\documentclass[11pt,twoside,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathrsfs}
\usepackage{lmodern,amssymb,mathtools,amsthm}
\usepackage[a4paper,textwidth=160mm,textheight=250mm,centering,headheight=12pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{indentfirst,xcolor}
\usepackage[colorlinks=true,linkcolor=black!45!blue,citecolor=black!45!blue,urlcolor=black!45!blue,
            bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{
 pdftitle={A symmetry criterion for localization of three and four quasiperiodic particles with a common frequency},
 pdfsubject={Spectral localization and absolutely continuous spectrum of infinite multiplicity for a fixed number of particles},
 pdfkeywords={Anderson localization, quasiperiodic operators, interacting particles, absolutely continuous spectrum, scattering theory}
}
\allowdisplaybreaks[4]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {.4\linespacing\@plus.2\linespacing}{-.5em}{\normalfont\itshape}}
\makeatother

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi\,#1}}.}
\newcommand{\Const}{\mathrm{C}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Three and four quasiperiodic particles]
{Localization  and delocalization of  interacting 
quasiperiodic particles}
\author[Shi]{Yunfeng Shi}
	\address[Y. Shi] {School of Mathematics,
		Sichuan University,
		Chengdu 610064,
		China}
	\email{yunfengshi@scu.edu.cn}
\date{}
\begin{document}

\begin{abstract}
We study localization and delocalization of $d\in\{3,4\}$ interacting
particles on $\Z$ in a real analytic quasiperiodic potential with a common frequency.
For asymmetric potentials we prove full spectrum Anderson localization
at sufficiently large coupling outside a frequency set of arbitrarily
small measure for each fixed phase and admissible interaction.
For symmetric potentials we obtain absolutely continuous spectrum of
infinite multiplicity for matched phases and suitable contact interactions.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}


Let $d\in\{3,4\}$ be the number of labelled particles and equip
$\T=\R/\Z$ with normalized Lebesgue measure.
For a phase $\theta\in\T^d$ and a common frequency $\omega\in\T$
we use $\theta+n\omega=(\theta_j+n_j\omega)_{j=1}^d$.
At coupling $\lambda>0$ and interaction translate
$a_{\mathrm{tr}}\in\Z^d$ we study the operator on $\ell^2(\Z^d)$ given by
\begin{equation}\label{eq:model}
 (H\psi)(n)=(\Delta_d\psi)(n)
      +\big[\lambda W(\theta+n\omega)+U(n+a_{\mathrm{tr}})\big]\psi(n).
\end{equation}
The adjacency operator is $(\Delta_d\psi)(n)=\sum_{m\sim n}\psi(m)$,
where $m\sim n$ means $\|m-n\|_1=1$. Each particle sees the
same real analytic profile $v\colon\T\to\R$ of least positive period one, with
\begin{equation}\label{eq:add}
 W(x)=W_v(x)=\sum_{i=1}^d v(x_i),\qquad
 \int_{\T}v(t)\,\dd t=0 .
\end{equation}
Subtracting the mean $v_{\mathrm{av}}$ of a general profile translates
the energy by $-d\lambda v_{\mathrm{av}}$, so we test symmetry after centering.

Given $m_{\mathrm{int}},\Const_{\mathrm{int}}>0$ we call
$U\colon\Z^d\to\R$ admissible at coupling $\lambda$ if
\begin{equation}\label{eq:complexity}
 \|U\|_\infty\le m_{\mathrm{int}}\lambda,\qquad
 \#\{U(\cdot+a)|_{\{0,\ldots,L-1\}^d}:a\in\Z^d\}
             \le L^{\Const_{\mathrm{int}}}\quad(L\in\N,\ L\ge2).
\end{equation}
Here $\N=\{1,2,\ldots\}$. The value at the origin of a translated
pattern of side two can be any value of $U$. Thus the distinct
values $U_1,\ldots,U_{N_{\mathrm{int}}}$ satisfy
$N_{\mathrm{int}}\le 2^{\Const_{\mathrm{int}}}$.

Following Bourgain and Kachkovskiy~\cite{BK}, we call $v$
\emph{symmetric} if there exist $\sigma\in\{-1,1\}$ and
$b_{\mathrm{sym}}\in\T$ such that
\begin{equation}\label{eq:negating}
             v(b_{\mathrm{sym}}+\sigma x)=-v(x)
                         \qquad(x\in\T).
\end{equation}
Otherwise $v$ is \emph{asymmetric}. For fixed $\sigma$ the shift
is unique modulo one since two such shifts differ by a period.
When $\sigma=1$, applying \eqref{eq:negating} twice gives
$2b_{\mathrm{sym}}=0$ in $\T$. Since $v$ is nonconstant,
$b_{\mathrm{sym}}=1/2$.

The operator $H$ is bounded and self-adjoint since $\Delta_d$ is a
sum of shifts and their adjoints and the diagonal is real and bounded.
We denote the absolutely continuous subspace by
$\mathcal H_{\mathrm{ac}}(H)$ and the set of energies of infinite
absolutely continuous multiplicity by $\mathcal D_\infty(H)$,
defined up to Lebesgue null sets. We use $\mathbf1_S$ for an
indicator and $|S|$ for cardinality or Lebesgue measure.
A solution on $\Z^d$ is polynomially bounded if
$|\psi(n)|\le \Const(1+\|n\|_\infty)^q$ for some $\Const,q\ge0$.

\subsection{Main results}

\begin{theorem}\label{thm:core}
Let $d\in\{3,4\}$ and consider \eqref{eq:model} with  $v$ specified above.

\noindent\textup{(i)} Suppose $v$ is asymmetric. For every
$\Const_{\mathrm{int}}>0$ there is
$c_{\mathrm{loc}}=c_{\mathrm{loc}}(d,v,\Const_{\mathrm{int}})>0$ such
that for every $m_{\mathrm{int}}>0$ and $0<\varepsilon<1$ there is a threshold
$\lambda_0=\lambda_0(d,v,m_{\mathrm{int}},\Const_{\mathrm{int}},\varepsilon)>1$
with the following property. For each $\lambda\ge\lambda_0$, $\theta\in\T^d$ and $U$
satisfying \eqref{eq:complexity}, there is a measurable
$\Omega=\Omega(\lambda,\theta,U)\subset\T$ of measure greater than
$1-\varepsilon$. For every $\omega\in\Omega$ and every
$a_{\mathrm{tr}}\in\Z^d$ the operator $H$ has pure point spectral
type on its full spectrum and, for every $E\in\R$, each
polynomially bounded solution of $H\psi=E\psi$ satisfies
\[
 |\psi(n)|\le \Const_\psi
       \exp\big(-c_{\mathrm{loc}}(\log\lambda)\|n\|_\infty\big)
                      \qquad(n\in\Z^d).
\]
The finite prefactor $\Const_\psi$ may depend on the operator and the solution.

\par\smallskip\noindent\textup{(ii)} Suppose $v$ is symmetric with
$\|v\|_\infty=1$. Choose $\sigma,b_{\mathrm{sym}}$ satisfying
\eqref{eq:negating} and fix any $\theta\in\T^d$ with
$\theta_2=b_{\mathrm{sym}}+\sigma\theta_1$. Take $a_{\mathrm{tr}}=0$
and, for $u=M\lambda$, the interaction
\begin{equation}\label{eq:signed-model}
 U(n)=u\left(\mathbf1_{\{n_1=\sigma n_2\}}+
       \sum_{\substack{1\le r<s\le d\\(r,s)\ne(1,2)}}
                      \mathbf1_{\{n_r=n_s\}}\right).
\end{equation}
For every $0<\varepsilon<1$ there exist a compact set
$\Omega_{\mathrm{ac}}\subset\T$ of measure greater than
$1-\varepsilon$ and a number $M_0>0$, both depending only on
$d,v,\theta,\sigma,\varepsilon$. For each $M\ge M_0$ there are
$\lambda_{\mathrm{ac}}>1$ and $\Const_{\mathrm{ac}}>0$ depending
only on $d,v,\theta,\sigma,\varepsilon,M$ such that
\begin{equation}\label{eq:symmetric-band}
 \big|[u-(d-2)\lambda,u+(d-2)\lambda]
                 \setminus\mathcal D_\infty(H)\big|
                      \le\Const_{\mathrm{ac}}
\end{equation}
for all $\lambda\ge\lambda_{\mathrm{ac}}$ and all $\omega\in\Omega_{\mathrm{ac}}$.
\end{theorem}

\subsection{Related work}

For particles with finite-range interactions in a common random
potential, Chulaevsky and Suhov proved Anderson localization at
large disorder for two particles~\cite{CS2} and extended the result
by induction to any fixed number of particles~\cite{CSN}.
Aizenman and Warzel~\cite{AW} proved dynamical localization by the
fractional moment method. In these models the random variables at
distinct sites are independent. In \eqref{eq:model} one rotation
determines the potential at every site.

Bourgain and Goldstein~\cite{BG} developed the Green function approach
to localization for analytic quasiperiodic potentials. In higher
dimensions Bourgain, Goldstein and Schlag~\cite{BGS},
Bourgain~\cite{Bou} and Jitomirskaya, Liu and Shi~\cite{JLS} use
several frequency parameters. The diagonal $(\omega,\ldots,\omega)$
has measure zero in the ambient torus and may lie entirely in the
exceptional set.

For two particles with a common frequency, Bourgain and
Kachkovskiy~\cite{BK} proved full spectrum
localization for asymmetric profiles. Their initial estimate uses
the absence of line segments in the level sets of $v(x_1)+v(x_2)$.
For three particles the asymmetric profile
$v(x)=\cos(2\pi x)+a\cos(4\pi x)$, $a\ne0$, already gives
\[
 v(x)+v(x+1/3)+v(x+2/3)=0 \qquad(x\in\R).
\]
Each harmonic sums to zero over the three translates, although
the first forces $b_{\mathrm{sym}}=1/2$ in \eqref{eq:negating}
and the second rules out that shift. A fourth coordinate
fixed at $y$ yields a line at level $v(y)$ for every $y\in\T$.
 For symmetric profiles bounded and analytic on
$|\operatorname{Im}z|\le20$, Bourgain and Kachkovskiy~\cite{BK}
proved localization outside intervals of total length $o(\lambda)$
centered at the values of $U$. 

For $d=3,4$ even ordinary pairwise contacts give a counterexample
to the analogous localization statement. Take $v(x)=\cos(2\pi x)$,
$\theta_2=\theta_1+1/2$ and $\sigma=1$ in \eqref{eq:signed-model}.
For fixed sufficiently large $M$ and $\omega\in\Omega_{\mathrm{ac}}$,
the part of $\mathcal D_\infty(H)$ left after deleting any intervals
of total length $o(\lambda)$ has measure at least
$2(d-2)\lambda-o(\lambda)$ by \eqref{eq:symmetric-band}.

To exclude double resonances, Bourgain and Kachkovskiy~\cite{BK}
use Wolff's Kakeya maximal function estimate~\cite{Wolff} to count
exceptional directions in the joint space of frequencies and phases.
For a one-dimensional operator with several frequencies,
Shi~\cite{Shi} proves localization at positive Lyapunov
exponents for each fixed Diophantine frequency vector and almost
every phase. To obtain the exact decay rate, Shi compares crossings
of translated levels to exclude distant approximate eigenvectors
at typical spectral pairs~\cite{Shi}.

Shi~\cite{Shi} uses discriminants to continue the simple
eigenvalues of finite Jacobi matrices holomorphically in the phase.
We continue central eigenvalues in the common frequency at fixed
phase. To allow for persistent multiplicities we approximate the
central matrix by a matrix polynomial and take the discriminant of
the square-free part of its characteristic polynomial.

\subsection{Main ideas and new ingredients of the proof (Summarized by AI)}

The second-order term in the Schur complement reveals whether
two hops can advance the particles whose potential energies cancel.

\paragraph{Returns and localization.}
For asymmetric $v$ at least three coordinates vary along any
line where $W$ is constant. Two hops cannot advance all three.
Outside a sparse exceptional set each isolated resonant block $J$
has fixed moving indices, so a two-step path back to $J$ retraces
any moving edge. For $h=\lambda^{-1}$ the Schur complement of
$(H-E)/\lambda$ on $J$ has leading terms
\begin{equation}\label{eq:outline}
 C_J+A(x,\mathbf a)I_J-h^2\operatorname{diag}_{j\in J}G_j(x,\mathbf a).
\end{equation}
At zero transverse displacement $\mathbf a=0$ the moving sum $A$
vanishes but the second-order returns $G_j$, sums of reciprocal
energy gaps, restore dependence on the line parameter $x$.
With at most one spectator, the $x$-independent matrix $C_J$ acts on a
single site or a finite chain. We track moving poles for single
sites and use analytic continuation and algebraic groups for chains.
For each retained frequency the normalized determinant is not
identically zero in $x$.

\paragraph{Pair hopping and delocalization.}
Under the phase matching in Theorem~\ref{thm:core}\,\textup{(ii)}
the cancellation persists along $n_1=\sigma n_2$. Four two-step
paths return to each site and two reach each neighbor on the line.
The pair Schur complement thus produces a leading hopping coefficient
$2h^2/M$, or $2/u$ in physical units. Pair wave packets of speed
comparable to $u^{-1}$ separate from low-energy spectators of speed
$O_M(\lambda^{-2})$, allowing a moving cutoff in Cook's method.
Infinite-rank spectator projections give the channel infinite
multiplicity, which the wave operator transfers to $H$.

\paragraph{Counting resonances.}
A sphere in four dimensions can receive linearly many orbit visits
without containing a segment. We supplement the line test of
Bourgain and Kachkovskiy~\cite[Theorem~5.1]{BK} with bounded-degree
algebraic curves in selected planes. In three dimensions the
corresponding sections are lines. An integer lift and the determinant
method yield a sublinear count controlling the number of small
singular values.

\paragraph{Eliminating the energy.}
At fixed phase a change of $1/K_{\mathrm{far}}$ in the common frequency
moves the lifted phase at distance $K_{\mathrm{far}}$ by order one but
shifts normalized eigenvalues in a central box of radius
$R_{\mathrm{cen}}\ll_v K_{\mathrm{far}}$ by only
$O_v(R_{\mathrm{cen}}/K_{\mathrm{far}})$. Freezing the energy and local
frequency gives a reference point via the large deviation estimate
on lines. Cartan's estimate along each moving eigenvalue branch
then permits summation over distant boxes without counting directions.

\subsection{Outline of this paper}

Sections~\ref{sec:short}--\ref{sec:one-dim} analyze the return determinant
for single sites and chains through finite continuation, algebraic variation
and one-dimensional subgroups. Section~\ref{sec:counting} counts visits of a
common rotation, while Sections~\ref{sec:families}--\ref{sec:msa} establish
transverse sublevel bounds, initial Green function estimates and multi-scale
propagation. Section~\ref{sec:elim} eliminates the energy to prove
Theorem~\ref{thm:core}\,\textup{(i)}. Finally,
Sections~\ref{sec:pair}--\ref{sec:ac} construct the pair waves and wave
operator for Theorem~\ref{thm:core}\,\textup{(ii)}.

\subsection{Some notation in the paper}

For $x\in\Z^d$ we use $|x|=\|x\|_\infty$ and for $t\in\R$ we denote
its distance to $\Z$ by $\|t\|_{\T}$. In complex Euclidean space,
$B(z,r)$ is the open ball of radius $r$. We identify periodic
analytic functions with their holomorphic lifts to a strip.
Positive constants $\Const,c$ may change between estimates.
In the localization proof, these constants and those implicit in
$O(\cdot)$, $\ll$ and $\asymp$ depend only on
$d,v,m_{\mathrm{int}},\Const_{\mathrm{int}},\varepsilon$ and the fixed
exponents unless a subscript indicates otherwise. The bounds are
uniform in the energy, pattern, phase, translate, scale, retained
frequency and coupling in the stated ranges. We specify dependencies
locally in the proof of the symmetric counterexample.
\subsection{Acknowledgment of AI assistance}

The results of this paper emerged primarily from sustained and intensive interactions between the author  and a large language model (LLM). Throughout this process, the author  continually refined his  understanding of the problem, adjusted the direction of the research and guided the LLM in exploring possible approaches to the proof.  
The author  has  independently checked and verified some of the proofs in this paper and has  developed a substantial understanding of the main ideas underlying the argument, but not all the detail of the proof. The proof has also undergone multiple rounds of review by the LLM. The author's  own verification of the entire proof is still in progress. In view of the importance of the problem, I have decided to make the present version available on the Hexagon website, so as to facilitate exchange with interested colleagues. This version was generated by the LLM and has undergone preliminary revision by the author. We will later prepare a more accessible exposition of the results on the arXiv website and to develop a deeper understanding of the proof.
\section{Short cancellations and scalar returns}\label{sec:short}

Assume that $v$ is asymmetric. In \eqref{eq:outline} the moving
potential vanishes on the cancellation line. Its transverse
derivatives and the two-step returns are the first terms that can
restore variation along the line. We retain both contributions
even when the constant block has a multiple eigenvalue.

\subsection{Rigidity of the moving coordinates}

A coordinate moves if its velocity is nonzero. Denote by
$c_k$ the Fourier coefficients of $v$ and by $S=\{k\ge1:c_k\ne0\}$
the positive support. The least period gives $\gcd S=1$,
since any common divisor $g>1$ would make $1/g$ a period.

\begin{lemma}[Short cancellations]\label{lem:four-lines}
Suppose $W_v$ is constant on a nontrivial real line segment
with at most four moving coordinates. Their number $r$ is three
or four. After an affine change of parameter the moving terms satisfy
\[
    f_i(x)=v(p_i x+b_i),\qquad
    p_i\in\Z\setminus\{0\},\quad
    \gcd_i |p_i|=1,\quad b_i\in\T,\qquad
    \sum_{i=1}^r f_i=0 .
\]
Every absolute speed occurs at least twice. For $r=3$ all
$|p_i|=1$ and taking any moving coordinate as parameter gives
$v(x),v(x+1/3),v(x+2/3)$ up to permutation. A triple occurs
exactly when $S\cap3\Z=\varnothing$. For $r=4$ the ordered
absolute speeds are $(1,1,1,1)$ or $(p,p,q,q)$ with coprime
$1\le p<q$.

The only complex linear relations among the $f_i$ are multiples
of their zero sum. Likewise $\sum_i f_i'=0$ generates all relations
among the derivatives. After any relabeling, the functions
\begin{equation}\label{eq:four-tangent}
            1,\qquad f_i',\qquad x f_i'\quad(2\le i\le r)
\end{equation}
are linearly independent over $\C$ on every nontrivial interval.
For fixed $v$ only finitely many affine lines in the moving
coordinates occur modulo integral translations.
\end{lemma}

\begin{proof}
\emph{Extreme speeds.}
Let $a_i\ne0$ be the original velocities. Real analyticity extends
the identity to $\R$ and averaging gives
\[
 \sum_i v(a_ix+b_i)=\sum_i\int_\T v(y)\,\dd y=0
\]
by \eqref{eq:add}. Multiplying by $\exp(-2\pi\mathrm i\xi x)$
and averaging on $[0,T]$ as $T\to\infty$, we obtain
\[
 \sum_{i,k:\,a_i k=\xi}c_k\exp(2\pi\mathrm i k b_i)=0
 \qquad(\xi\in\R)
\]
by absolute convergence. For $\xi=\min_i|a_i|\min S$ every
nonzero summand has modulus $|c_{\min S}|$ and comes from
a slowest coordinate. Hence the minimum occurs at least twice.

In particular $r\ne1$. For a cancelling pair the two speeds
would agree in modulus. Parametrizing by the first argument
would then give \eqref{eq:negating}, contrary to asymmetry.
Thus $r\ge3$ and no pair in the sum cancels.

Suppose $A=\max_i|a_i|$ occurs once. Denote the largest
remaining speed by $A'<A$. For every $k\in S$, cancellation
at frequency $Ak$ requires by the triangle inequality a slower term
of absolute index $k'\in S$ satisfying
\[
         k'\ge (A/A')k,\qquad |c_{k'}|\ge |c_k|/(r-1).
\]
Starting at $k_0=\min S$, iteration and analytic Fourier decay give
\[
 k_n\ge (A/A')^n k_0,\qquad
 (r-1)^{-n}|c_{k_0}|\le |c_{k_n}|\le \Const_v e^{-c_v k_n}
 \qquad(n\ge0),
\]
which is impossible. Hence the maximum occurs at least twice.
For a common absolute speed we normalize it to one. Otherwise
$r=4$ and each speed occurs twice. The two pair sums are
nonzero, opposite and of mean zero. A common nonzero frequency
is an integral multiple of each speed, so their ratio is rational.
Rescaling yields the primitive speeds $p,q$.

\paragraph{The triple.}
For $r=3$ take the first moving coordinate as parameter, so
$f_1=v$. At $k\in S$, the numbers
$c_{p_i k}\exp(2\pi\mathrm i p_i k b_i)$ have equal positive
modulus and zero sum. Their pairwise ratios are primitive cube
roots of unity. Choosing $i\ne j$ with $p_i=p_j$, we get
\begin{align*}
 &3k(b_i-b_j)\in\Z,\qquad k(b_i-b_j)\notin\Z \qquad(k\in S),\\
 &\gcd S=1\quad\Longrightarrow\quad
 b_i-b_j=\pm1/3\pmod1,\qquad S\cap3\Z=\varnothing .
\end{align*}
Conversely, if $S\cap3\Z=\varnothing$, the geometric sum formula
gives $\sum_{\ell=0}^2 f_i(x+\ell/3)=0$. Two translates are
$f_i,f_j$, so the third must be the remaining function.
Since the list contains $v$, it consists of the three stated translates.

\paragraph{Relations and transverse derivatives.}
Since $p_i\in\Z\setminus\{0\}$, all $f_i$ have $L^2(0,1)$ norm
$\|v\|_2>0$. For $r=3$ and $i\ne j$,
\[
 \|f_i+f_j\|_2^2=\|v\|_2^2
 \quad\Longrightarrow\quad
 \langle f_i,f_j\rangle=-\tfrac12\|v\|_2^2,
\]
so any two functions are independent. For $r=4$ the nonzero
functions $h_i=f_1+f_i$ are mutually orthogonal. Indeed, for
$\{i,j,k\}=\{2,3,4\}$ we have $\|f_1+f_i+f_j\|_2^2=\|f_k\|_2^2$,
whence
\[
 2\langle h_i,h_j\rangle
   =\|f_1\|_2^2+\|f_k\|_2^2-\|f_i\|_2^2-\|f_j\|_2^2=0 .
\]
In both cases the complex span has dimension $r-1$. Integrating
a relation among the derivatives yields a constant, necessarily
zero by the mean of each $f_i$. For a relation in
\eqref{eq:four-tangent}, continue along $\R$ and subtract its value
at $x$ from its value at $x+1$. Independence of $f_2',\ldots,f_r'$
forces all coefficients of $x f_i'$ to vanish. Averaging eliminates
the constant, leaving the independent derivatives.

\paragraph{Finiteness of the lines.}
Choose a fastest coordinate as the first and use its value $t$
as parameter. The other coordinates are $A_i t+B_i$ with
$|A_i|\le1$ and $B_i\in\T$ modulo integral translations. The solutions with all $A_i\ne0$ of
\[
  \Phi(A,B)(t):=v(t)+\sum_{i=2}^r v(A_i t+B_i)=0
                    \qquad(0\le t\le1)
\]
form a compact set. In fact, the identity persists under limits.
A zero limiting slope is possible only for $r=4$,
with both slower slopes tending to zero. The remaining two terms
would then sum to a constant, hence to zero by averaging, which asymmetry excludes.

The columns of $\dd\Phi$ corresponding to $B_i,A_i$ become,
under $t=p_1x+b_1$,
\[
 v'(A_it+B_i)=f_i'(x)/p_i,\qquad
 t v'(A_it+B_i)=(p_1x+b_1)f_i'(x)/p_i .
\]
Thus \eqref{eq:four-tangent} gives injectivity. Compactness of
the unit sphere and Taylor's formula in local lifts give at
each solution
\[
 \|\Phi((A,B)+\Delta)\|_\infty
 \ge c_{A,B}\|\Delta\|-\Const_{A,B}\|\Delta\|^2,\qquad c_{A,B}>0 .
\]
Each solution is isolated. Compactness and the finite number
of choices of first coordinate prove the claim.
\end{proof}

\paragraph{An unequal-speed cancellation.}
For the asymmetric profile $v(x)=\cos(2\pi x)+2^{-1/2}\cos(4\pi x)$
the addition formula gives
\[
 v(x)+v(x+1/2)=\sqrt2\cos(4\pi x)
              =-v(2x+3/8)-v(2x+5/8).
\]
Thus the list $(1,1,2,2)$ occurs even for a two-harmonic profile.

\subsection{The normalized return matrix}

\paragraph{Scale hierarchy guide.}
Let $h=\lambda^{-1}>0$. For a transverse displacement
$\mathbf a=(a_2,\ldots,a_r)\in\C^{r-1}$ and eigenvalues $s_\ell$ of a
real symmetric block $C_0$ of size $b$ the scales are
\[
 0<h^2\le M_{\mathrm{row}}=\max(h^2,\|\mathbf a\|_\infty)
       \le m_\ell=\max(M_{\mathrm{row}},|s_\ell|)
           \qquad(1\le\ell\le b).
\]
Each hop contributes $h$, giving $h^2$ for a return.
The common scale $M_{\mathrm{row}}$ compares the return with the
transverse variation. The row scale $m_\ell$ also accounts for
the unperturbed eigenvalue $s_\ell$, including $s_\ell=0$.

Fix a line of Lemma~\ref{lem:four-lines}. Holding its first
coordinate fixed gives transverse variations of the other
intercepts. For $\zeta\in\C^{r-1}$ the resulting tangent is
\[
 T_\zeta(x)=\sum_{i=2}^r\zeta_i v'(p_ix+b_i)
           =\sum_{i=2}^r(\zeta_i/p_i)f_i'(x).
\]
Thus $T_\zeta$ is constant only for $\zeta=0$ by
\eqref{eq:four-tangent}. For $a_1=0$ and $\|\mathbf a\|_\infty$ sufficiently
small, Taylor's theorem and the zero sum give
\[
 A(x,\mathbf a)=\sum_{i=1}^r v(p_ix+b_i+a_i)
       =T_{\mathbf a}(x)+O_v(\|\mathbf a\|_\infty^2)
\]
in \eqref{eq:outline}. If $v$ is bounded on $|\operatorname{Im}z|<s_v$, take
$|\operatorname{Im}x|<s_v/(4\max_i |p_i|)$ and $\|\mathbf a\|_\infty<s_v/4$.
Cauchy's estimate then bounds the second derivatives on the
intervening segments uniformly over the finite line list.

\paragraph{Edge denominators.}
For two sites with identical moving indices, a path of length
two using a moving edge must retrace it. At a neighbor with
diagonal gap $D\ne0$ the second-order Schur complement term is
$-hD^{-1}h=-h^2/D$. Paths confined to a spectator
coordinate can connect distinct sites.

The rectangle produces the same allowed moving steps in each row.
Fix their nonempty list $I\subset\{1,\ldots,r\}\times\{-1,1\}$.
For the limiting test in \eqref{eq:outline}, fix
$t\in\T\setminus\{0\}$ and real offsets $a_{j,i,\sigma}$
independent of $\mathbf a$. We define
\begin{align}
 D_{j,i,\sigma}(x)&=a_{j,i,\sigma}
       +v(p_i x+b_i+\sigma t)-v(p_i x+b_i),\notag\\
 G_j(x)&=\sum_{(i,\sigma)\in I}D_{j,i,\sigma}(x)^{-1},\qquad
 G(x)=\operatorname{diag}(G_1(x),\ldots,G_b(x)),\label{eq:return-def}\\
 P(x)&=\prod_{j=1}^b\prod_{(i,\sigma)\in I}D_{j,i,\sigma}(x).\notag
\end{align}
The offsets may vary from row to row. For $t\ne0$ on $\T$ no
denominator is identically zero. Integrating in $x$ would first
give zero offset and then $\sigma t$ would be a period of $v$.
In particular $P\not\equiv0$.

Let
\[
 d_v=\operatorname{trdeg}_{\C}\C\big(v(z+c):c\in\R\big)
                                      \in\N\cup\{\infty\}
\]
be the transcendence degree of the field generated by the
translates on a common strip. A positive integer $b$ is admissible
for the test if $b=1$ or if $b>1$, $r=3$ and either $d_v=\infty$ or $b=2$.

\paragraph{The limiting parameters.}
Fix $K>0$. Let $Q$ be real orthogonal, $\mathscr B,\mathscr L$
real diagonal and $\mathscr E$ complex, all of size $b$ and
independent of $x$. With subscripts denoting diagonal entries, impose the conditions
\begin{align*}
 &\mathscr L_\ell\ge0,\quad \max(|\mathscr B_\ell|,\mathscr L_\ell)=1
                                     \quad(1\le\ell\le b),\\
 &\tau\ge0,\qquad \max(\|\zeta\|_\infty,\tau)=1,\qquad
      \|\mathscr E\|\le K\|\zeta\|_\infty .
\end{align*}
The function to be tested is
\begin{equation}\label{eq:all-four-test}
 P(x)\det\!\left(\mathscr B+\mathscr L Q^{\mathsf t}
      (\mathscr E+T_\zeta(x)I_b-\tau G(x))Q\right).
\end{equation}
For compatible matrices $R,Q$ and the coordinate vectors $e_j$,
\[
 R G Q=\sum_{j=1}^b G_j (Re_j)(e_j^{\mathsf t}Q).
\]
Each outer product has rank at most one and selecting it
in two columns gives zero. By multilinearity the determinant
in \eqref{eq:all-four-test} is affine in each $G_j$. Hence a
single factor $P$ clears all denominators with multiplicities.
The resulting polynomial in the edge denominators extends to $t=0$.

\paragraph{Row division.}
For $C_0=Q\operatorname{diag}(s_\ell)Q^{\mathsf t}$ let
\[
 \mathscr B_\ell=s_\ell/m_\ell,\qquad
 \mathscr L_\ell=M_{\mathrm{row}}/m_\ell,\qquad
 \zeta=\mathbf a/M_{\mathrm{row}},\qquad\tau=h^2/M_{\mathrm{row}} .
\]
Then $\max(|\mathscr B_\ell|,\mathscr L_\ell)=
\max(\|\zeta\|_\infty,\tau)=1$. Conjugating
by $Q$ and dividing row $\ell$ by $m_\ell$ gives, for any $\mathscr E$,
\begin{equation}\label{eq:sp-normalized}
 \frac{P\det(C_0+M_{\mathrm{row}}\mathscr E+T_{\mathbf a} I_b-h^2G)}{\prod_\ell m_\ell}
   =P\det\!\left(\mathscr B+\mathscr L Q^{\mathsf t}
       (\mathscr E+T_\zeta I_b-\tau G)Q\right).
\end{equation}
As $h\to0$ the inequality $\|\mathscr E\|\le K\|\zeta\|_\infty+o(1)$
passes to the limit. For a matrix error $\Delta$ outside the
reciprocals the normalized error satisfies
\[
 \|\operatorname{diag}(m_\ell^{-1})Q^{\mathsf t}\Delta Q\|
 \le M_{\mathrm{row}}^{-1}\|\Delta\|=o(1)
 \quad\text{if }\|\Delta\|=o(M_{\mathrm{row}}).
\]
An $o(1)$ change of the denominators on the strip also costs
$o(1)$ in the cleared expression, provided $P$ uses the changed
factors. Indeed for fixed $v,K$, bounded $b$ and bounded offsets,
the polynomial is uniformly continuous on the resulting bounded
sets. No separation of the eigenvalues is needed.

\paragraph{One compression for all block sizes.}
Since $P\not\equiv0$ for $t\ne0$, we may cancel $P$ in the
field of meromorphic functions. Let $J_{\mathrm{act}}=\{\ell:\mathscr L_\ell>0\}$,
$l=|J_{\mathrm{act}}|$ and let $V_{\mathrm{act}}$ consist of the corresponding
columns of $Q$. Each omitted row has only its diagonal entry
$\mathscr B_\ell=\pm1$. Expanding along those rows and dividing
each retained row by $\mathscr L_\ell$ reduces identical vanishing
in \eqref{eq:all-four-test} to
\[
 \det(B_{\mathrm{act}}+T_\zeta I_l-\tau V_{\mathrm{act}}^{\mathsf t}G V_{\mathrm{act}})\equiv0,\qquad
 B_{\mathrm{act}}=\operatorname{diag}_{\ell\in J_{\mathrm{act}}}
 (\mathscr B_\ell/\mathscr L_\ell)+V_{\mathrm{act}}^{\mathsf t}\mathscr E V_{\mathrm{act}} .
\]
The empty determinant is one. If $l>0$ and $\tau=0$ then
$\|\zeta\|_\infty=1$, so the nonconstant $T_\zeta$ cannot solve a
monic polynomial with constant coefficients. Thus any identity
requires $l\ge1$ and $\tau>0$. Dividing the matrix by $\tau$ gives
\begin{equation}\label{eq:active-det}
 \det(C+T_{\zeta/\tau} I_l-V_{\mathrm{act}}^{\mathsf t}G V_{\mathrm{act}})\equiv0,\qquad
 C=B_{\mathrm{act}}/\tau,\qquad V_{\mathrm{act}}^{\mathsf t}V_{\mathrm{act}}=I_l .
\end{equation}
If $\zeta=0$, the normalization forces $\mathscr E=0$ and
$\tau=1$, so $C$ is real diagonal. No bound on $C$ is needed.

\subsection{Moving poles of a scalar return}

At a single site \eqref{eq:active-det} would put $G_1$ in the
span of the constant function and the transverse derivatives.
We allow any fixed finite-dimensional space of meromorphic germs
in place of the span.

\begin{lemma}[Moving poles]\label{lem:movable}
Fix a line of Lemma~\ref{lem:four-lines} and one row of
\eqref{eq:return-def} with a nonempty edge set $I$ and fixed real
offsets. Let $\mathcal M$ be a finite-dimensional complex vector
space of meromorphic germs along a nondegenerate real interval.
The return belongs to $\mathcal M$ for only finitely many
$t\in\T\setminus\{0\}$. The exceptional set may depend on the
line, edge set, offsets and $\mathcal M$.
\end{lemma}

\begin{proof}
For each edge $e=(i,\sigma)\in I$ abbreviate $f_e=f_i$,
$\rho_e=\sigma/p_i$ and denote its offset by $a_e$. The return is
\[
 G_{\mathrm{sc}}(x,t)=\sum_{e\in I}\frac1{D_e(x,t)},\qquad
 D_e(x,t)=a_e+f_e(x+\rho_e t)-f_e(x).
\]
Each $D_e(\cdot,t)$ is nonzero as a germ for $t\ne0$ on $\T$
by the period test after \eqref{eq:return-def}.

\paragraph{Separation of the two variables.}
Suppose distinct exceptional $t_n$ converge modulo one. Choose a
basis $g_\ell=G_{\mathrm{sc}}(\cdot,t_{n_\ell})$ of the span of
the selected returns. Removing the zeros of all $D_e(\cdot,t_n)$
leaves a dense set. By the identity theorem its evaluations
separate the span. Thus we can choose points $x_j$ there with
\[
 V_{\mathrm{ev}}=(g_\ell(x_j))_{j,\ell}\ \text{invertible},
 \qquad
 (\beta_\ell(t))_\ell=V_{\mathrm{ev}}^{-1}(G_{\mathrm{sc}}(x_j,t))_j .
\]
The coefficients $\beta_\ell$ are meromorphic and satisfy
\begin{equation}\label{eq:separated-return}
                   G_{\mathrm{sc}}(x,t)=\sum_\ell g_\ell(x)\beta_\ell(t).
\end{equation}
In fact, for every real $x$ in the dense set the identity holds at
every $t_n$. The identity theorem in $t$ applies after clearing
local poles even if $t_n\to0$. The identity theorem in $x$ gives
\eqref{eq:separated-return} as a meromorphic identity, with the
empty sum allowed for a zero span.

Denote the largest active speed by
$p_*=\max_{(i,\sigma)\in I}|p_i|$. Whenever $v$ is meromorphic
on $|\operatorname{Im}z|<s$, the sampled functions $g_\ell$
and $\beta_\ell$ are meromorphic for
$p_*|\operatorname{Im}x|<s$ and $|\operatorname{Im}t|<s$,
respectively. Thus \eqref{eq:separated-return} holds throughout
$p_*|\operatorname{Im}x|+|\operatorname{Im}t|<s$ by continuation.

\paragraph{Reciprocal derivatives.}
For every nonempty subset $A\subset\{1,\ldots,r\}$,
\begin{equation}\label{eq:reciprocal-subsets}
                        \sum_{i\in A}1/f_i'\not\equiv0.
\end{equation}
Lemma~\ref{lem:four-lines} gives the assertion for one or two
indices by nonproportionality. For $|A|=3$ a vanishing sum
would give, after clearing denominators,
\[
 \sum_{i<j,\ i,j\in A} f'_i f'_j=0,\qquad
 \left\|\sum_{i\in A}f'_i\right\|_2^2
       =\sum_{i\in A}p_i^2\|v'\|_2^2 .
\]
The squared norm on the left is zero if $r=3$. For $r=4$ it is
$p_k^2\|v'\|_2^2$ for the omitted $k$ and $|p_k|$ occurs
again in $A$. Both cases are impossible.

For $|A|=4$ a vanishing sum makes the third elementary symmetric
function of the $f'_i$ zero. Since $\sum_i f'_i=0$, the polynomial
$\prod_i(X-f'_i)$ is even. In the field of meromorphic germs
$-f'_1$ must equal another derivative, again impossible.

\paragraph{Residues on a moving graph.}
Suppose a nonconstant local holomorphic function $\xi$ gives
a graph $t=\xi(x)/\rho_{e_0}$ on which $D_{e_0}=0$ in the
domain of \eqref{eq:separated-return}. Let $J$ consist of all
edges whose denominators vanish identically on the graph.
With $\chi_e=\rho_e/\rho_{e_0}$ we have
\begin{equation}\label{eq:graph-shift}
           f_e(x+\chi_e\xi(x))=f_e(x)-a_e\qquad(e\in J).
\end{equation}
For $e\in J$, nonconstancy of $f_e(x)-a_e$ implies nonconstancy
of the shifted argument. By \eqref{eq:graph-shift} at a generic point of the graph
\[
  \partial_t D_e=\rho_e f'_e(x+\chi_e\xi(x))\ne0,\qquad
  f'_e(x+\chi_e\xi(x))(1+\chi_e\xi'(x))=f'_e(x).
\]
The other reciprocals are regular there, even at poles of
their denominators. The poles of the separated sum in
\eqref{eq:separated-return} lie on coordinate lines, so its
$t$-residue vanishes. Multiplication by $\rho_{e_0}$ gives
\begin{equation}\label{eq:graph-residue}
  0=\sum_{e\in J}\frac{1}{\chi_e f_e'(x+\chi_e\xi(x))}
   =\sum_{e\in J}\frac{\chi_e^{-1}+\xi'(x)}{f_e'(x)} .
\end{equation}
In particular, the ratios $\chi_e$ cannot all be one. Otherwise
each coordinate occurs at most once in $J$ and the first sum
contradicts \eqref{eq:reciprocal-subsets} at $x+\xi(x)$.

\paragraph{A vanishing offset.}
If $a_{e_0}=0$, choose a real extremum $x_0$ and a local
holomorphic coordinate $w$ with $w(x_0)=0$ such that
\[
 f_{e_0}(x)-f_{e_0}(x_0)=w(x)^m,\qquad
 \xi(x)=w^{-1}(-w(x))-x,\qquad \xi'(x_0)=-2
\]
for some even $m\ge2$. For $e\in J$, evaluation of
\eqref{eq:graph-shift} at $x_0$ gives $a_e=0$. Comparing the
first nonconstant terms, of order $m_e$, yields
\[
 (1-2\chi_e)^{m_e}=1,\qquad \chi_e\in\R\setminus\{0\}
 \quad\Longrightarrow\quad \chi_e=1 .
\]
The equality $\chi_e=1$ for all $e\in J$ contradicts
\eqref{eq:graph-residue} by \eqref{eq:reciprocal-subsets}.
Thus all offsets are nonzero.

\paragraph{Rational recovery of the shifted values.}
Choose $\rho_*$ among the $\rho_e$ with $|\rho_*|=1/p_*$. The
corresponding edges have distinct coordinates $i\in A_*$ and
offsets $a_i^*$. Let $F=(f_i)_{i\in A_*}$ and let $Z$ be its
Zariski closure on a disk of regularity in the common strip.
By the identity theorem $Z$ is irreducible and independent of
the disk. Lemma~\ref{lem:four-lines} and the zero means exclude
any affine relation between two coordinates. On $Z\times Z$ let
\[
             \mathscr R(X,Y)=\sum_{i\in A_*}\frac1{a_i^*+Y_i-X_i}.
\]
We show that $Y$ can be recovered rationally from finitely many
values $\mathscr R(F(x_\ell),Y)$ with all $x_\ell$ in the given disk.

For generic $Y\in Z$ each divisor
$D_i(Y)=\{X\in Z_{\mathrm{sm}}:X_i=Y_i+a_i^*\}$ is nonempty
and reduced. Indeed, the coordinate image on the smooth locus
is cofinite by Chevalley's theorem. In characteristic zero
each irreducible component of the critical locus maps to a point,
so there are only finitely many critical values.

For $i\ne k$ let $Z_{ik}$ be the closure of the projection to
coordinates $i,k$. If $Z_{ik}=\C^2$, the fiber dimension theorem
gives $\operatorname{codim}(D_i(Y)\cap D_k(Y))=2$ generically.
If $Z_{ik}$ is a curve, intersection for generic $Y$ would imply
\[
 Z_{ik}+(a_i^*,a_k^*)=Z_{ik}
 \quad\Longrightarrow\quad P_0+\C(a_i^*,a_k^*)\subset Z_{ik}
 \qquad(P_0\in Z_{ik})
\]
by iteration and Zariski closure. Since $(a_i^*,a_k^*)\ne0$,
irreducibility would make $Z_{ik}$ a line. Thus for generic $Y$
no two divisors share a component.

Suppose $\mathscr R(\cdot,Y)=\mathscr R(\cdot,Y')$ for $Y,Y'$
in the resulting open set. Each polar component matches a unique
term on either side. At a general point $X$ of a component
matching $i,k$, let $d_i=a_i^*+Y_i-X_i$ and $d'_k=a_k^*+Y'_k-X_k$.
Equality of principal parts gives
\[
 d_i^{-1}-(d'_k)^{-1}\in\mathcal O_{Z,X}
 \ \Longrightarrow\ d'_k-d_i\in\mathfrak m_X^2
 \ \Longrightarrow\ \dd X_i=\dd X_k\quad\text{on }T_XZ .
\]
For $i\ne k$, the zero locus of $\dd(X_i-X_k)$ is proper.
A component of a fiber of $X_i$ has codimension one, so the
zero locus can contain such components for only finitely many
fiber values. Excluding those values leaves $i=k$ for every
match, whence $Y_i=Y'_i$ for all $i$.

Clearing denominators in the difference leaves a polynomial
of degree at most $2|A_*|-1$ in $X$. By Zariski density
finitely many evaluations at $F(x_\ell)$ separate the restrictions
of all such polynomials to $Z$. Away from poles at the samples,
\[
  Y\longmapsto\big(\mathscr R(F(x_\ell),Y)\big)_\ell
\]
is therefore generically injective. The generic fiber has
dimension zero. In characteristic zero the separable field
degree counts the points of a general fiber after exclusion
of poles and discriminant zeros. Thus the degree is one and
the map is birational onto its image closure.

\paragraph{Continuation to the plane.}
Suppose the maximal symmetric strip of meromorphy of $v$ has
finite half-width $s$. For $|\operatorname{Im}y_0|=s/p_*$
let $\epsilon_0=\operatorname{sgn}(\operatorname{Im}y_0)$.
For sufficiently small $\delta_{\mathrm{in}}>0$ take
\begin{align*}
 &x\in B(y_0-\mathrm i\epsilon_0\delta_{\mathrm{in}},\delta_{\mathrm{in}}/4),
 \quad y\in B(y_0,\delta_{\mathrm{in}}/4),\quad t=(y-x)/\rho_* ,\\
 &|\operatorname{Im}t|\le 3p_*\delta_{\mathrm{in}}/2<s,\qquad
 p_*|\operatorname{Im}x|+|\operatorname{Im}t|=p_*|\operatorname{Im}y| .
\end{align*}
Thus \eqref{eq:separated-return} holds on the inner part of the
$y$-disk. For $\rho_e\ne\rho_*$ the shifted terms are meromorphic
throughout the disk. Smaller speeds have a strict margin at
$x=y=y_0$ and the opposite shift satisfies
\[
 |\operatorname{Im}(2x-y)|\le s/p_*-5\delta_{\mathrm{in}}/4 .
\]

Take the recovery samples $x_\ell$ in the $x$-disk off the poles
of $F$ and the basis functions $g_k$. With $t_\ell=(y-x_\ell)/\rho_*$,
\[
 \mathscr R(F(x_\ell),F(y))
 =\sum_k g_k(x_\ell)\beta_k(t_\ell)
     -\sum_{\rho_e\ne\rho_*}D_e(x_\ell,t_\ell)^{-1}
\]
extends across $y_0$. The rational recovery formulas continue
$F(y)$ meromorphically since $F$ is Zariski dense already on
the inner part, so no recovery denominator vanishes identically.
Any one coordinate continues $v$ across both boundaries as $y_0$
varies. Uniqueness on overlaps and compactness modulo one give
a wider strip, a contradiction. Hence $v$ is meromorphic on $\C$.

\paragraph{A finite pole of the profile.}
If $v$ has a pole, choose $e_0\in I$ and a pole $x_0$ of $f_{e_0}$
of order $m$. In a local coordinate $w$ centered there we have
$f_{e_0}=w^{-m}$. Taking the branch equal to one at $w=0$ in
the parenthesized factor, define
\[
 \xi(x)=w^{-1}\!\left(w(x)(1-a_{e_0}w(x)^m)^{-1/m}\right)-x .
\]
Then $\xi$ has order $m+1$ and satisfies \eqref{eq:graph-shift}
for $e_0$ on a punctured disk. For $e\in J$, the difference in
\eqref{eq:graph-shift} is a nonzero constant, so $f_e$ has a
pole at $x_0$, say of order $m_e$. We have
\[
 \operatorname{ord}_{x_0}(\xi^k f_e^{(k)})=km-m_e
 \quad(k\ge1),\qquad
 m_e=m,\qquad \lim_{x\to x_0}\xi f'_e=-a_e/\chi_e ,
\]
where the last two identities follow by comparing lowest orders.
Dividing by $\xi$ gives, with constants depending on the local
germs and offsets,
\[
 -\frac{a_e}{\xi}=\chi_e f_e'+\frac{\chi_e^2}{2}\xi f_e''
                       +O(|x-x_0|^{m-1}).
\]
The remainder estimate follows by expanding the convergent
Laurent series in $\chi_e\xi/(x-x_0)=O(|x-x_0|^m)$. The derivative $f_e'$ has zero residue and
$f_e''/f_e'=-(m+1)/(x-x_0)+O(1)$. Comparing residues gives
\[
 -a_e\operatorname*{Res}_{x=x_0}(1/\xi)
     =\tfrac12(m+1)\chi_e a_e .
\]
Comparison with $e=e_0$ forces every $\chi_e=1$, contrary to
\eqref{eq:graph-residue} and \eqref{eq:reciprocal-subsets}.

\paragraph{An entire profile.}
Suppose $v$ is entire. For $e_0\in I$ choose $z,z-a_{e_0}$
attained as regular values of $f_{e_0}$. Little Picard's theorem
excludes at most one value and the critical values are countable.
Local inversion near a preimage of $z-a_{e_0}$ gives
$f_{e_0}(x+\xi(x))=f_{e_0}(x)-a_{e_0}$ near a preimage of $z$.
If $\xi$ were constant, Cauchy's theorem and periodicity would give
\[
 -a_{e_0}=\int_0^1\big(f_{e_0}(x+\xi)-f_{e_0}(x)\big)\,\dd x=0 ,
\]
a contradiction.

To solve \eqref{eq:graph-residue} for $\xi'$, first observe that
there is at most one independent linear relation among the $1/f_i'$.
Otherwise their span has dimension at most $r-2\le2$. Since
they are pairwise nonproportional, its dimension must be two.
Writing $1/f_i'=A(\gamma_i+\delta_i H_{\mathrm{rat}})$ in a basis $A,AH_{\mathrm{rat}}$
with $H_{\mathrm{rat}}$ nonconstant, we would have
\[
             \sum_i(\gamma_i+\delta_i H_{\mathrm{rat}})^{-1}=0
\]
by $\sum_i f_i'=0$. The resulting rational identity is impossible
since at least one linear form is nonconstant and its simple
zero cannot be shared by a nonproportional form.

Let $\mu_i$ count the occurrences of $i$ in $J$ and let $\nu_i$
sum $\chi_e^{-1}$ over those occurrences. By \eqref{eq:graph-residue},
\[
 \xi'\sum_i\frac{\mu_i}{f'_i}=-\sum_i\frac{\nu_i}{f'_i}.
\]
If the coefficient of $\xi'$ vanished identically, both vectors
would be relations, hence proportional. But $\mu_i=2$ implies
$\nu_i=0$ by the opposite signs and $\mu_i=1$ implies $\nu_i\ne0$.
Thus the positive $\mu_i$ would all agree, contradicting
\eqref{eq:reciprocal-subsets}. Consequently $\xi'$ is meromorphic
on $\C$.

Continue $\xi$ by integration off the poles of $\xi'$. A circuit
adds a period of $f_{e_0}$ by \eqref{eq:graph-shift} and the
open mapping theorem applied to $x+\xi(x)$. For $e_0=(i_0,\sigma_0)$
the period group is $p_{i_0}^{-1}\Z$ by the least period of $v$,
since a nonreal period would make $v$ constant by Liouville's
theorem. Hence
\[
 w_{\mathrm{per}}(x)=\exp(2\pi\mathrm i p_{i_0}\xi(x))
\]
is single-valued on the punctured plane. Let
$v(z)=V(\exp(2\pi\mathrm i z))$ with $V$ holomorphic on $\C^*$.
Both zero and infinity are nonremovable singularities of $V$
by the positive and negative Fourier modes of $v$. The composition
\[
   V\big(\exp(2\pi\mathrm i(p_{i_0}x+b_{i_0}))w_{\mathrm{per}}(x)\big)
                       = f_{e_0}(x)-a_{e_0}
\]
is bounded near every puncture. A zero or pole of $w_{\mathrm{per}}$
would bound $V$ near zero or infinity by local surjectivity.
An essential singularity of the argument would bound $V$ throughout
$\C^*$ by Casorati--Weierstrass, implying constancy by removability
and Liouville's theorem.

Thus $w_{\mathrm{per}}$ extends to an entire function omitting
zero. It also omits one since $a_{e_0}\ne0$. Little Picard's
theorem forces constancy of $w_{\mathrm{per}}$, contradicting
nonconstancy of $\xi$.
\end{proof}

Taking $\mathcal M=\operatorname{span}_{\C}\{1,f_2',\ldots,f_r'\}$
in Lemma~\ref{lem:movable} and using \eqref{eq:four-tangent} gives,
outside a finite union of exceptional sets for the fixed rows,
\begin{equation}\label{eq:edge-independence}
   1,\quad f'_2,\ldots,f'_r,\quad G_j
   \quad\text{linearly independent over }\C
   \qquad(1\le j\le b).
\end{equation}
In particular \eqref{eq:active-det} is impossible whenever all
indices of nonzero rows of $V_{\mathrm{act}}$ share one return $G_j$.
In fact, $V_{\mathrm{act}}^{\mathsf t}GV_{\mathrm{act}}=G_j I_l$ would force
$G_j-T_{\zeta/\tau}$ to take values in the finite spectrum of
$C$, hence to be constant. The argument covers every single site.
Rowwise independence alone does not rule out relations among
distinct returns.

\section{Finite continuation and exclusion of nonzero tangents}\label{sec:finite-cont}

\paragraph{Scale hierarchy guide.}
For a candidate finite radius $a_{\mathrm{disk}}$ of continuation
and a common convergence radius $r_{\mathrm{freq}}$ for the
frequency parameters we choose $0<\alpha<1/4$ and
\[
 0<2\beta<\epsilon_{\mathrm{ext}}<
 \tfrac12\alpha\min(1,a_{\mathrm{disk}})<
 \alpha a_{\mathrm{disk}}<\alpha(a_{\mathrm{disk}}+1)<r_{\mathrm{freq}} .
\]
The factor $\alpha$ contracts two arguments while the margin
$\epsilon_{\mathrm{ext}}$ enlarges the disk. Varying the free
shift $\beta$ recovers a two-variable identity from restrictions
to lines. The frequency radius keeps the parameters algebraic
over the field of meromorphic functions on the enlarged disk
after each restriction.

Only chains with three moving coordinates remain in the
admissible test. We study how the common part of their
second-order returns survives the compression in
\eqref{eq:active-det}.

Using the first coordinate as parameter, Lemma~\ref{lem:four-lines}
gives, after permuting the two other coordinates,
\[
 F_j(x)=v(x+j/3)\quad (j=0,1,2),\qquad
 \sum_{j=0}^2 F_j=0,\qquad T_p=p_1F'_1+p_2F'_2 .
\]
Here $p\in\C^2$ represents $\zeta/\tau$ from
\eqref{eq:active-det} in the new coordinates. If $v(b_i-x)=F_j(x)$ then
$v(b_i-x+\sigma t)=F_j(x-\sigma t)$ and
$v'(b_i-x)=-F'_j(x)$. Reversing the corresponding edge sign
and tangent coefficient preserves the common edge list
condition and the tangent norm.

Throughout the argument $j$ is taken modulo three.
For $b$ rows indexed by $1\le r\le b$, fix real offsets
$a_{r,j,\sigma}$ and a common nonempty list
$I\subset\{0,1,2\}\times\{-1,1\}$. Formula \eqref{eq:return-def}
at frequency $t$ becomes
\begin{align}
 D_{r,j,\sigma}(x)&=a_{r,j,\sigma}+F_j(x+\sigma t)-F_j(x),\notag\\
 G_r(x)&=\sum_{(j,\sigma)\in I}D_{r,j,\sigma}(x)^{-1}.\label{eq:sp-G}
\end{align}
We retain $P=\prod_{r=1}^b\prod_{(j,\sigma)\in I}D_{r,j,\sigma}$
and $G=\operatorname{diag}(G_1,\ldots,G_b)$.

The transformed version of \eqref{eq:edge-independence} says
that $1,F'_1,F'_2,G_r$ are linearly independent over $\C$ for
each row outside a common finite set of real frequencies.

\subsection{Algebraic parameters and the first return coefficient}

For algebraic specialization we replace the transpose in
\eqref{eq:active-det} by a left inverse. Let $1\le l\le b$
and let $Q\in\C^{b\times l}$, $R\in\C^{l\times b}$ and
$C\in\C^{l\times l}$ be independent of $x$, with $RQ=I_l$.
We study the meromorphic identity
\begin{equation}\label{eq:alg-det}
 \det\left(C+T_p I_l-R\operatorname{diag}(G_r)Q\right)=0 .
\end{equation}
For $p=0$ we impose the rank condition
\[
 \operatorname{rank}C^2=\operatorname{rank}C
 \quad\Longleftrightarrow\quad
 \C^l=\ker C\oplus\operatorname{im}C
\]
by rank--nullity. Every Hermitian $C$ satisfies the condition.
The rank-one calculation for \eqref{eq:all-four-test} shows
that $P$ alone clears \eqref{eq:alg-det}, including repeated
denominators.
In local expansions of the returns the implicit constants
may depend on the fixed offsets, the chosen germs and the
compact subdomains of their regular parameters. Estimates at
a fixed frequency may also depend on its matrices. We indicate
separately when the frequency varies in a limit.

\begin{lemma}[Compression on the kernel]\label{lem:ret-coeff}
Suppose \eqref{eq:alg-det} holds with $p=0$ and the rank
condition. Keep $C,R,Q$ independent of the local parameter
$w$ and assume $G_r\to0$ as $w\to0$. Then $C$ is singular.
Let $\Pi$ project onto $\mathcal N=\ker C$ along $\operatorname{im}C$.
If $G_r=w^\mu(d_r+o(1))$ for every row with $\mu>0$, then
\begin{equation}\label{eq:alg-leading}
 \det\nolimits_{\mathcal N}
 \big(\Pi R\operatorname{diag}(d_r)Q|_{\mathcal N}\big)=0 .
\end{equation}
For rational $\mu>0$ the coefficient test also holds for formal
Laurent--Puiseux series over any field of characteristic zero.

If $\dim\mathcal N=1$ and $G_r=g+e_r$ with $g,e_r\to0$, then
\begin{equation}\label{eq:kernel-weight}
 \sum_r \pi_rG_r=O_{C,R,Q}\big(\max_r |e_r|^2\big),\qquad
 \pi_r=(Q\Pi R)_{rr},\qquad \sum_r \pi_r=1 .
\end{equation}
For $l=1$ the weighted sum vanishes exactly.
\end{lemma}

\begin{proof}
The limit in \eqref{eq:alg-det} gives $\det C=0$. In the order
$\mathcal N,\operatorname{im}C$ let $B=R\operatorname{diag}(G_r)Q$.
By the rank condition $D=C|_{\operatorname{im}C}-B_{22}$
is invertible near zero. The Schur complement gives
\[
 0=\det(C-B)
  =\det D\,\det(-B_{11}-B_{12}D^{-1}B_{21}),
\]
with the correction absent for $\operatorname{im}C=0$.
If $G_r=w^\mu(d_r+o(1))$, then
\[
 w^{-\mu}(B_{11}+B_{12}D^{-1}B_{21})
 =\Pi R\operatorname{diag}(d_r)Q|_{\mathcal N}+o(1)+O(|w|^\mu).
\]
Taking determinants yields \eqref{eq:alg-leading}. For formal
series \eqref{eq:alg-leading} follows by taking constant terms
since $D$ has invertible constant term.

For \eqref{eq:kernel-weight}, if $\dim\mathcal N=1$ and $G_r=g+e_r$, then
\begin{align*}
 B&=gI_l+R\operatorname{diag}(e_r)Q,\qquad
 \sum_r\pi_r=\operatorname{tr}(\Pi RQ)=1,\\
 \sum_r\pi_rG_r&=\operatorname{tr}(\Pi B)=B_{11}
       =-B_{12}D^{-1}B_{21}
       =O_{C,R,Q}(\max_r|e_r|^2).
\end{align*}
Indeed both off-diagonal blocks are $O_{C,R,Q}(\max_r|e_r|)$
and $D^{-1}$ stays bounded. For $l=1$ the correction vanishes.
\end{proof}

Since $RQ=I_l$, a common leading coefficient must be zero.
More generally, \eqref{eq:alg-leading} gives
\[
 d_r=\beta_{\mathrm{com}}+c_r
 \quad\Longrightarrow\quad
 \det\nolimits_{\mathcal N}
  (\beta_{\mathrm{com}}I_{\mathcal N}
      +\Pi R\operatorname{diag}(c_r)Q|_{\mathcal N})=0 .
\]
By separability of the minimal polynomial, a derivation
annihilating the matrix entries also annihilates $\beta_{\mathrm{com}}$.
In particular a holomorphic $\beta_{\mathrm{com}}$ is constant
on any connected open set where the matrix is fixed.

\begin{lemma}[Algebraic choice of parameters]\label{lem:ret-param}
Fix $I,b,l$ and the offsets. If infinitely many real frequencies
admit \eqref{eq:alg-det} with $RQ=I_l$ and the rank condition
whenever $p=0$, one can choose
solutions algebraic over the field generated over $\C$ by
$F_j(x\pm t)$ for rational $x$.

One may preserve either a
specified nonzero entry of $p$ or $p=0$ and specified equal
ranks, provided the chosen conditions hold on an infinite
subset. The solutions specialize at all but finitely many
real frequencies and admit convergent Laurent--Puiseux
expansions about every real frequency.
\end{lemma}
\begin{proof}
Retaining the prescribed conditions, pass to an infinite subset
where either a fixed entry of $p$ is nonzero or $p=0$ with fixed
equal ranks. In the second case fix witnessing maximal minors
on a further infinite subset, using the empty minor for rank
zero. Require all larger minors to vanish. For every required
nonzero entry or minor $\Delta_\alpha$ introduce $u_\alpha$ with
$u_\alpha\Delta_\alpha=1$.

Adjoining $RQ=I_l$ and \eqref{eq:alg-det} cleared by $P$ at
every rational $x$ gives polynomial equations over
\[
 K_{\mathrm{freq}}=\C(F_j(x\pm t):0\le j\le2,\ x\in\mathbb Q).
\]
If the system had no solution over the algebraic closure,
Hilbert's Nullstellensatz would give for finitely many equations
$P_i=0$ an identity $1=\sum_i A_iP_i$. Fixing the degrees of the
$A_i$, comparison of coefficients produces a finite linear system.
By Gaussian elimination we may take the coefficients in
$K_{\mathrm{freq}}$.

The coefficients of the $A_i$ are meromorphic on a common strip with
only finitely many poles on the frequency circle. At any
retained frequency outside the poles specialization would
give $1=0$.

By the primitive element theorem all entries of one solution,
including the $u_\alpha$, are polynomials over $K_{\mathrm{freq}}$
in a single separable element. Let $D$ be its monic minimal
polynomial. Exclude $t=0$, poles of the representing coefficients
and of the coefficients of $D$ and zeros of $\operatorname{disc}D$.
On each remaining branch all equations hold simultaneously.

Indeed every sampled translate is holomorphic on the common
strip, so reduction modulo the monic polynomial $D$ introduces
no exceptional frequency depending on the sample. Density
and the identity theorem in $x$ give the cleared identity.
For $t\ne0$ on $\T$ the period test after \eqref{eq:return-def}
gives $P\not\equiv0$, hence \eqref{eq:alg-det}.

At each exceptional point the convergent Newton--Puiseux theorem
gives germs in a common fractional power of the local variable.
All equations hold in the germ field, including
$u_\alpha\Delta_\alpha=1$, which preserves the required
nonvanishings.
\end{proof}

\subsection{Independent substitutions on an algebraic locus}

Let $H_{\mathrm{germ}}$ be the field of convergent Laurent--Puiseux germs at
zero in $z$. The convergent Newton--Puiseux theorem makes
$H_{\mathrm{germ}}$ algebraically closed by first reducing
the coefficients of a polynomial to a common fractional
power of $z$. For a subfield $K_{\mathrm{alg}}\subseteq H_{\mathrm{germ}}$ containing
$\C$ and an integer $N\ge1$, the Taylor embeddings are
\[
 \tau_\sigma\colon K_{\mathrm{alg}}\longrightarrow H_{\mathrm{germ}}((s^{1/N})),\qquad
 A\longmapsto \sum_{q\ge0}\frac{(\sigma s)^q}{q!}A^{(q)}(z),
 \qquad \sigma=\pm1.
\]
The Leibniz rule gives multiplicativity and the constant
coefficient gives injectivity. We denote $\tau_\sigma A$ by
$A(z+\sigma s)$ and apply $\tau_\sigma$ to a variety by applying
the embedding to the coefficients of its defining equations.
The field $K_{\mathrm{alg}}$ need not be closed under differentiation.

\begin{lemma}[Two independent substitutions]\label{lem:alg-subst}
Let $K_{\mathrm{alg}}$ be an algebraically closed subfield of
$H_{\mathrm{germ}}$ containing $\C$. For a holomorphic triple
$Y$ at zero denote its algebraic locus over $K_{\mathrm{alg}}$ by $Z$.
Let
$\mathscr P(A,B;z,s)$ be a polynomial in two triples whose
coefficients are holomorphic in $(z,s^{1/N})$ near zero
after multiplication by a common power of $s$. Suppose
\[
             \mathscr P(Y(z+s),Y(z-s);z,s)=0 .
\]
For some $0<\alpha\le1/2$ assume the following conditions,
using positive determinations of fractional powers.
\begin{enumerate}
\item For $s=\alpha y+\beta$, the polynomial
$\mathscr P(A,Y(y-2s);y-s,s)$ in $A$ has coefficients in
$K_{\mathrm{alg}}$ in the variable $y$.
\item For each $A_0\in Z(K_{\mathrm{alg}})$ and $s=-\alpha y+\beta$, the
polynomial $\mathscr P(A_0(y+2s),B;y+s,s)$ in $B$ has
coefficients in $K_{\mathrm{alg}}$ in the variable $y$.
\end{enumerate}
Each condition is required for $\beta$ in a dense subset
of a sufficiently small positive interval $(0,\delta)$,
which may depend on $A_0$ in the second condition.
Then $\mathscr P$ vanishes on
$\tau_+Z\times\tau_-Z$ over $H_{\mathrm{germ}}((s^{1/N}))$. In particular
one may substitute independent formal Laurent points of $Z$,
applying $\tau_\pm$ to their coefficients.
\end{lemma}

\begin{proof}
Let $y=z+s$. Along $s=\alpha y+\beta$ the first polynomial
vanishes at $Y(y)$. By the first hypothesis its coefficients
belong to $K_{\mathrm{alg}}$, so the definition of the algebraic locus gives
\[
 \mathscr P(A_0(y),Y(y-2s);y-s,s)=0
 \qquad(A_0\in Z(K_{\mathrm{alg}})).
\]
For fixed $A_0$ the expression is real analytic in a sufficiently
small square $0<y,s<\delta$. Vanishing as a germ on each
permitted line implies vanishing along its entire segment.
Density in $\beta$ gives vanishing on an open subset, hence
on the square by real analytic uniqueness.

Replacing $y$ by $y+2s$ gives
\[
 \mathscr P(A_0(y+2s),Y(y);y+s,s)=0 .
\]
Along $s=-\alpha y+\beta$ use the regular determination of $A_0$
near $2\beta$. By the second hypothesis we may replace $Y(y)$ by any
$B_0(y)$ with $B_0\in Z(K_{\mathrm{alg}})$. Continuing on each
segment and using density in $\beta$ gives vanishing for all
small positive $y,s$. Hence, for $0<s<z$ sufficiently small,
\[
       \mathscr P(A_0(z+s),B_0(z-s);z,s)=0 .
\]
Expanding first at $s=0$ for fixed positive $z$ gives the
identity in $H_{\mathrm{germ}}((s^{1/N}))$, since every coefficient is a
Puiseux germ in $z$ vanishing on a positive interval.

By Hilbert's Nullstellensatz $Z(K_{\mathrm{alg}})$ is Zariski
dense in $Z$. Its image under $\tau_\sigma$ stays dense after
scalar extension to $H_{\mathrm{germ}}((s^{1/N}))$. In fact,
expand the coefficients of a polynomial test in a basis over
$\tau_\sigma K_{\mathrm{alg}}$ and apply density to each component.

Applying density in one factor at a time proves vanishing on
the product. The polynomial identity persists over every further
extension, in particular the iterated Laurent series field in
two independent parameters.
\end{proof}

\subsection{A common obstruction at three poles}

For a real base point
$x_*$ and $n=0,1,2$, the substitutions $x=x_*+z+n/3$
and $t=m/3+s$ with $m\in\{0,1\}$ give the three entries
\begin{equation}\label{eq:alg-triples}
 Y_{j+n}(z),\qquad
 Y^+_{j+n+m}(z+s),\qquad Y^-_{j+n-m}(z-s),
\end{equation}
initially with $Y=Y^+=Y^-=F(x_*+\cdot)$. The tangent uses
$J=Y'$ at the center. Multiplication by $P$ gives a
polynomial identity in the three triples and $J$ whenever
\eqref{eq:alg-det} holds. For the choices in
Lemma~\ref{lem:ret-param} the coefficients are convergent
Laurent--Puiseux germs in $s$.

If all positive slots have zero reciprocal limit, the remaining
negative slots admit the following test at $m=0$.

\begin{lemma}[Three polar coordinates]\label{lem:all-poles}
Let $\mathcal P_j\in H_{\mathrm{germ}}((w))$ for $j=0,1,2$
have poles at $w=0$ and satisfy $\sum_j\mathcal P_j=0$. For a nonempty set $I_-\subset\{0,1,2\}$
of indices with negative direction consider the returns
\[
 G_r^{(-)}=\sum_{j\in I_-}
 \big(a_{r,j,-}+\tau_-\mathcal P_{j+n}-F_{j+n}(x_*+z)\big)^{-1},
\]
where $\tau_-$ acts coefficientwise. For $p=0$, $RQ=I_l$ and
$\operatorname{rank} C^2=\operatorname{rank} C$ with matrices over
$\C((s^{1/N}))$, identity \eqref{eq:alg-det} with $G_r^{(-)}$
in place of $G_r$ cannot hold for all three $n$.
\end{lemma}

\begin{proof}
Suppose all three identities hold. If the pole orders are unequal, the
smallest is unique since the three coordinates sum to zero.
Choosing $n$ to place the smallest order in a retained slot
gives a common nonzero leading coefficient in all rows,
contradicting \eqref{eq:alg-leading}.

Suppose all orders equal $\mu$, with leading coefficients $u_j$.
No one or two reciprocals sum to zero since $\sum_j u_j=0$.
By \eqref{eq:alg-leading} and injectivity of $\tau_-$ we obtain
\[
 I_-=\{0,1,2\},\qquad \sum_j u_j^{-1}=0,\qquad
 \prod_j(X-u_j)=X^3-u_0u_1u_2 .
\]
Thus $u_j=u_{\mathrm{amp}}\xi^j$ for a primitive cube root $\xi$.
For $n=0$ and $y=z-s$, expansion in $w$ gives
\begin{align*}
 G_r^{(-)}
 &=\sum_j(\tau_-\mathcal P_j)^{-1}
    +w^{2\mu}\sum_j\frac{F_j(x_*+z)-a_{r,j,-}}{u_j(y)^2}
    +O(w^{2\mu+1}).
\end{align*}
Every coefficient below order $2\mu$ vanishes since the first
nonzero one would be common to all rows. Using $\xi^{-2j}=\xi^j$,
we get
\begin{align*}
 u_{\mathrm{amp}}(y)^2 [w^{2\mu}]G_r^{(-)}
   &=\gamma(y)+f(z)-\sum_j\xi^j a_{r,j,-},\\
 \gamma(y)&=u_{\mathrm{amp}}(y)^2 [w^{2\mu}]
         \sum_j(\tau_-\mathcal P_j)^{-1},\qquad
 f(z)=\sum_j\xi^j F_j(x_*+z).
\end{align*}
Here $\gamma\in H_{\mathrm{germ}}$. The multiplier is common
and nonzero, so \eqref{eq:alg-leading} makes $\gamma(z-s)+f(z)$
algebraic over $\C((s^{1/N}))$. By separability,
\[
 \partial_z(\gamma(z-s)+f(z))=0
 \quad\Longrightarrow\quad
 \gamma'+f'=0,\qquad \gamma''=0
\]
by the coefficients of $1,s$. Hence $f''=0$, contrary to
periodicity and nonconstancy by \eqref{eq:four-tangent}
and the zero sum.
\end{proof}

\subsection{From a persistent determinant to a finite cover}

\begin{lemma}[Finite continuation]\label{lem:alg-cover}
If infinitely many real frequencies admit \eqref{eq:alg-det}
with $RQ=I_l$ and the rank condition whenever $p=0$,
the triple $F$ admits meromorphic continuation on a connected finite branched
cover of $\C/\Z$. The projection is proper with locally finite
branch locus.
\end{lemma}

\begin{proof}
Reversing $t$ and interchanging signs if necessary, arrange
that $I$ contains a negative slot. On an infinite subset
either a specified entry of $p$ is nonzero or $p=0$ with
fixed equal ranks. Lemma~\ref{lem:ret-param} supplies solutions
retaining the selected conditions at $t=m/3$, $m=0,1$, as
germs in $s^{1/N}$ with $s=t-m/3$ and a common $N$.
We keep one determination for each $m$.

\paragraph{Two possible obstructions to continuation.}
Denote the meromorphic function field on $\mathbb D_a=\{|z|<a\}$
by $\operatorname{Mer}(\mathbb D_a)$. Finite continuation means
\[
 [\operatorname{Mer}(\mathbb D_a)(F_0,F_1,F_2):
     \operatorname{Mer}(\mathbb D_a)]<\infty .
\]
On the normalization a primitive element for the extension
yields a finite covering outside the discrete set of coefficient poles
and discriminant zeros. The convergent Newton--Puiseux theorem
fills the missing fibers by finite maps of disks, giving a
proper projection with meromorphic coordinates.

The covering off the exceptional set is connected. Otherwise
the product of the linear factors in one monodromy orbit would
be a proper factor of the minimal polynomial. Its coefficients
are single-valued and the Puiseux expansions give meromorphic
extensions across the exceptional set.

Finite continuation holds on small disks. Two obstructions
could prevent a single finite cover of the plane. In each
case we construct an algebraically closed $K_{\mathrm{alg}}\subseteq H_{\mathrm{germ}}$ and
a positive-dimensional irreducible variety $Z$ over $K_{\mathrm{alg}}$
in the zero-sum plane. We show that in the cleared identity
the two translated triples can independently range over
$\tau_+Z$ and $\tau_-Z$.

\paragraph{A finite supremum of radii.}
Suppose the radii of finite continuation have finite supremum
$a_{\mathrm{disk}}$. Take $x_*=0$ and choose the scales above
with $r_{\mathrm{freq}}$ a common radius of convergence in $s$
for the frequency germs. We use
\[
 K_{\mathrm{alg}}=\{A\in H_{\mathrm{germ}}: A\text{ is algebraic over }
     \operatorname{Mer}(\mathbb D_{a_{\mathrm{disk}}+\epsilon_{\mathrm{ext}}})\}.
\]
Transitivity of algebraicity and implicit differentiation of
separable equations give algebraic closure and stability under
differentiation, respectively. The locus $Z$ of $Y=F$ over
$K_{\mathrm{alg}}$ has positive dimension by the choice of
$a_{\mathrm{disk}}$.

To apply Lemma~\ref{lem:alg-subst} with the original central
germs, observe that
\begin{align*}
 s=\alpha y+\beta&\ \Longrightarrow\
   (y-s,y-2s)=((1-\alpha)y-\beta,(1-2\alpha)y-2\beta),\\
 s=-\alpha y+\beta&\ \Longrightarrow\
   (y+s,y+2s)=((1-\alpha)y+\beta,(1-2\alpha)y+2\beta).
\end{align*}
The scale hierarchy gives
\[
 (1-\alpha)(a_{\mathrm{disk}}+\epsilon_{\mathrm{ext}})+2\beta
 <a_{\mathrm{disk}},\qquad
 \alpha(a_{\mathrm{disk}}+\epsilon_{\mathrm{ext}})+\beta
 <r_{\mathrm{freq}} .
\]
All four maps thus take the enlarged disk into a strictly
smaller disk of finite continuation. Pulling back the monic
equations puts the required original coordinates and central
derivatives in $K_{\mathrm{alg}}$, since the germs at
$\pm\beta,\pm2\beta$ lie on the original strip for small $\beta$.
The equations for $A_0\in Z(K_{\mathrm{alg}})$ pull back under
$y\mapsto y+2s$ using the chosen determination at $2\beta$.

For a frequency germ $h(s^{1/N})$ we have
\[
 \prod_{\zeta^N=1}\big(X-h(\zeta s^{1/N})\big)
   \in\operatorname{Mer}(\mathbb D_{r_{\mathrm{freq}}})[X].
\]
The second bound pulls the coefficients back to the enlarged
disk under both frequency maps. Hence both hypotheses of
Lemma~\ref{lem:alg-subst} hold.

\paragraph{Unbounded numbers of branches.}
Suppose continuation is finite on every disk with unbounded
degrees. At a real $x_*$ near zero avoid the countable union
of exceptional sets and projected poles for the integer disks.
Denote by $S_j$ the triple germs at $x_*$ from the cover over
$\mathbb D_j$. Then
\[
 S_j\subseteq S_{j+1},\qquad
 |S_j|=[\operatorname{Mer}(\mathbb D_j)(F):
               \operatorname{Mer}(\mathbb D_j)]\longrightarrow\infty .
\]
Indeed, connectedness realizes each germ by a loop in the smaller
punctured disk. Perturbing off the additional punctures preserves
the homotopy class there, hence the endpoint germ by uniqueness
of continuation. The coordinates distinguish the sheets since
they generate the extension.

In the variable $z$ centered at $x_*$ take
$K_{\mathrm{alg}}=H_{\mathrm{germ}}$. Since $\bigcup_j S_j$ is
infinite, its Zariski closure over $K_{\mathrm{alg}}$ has an
irreducible component $Z$ of positive dimension.

We claim that any three germs in the union can occur independently
in \eqref{eq:alg-triples}. Choose three realizing loops in a disk
compactly contained in a larger integer disk and perturb off
the exceptional set of the larger cover. The smaller disk and
its translates by $\pm s$ lie in a fixed compact subdisk of
the larger one for small real $s$. For the finite exceptional
set $E$ there,
\[
 \{s,2s\}\cap(E-E)=\varnothing
 \quad\Longrightarrow\quad
 E,\ E+s,\ E-s\ \text{are pairwise disjoint}.
\]
The hypothesis holds for all small $s>0$. Connect $x_*\pm s$
to $x_*$ by short regular paths, follow the respective loops
and retrace the paths. Translating by $\mp s$ realizes the
desired shifted germs.

By van Kampen's theorem for a punctured disk each monodromy
is a product of actions of conjugated small circles about its
own punctures. The paths to the circles may avoid all other
punctures and each circle may enclose just its own puncture.
Thus each action fixes the other two covers.

Continuing the cleared identity along the loops gives zero for
the prescribed germs for all small $s>0$. Since the germs are
regular at $x_*$, multiplication by a power of $s$ gives a
holomorphic function of $(z,s^{1/N})$ near zero. Applying the
identity theorem in $s^{1/N}$ to each Taylor coefficient in
$z$ produces the Laurent identity for every fixed choice of germs.

For each central germ the scalar extension argument of
Lemma~\ref{lem:alg-subst} gives density of the Taylor images
in the translated closures. In particular the cleared identity
holds on $\tau_+Z\times\tau_-Z$.

\paragraph{The central coordinates.}
For finite radius take the algebraic locus of the original
pair $(Y,J)$ over $K_{\mathrm{alg}}$. For unbounded degrees
take an irreducible component of the closure of the pairs
$(Y,Y')$ projecting dominantly onto $Z$. In fact, the finitely
many image closures cover the triple locus, so one contains
$Z$ and equals $Z$ by maximality. In the function field
$\mathbb K_Z$ of the chosen pair variety the coordinates satisfy
\[
 \sum_jY_j=\sum_jJ_j=0,\qquad
 Y_k\in K_{\mathrm{alg}}\ \Longrightarrow\ Y_k\notin\C .
\]
In the first case $Y_k$ is the original germ. In the second
case the actual pairs on the chosen component are Zariski
dense there and no continuation of $F_k$ can be constant.
Likewise \eqref{eq:four-tangent} excludes a constant nontrivial
linear combination of two distinct derivative coordinates on
any branch.

Differential stability gives
$\tau_\sigma K_{\mathrm{alg}}\subset K_{\mathrm{alg}}((s^{1/N}))$.
After substituting the Taylor images of any two points of
$Z(K_{\mathrm{alg}})$, each coefficient in $s^{1/N}$ is a
polynomial in $(Y,J)$ over $K_{\mathrm{alg}}$. The cleared
identity therefore holds on the chosen pair variety. By density
the identity holds on $\tau_+Z\times\tau_-Z$ with the generic
pair over $\mathbb K_Z((s^{1/N}))$. For the original central
germ we already have the identity over $H_{\mathrm{germ}}((s^{1/N}))$.

\paragraph{The reduced equations.}
For $\dim Z=2$ use the point $(1,1,-2)/w$ of the zero-sum
plane. For $\dim Z=1$ take a pole of a nonconstant coordinate
on the smooth projective model of $Z$ with uniformizer $w$.
In either case the point has Laurent coordinates
$\mathcal P_j(w)$ over $K_{\mathrm{alg}}$ with at least two
poles by the zero sum. Use independent parameters $w_+,w_-$
and substitute $\tau_\sigma\mathcal P_j(w_\sigma)$ for the
translated coordinates.

A polar coordinate gives a nonzero principal part in the
corresponding denominator. If coordinate $k$ stays finite, let
$\ell_{\mathrm{fin}}=\mathcal P_k(0)\in K_{\mathrm{alg}}$. For
$j_\sigma=k-n-\sigma m\bmod 3$ the constant term in $w_\sigma$ is
\[
 a_{r,j_\sigma,\sigma}+\ell_{\mathrm{fin}}(z)-Y_{k-\sigma m}(z)
       +\sigma s\ell_{\mathrm{fin}}'(z)+O(s^2).
\]
The linear coefficient is nonzero for nonconstant
$\ell_{\mathrm{fin}}$. Otherwise the constant coefficient
is nonzero since $Y_{k-\sigma m}$ is nonconstant.

Division by the clearing factor is therefore legitimate.
The reciprocals have no negative powers of the local
parameters, so we may set either parameter to zero while
retaining the other expansion. Setting both to zero gives
zero returns when all three coordinates have poles. With one
finite coordinate the reduced returns are
\begin{equation}\label{eq:alg-reduced}
 G_r^{\mathrm{red}}=\sum_{\substack{\sigma=\pm1\\(j_\sigma,\sigma)\in I}}
 \frac{1}{a_{r,j_\sigma,\sigma}+\ell_{\mathrm{fin}}(z+\sigma s)-Y_{k-\sigma m}(z)},
 \qquad j_\sigma=k-n-\sigma m\pmod3 .
\end{equation}
In either case $T=p_1(s)J_{1+n}+p_2(s)J_{2+n}$. For the
original central germ, each finite coefficient comparison
after clearing denominators also holds analytically for
$0<s<z$ sufficiently small. In fact, the finitely many Taylor
series involved converge for $s$ near zero at fixed positive
$z$ and real analytic uniqueness extends the cleared identity
over the triangle. No convergence in $w$ is needed.

We record two consequences. First, on the original germ,
\[
 \det(C+T I_l)=0\quad\Longrightarrow\quad
 \partial_z T=0\quad\Longrightarrow\quad p=0.
\]
Indeed the monic equation has coefficients independent of $z$,
so separability yields the first implication. Comparison of
powers of $s^{1/N}$ and \eqref{eq:four-tangent} give the second.
On the pair variety all coefficients vanish on the original
pair for finite radius and on every actual pair in the chosen
component for unbounded degrees. Continuing back to the original
branch produces the assertion in both cases.

Second, suppose that $u_{\mathrm{cen}}\in\mathbb K_Z$ is transcendental
over $K_{\mathrm{alg}}$ and every surviving denominator has the form
\begin{equation}\label{eq:alg-moving}
              \pm u_{\mathrm{cen}}+A(s),\qquad A(s)\in K_{\mathrm{alg}}((s^{1/N}))\setminus K_{\mathrm{alg}} .
\end{equation}
Then $T\in K_{\mathrm{alg}}((s^{1/N}))$. In fact, for each
discrete valuation $\nu$ of $\mathbb K_Z$ trivial on
$K_{\mathrm{alg}}$, use the Gauss valuation
\[
 \nu_{\mathrm G}\Big(\sum_i h_i s^{i/N}\Big)=\min_i\nu(h_i)
 \qquad\big(\inf_i\nu(h_i)>-\infty\big).
\]
Dividing each nonzero series by the corresponding power of a
uniformizer gives a nonzero Laurent series over the residue
field upon reduction. Thus $\nu_{\mathrm G}$ is multiplicative
and extends to the fraction field.

The entries of $C,R,Q,p$ are integral. Since $A$ has a nonzero
coefficient at some nonzero exponent, we obtain
\begin{align*}
 \nu_{\mathrm G}(T)&\ge\min\{\nu(J_{1+n}),\nu(J_{2+n})\},\\
 \nu_{\mathrm G}(\pm u_{\mathrm{cen}}+A(s))
   &=\min\{\nu(u_{\mathrm{cen}}),0\}\le0 .
\end{align*}
All returns are integral, hence so is $T$ by the monic
determinant equation. In particular $\nu([s^{i/N}]T)\ge0$
for every $i$.

Any transcendental element over $K_{\mathrm{alg}}$ has a pole
at some such valuation. Extend the element to a transcendence
basis and take the order at infinity in that variable over
the others. The extension theorem for discrete valuations
extends the order to the finite extension $\mathbb K_Z$ with
finite ramification index, so rescaling gives integer values.
Algebraic closure now puts every coefficient of $T$ in
$K_{\mathrm{alg}}$.

By coefficient comparison $u_{\mathrm{cen}}$ remains
transcendental over $K_{\mathrm{alg}}((s^{1/N}))$. The rational
identity in $u_{\mathrm{cen}}$ therefore gives
\[
 u_{\mathrm{cen}}\to\infty\quad\Longrightarrow\quad
 G_r^{\mathrm{red}}\to0\quad\Longrightarrow\quad
 \det(C+T I_l)=0\quad\Longrightarrow\quad p=0 .
\]

\paragraph{Three poles in the substituted triple.}
For $m=0$ the two limits give $p=0$ and $\det C=0$. Keeping the
original central germ, set only the positive parameter to zero.
The negative list is nonempty, so Lemma~\ref{lem:all-poles}
excludes the identities for the remaining series.

\paragraph{One finite coordinate.}
Suppose first $Y_k\notin K_{\mathrm{alg}}$ on $Z$. Take $m=0$
and choose $n$ leaving $N_{\mathrm{surv}}>0$ terms in
\eqref{eq:alg-reduced}, possible since the list is nonempty.
For $u_{\mathrm{cen}}=Y_k$ and nonconstant $\ell_{\mathrm{fin}}$
the denominators have form \eqref{eq:alg-moving}, giving $p=0$.
Whenever $p=0$, even for constant $\ell_{\mathrm{fin}}$, we have
\[
 G_r^{\mathrm{red}}=-N_{\mathrm{surv}}u_{\mathrm{cen}}^{-1}
       +O(u_{\mathrm{cen}}^{-2})\qquad(u_{\mathrm{cen}}\to\infty),
\]
contrary to \eqref{eq:alg-leading}.

If $Y_k\in K_{\mathrm{alg}}$ then $\ell_{\mathrm{fin}}=Y_k$ is
nonconstant. For $m=1$ choose $n$ leaving at least one term.
Since $\dim Z>0$,
\[
 Y_{k-1}=u_{\mathrm{cen}}\notin K_{\mathrm{alg}},\qquad
 Y_{k+1}=-u_{\mathrm{cen}}-\ell_{\mathrm{fin}} .
\]
Both possible denominators have form \eqref{eq:alg-moving},
so $p=0$. A single term has common leading coefficient
$\pm1$ at infinity, contrary to \eqref{eq:alg-leading}. For two terms the coefficients of
$u_{\mathrm{cen}}^{-1}$ cancel and those of $u_{\mathrm{cen}}^{-2}$ are
\[
 -a_{r,j_+,+}-a_{r,j_-,-}
             -\big(\ell_{\mathrm{fin}}(z+s)+\ell_{\mathrm{fin}}(z-s)+\ell_{\mathrm{fin}}(z)\big).
\]
By \eqref{eq:alg-leading} the parenthesized sum has zero
$z$ derivative. Its constant term in $s$ is $3\ell_{\mathrm{fin}}(z)$, a
contradiction.

\paragraph{A constant finite limit with nonzero tangent.}
The remaining case has $\ell_{\mathrm{fin}}\in\C$ and $p\ne0$ at $m=0$.
Each $n$ must leave a term since otherwise $\det(C+T I_l)=0$.
With the original central germ all three cleared identities
specialize at one small ordinary $s>0$ with $p(s)\ne0$ by
convergence. Returning to $x=x_*+z+n/3$ leaves only
$F_{k-n}(x)$ in the denominators for each $n$.
Continuing on the original strip gives
\[
 T_p(x)\ \text{algebraic over }\C(F_j(x))\qquad(j=0,1,2)
\]
by the monic determinant equations. Since $T_p$ is nonconstant,
each $F_j$ is in turn algebraic over $\C(T_p)$ by equality
of transcendence degrees. The algebraic locus $Z_0$ of the
triple over $\C$ is therefore an irreducible curve. All
continued triples satisfy its equations. Hence $Z$ is the
extension of $Z_0$ to $K_{\mathrm{alg}}$ by positive dimension and geometric
irreducibility over the algebraically closed field $\C$.

For $m=n=0$ we may now substitute arbitrary points
$P^+,P^-\in Z_0(\C)$ in the independent translated triples.
At the fixed ordinary $s$ we obtain
\begin{equation}\label{eq:alg-freedom}
 \det\left(C+T_p I_l-R\operatorname{diag}
 \left(\sum_{(j,\sigma)\in I}
       \frac{1}{a_{r,j,\sigma}+P^\sigma_j-F_j(x)}\right)Q\right)=0 .
\end{equation}
The finitely many coefficients in the point coordinates converge
on a common punctured frequency disk independent of the points.
Nonconstancy of each $F_j$ permits division after specialization.
On the compact normalization of the joint curve of $F,T_p$ take
a pole $P_*$ of $T_p$. For every finite $F_j(P_*)$ impose
\[
 P^\sigma_j\ne F_j(P_*)-a_{r,j,\sigma}
 \qquad((j,\sigma)\in I,\ 1\le r\le b).
\]
Each coordinate on $Z_0$ is nonconstant, so both points may
avoid the finitely many forbidden level sets. All returns in
\eqref{eq:alg-freedom} are then regular at $P_*$, impossible
in a monic equation for $T_p$.

\paragraph{The resulting cover.}
Both obstructions being excluded, at a common ordinary base
point the nested sets $S_j$ stabilize. For large $j$ the
polynomials
\[
 \prod_{Y\in S_j}(X-Y_k),\qquad k=0,1,2,
\]
agree as germs. Their coefficients are meromorphic across the
exceptional sets by the Puiseux expansions, hence agree on
overlaps by the identity theorem.

Translation by one identifies the sets of germs at ordinary
points with ordinary translates. Indeed, a translated path
starts at a translate of the original germ by periodicity.
A path in the original strip connects the base points and
translation by $-1$ reverses the map on germs. Each
path is compact, hence lies in some disk.

Meromorphic uniqueness therefore gives coefficients on
$\C/\Z$. Normalizing the finite extension of its meromorphic
function field generated by the original triple gives the
proper connected cover by the primitive element and local
Puiseux construction above.
\end{proof}

\subsection{Growth of the triple and exclusion of nonzero tangents}

\paragraph{Growth-rate scale parameters.}
At the selected heights $s_n\to\infty$, the peak amplitudes
$M_n$ and logarithmic growth rates $\nu_n$ satisfy
\[
 0<M_n^{-1}\ll_1 \nu_n^{-1}\ll_1 1\ll_1 \nu_n\ll_\gamma M_n^\gamma
 \qquad(\gamma>0\text{ fixed}),
\]
where each comparison means that the ratio of consecutive quantities
tends to zero as $n\to\infty$ (with fixed $\gamma>0$ in the last bound).
The reciprocal amplitude $M_n^{-1}$ measures a reciprocal increment
and $\nu_n^{-1}$ yields a displacement on which the peak changes by a
bounded factor. The final comparison makes every fixed power
of $\nu_n$ negligible compared with $M_n$.

On the minimal connected cover from Lemma~\ref{lem:alg-cover}
of degree $d_{\mathrm{cov}}$, count sheets with multiplicity.
For the full multisets of triples we have
\[
 F(\bar z)=\overline{F(z)},\qquad
 F(z+1/3)=\{(Y_1,Y_2,Y_0):Y\in F(z)\}.
\]
Both rules hold on the original branch. At ordinary points with
ordinary images a path to any sheet can avoid the branch locus
and its preimage. Transforming the path in both directions gives
a bijection of germs. Local Puiseux expansions give the rules
with multiplicities at exceptional points.

\begin{lemma}[Independent sheets]\label{lem:sheet-choice}
Fix distinct real slopes $a_1,\ldots,a_m$. Outside a countable
set of $t\in\C$, every polynomial identity in the triples and
their derivatives at $z+a_i t$ with single-valued meromorphic
coefficients in $z$ on the plane continues from any open set
of regular germs to arbitrary independent choices of sheets,
one per argument.

If the branch locus on the cylinder is finite,
only finitely many $t$ in any bounded real interval are excluded.
For slopes $0,1,-1$ the exceptions descend to $\C/\Z$. In
particular the cleared form of \eqref{eq:alg-det} then holds
for all sheet choices and all three simultaneous cyclic
permutations whenever it holds for the original germs.
One may divide wherever the selected edge denominators are nonzero.
\end{lemma}

\begin{proof}
Let $B_{\mathrm{br}}$ denote the branch locus on the cylinder.
The pullbacks to the $z$-plane have disjoint branch loci unless
\[
       (a_i-a_j)t\in B_{\mathrm{br}}-B_{\mathrm{br}}\pmod1
       \quad\text{for some }i\ne j .
\]
Local finiteness produces the asserted countability. For finite
$B_{\mathrm{br}}$ only finitely many integer lifts matter on
a bounded real interval.

Each pullback is connected off its branch values. On the punctured
cylinder take a loop $\gamma_0$ of winding one fixing the original
germ by periodicity, after a small deformation in the strip.
Connectedness gives a loop $\gamma$ reaching any prescribed sheet.
For $h=\operatorname{wind}(\gamma)$, first traverse $\gamma_0^{-h}$
and then $\gamma$. The endpoint sheet is unchanged and the total
winding is zero, so the loop lifts to a closed loop in the plane.
Transport of the base point preserves transitivity.

Each loop lies in a disk meeting only finitely many branch values.
By van Kampen's theorem its monodromy is a product of actions of
conjugated small circles about its own punctures. The connecting
paths may avoid all other punctures and each circle may enclose
just one branch value. Each conjugated circle is then null
homotopic on the other punctured bases.

Continuation thus gives independent choices of sheets with poles
interpreted meromorphically. Since the coefficients of
\eqref{eq:alg-det} are independent of $z$, translation by $1/3$
gives simultaneous cyclic permutations.
\end{proof}

In the absence of poles over the cylinder define
\[
 M_{\mathrm{pk}}(s)=\max_{\operatorname{Im}z=s}\max_{j,\,\text{all sheets}}
 |F_j(z)|,\qquad \phi(s)=\log M_{\mathrm{pk}}(s).
\]
The maximum exists by properness and is positive by
nonconstancy. Conjugation gives evenness of $\phi$.
Convexity follows from the subharmonic maximum principle
on the preimage of each closed annulus, subtracting the
harmonic affine interpolant in height of the two boundary
values of $\phi$ from $\log|F_j|$.

The elementary symmetric functions $e_{j,k}$ of the values of
$F_j$ over the sheets are holomorphic on the cylinder with
\[
 |e_{j,k}(z)|\le\binom{d_{\mathrm{cov}}}{k}e^{k\phi(s)},
 \qquad s=\operatorname{Im}z .
\]
Bounded $\phi$ would give constant $e_{j,k}$ by Liouville's theorem
on the plane, hence constant coordinates. By evenness and
convexity $\phi(s)\to\infty$ as $s\to+\infty$. Moreover
$\phi(s)/s\to\infty$ unless $\phi(s)=O(s)$.

If $\phi(s)=O(s)$, then $|w_{\mathrm{cyl}}|=e^{2\pi s}$ for
$w_{\mathrm{cyl}}=\exp(-2\pi i z)$, so each $e_{j,k}$ has at most
polynomial growth at both ends. Laurent's theorem gives
\[
 e_{j,k}\in\C[w_{\mathrm{cyl}},w_{\mathrm{cyl}}^{-1}],
 \qquad
 [\C(w_{\mathrm{cyl}},F):\C(w_{\mathrm{cyl}})]<\infty .
\]
The compact normalization over the sphere restricts to the
minimal connected cover over $\C^*$. In fact, removing the fibers
over zero and infinity preserves connectedness. All ordinary
sheets are reached by continuation on $\C^*$ and their germs
are distinct since the coordinates generate the joint field.

\begin{lemma}[Peaks on a finite cover]\label{lem:sheet-peak}
Suppose there are no finite poles and $\phi(s)/s\to\infty$.
There exist $s_n\to\infty$, $M_n=M_{\mathrm{pk}}(s_n)$,
$\nu_n\to\infty$ with $\nu_n=M_n^{o(1)}$, points
$z_n=x_n+i s_n$ realizing the maximum and $d_{\mathrm{cov}}$
zero-sum vectors $u^{(r)}\in\C^3$ with
$\max_{r,j}|u^{(r)}_j|=1$, such that the multiset
\begin{equation}\label{eq:sheet-peak}
 M_n^{-1} F(z_n+w/\nu_n)\longrightarrow
                  \{e^{-iw}u^{(r)}:1\le r\le d_{\mathrm{cov}}\}
\end{equation}
converges uniformly on compact subsets of $\C$, counting
multiplicities. For a limiting vector $u$ let
$\overline F^{\,u}_n$ be the average of the original triples
in the group converging after rescaling to $e^{-iw}u$.
At ordinary $Z_n=z_n+o(1/\nu_n)$,
\begin{equation}\label{eq:sheet-jets}
       (\overline F^{\,u}_n)'(Z_n)
                   =-i M_n\nu_n (u+o(1)).
\end{equation}
\end{lemma}

\begin{proof}
For $j\ge1$ consider the intervals
\[
 a_j=\exp(\sqrt j),\qquad
 I_j=\{s>0:a_j\le\phi'_+(s)<a_{j+1}\}.
\]
By convexity and superlinear growth $\phi'_+$ is nondecreasing
and unbounded, so the intervals cover a positive half-line.
Trim $j/a_j$ at each end of $I_j$, dropping intervals of length
at most $2j/a_j$. The total length removed is at most
$2\sum_{j\ge1}j\exp(-\sqrt j)<\infty$.

Choose remaining heights $s_n\to\infty$ with indices
$j_n\to\infty$ and let $\nu_n=a_{j_n}$. Integration gives
\[
 \phi(s_n)\ge\phi(s_n-j_n/\nu_n)+j_n\ge\phi(0)+j_n,
 \qquad \log\nu_n=\sqrt{j_n}=o(\log M_n).
\]
For $|y|\le j_n$ integration in $I_{j_n}$ also gives
\[
 \big|\phi(s_n+y/\nu_n)-\phi(s_n)-y\big|
 \le |y|\big(a_{j_n+1}/a_{j_n}-1\big),
\]
which tends to zero uniformly for bounded $y$.

At maximizing points $z_n$ multiply the vectors on the left
of \eqref{eq:sheet-peak} by $e^{iw}$ and denote the multiset
by $\{U_n^{(r)}(w)\}_r$. Taking $y=\operatorname{Im}w$ in the
height estimate bounds each coordinate by $1+o(1)$ on every
fixed compact set. The coefficients in $X,Y_0,Y_1,Y_2$ of
\[
          \prod_{r=1}^{d_{\mathrm{cov}}}
          \left(X+\sum_{j=0}^2 Y_j U_{n,j}^{(r)}(w)\right)
\]
are single-valued by symmetry and holomorphic by removability at
the branch points. Montel's theorem yields a locally uniformly
convergent subsequence for all coefficients. Their limits are
bounded on the plane by constants depending only on
$d_{\mathrm{cov}}$, hence constant by Liouville's theorem.

At $w=0$ a limit of the bounded tuples factors the limiting
polynomial into linear forms monic in $X$. Unique factorization
determines the vectors $u^{(r)}$ up to permutation with maximal
coordinate modulus one. For every compact $K_0\subset\C$,
\[
 \sup_{w\in K_0}\min_{\pi\in S_{d_{\mathrm{cov}}}}
  \max_r\|U_n^{(r)}(w)-u^{(\pi(r))}\|_\infty\longrightarrow0 .
\]
Otherwise a sequence of points in $K_0$ would give a convergent
subsequence of bounded tuples with a different limiting
factorization. Removing $e^{iw}$ proves \eqref{eq:sheet-peak}.

On $|w|\le2$ the groups of $U_n^{(r)}$ near distinct limiting
vectors are separated for large $n$. Monodromy preserves
each group, so its average is single-valued and holomorphic
by removability at branch points. Since
$M_n^{-1}\overline F^{\,u}_n(z_n+w/\nu_n)$ converges uniformly
there to $e^{-iw}u$, Cauchy's derivative formula on $|w|<1$
and the chain rule prove \eqref{eq:sheet-jets}.
\end{proof}

\begin{lemma}[Nonzero tangents]\label{lem:sheet-tangent}
For fixed offsets and $1\le l\le b<\infty$, only finitely
many real frequencies admit \eqref{eq:alg-det} with $p\ne0$,
$RQ=I_l$ and arbitrary complex $C$.
\end{lemma}

\begin{proof}
Assume infinitely many such frequencies. Lemma~\ref{lem:alg-cover}
yields the finite cover and Lemma~\ref{lem:ret-param} on an
infinite subset supplies Laurent--Puiseux parameters with
a specified entry of $p$ nonzero. Use one determination
for real $t>1/3$ sufficiently close to $1/3$, avoiding the
countable exceptions of Lemma~\ref{lem:sheet-choice}.

For any nonzero zero-sum vector $u\in\C^3$, the cyclic
shifts of $u,\bar u$ span the complex zero-sum plane. Their
span contains the cyclic orbit of a nonzero real zero-sum
vector, which cannot be a real eigenvector of the cyclic
permutation. Thus for any $p\ne0$ the functional
$U\mapsto p_1U_1+p_2U_2$ is nonzero on at least one of the
six vectors. Reflection acts only on the chosen triples. We use
\eqref{eq:alg-det} at the reflected argument with the original
coefficients $t,C,R,Q,p$.

At a pole over $z_*$ on the cylinder use $z=z_*+\eta^q$.
For a highest pole term of order $\mu>0$ we have
\[
 F=\eta^{-\mu}(u+O(\eta)),\qquad
 F'=\eta^{-\mu-q}(-\mu u/q+O(\eta)),\qquad u\ne0 .
\]
Outside finitely many $t\in\T$ the shifted points over
$z_*\pm t,\bar z_*\pm t$ are ordinary with finite coordinates.
At each cyclic or reflected center with finite central
coordinate, the corresponding limiting denominator in the monic
determinant equation can also be kept nonzero. In fact, a forbidden level has discrete preimage
by nonconstancy and each horizontal circle has compact preimage
by properness.

At a cyclic or reflected center the spanning property gives
a pole of the tangent while all returns are regular, impossible
in the monic determinant equation.

Suppose there are no finite poles and $\phi(s)=O(s)$. Since
$\phi(s)\to\infty$, the compact algebraic cover has a polar
branch at $w_{\mathrm{cyl}}=\infty$. Along the positive ray its
Puiseux expansion gives, for $\rho>0$ and $u\ne0$,
\[
 F=w_{\mathrm{cyl}}^\rho(u+o(1)),\qquad
 F'=w_{\mathrm{cyl}}^\rho(-2\pi i\rho u+o(1)).
\]
For $t=1/3+\delta$ continue along arcs of angle $-2\pi\sigma\delta$
in $w_{\mathrm{cyl}}$ and then permute by $\sigma$. At cyclic
center $k$ the denominators divided by $w_{\mathrm{cyl}}^\rho$ tend to
\[
          e^{-2\pi i\sigma\rho\delta}u_{j+k+\sigma}-u_{j+k}.
\]
At most one coordinate of $u$ is zero, so all limits are
nonzero after excluding finitely many $\delta$ in the chosen
interval. Reflection implies the conjugate increments at the
other end. The spanning property makes $T_p$ diverge at one
center while all returns tend to zero, again impossible.

In the superlinear case take peaks from Lemma~\ref{lem:sheet-peak}
and a nonzero limiting vector $u$. On the chosen determination
let $p(t)=(t-1/3)^\beta(p_*+o(1))$ with $p_*\ne0$. Choose
$Z_n=z_n+o(1/\nu_n)$ ordinary at all cyclic and reflected
centers, possible by local finiteness of the branch locus.
For a fixed $\theta_{\mathrm{pk}}\in(0,1)$ take
\[
              t_n=1/3+\theta_{\mathrm{pk}}/\nu_n .
\]
For large $n$ the parameter germs apply. A countable exclusion
of $\theta_{\mathrm{pk}}$ suffices to avoid the exceptions of
Lemma~\ref{lem:sheet-choice} and branch values at every shifted
point for all $n$. The newly chosen $t_n$ need not lie in the
original infinite set. Lemma~\ref{lem:ret-param} supplies
parameters on the entire punctured interval after shrinking it.

At the center take the group corresponding to $u$. At
$Z_n+\sigma\theta_{\mathrm{pk}}/\nu_n$ take a sheet from
the group with scaled displacement
$\sigma\theta_{\mathrm{pk}}+o(1)$ and limiting vector $u$,
then permute by $\sigma$ for the shift $\sigma/3$. By
\eqref{eq:sheet-peak} at cyclic center $k$ the denominators
divided by $M_n$ tend to
\[
              e^{-i\sigma\theta_{\mathrm{pk}}}u_{j+k+\sigma}-u_{j+k}.
\]
Since $u\ne0$ has zero sum, a further finite exclusion makes
all limits nonzero, uniformly over the central group, with
conjugate limits after reflection. By \eqref{eq:sheet-jets}
and the spanning property for $p_*$, at some cyclic or
reflected center we have for all large $n$
\[
 \max_{\text{central group}}|T_p|
 \ge|\text{group average of }T_p|
 \ge c M_n\nu_n^{1-\beta},\qquad c>0.
\]
Choose a maximizing sheet. Here $G_r=O_{\theta_{\mathrm{pk}},u}(M_n^{-1})$
and the Puiseux expansions bound the entries of $C,R,Q$ by
fixed powers of $\nu_n$. Since $\nu_n=M_n^{o(1)}$,
\[
 T_p^{-1}\big(C+T_p I_l-R\operatorname{diag}(G_r)Q\big)
     =I_l+O(M_n^{-1}\nu_n^{B})\longrightarrow I_l
\]
for some fixed $B>0$, contradicting \eqref{eq:alg-det}.
\end{proof}

\section{Two returns for finite transcendence degree}\label{sec:two-returns}

\paragraph{Scale hierarchy guide.}
For polar increments of size comparable to $M_{\mathrm{pole}}\to\infty$,
consecutive terms have ratios $M_{\mathrm{pole}}^{-1}\to 0$ (power separation):
\[
 0<M_{\mathrm{pole}}^{-4}\ll_1 M_{\mathrm{pole}}^{-3}
     \ll_1 M_{\mathrm{pole}}^{-2}\ll_1 M_{\mathrm{pole}}^{-1}\ll_1 1 .
\]
For $|D|\asymp_1 M_{\mathrm{pole}}$ and fixed offset $a$,
\[
 (D+a)^{-1}=D^{-1}-aD^{-2}+a^2D^{-3}+O_a(M_{\mathrm{pole}}^{-4}).
\]
The Schur complement correction on a one-dimensional kernel
is $O(M_{\mathrm{pole}}^{-4})$ since both off-diagonal blocks come
from offsets. At a pole of order $\mu$ in $x-x_*=s^q$ a
displacement $\epsilon$ gives $M_{\mathrm{pole}}=|\epsilon|^{-\mu/q}$
for nonzero leading increment. The estimates concern fixed
frequencies and matrices unless a frequency limit is specified.

\subsection{The zero tangent in the absence of finite poles}

\begin{lemma}[Growth and the field of translates]\label{lem:peak-degree}
If $d_v<\infty$ and the finite cover of the triple has
no poles over the cylinder, then $\phi(s)=O(s)$ as
$s\to+\infty$.
\end{lemma}

\begin{proof}
Otherwise $\phi(s)/s\to\infty$ by convexity, so
Lemma~\ref{lem:sheet-peak} gives peaks with a limiting
vector $u$ and an index $j$ such that $u_j\ne0$.
Choose $m=d_v+1$ real numbers $a_i$ linearly independent
over $\mathbb Q$. At each real $t$ the $m$ translates
$F_j(x+a_i t)$ are algebraically dependent as functions of
$x$. For a finite list of distinct multi-indices
$\alpha\in\Z_{\ge0}^m$ we have
\begin{equation}\label{eq:peak-degree}
    \sum_\alpha c_\alpha(t)\prod_{i=1}^m F_j(x+a_i t)^{\alpha_i}=0
\end{equation}
with coefficients holomorphic near $t=0$ and not all zero as
germs. Indeed, by countability some integer degree bound gives
dependent monomials at infinitely many $t\in[0,1]$. All full
evaluation minors at fixed real samples of $x$ then vanish
identically in $t$ by the identity theorem on a common strip.

Choose a maximal minor nonzero as a germ. Appending a remaining
column and a variable sample row produces a zero determinant whose
expansion in that row proves \eqref{eq:peak-degree}. Define
\begin{align*}
 D_{\mathrm{top}}&=\max\{|\alpha|_1:c_\alpha\not\equiv0\},\\
 k&=\min_{|\alpha|_1=D_{\mathrm{top}}}\operatorname{ord}_0 c_\alpha,
 & b_\alpha&=[t^k]c_\alpha\qquad(|\alpha|_1=D_{\mathrm{top}}).
\end{align*}
Take $t_n=c/\nu_n$ with $c\in(1,2)$. Since the $a_i$ are
distinct and nonzero, discarding countably many $c$ suffices
for Lemma~\ref{lem:sheet-choice} and regularity at every
$z_n+a_i t_n$. For large $n$ the coefficients in
\eqref{eq:peak-degree} are defined at $t_n$ and independent of
$x$. Independent continuation and \eqref{eq:sheet-peak} allow
determinations satisfying
\[
   M_n^{-1}F_j(z_n+a_i t_n)\longrightarrow u_j e^{-\mathrm i a_i c}
          \qquad(1\le i\le m).
\]
Multiplication of \eqref{eq:peak-degree} by
$\nu_n^k M_n^{-D_{\mathrm{top}}}$ suppresses every lower
degree because $\nu_n=M_n^{o(1)}$. Taking the limit gives
\[
 c^k u_j^{D_{\mathrm{top}}}
   \sum_{|\alpha|_1=D_{\mathrm{top}}}
          b_\alpha e^{-\mathrm i c \sum_i a_i\alpha_i}=0 .
\]
The exponential sum vanishes on a dense subset of $(1,2)$.
Its frequencies are distinct by rational independence, so
the Vandermonde determinant obtained by differentiation
forces every $b_\alpha=0$, contrary to the choice of $k$.
\end{proof}

\begin{lemma}[A simple kernel for algebraic profiles]\label{lem:bounded-kernel}
Suppose $d_v<\infty$ and the finite cover has no poles
over the cylinder. For fixed offsets and $1\le l\le b$,
outside a finite set of real frequencies there is no
identity \eqref{eq:alg-det} with $p=0$, $Q^*Q=I_l$,
$R=Q^*$, $C=C^*$ and $\dim\ker C\le1$.
\end{lemma}

\begin{proof}
Assume infinitely many frequencies admit the identity. By
Lemma~\ref{lem:peak-degree} and the growth criterion preceding
Lemma~\ref{lem:sheet-peak},
\[
 Z=\exp(-2\pi i x),\qquad \phi(s)=O(s)
 \quad\Longrightarrow\quad
 [\C(Z,F_0,F_1,F_2):\C(Z)]<\infty .
\]
On the connected compact normalization of the joint field
the only poles lie over $0,\infty$ and the branch set is
finite. For $x,x\pm t$ the branch loci on the cylinder are
therefore disjoint outside finitely many $t\in[0,1)$, so
Lemma~\ref{lem:sheet-choice} applies. All further exclusions
are finite and independent of the matrices, kept fixed at
each frequency.

\paragraph{Leading terms on each polar branch.}
Near either end take $Z_*=Z^\epsilon\to+\infty$,
$\epsilon\in\{1,-1\}$. On any polar Puiseux branch the
largest pole exponent $\rho>0$ gives
\[
       F_j/M_{\mathrm{pole}}\longrightarrow u_j,\qquad
       M_{\mathrm{pole}}=Z_*^\rho,\qquad u\ne0,\qquad \sum_j u_j=0 .
\]
For $s=t-1/3$ continue the determination to $x+\sigma s$
along the arc of angle $-2\pi\epsilon\sigma s$ in $Z_*$,
then permute the coordinates by $\sigma$ to obtain a
determination at $x+\sigma t$. The arc prescribes the
phase even for fractional powers. The permutation is
available by continuation of the cyclic rule for the
original germs. With the indicated arc and permutation at each cyclic center
$\iota$, the denominators divided by $M_{\mathrm{pole}}$ tend to
\[
             y^\sigma u_{j+\iota+\sigma}-u_{j+\iota},
           \qquad y=\exp(-2\pi i\epsilon \rho s).
\]
At most one $u_j$ vanishes, so the limits are nonzero
outside a finite set of shifts. All returns tend to zero,
forcing $C$ singular, hence of nullity one.

Whenever all increments have modulus comparable to
$M_{\mathrm{pole}}$, each return differs from the return with
zero offsets by $O_t(M_{\mathrm{pole}}^{-2})$. Applying
\eqref{eq:kernel-weight} with $R=Q^*$ gives
\begin{equation}\label{eq:pk-scalar}
 \sum_r \pi_rG_r=O_t(M_{\mathrm{pole}}^{-4}),\qquad
 \pi_r=(Q\Pi Q^*)_{rr},\qquad \sum_r \pi_r=1 .
\end{equation}
The constants in $O_t$ may depend on the fixed matrices,
offsets and determinations. The weights depend only on the
matrices, so they are fixed across all cyclic centers at a
given frequency.

By \eqref{eq:pk-scalar} the common coefficient of
$M_{\mathrm{pole}}^{-1}$ in the returns vanishes at every center. Pairing
$(j,+)$ with the reverse edge $(j+1,-)$ and denoting the
indicator of $I$ by $\chi$, we get
\[
  \sum_j\frac{\chi_{j,+}-y\chi_{j+1,-}}
                  {y u_{j+1+\iota}-u_{j+\iota}}=0 .
\]
Indeed the reverse denominator is $-y^{-1}$ times the forward
one. Infinitely many frequencies give infinitely many $y$,
hence a rational identity. If some $u_j=0$, choose $\iota$
placing a retained edge between the two nonzero entries.
Only its denominator vanishes at $y=-1$ and its numerator
is positive, a contradiction.

Otherwise evaluation at zero and infinity gives
\[
 \sum_j\frac{\chi_{j,+}}{u_{j+\iota}}=0,\qquad
 \sum_j\frac{\chi_{j,-}}{u_{j+\iota}}=0 .
\]
No one or two reciprocals sum to zero by $\sum_j u_j=0$.
Thus each retained sign has all three indices. The first two
elementary symmetric functions vanish, giving $u_j=u_0\xi^j$
for a primitive cube root $\xi$.

\paragraph{The two cyclic components.}
In the decomposition
\[
              F_j=\xi^j\Phi_++\xi^{-j}\Phi_-
\]
the components are conjugate on the initial real branch.
Both are nonconstant since $F_0=v$ is nonconstant there.
On the chosen branch we have
$\Phi_+\sim u_0 Z_*^\rho$ and $\Phi_-\sim e_0 Z_*^{\alpha \rho}$,
where $e_0\ne0$ and $\alpha<1$ by the leading vector.
Denote the increments of $\Phi_+,\Phi_-$ at shift $\sigma t$
by $D_\sigma,J_\sigma$, respectively. The arc and permutation
chosen above give
\begin{align*}
 D_\sigma/\Phi_+&\longrightarrow q_+^\sigma-1,
   & q_+&=\xi y,\\
 J_\sigma/\Phi_-&\longrightarrow q_-^\sigma-1,
   & q_-&=\xi^{-1}\exp(-2\pi i\epsilon\alpha \rho s).
\end{align*}
For a retained sign let $H_j=\xi^j D_\sigma+\xi^{-j}J_\sigma$.
The zero sum and direct multiplication give
\[
   \sum_j H_j^{-1}=-\frac{3D_\sigma J_\sigma}{D_\sigma^3+J_\sigma^3}.
\]
Whenever $|D_\sigma|\asymp_t M_{\mathrm{pole}}$ and
$J_\sigma=o(M_{\mathrm{pole}})$, the contribution of that sign
to the left side of \eqref{eq:pk-scalar}, averaged over all
three centers, is
\begin{equation}\label{eq:bk-common}
 -\frac{3D_\sigma J_\sigma}{D_\sigma^3+J_\sigma^3}
       +O_t\left(\frac{|J_\sigma|^2}{M_{\mathrm{pole}}^4}
                        +M_{\mathrm{pole}}^{-3}\right).
\end{equation}
For each slot the offsets are fixed across centers, so the
first offset correction averages to $-a_{r,j,\sigma}\sum_i H_i^{-2}/3$.
The constant and linear terms of $D_\sigma^2\sum_i H_i^{-2}$
in $J_\sigma/D_\sigma$ vanish by
$\sum_i\xi^{-2i}=\sum_i\xi^{-4i}=0$.
The higher offset corrections are $O_t(M_{\mathrm{pole}}^{-3})$.

Suppose $-1<\alpha<1$. After division by
$-3\Phi_-/\Phi_+^2$ the main terms in \eqref{eq:bk-common}
tend to the sum over retained signs of
$(q_-^\sigma-1)/(q_+^\sigma-1)^2$. With both signs the sum is
\[
              \frac{(q_--1)(1-q_+^2/q_-)}{(q_+-1)^2}.
\]
For one or both signs the sum is nonzero off a finite set,
since $q_-\not\equiv1$ even for $\alpha=0$ and
$q_+^2/q_-\not\equiv1$ by $\alpha<1$. After clearing denominators
the nonzero analytic expressions have finitely many zeros
on the compact parameter interval. But
\[
 M_{\mathrm{pole}}^{2\alpha-4}+M_{\mathrm{pole}}^{-3}
    +M_{\mathrm{pole}}^{-4}=o(M_{\mathrm{pole}}^{\alpha-2}).
\]
The main term dominates both errors and the right side of
\eqref{eq:pk-scalar}, proving $\alpha\le-1$.

There are only finitely many polar branches. Replacing $\xi$
by $\xi^{-1}$ on any branch exchanges the two components
and preserves their product. Thus $\Phi_+\Phi_-$ is holomorphic
on the whole compact normalization and is a constant
$\kappa>0$ by the maximum principle and conjugation on the
original real locus. In particular neither component has a
zero or pole over $\C^\times$.

\paragraph{Comparison between branches.}
Reflection exchanges the two ends and interchanges the
components up to conjugation, by continuation of the real
germs. Hence there is a pole over infinity. Choose a branch
of largest pole exponent $\rho$ there and orient $\xi$ so
$\Phi_+\sim u_0 Z^\rho$ on that branch. On another branch let
$\Phi_+\sim u_1 Z^m$, $u_1\ne0$. Since $\Phi_+\Phi_-=\kappa$
we have $-\rho\le m\le \rho$.

Suppose $m<\rho$ and choose any retained sign $\sigma$.
Use the second branch at $x+\sigma t$ and the maximal
branch at $x$ and at $x-\sigma t$. Here the arcs have
angles $\mp2\pi\sigma t$ at the two endpoints with no
permutation. For $M_{\mathrm{pole}}=Z^\rho$ we get
\[
 D_\sigma\sim-u_0 Z^\rho,\qquad
 J_\sigma\sim(\kappa/u_1)\exp(2\pi i m\sigma t) Z^{-m}.
\]
For $-\rho<m<\rho$ the leading term in \eqref{eq:bk-common}
has order $Z^{-2\rho-m}$ and dominates both errors since
\[
 Z^{-4\rho-2m}+Z^{-3\rho}=o(Z^{-2\rho-m}).
\]
For $m=-\rho$ the nonconstant phase gives
\[
 |D_\sigma^3+J_\sigma^3|\asymp_t Z^{3\rho},
 \qquad |H_j|\asymp_t Z^\rho
\]
outside finitely many $t$, since $H_j=O_t(Z^\rho)$ and the
product has order $Z^{3\rho}$. The exact reciprocal sum has
order $Z^{-\rho}$ and offsets cost only $O_t(Z^{-2\rho})$.

If the opposite sign occurs, then outside finitely many $t$
\[
 |D_{-\sigma}|\asymp_t Z^\rho,\qquad
 J_{-\sigma}=O_t(Z^{-\rho}),
\]
so its contribution is $O_t(Z^{-3\rho})$ by \eqref{eq:bk-common}.
Both cases contradict \eqref{eq:pk-scalar}. Hence $m=\rho$ on
every branch at infinity.

By reflection $\Phi_+$ vanishes with exponent $\rho$ on every
branch at zero. Take an integer $q_{\mathrm{den}}>0$ clearing
the denominator of $\rho$. Compactness gives
\[
 \Phi_+^{q_{\mathrm{den}}}/Z^{q_{\mathrm{den}}\rho}
     \in\C^\times,\qquad
 \Phi_+(x)=c\exp(-2\pi i\rho x)\quad(c\ne0)
\]
on the original germ since the quotient is holomorphic and
nowhere zero. Periodicity forces $\rho$ integral, so conjugation
makes $v=\Phi_++\Phi_-$ a single harmonic, contrary to asymmetry.
\end{proof}

\subsection{Two returns and ramification}

\begin{lemma}[Two returns at a pole on a finite cover]\label{lem:ramified-two}
Suppose that the triple has a meromorphic continuation on a
connected finite branched cover of $\C/\Z$ and that at least
one coordinate has a pole above the cylinder. Fix real offsets
for two returns with a common nonempty list $I$.
Outside a finite set of real frequencies both returns are
nonconstant and there is no identity
\[
             G_2=g(G_1),\qquad
             g(Y)=\frac{aY+b}{cY+\delta},\qquad
             a,b,c,\delta\in\R,\quad a\delta-bc<0 .
\]
\end{lemma}

\begin{proof}
We first derive one bilinear equation on all ordinary sheets
of the minimal connected cover. Discard $t=0$ and the finite
exceptional set in \eqref{eq:edge-independence}. If infinitely
many remaining frequencies admit the stated relation, then
at every such frequency
\[
 \dim_{\R}\operatorname{span}_{\R}\{1,G_1,G_2,G_1G_2\}=3 .
\]
The relation gives the upper bound. If the first three
functions are dependent, $G_2$ is a nonconstant affine function
of $G_1$, so $G_1G_2$ contributes a nonzero quadratic term.

At fixed real samples $x$ multiply each evaluation row by
$P(x)$. The resulting four-row minors are holomorphic in $t$
on a common strip. At every retained frequency they vanish
first at regular samples and then at all samples by continuity
in $x$. The identity theorem in $t$ makes the minors identically
zero. Three ordinary samples of rank three at one frequency
yield a common equation
\[
            cG_1G_2+\delta G_2-aG_1-b=0
\]
with coefficients given by signed minors, meromorphic near the
frequency circle since the samples avoid poles at the chosen
frequency. Appending a variable fourth sample yields the equation
at every ordinary $t$. Removing the finitely many zeros of a
witnessing minor and poles leaves an infinite set $E_{\mathrm{neg}}$
on which uniqueness up to a nonzero real scalar gives
\[
 a,b,c,\delta\in\R,\qquad a\delta-bc<0 .
\]
Only on $E_{\mathrm{neg}}$ do we use the sign. The countable
exceptional set of Lemma~\ref{lem:sheet-choice} could contain
$E_{\mathrm{neg}}$. For any ordinary arguments $x,x+t,x-t$ choose
a local sheet at each. The equation multiplied by $P$ holds
on a dense set of nearby nonexceptional frequencies, hence at
the prescribed $t$ by continuity.

We may therefore permute all triples cyclically with fixed
offsets and use a local uniformizer as one argument approaches
a branch point. Fix a pole above $x_*$ with $x=x_*+s^q$. Keep
all sheets at $x_*\pm t$ ordinary and finite. For every
coordinate finite at the pole require, in each cyclic placement,
\begin{align*}
 a_{r,j,\sigma}+F_j(x_*+\sigma t)-F_j(x_*)&\ne0,\\
 a_{r,j,\sigma}+F_j(x_*)-F_j(x_*-\sigma t)&\ne0 .
\end{align*}
Only finitely many frequencies are lost since the preimage of
$x_*+\T$ is compact by properness and each nonconstant coordinate
takes a given value finitely often there. We use a shifted
pole only for a list with one sign. Every increment then involves
the pole, so the clearing factor is nonzero in the local
meromorphic field.

\paragraph{Three polar coordinates.}
Denote the extreme pole orders by $\mu_{\min}\le\mu$. At each
cyclic center and on every ordinary shifted sheet,
\[
 \frac{1}{a+F_j(x+\sigma t)-F_j(x)}
   =-F_j(x)^{-1}+O_t(s^{2\mu_{\min}}).
\]
Both returns vanish. Thus $g(0)=0$ and $g'(0)<0$ on
$E_{\mathrm{neg}}$. Any first nonzero coefficient below order
$2\mu_{\min}$ would be common to both returns and multiplied
by $g'(0)$, a contradiction. If $\mu_{\min}<\mu$, the smallest
order occurs once by the zero sum. Placing that coordinate
at a retained index produces a nonzero coefficient of order
$\mu_{\min}$.

Thus all pole orders equal $\mu$. For the leading coefficients
$u_j$, summation over the cyclic centers at order $\mu$ gives
\[
 -|I|\sum_j u_j^{-1}=0,\qquad \sum_j u_j=0
 \quad\Longrightarrow\quad
 \prod_j(X-u_j)=X^3-u_0u_1u_2 .
\]
Hence $u_j=u_0\xi^j$ for a primitive cube root $\xi$.
To compute the sum at order $2\mu$ use
\[
 \frac1{a+F_j(x+\sigma t)-F_j(x)}
 =-\frac1{F_j(x)}
  -\frac{a+F_j(x+\sigma t)}{F_j(x)^2}+O_t(s^{3\mu}).
\]
Summing over the centers kills every offset by $\sum_j u_j^{-2}=0$.
Both rows thus give
\[
 K_{\mathrm{pole}}-N_+\Psi(x_*+t)-N_-\Psi(x_*-t),\qquad
 \Psi(x)=\sum_j F_j(x)/u_j^2 ,
\]
where $K_{\mathrm{pole}}$ is independent of $t$ and $N_\sigma$
counts slots of sign $\sigma$. Since both rows vanish through
order $2\mu-1$, their sums at order $2\mu$ are related by
the factor $g'(0)<0$. Hence the common sum is zero for every
choice of shifted sheets on $E_{\mathrm{neg}}$.

On the original branch $\Psi$ is a nonzero multiple of a
nontrivial cyclic Fourier component. The other component is
its conjugate up to a constant factor, so $\Psi$ is nonconstant
since $F_0$ is nonconstant.

For any meromorphic coordinate $H$ on the finite cover consider
\[
 P_H(X)=\prod_{\text{distinct germs }h\text{ of }H}(X-h),
 \qquad \operatorname{disc}_X P_H\not\equiv0 .
\]
Local Puiseux expansions give single-valued meromorphic
coefficients on the cylinder. Outside finitely many points
of $x_*+\T$ the distinct germs thus have distinct finite values.
If $\Psi$ has several germs, varying one sheet at a sign
with $N_\sigma>0$ contradicts the vanishing sum.

Otherwise the sum vanishes identically as a meromorphic function
of $t$ by the identity theorem. But
\[
 \Psi(x_*+\sigma(t+1/3))=\xi^{-\sigma}\Psi(x_*+\sigma t),
 \qquad\sigma=\pm1.
\]
The three distinct cyclic characters separate the constant term
and the two shifted functions, contradicting $N_++N_->0$.

\paragraph{Two polar coordinates.}
The zero sum leaves two poles of equal order $\mu$ and
opposite leading coefficients. Let $m=\mu/q$ and denote the
vector of coefficients at order $-\mu$ by $u$, a cyclic
permutation of $(A,-A,0)$ with $A\ne0$. We use the bilinear
equation near $t=1/3$ at ordinary parameters, without a
sign assumption. For $k=0,1,2$ take
\[
 t=1/3+\epsilon,\quad x=x_*+k/3+\epsilon w,\quad
 \rho_{\mathrm{pole}}=\epsilon^m,\qquad \epsilon\downarrow0.
\]
Locally away from $0,1,-1$ choose $q$th roots of $w,w+1,w-1$
independently, always using the same root at a given argument
for all coordinates. The independently continued bilinear
relation permits all choices of local coordinates
\[
 s_\sigma=\epsilon^{1/q}(w+\sigma)^{1/q}
 \qquad(\sigma=0,\pm1),
\]
with the coordinates of $u$ permuted cyclically by $k+\sigma$.
For
fixed $w$ with nonzero leading differences we obtain
\begin{align*}
 \mathfrak r_{j,\sigma}
   & =\left(\frac{u_{j+k+\sigma}}{(w+\sigma)^m}
                     -\frac{u_{j+k}}{w^m}\right)^{-1},
       \qquad \mathcal R=\sum_I \mathfrak r_{j,\sigma},\\
 G_r/\rho_{\mathrm{pole}}&\longrightarrow \mathcal R,\qquad
                d_{j,\sigma}=a_{2,j,\sigma}-a_{1,j,\sigma},\\
 (G_1-G_2)/\rho_{\mathrm{pole}}^2&\longrightarrow
                  \sum_I d_{j,\sigma} \mathfrak r_{j,\sigma}^2 .
\end{align*}
In fact, subtraction of corresponding fractions gives numerator
$a_{2,j,\sigma}-a_{1,j,\sigma}$ over the product of their
denominators, so intermediate Puiseux orders do not enter.

For each fixed slot choose $k$ so the ordered edge joins the
two nonzero entries of $u$. To make $\mathfrak r_{j,\sigma}$
unbounded with all other terms of smaller order, choose
$\eta^\mu=-1$. When $\eta^q\ne1$ take
\[
 w=\frac{\sigma}{\eta^q-1},\qquad
 (w+\sigma)^{1/q}=\eta w^{1/q},\qquad
 \operatorname{Re} w=-\sigma/2 .
\]
The scaled denominator has a simple zero since the derivative
of the local root ratio is nonzero. The point avoids $0,1,-1$.
Edges with a zero endpoint have nonzero denominators and the
reverse edge can vanish only on $\operatorname{Re} w=\sigma/2$.
When $\eta^q=1$, work near infinity on a sector with
\[
 (w+\sigma)^{1/q}=\eta w^{1/q}(1+\sigma/w)^{1/q},
 \qquad
 (w-\sigma)^{1/q}=w^{1/q}(1-\sigma/w)^{1/q}
\]
with both last factors near one. The selected denominator
is $u_{j+k}w^{-m}((1+\sigma/w)^{-m}-1)$, of order $w^{-m-1}$. The reverse edge has a nonzero
coefficient at $w^{-m}$, as do all edges with a zero
endpoint. Thus the chosen $\mathfrak r$ has order $w^{m+1}$ and the
others are $O(w^m)$. In both cases we vary $w$ in the
limiting functions after taking $\epsilon\downarrow0$.

In particular $\mathcal R$ is nonconstant for some choices. At three
regular samples with distinct limiting values of $\mathcal R$, the
columns
\[
               1,\qquad G_1/\rho_{\mathrm{pole}},\qquad G_1G_2/\rho_{\mathrm{pole}}^2
\]
give an invertible limiting Vandermonde matrix. Thus for all small
ordinary $\epsilon>0$ the coefficient of $G_2$ in the bilinear
equation is nonzero, since the other three columns are independent.
Consequently
\[
 \frac{G_1-G_2}{\rho_{\mathrm{pole}}^2}
   =a_\epsilon\frac{G_1G_2}{\rho_{\mathrm{pole}}^2}
     +b_\epsilon\frac{G_1}{\rho_{\mathrm{pole}}}+c_\epsilon .
\]
The coefficients $a_\epsilon,b_\epsilon,c_\epsilon$ work for
every $k,w$ and choice of roots.
Solving at the three samples gives finite limits $a_0,b_0,c_0$,
hence
\begin{equation}\label{eq:ramified-quadratic}
      \sum_I d_{j,\sigma} \mathfrak r_{j,\sigma}^2
                =a_0 \mathcal R^2+b_0 \mathcal R+c_0 .
\end{equation}
At the unbounded values just constructed, divide by the square
of the chosen $\mathfrak r$ and take the limit. We obtain
$d_{j,\sigma}=a_0$ for every slot. Their common value $d_*$
is nonzero, since identical returns cannot be related by a
negative-determinant map.

\paragraph{The retained list.}
At infinity choose the determinations with
$(w\pm1)^{1/q}/w^{1/q}\to1$. The terms of order $w^{2m}$
in \eqref{eq:ramified-quadratic} give
\[
  \left(\sum_{I} c_{j,\sigma}\right)^2=\sum_I c_{j,\sigma}^2,
  \qquad c_{j,\sigma}=(u_{j+k+\sigma}-u_{j+k})^{-1}
  \qquad(k=0,1,2).
\]
Let $\chi$ be the indicator of the list and put
\[
 b_j=\chi_{j,+}-\chi_{j+1,-},\quad
 l_j=\chi_{j,+}+\chi_{j+1,-},\qquad
 B_{\mathrm{sgn}}=\sum_j b_j .
\]
The three forward differences are $-2A,A,A$ in cyclic order
and each reverse difference is its negative. Placing
$-2A$ at edge $j$ and multiplying by $4A^2$ gives
\[
             (2B_{\mathrm{sgn}}-3b_j)^2=4|I|-3l_j\qquad(j=0,1,2).
\]
Summing over $j$ gives $\sum_j b_j^2=|I|$, hence
\[
 2\sum_j\chi_{j,+}\chi_{j+1,-}
   =\sum_j(l_j-b_j^2)=0 .
\]
No undirected edge occurs twice. Two retained edges violate
the square identity since both leading coefficients are nonzero.
For three edges $l_j=1$ and $b_j=\pm1$. Mixed signs would give
$|B_{\mathrm{sgn}}|=1$ and hence $(2B_{\mathrm{sgn}}-3b_j)^2=1$
at a majority edge, whereas $4|I|-3l_j=9$.
Thus the list has one slot or all three indices with a common sign.

\paragraph{Orientation at the two pole placements.}
The map $f(Y)=Y/(1+d_*Y)$ has positive determinant.
A single slot gives $G_2=f(G_1)$, impossible on
$E_{\mathrm{neg}}$ by nonconstancy of $G_1$. For a full
triple with common sign $\sigma$, denote the finite index at
the pole by $j$ and its value by $\Lambda=F_j(x_*)$.
The summand $Y$ of index $j$ in $G_1$ contributes $f(Y)$
to $G_2$. At either placement, $x=x_*+s^q$ or
$x+\sigma t=x_*+s^q$, we have
\[
           G_1=Y+O_t(s^{2\mu}),\qquad G_2=f(Y)+O_t(s^{2\mu}).
\]
In fact, the two polar denominators have product of pole order
$2\mu$, whereas their sum equals the sum of their offsets
minus the bounded finite increment, by the zero sum.

For $t\in E_{\mathrm{neg}}$ the limiting values $Y_*$ at both
placements are finite coincidences of $f$ and $g$ with finite
images. To determine their imaginary parts, observe that
\[
 \operatorname{Im} f(Y_*)=\frac{\operatorname{Im} Y_*}{|1+d_*Y_*|^2},\qquad
 \operatorname{Im} g(Y_*)=\frac{(a\delta-bc)\operatorname{Im} Y_*}{|cY_*+\delta|^2}.
\]
Equality forces $Y_*\in\R$, hence $f'(Y_*)>0>g'(Y_*)$.
Cross multiplication gives at most two coincidences. Thus the values
\[
            (a_{1,j,\sigma}+F_j(x_*+\sigma t)-\Lambda)^{-1}
\]
over all shifted sheets belong to a set of size at most two.
By the discriminant argument for distinct germs, the degree
of $F_j$ over the cylinder is at most two,
since the circle $x_*+\T$ meets only finitely many exceptional
values. Translation gives the same degree for every coordinate.
The square of local monodromy therefore fixes all coordinate
germs and hence all triple germs, so $q\le2$ on the minimal
triple cover.

At the central pole, if $F_j$ has a first nonconstant term
of order below $q$, its order is also the order of $Y-Y_*$ since
the endpoint is ordinary. Otherwise, denoting the coefficient
of $s^q$ in $F_j$ by $\Lambda_1$, the coefficient of $s^q$
in the finite increment is
\[
           \Theta=F'_j(x_*+\sigma t)-\Lambda_1 .
\]
The chain rule in a uniformizer makes $F'_j$ meromorphic on the
cover. Periodicity and nonconstancy of the original germ imply
nonconstancy of $F'_j$, so properness gives $\Theta\ne0$ on every
sheet outside finitely many $t$. Thus $\operatorname{ord}_s(Y-Y_*)\le q$.
Moreover the two expansions and $G_2=g(G_1)$ give
\[
 (f'(Y_*)-g'(Y_*))(Y-Y_*)=O_t((Y-Y_*)^2)+O_t(s^{2\mu}).
\]
Since the derivatives have opposite signs,
$2\mu\le\operatorname{ord}_s(Y-Y_*)\le q\le2$.
Only $q=2$, $\mu=1$ remains with no linear term in the finite
coordinate.

\paragraph{Quadratic ramification.}
At least one coordinate ramifies and the three degrees coincide,
so each degree is two. For all but finitely many
$t\in E_{\mathrm{neg}}$ each placement gives two distinct
coincidences of $f$ and $g$. The two sets therefore coincide.
Since both values are nonzero, applying
$Y\mapsto 1/Y-a_{1,j,\sigma}$ gives equality of
the unordered pairs of values of
\[
    F_j(x_*+\sigma t)-\Lambda
             \qquad\text{and}\qquad \Lambda-F_j(x_*-\sigma t).
\]
The elementary symmetric functions of each pair are single-valued
meromorphic functions of $t$ on the cylinder. Equality at infinitely
many points of the compact real circle makes both symmetric
functions identical by the meromorphic identity theorem.
Fix a retained ordinary $t$ with distinct values and $\Theta\ne0$.
Matching the simple roots of the two monic quadratics gives
the local analytic identity
\begin{equation}\label{eq:ramified-match}
 F_j(x_*+\sigma t)-\Lambda=\Lambda-F_j(x_*-\sigma t).
\end{equation}
Differentiating \eqref{eq:ramified-match} cancels the common
factor $\sigma$ and yields $F'_j(x_*+\sigma t)=F'_j(x_*-\sigma t)$.

Denote the common increment by $\Delta_{\mathrm{fin}}$. With
the fixed pole germ at $x_*+s^2$, the finite increments are
\begin{align*}
 \Delta^{\mathrm{central}}&=\Delta_{\mathrm{fin}}+\Theta s^2+O_t(s^3),\\
 \Delta^{\mathrm{shifted}}&=\Delta_{\mathrm{fin}}-\Theta s^2+O_t(s^3).
\end{align*}
In either placement the sum of the polar summands in row $r$ is
\[
 \frac{\sum_{i\ne j}a_{r,i,\sigma}-\Delta_{\mathrm{fin}}+O_t(s^2)}
      {-A^2s^{-2}(1+O_t(s))}.
\]
Hence the polar terms cancel at order two upon subtraction, giving
\[
 G_r^{\mathrm{central}}-G_r^{\mathrm{shifted}}
    =-2\Theta(a_{r,j,\sigma}+\Delta_{\mathrm{fin}})^{-2}s^2+O_t(s^3).
\]
At $Y_*=(a_{1,j,\sigma}+\Delta_{\mathrm{fin}})^{-1}$ the ratio
of the quadratic coefficients in rows two and one must satisfy
\[
 0>g'(Y_*)=
 \left(\frac{a_{1,j,\sigma}+\Delta_{\mathrm{fin}}}
 {a_{2,j,\sigma}+\Delta_{\mathrm{fin}}}\right)^2
 =f'(Y_*)>0
\]
by $G_2=g(G_1)$ and $\Theta\ne0$. The contradiction excludes
the last ramification case.
\end{proof}

\section{Algebraic variation of the triple and finite poles}\label{sec:alg-var}

\paragraph{Scale hierarchy guide.}
For the local substitutions we use
\[
       0<s<z<r_{\mathrm{sub}}<r_{\mathrm{germ}}/3 .
\]
Here $s$ is the displacement of the frequency from $0$ or
$1/3$ and $z$ is the central argument. The interval of radius
$r_{\mathrm{sub}}$ keeps both $z\pm s$ inside a common disk of
radius $r_{\mathrm{germ}}$ for the finitely many Puiseux germs
being evaluated. We decrease the radii whenever the finite list
is enlarged.

Assume $d_v=\infty$ and fix $b,l,I$ and the offsets in
\eqref{eq:sp-G}. Suppose infinitely many distinct $t\in\T$
admit \eqref{eq:alg-det} with $p=0$, $RQ=I_l$ and
$\operatorname{rank}C^2=\operatorname{rank}C$. Each matrix may
depend on $t$. We vary the three arguments of the returns
while preserving the determinant identity. A common first
coefficient in the returns then tests every compression
by \eqref{eq:alg-leading}.

On the minimal connected cover of $F$ from Lemma~\ref{lem:alg-cover},
let $d_{\mathrm{cov}}$ be the degree and $\sigma_{jk}$ the $k$th
elementary symmetric function of the sheet values of $F_j$,
counted with multiplicity. The tuple
\[
  \Sigma(z)=\big(\sigma_{jk}(z),\sigma_{jk}(-z)\big)_{
                0\le j\le2,\ 1\le k\le d_{\mathrm{cov}}}
\]
is single-valued and meromorphic on the plane with period one
since local Puiseux expansions give at most poles at branch values.
For a field of germs in one variable $\operatorname{acl}$ denotes
algebraic closure inside the algebraically closed field
$H_{\mathrm{germ}}$ of convergent Laurent--Puiseux germs at zero.

\subsection{Algebraicity of the midpoint}

\begin{lemma}[Two cosets]\label{lem:jet-cosets}
For all real $u,w$ the tuple $\Sigma(2z+u+w)$ is algebraic over
\[
  \C\big(\Sigma(z+u+h),\Sigma(z+w+h): h\in\mathbb Q\big).
\]
\end{lemma}

\begin{proof}
By translation it suffices to treat $u=\xi$, $w=-\xi$.
We first work with the half argument. For $\xi\in\R$ let
\[
 S_\xi=(\xi+\mathbb Q)\cup(-\xi+\mathbb Q),\qquad
 \Bbbk_0=\C\big(\Sigma(z/2+c):c\in S_\xi\big),\qquad
 \Bbbk=\operatorname{acl}(\Bbbk_0).
\]
Both signs of the argument occur in $\Sigma$ and $-S_\xi=S_\xi$.
The monic sheet equations therefore put every determination
of $F(\pm z/2+c)$ in $\Bbbk$ for $c\in S_\xi$.
Translation by a rational number preserves $\Bbbk_0$.
For a germ in $\Bbbk$ continued to a rational point, translating
a defining polynomial over $\Bbbk_0$ thus yields a germ in
$\Bbbk$ in the new variable. No differential closure is needed.

\paragraph{Two successive specializations.}
Reversing $t$ and the edge signs if necessary, we retain a
negative slot. Fix both ranks on an infinite subset. By
Lemma~\ref{lem:ret-param} the parameters at $t=m/3+s$,
$m=0,1$, are Laurent--Puiseux germs algebraic over
$\C(F_j(x\pm t):x\in\mathbb Q,\,0\le j\le2)$. We use the
positive determination of the fractional power of $s$.

For small $\beta>0$ in $S_\xi$ and $\varepsilon,\sigma=\pm1$,
\[
 s=\varepsilon y/2+\beta\quad\Longrightarrow\quad
 x+\sigma t=\sigma\varepsilon y/2+c,\qquad
 c=x+\sigma(m/3+\beta)\in S_\xi .
\]
Thus both substitutions put the parameters in $\Bbbk$ in
the variable $y$.

Suppose $F$ is not algebraic over $\Bbbk_0$. Its locus $Z$
over $\Bbbk$ has positive dimension in the zero-sum plane.
In \eqref{eq:alg-triples} take $x_*=0$ and multiply the
determinant by $P$ and a power of $s$. The resulting polynomial
in the translated triples has coefficients holomorphic in
$z$ and a fractional power of $s$.

To apply Lemma~\ref{lem:alg-subst} with $\alpha=1/2$ and
$K_{\mathrm{alg}}=\Bbbk$ we use
\begin{align*}
 y=z+s,\quad s=y/2+\beta
    &\quad\Longrightarrow\quad (z,z-s)=(y/2-\beta,-2\beta),\\
 y=z-s,\quad s=-y/2+\beta
    &\quad\Longrightarrow\quad (z,z+s)=(y/2+\beta,2\beta).
\end{align*}
In the second line the prescribed point of $Z(\Bbbk)$ in
the positive slot is regular at $2\beta$ for all sufficiently
small positive $\beta$ depending on the point. Since $S_\xi$
is dense, both coefficient tests hold.

For $\dim Z=2$ we take $(1,1,-2)/\varpi$. For $\dim Z=1$
a nonconstant coordinate has a pole on the smooth projective
model, since a regular function there is constant. The zero
sum forces a second pole. Use independent Laurent parameters
for the two triples, applying $\tau_\pm$ to their coefficients.
We first take the positive limit, keeping the negative expansion.

By \eqref{eq:alg-reduced} polar coordinates contribute zero
in the limit. If coordinate $k$ stays finite, the surviving
denominators are
\[
 a_{r,j_\sigma,\sigma}+\ell_{\mathrm{fin}}(z+\sigma s)
        -F_{k-\sigma m}(z),\qquad \ell_{\mathrm{fin}}\in\Bbbk .
\]
None vanishes identically since $z,z+\sigma s$ vary
independently and $F_{k-\sigma m}$ is nonconstant.
At fixed small $z>0$ the finitely many Taylor series in $s$
converge near zero. Real analytic uniqueness extends the
cleared reduced identity to $0<s<z<r_{\mathrm{sub}}$.

\paragraph{Excluding a positive-dimensional locus.}
If all three coordinates are polar, take $m=0$. The positive
limit removes the positive slots and leaves the nonempty negative
list with the Taylor image $\tau_-$ of a zero-sum Laurent triple.
The center is the original $F$, the tangent is zero and the
matrix conditions hold over the frequency germ field.
Lemma~\ref{lem:all-poles} excludes the resulting one-sign identity.

If coordinate $k$ stays finite, fix a small positive rational
$s$ and continue the cleared equation from $z>s$ to $z=0$
along a path detouring around $s$ inside the Puiseux disks.
Both translated limits $\ell_{\mathrm{fin}}(z\pm s)$ belong
to $\Bbbk$ by rational translation, while the central triple
returns to the original holomorphic germ. Since the specialized
parameters are constants, the cleared equation is polynomial
over $\Bbbk$ in the central triple and hence holds on $Z$.

If $Y_k$ is nonconstant on $Z$, take $m=0$ and choose a center
retaining $h_{\mathrm{sur}}\ge1$ terms in \eqref{eq:alg-reduced}.
Since $Y_k$ is transcendental over $\Bbbk$, all denominators
are nonzero and each return satisfies
\[
 G_r^{\mathrm{red}}=-h_{\mathrm{sur}}Y_k^{-1}+O(Y_k^{-2})
               \qquad(Y_k\to\infty),
\]
contrary to \eqref{eq:alg-leading}.

Otherwise $Y_k=\ell_{\mathrm{fin}}=F_k(z)$ and $Y_{k-1}$ is
transcendental over $\Bbbk$. Take $m=1$ and a center retaining
at least one term. The possible denominators are
\begin{align*}
 &-Y_{k-1}+a_{r,j_+,+}+F_k(z+s),\\
 &\phantom{-}Y_{k-1}+a_{r,j_-,-}+F_k(z-s)+F_k(z).
\end{align*}
Neither is zero. At infinity a single term has coefficient
$\pm1$ at order $Y_{k-1}^{-1}$ in every row. For both signs
the first coefficients cancel and the second coefficient is
\[
 -a_{r,j_+,+}-a_{r,j_-,-}-F_k(z+s)-F_k(z-s)-F_k(z).
\]
Thus \eqref{eq:alg-leading} makes the sum of the three $F_k$
values constant in $z$. Letting rational $s\downarrow0$ on a
fixed small real interval would make $3F_k$ constant. The
contradictions prove algebraicity of $F$ over $\Bbbk_0$.

\paragraph{Passing to all sheets.}
The functions in $\Bbbk_0$ are single-valued on the plane but
need not have period one. As in Lemma~\ref{lem:sheet-choice},
let $\gamma$ reach a prescribed sheet at an ordinary base point
of the punctured cylinder. A loop $\gamma_1$ of winding one
fixes the original sheet by periodicity. Traversing
$\gamma_1^{-\operatorname{wind}(\gamma)}$ before $\gamma$
produces a closed lift in the plane.

Continuation along the lift keeps the original coefficients.
Hence all sheet values and their symmetric functions are
algebraic over $\Bbbk_0$. Reflection preserves $\Bbbk_0$, so
the conclusion holds for $\Sigma$. The two cosets follow from
\[
 \xi=(u-w)/2,\qquad (2z+u+w)/2+\xi=z+u,\qquad
 (2z+u+w)/2-\xi=z+w .
\]
\end{proof}

\begin{lemma}[Derivatives and midpoints]\label{lem:jet-midpoint}
All entries of $\Sigma$ and the original profile $v$ satisfy
autonomous algebraic differential equations over $\C$.
There exists an integer $N_{\mathrm{cyc}}\ge3$ divisible by three
such that, with $D=N_{\mathrm{cyc}}^{-1}\Z/\Z$, the fields
\[
 \mathscr K_u=\C\big(\Sigma^{(a)}(z+u+q):a\ge0,\ q\in D\big),
                  \qquad u\in\R ,
\]
have equal finite transcendence degree over $\C$ and obey
\[
 \mathscr K_{(u+w)/2}\subseteq
     \operatorname{acl}(\mathscr K_u\mathscr K_w)
             \qquad(u,w\in\R).
\]
The product of fields denotes their compositum and the
derivatives act componentwise.
\end{lemma}

\begin{proof}
For every $\xi\in\R$ and every entry $f$ of $\Sigma$,
Lemma~\ref{lem:jet-cosets} with $u=0,w=\xi$ makes $f(2z+\xi)$
algebraic over
finitely many rational translates of $\Sigma(z),\Sigma(z+\xi)$.
We first make the list independent of $\xi$. Let $\mathcal M_\xi$
be the meromorphic field on the $\xi$ plane. We claim that
for some finite $J\subset\mathbb Q$ the tuple
$B_{\mathrm{sh}}(z)=(\Sigma(z+c))_{c\in J}$ satisfies
\begin{equation}\label{eq:jet-alg}
 f(2z+\xi)\text{ is algebraic over }
       \mathcal M_\xi\big(B_{\mathrm{sh}}(z),B_{\mathrm{sh}}(z+\xi)\big).
\end{equation}

For a candidate $J$ let $E_j$ be the span of a finite list
of monomials in $B_{\mathrm{sh}}(z),B_{\mathrm{sh}}(z+\xi)$,
over $\C$ at fixed $\xi$ or over $\mathcal M_\xi$ for variable
$\xi$. A nontrivial relation in the target exists precisely when
\[
 \dim\Big(\sum_{j=0}^h f(2z+\xi)^j E_j\Big)<\sum_{j=0}^h\dim E_j .
\]
Indeed taking spans removes all relations internal to each
list. The inequality tests the kernel of the resulting map
from $\bigoplus_{j=0}^h E_j$.

For a list $g_1,\ldots,g_{n_{\mathrm{ev}}}$ under consideration we have
\[
 \dim_{\mathcal M_\xi}\operatorname{span}\{g_j\}
    =\max_{z_1,\ldots,z_{n_{\mathrm{ev}}}}\operatorname{rank}_{\mathcal M_\xi}
                   (g_j(z_i,\xi))_{i,j},
\]
where we use fixed ordinary samples. For positive rank append a variable sample
to a maximal minor and apply Cramer's rule to express each
remaining column in the selected ones. Rank zero means that
all columns vanish.

For positive rank, off a discrete set of real $\xi$ the pivot
minor stays finite and nonzero and the expressions specialize.
Hence the rank over $\C$ equals the generic rank. There are
only countably many choices of $J$ and monomial lists.
If no strict inequality held over $\mathcal M_\xi$, all
comparisons would be equalities at a common real $\xi$,
contrary to Lemma~\ref{lem:jet-cosets}. Taking the union of
the finite lists over the entries proves \eqref{eq:jet-alg}.

\paragraph{Differentiating independent shifts.}
Let $n_{\mathrm{sh}}$ be the length of $B_{\mathrm{sh}}$ and
$m=n_{\mathrm{sh}}+1$. Denote by $\mathcal M$ the meromorphic
function field of independent parameters $u,w_1,\ldots,w_m$
on a polydisk. For $k\ge0$
the functions
\[
 f^{(a)}(2z+u+w_i),\qquad 0\le a\le k,\quad 1\le i\le m,
\]
are algebraic over
\[
 \mathcal M\big(B_{\mathrm{sh}}^{(a)}(z+u):0\le a\le k,\
                   B_{\mathrm{sh}}(z+w_i):1\le i\le m\big).
\]
For $k=0$ substitute $z+u$ and $w_i-u$ in \eqref{eq:jet-alg}.
The two arguments vary independently, so the equation remains
nontrivial. At order $k$ differentiate a separable minimal
polynomial of each target in $u$, with all $w_i$ fixed.
The derivative in the target is nonzero and the differentiated
coefficients require at most the new entries $B_{\mathrm{sh}}^{(k+1)}(z+u)$.
Implicit differentiation therefore proves the assertion
at order $k+1$.

For $k=mn_{\mathrm{sh}}$ the number of targets exceeds the
bound on transcendence degree over $\mathcal M$ by
\[
 m(k+1)-n_{\mathrm{sh}}(k+1+m)=k+1-mn_{\mathrm{sh}}=1 .
\]
Denote the targets by $X_{i,a}=f^{(a)}(2z+u+w_i)$. Among
nonzero relations $P_{\mathrm{rel}}(X)=0$ over $\mathcal M$ choose one of
least total degree. At an index $i$ occurring in $P_{\mathrm{rel}}$ let $a$
be the highest order present. By minimality and characteristic
zero, $(\partial_{X_{i,a}}P_{\mathrm{rel}})(X)\ne0$. Since only the $i$th argument
moves under $\partial_{w_i}$, we obtain
\[
 X_{i,a+1}=
 -\frac{(\partial_{w_i}P_{\mathrm{rel}})(X)+
             \sum_{b<a}(\partial_{X_{i,b}}P_{\mathrm{rel}})(X)X_{i,b+1}}{(\partial_{X_{i,a}}P_{\mathrm{rel}})(X)} ,
\]
where $\partial_{w_i}P_{\mathrm{rel}}$ differentiates the coefficients.
Thus the field generated over $\mathcal M$ by the targets
through order $a$ at $i$ and through $k$ elsewhere is closed
under $\partial_{w_i}$ and contains all higher derivatives at $i$.

Finite transcendence degree now gives a relation over
$\mathcal M$ among derivatives at $i$ alone. Specializing
off the coefficient poles and the zeros of one nonzero
coefficient and varying $z$, we obtain the autonomous equation
for $f$.

For any such equation $H(f,\ldots,f^{(n)})=0$ of least
order and then least degree in the highest variable, minimality
gives $H_{X_n}\ne0$ on the tuple. Thus
\[
 f^{(n+1)}=-\frac{\sum_{j<n}H_{X_j}f^{(j+1)}}{H_{X_n}}
        \in\C(f,\ldots,f^{(n)}).
\]
The compositum of the resulting differential fields for
$\Sigma$ has finite transcendence degree. By the monic sheet
equation and separability, adjoining $v=F_0$ preserves both
properties. Hence $v$ also satisfies an autonomous algebraic
differential equation.

\paragraph{All parameter values.}
Choose $N_{\mathrm{cyc}}$ a common multiple of three and the denominators in
$J$. By periodicity and finite generation of the derivative
fields, each $\mathscr K_u$ has finite transcendence degree.
Consider the doubled arguments
\[
  \mathscr K^{(2)}_w=
      \C\big(\Sigma^{(a)}(2z+w+q):a\ge0,\ q\in D\big).
\]
For any real $\xi_0$ clear \eqref{eq:jet-alg} and expand the
coefficients $A_j(z,\xi)$ in $\xi-\xi_0$ over meromorphic
functions of $z$. Let $h_{\mathrm{ord}}$ be their minimum order. Since the
target is regular in $\xi$ for generic $z$, we have
\begin{align*}
 0&=\sum_j A_j(z,\xi) f(2z+\xi)^j,\\
 0&=\sum_j [(\xi-\xi_0)^{h_{\mathrm{ord}}}]A_j(z,\xi)\, f(2z+\xi_0)^j .
\end{align*}
The second equation is nontrivial. Each $A_j$ is polynomial
in $B_{\mathrm{sh}}(z),B_{\mathrm{sh}}(z+\xi)$ over
$\mathcal M_\xi$, so the extracted coefficients involve only
finitely many derivatives at $z,z+\xi_0$.

For $q\in D$ replace $z$ by $z+u+q$ and take $\xi_0=w-u-q$.
Since $J\bmod 1\subset D$, the coefficients belong to the
differential field $\mathscr K_u\mathscr K_w$. By separability
and implicit differentiation we get
\[
 f(2z+u+w+q)\in\operatorname{acl}(\mathscr K_u\mathscr K_w)
 \quad\Longrightarrow\quad
 \mathscr K^{(2)}_{u+w}\subseteq
          \operatorname{acl}(\mathscr K_u\mathscr K_w)
\]
upon taking all entries, shifts and derivatives.

For $w=u$ we obtain
$\mathscr K^{(2)}_{2u}\subseteq\operatorname{acl}(\mathscr K_u)$.
The fields before closure have equal finite transcendence
degree by the invertible substitutions $z\mapsto2z+2u$ and
$z\mapsto z+u$ on meromorphic functions on the plane. Their
algebraic closures therefore agree. Applying the equality at
$(u+w)/2$ yields the midpoint inclusion.
\end{proof}

\subsection{A common variation for arithmetic progressions}

A choice of real parameters is generic if it avoids a
countable union of proper real analytic exceptional sets in
connected open boxes. In one variable the exclusions are
countable. To fix the first block of parameters, consider
a nonzero meromorphic test $H(a,b)$. By holomorphic uniqueness
on real boxes some regular real $b_0$ satisfies
\[
 H(\cdot,b_0)\not\equiv0,\qquad
 0<|H(a,b_0)|<\infty\quad\Longrightarrow\quad H(a,\cdot)\not\equiv0 .
\]
The Baire category theorem allows countably many tests since
each exceptional set is nowhere dense.

Use $N_{\mathrm{cyc}},D$ from Lemma~\ref{lem:jet-midpoint}. Form a tuple
$Y(z)$ of length $n_{\mathrm{jet}}$ consisting of finitely many
successive derivatives starting at order zero of each entry of
$\Sigma(z+q)$ and of the original triple $F(z+q)$ for $q\in D$.
With $A_u=\C(Y(z+u))$ choose the orders so that
\begin{equation}\label{eq:aff-jet}
 Y'=D_{\mathrm{jet}}(Y),\quad Y(z+q)=P_qY(z),\quad
 A_{(u+w)/2}\subseteq\operatorname{acl}(A_uA_w).
\end{equation}
Here $D_{\mathrm{jet}}$ is a rational vector field over $\R$ and
$P_q$ is a permutation depending only on $q\bmod1$ for
$q\in N_{\mathrm{cyc}}^{-1}\Z$. Complex conjugation permutes the
sheets of the minimal cover by continuation of the original
real germ, so all entries are real at regular real times.

For each entry use a real or imaginary part of a minimal-order
equation from Lemma~\ref{lem:jet-midpoint} with nonzero derivative
in the highest variable as a germ. Include all orders through
the highest at every companion shift. By the sheet equations
and separability,
\[
 \mathscr K_u\subseteq A_u\subseteq\operatorname{acl}(\mathscr K_u),
 \qquad A_{(u+w)/2}\subseteq\operatorname{acl}(A_uA_w).
\]
In a horizontal strip about the real axis remove the discrete
set of poles of $Y$ and zeros of the chosen denominators along
$Y$, together with their companion translates. We call the
remaining times ordinary.

\begin{lemma}[Affine variation]\label{lem:vertical-affine}
Under the hypotheses of the section there are an integer
$\nu>0$ and a family of holomorphic germs $Y_s(w)$ at
$s=0$ in $\C^\nu$ depending holomorphically on every ordinary
time $w$ in a common strip, with $Y_0=Y$ and differential
of rank $\nu$ in $s$. The family has the following properties.
\begin{enumerate}
\item It is real for real arguments, solves
$\partial_wY_s=D_{\mathrm{jet}}(Y_s)$ and satisfies
$Y_s(w+q)=P_qY_s(w)$ for $q\in N_{\mathrm{cyc}}^{-1}\Z$, including period
one. The original triple coordinates $F_j(w,s)=F_{j,s}(w)$
have positive joint rank in $s$ at some ordinary time.
\item For generic real $t$ every polynomial relation over
$\C$ between $Y(w),Y(w+t),Y(w-t)$ as functions of $w$
persists for
\[
                Y_s(w),\quad Y_{s+\eta}(w+t),\quad Y_{s-\eta}(w-t)
\]
as a germ in $s,\eta$ whenever the three times are ordinary.
\item At a generic real $w_*$ the map $B(s)=Y_s(w_*)$
parametrizes a smooth algebraic germ on which the local group
law $B(s)*B(t)=B(s+t)$ and inversion are algebraic in the
tuple coordinates. On any bounded ball about zero the coordinates
of $B$ are algebraic as germs over the meromorphic functions
of the ball, also after restriction to a fixed complex subspace
through zero.

For one such $B$, each coordinate of $Y_s(w)$
is algebraic over the field generated by $B(s)$ and the
meromorphic functions of $w$ on a common strip. At every
ordinary $w$ the coordinates are algebraic over $\C(B(s))$.
Both assertions persist on any fixed complex linear subspace
of the variation parameters.
\end{enumerate}
\end{lemma}

\begin{proof}
We first fix the dimensions of the algebraic loci of the
translates. Let $\delta_0=0$ and denote by $\delta_n$ the
transcendence degree of $n\ge1$ generic translates of $Y$.
For any list of monomials $M_1,\ldots,M_{n_{\mathrm{ev}}}$ in the translates,
the identity theorem gives
\[
 \dim_\C\operatorname{span}\{M_j\}
     =\max_{z_1,\ldots,z_{n_{\mathrm{ev}}}}\operatorname{rank}(M_j(z_i))_{i,j},
\]
using regular samples in a countable dense subset of $\R$.
A nonzero minor remains nonzero generically. Thus the ranks
attain their maxima simultaneously for the countably many lists,
including lists of dependent linear forms in free shifts.

Cramer's rule on a maximal minor yields a meromorphic basis
of relations in the shifts, specializing to a basis at every
generic parameter. For rank zero use the full coordinate basis.

Submodularity applied to two generic $n$-tuples overlapping
in $n-1$ translates within a generic $(n+1)$-tuple gives
\[
 0\le\delta_{n+1}-\delta_n\le\delta_n-\delta_{n-1}
                  \qquad(n\ge1).
\]
The integer differences stabilize at some $\nu\ge0$. If
$\nu=0$ all $\delta_n$ are bounded. An independent tuple of
profile translates at particular shifts would remain independent
at generic shifts by the maximal-rank property for all its
finite monomial lists. Since $v$ occurs in $Y$, the bound
would contradict $d_v=\infty$.

Choose $m\ge1$ with $\delta_{n+1}-\delta_n=\nu$ for all
$n\ge m$. Fix generic anchor shifts $c_j$ and denote the
anchor tuple by $P_{\mathrm{anc}}(z)=(Y(z+c_j))_{1\le j\le m}$.
By the slice observation we may fix the anchors so that
for every $k\ge1$ and generic $a_1,\ldots,a_k$,
\[
 \operatorname{trdeg}_{\C(P_{\mathrm{anc}}(z))}
   \C\big(P_{\mathrm{anc}}(z),Y(z+a_1),\ldots,Y(z+a_k)\big)
   =\delta_{m+k}-\delta_m=k\nu .
\]
Surjectivity produces the formula for $k$ independent linear
time forms. We need only countably many lists,
including the forms obtained by iterated midpoints of up to
four free times.

\paragraph{A common regular base point.}
For a required list $T_1,\ldots,T_k$ of linear forms, possibly
dependent, let $X_\vartheta$ be the Zariski closure of the tuples
\[
 \big(P_{\mathrm{anc}}(z),Y(z+T_1(\vartheta)),\ldots,
                         Y(z+T_k(\vartheta))\big)
\]
as $z$ varies. The relation ideal is prime since the entries
are meromorphic. The rank tests fix the dimensions of
$X_\vartheta$ and all coordinate image closures generically.
By generic smoothness in characteristic zero each coordinate
projection onto its image closure is submersive on a dense
open set of smooth points with smooth images. The trajectory
meets that set for generic real $z$ by Zariski density.

We need one ordinary real $z_*$ for all lists. For each list
first fix a generic $\vartheta^0$. At a generic trajectory
point the meromorphic bases span all polynomial relations.
For a closure $X$ and a projection $\pi_0$ the Jacobian
criterion gives a relation matrix $J$ of differentials with
\[
 \operatorname{rank}J=\operatorname{codim}X,\qquad
 \operatorname{rank}\begin{pmatrix}J\\ \dd\pi_0\end{pmatrix}
     =\operatorname{codim}X+\dim\overline{\pi_0(X)}^{\,\mathrm{Zar}} .
\]
Choose $z_*$ avoiding poles and preserving the witnessing
minors for the countably many reference choices. The minors
remain nonzero for generic $\vartheta$ and the dimensions
remain unchanged.

Let $X^*_\vartheta$ be the smooth fiber germ at the trajectory
point over $P_{\mathrm{anc}}(z_*)$. A sublist projection retaining
the anchors is submersive on these fibers, since a lift of a
tangent vector with zero anchor entries also has zero anchor
entries.

For one free time $a$ include the projection retaining the
anchors and $F(z+a)$. Its image dimension exceeds $\delta_m$.
Otherwise any finite tuple of generic translates of $F$ would
be algebraic over the anchor field. The evaluation minors
would bound the transcendence degree at arbitrary shifts by
$\delta_m$, contradicting $d_v=\infty$. Subtracting the anchor
rank $\delta_m$ gives positive rank on the single-time fiber.

\paragraph{Transport of the relation germs.}
Let $\mathbf e=Y(z_*)$ and denote by $\varphi_a$ the local
holomorphic flow of $D_{\mathrm{jet}}$ near $\mathbf e$.
For small generic parameters consider the germ at
$(\mathbf e,\ldots,\mathbf e)$
\begin{equation}\label{eq:aff-pull}
 \left\{(x_i)_{i=1}^k:
    \big(\varphi_{T_i(\vartheta)}(x_i)\big)_{i=1}^k
       \in X^*_\vartheta\right\}.
\end{equation}
For each basis relation $J_\vartheta(P_{\mathrm{anc}},X_1,\ldots,X_k)$
the evaluation on the original trajectory vanishes meromorphically
in $z,\vartheta$. By the chain rule, vanishing persists under
every iterate of the operators
\[
 \partial_{\vartheta_j}+
 \sum_i(\partial_{\vartheta_j}T_i)
             D_{\mathrm{jet}}(X_i)\cdot\nabla_{X_i}
\]
on the relation. At a fixed small generic $\vartheta^0$ each
iterate vanishes on $X_{\vartheta^0}$ by Zariski
density and is regular near the base tuple since the times
are ordinary. Consequently every Taylor coefficient at
$\vartheta^0$ of
\[
 J_\vartheta\big(P_{\mathrm{anc}}(z_*),
             \varphi_{T_1(\vartheta)}(x_1),\ldots,
             \varphi_{T_k(\vartheta)}(x_k)\big)
\]
vanishes on the fixed germ \eqref{eq:aff-pull} at $\vartheta^0$.
In local coordinates on the fixed germ holomorphic Taylor
expansion gives vanishing jointly in the parameters and
the germ variables.

For continuation we use the parameter domain
\[
 \{\vartheta:z_*+T_i(\vartheta)\text{ is ordinary for all }i\}.
\]
Removing a locally finite union of complex hyperplanes from
a convex intersection of strips leaves a path connected set,
as seen by perturbing polygonal paths. Since the evaluation
samples are real, the coefficients of the relations are
single-valued meromorphic on the domain.

Along each trajectory path holomorphic existence and uniqueness
for ordinary differential equations on a finite chain of disks
continue the flow as a local biholomorphism. The reversed path
gives its inverse. The pulled equations continue meromorphically
after clearing local coefficient poles.

At a generic endpoint finitely many continued relations cut
out the smooth fiber germ by the Jacobian criterion and the
implicit function theorem. The transported germ lies in the
fiber and has equal dimension, hence coincides with it. Thus
\eqref{eq:aff-pull} is constant for small generic parameters
with the initial flow. For longer paths equality holds separately
along each path, without assuming trivial monodromy.

\paragraph{One midpoint law.}
For one free time the germ in \eqref{eq:aff-pull} is a smooth
$\nu$-dimensional germ $A$ at $\mathbf e$. For $k$ independent
times inclusion in $A^k$ and dimension $k\nu$ give equality.
For $u,\upsilon,(u+\upsilon)/2$ the dimension is $2\nu$ by
\eqref{eq:aff-jet}. Projection to any pair is submersive and
thus a local isomorphism. The pulled germ is therefore
\[
 \{(x,y,\mathfrak m(x,y)):x,y\in A\},\qquad
 \mathfrak m(\mathbf e,\mathbf e)=\mathbf e ,
\]
where $\mathfrak m$ is holomorphic and locally invertible in
either argument. Interchanging the endpoints preserves the
graph by independence of the generic parameters, so $\mathfrak m$
is symmetric. Surjectivity yields the same graph for any two
independent linear time forms and their midpoint.

For three and four independent free times adjoin successively
the midpoint times in the two expressions on each line of
\begin{align*}
 \mathfrak m(\mathfrak m(x,z),y)
   &=\mathfrak m(\mathfrak m(x,y),\mathfrak m(y,z)),\\
 \mathfrak m(\mathfrak m(x,y),\mathfrak m(z,w))
   &=\mathfrak m(\mathfrak m(x,z),\mathfrak m(y,w)).
\end{align*}
Each pair being averaged consists of linearly independent
forms in the original times.
The final time agrees on both sides and is included just once.
Adjoining a midpoint adds no dimension by \eqref{eq:aff-jet}.
The full germ projects submersively onto the free inputs and
every midpoint sublist lies on the graph of $\mathfrak m$.
Thus both identities hold for arbitrary nearby inputs. Taking
$x=y=z$ in the first and using injectivity in the second
argument gives $\mathfrak m(x,x)=x$.

Let $T(x)=\mathfrak m(x,\mathbf e)$ and
$x*y=T^{-1}(\mathfrak m(x,y))$. Taking $z=w=\mathbf e$ in
the four-input identity gives
$T(\mathfrak m(x,y))=\mathfrak m(Tx,Ty)$, so $*$ satisfies
that identity as well. Since $*$ is commutative with identity
$\mathbf e$, we have
\[
 (x*y)*w=(x*y)*(\mathbf e*w)=(x*\mathbf e)*(y*w)=x*(y*w).
\]
The implicit function theorem gives local inverses. Conjugation
preserves the relation ideals for real shifts and the initial
flow, so $A$ and $\mathfrak m$ are real germs.

For the local Lie group logarithm take the invariant vector
fields associated with a real basis at $\mathbf e$. They
commute, so their dual forms are closed. The holomorphic
Poincar\'e lemma gives primitives $\mathcal L$ vanishing at
$\mathbf e$ and real on real points. They form a chart and
translation invariance of their differentials gives
\[
 \mathcal L(x*y)=\mathcal L(x)+\mathcal L(y),\qquad
 T(x*x)=x\quad\Longrightarrow\quad \mathcal L(Tx)=\tfrac12\mathcal L(x).
\]
Hence the midpoint operation and the desired variation are
\[
 \mathcal L(\mathfrak m(x,y))=
       \big(\mathcal L(x)+\mathcal L(y)\big)/2,\qquad
 Y_s(w)=\varphi_{w-z_*}(\mathcal L^{-1}(s)),
\]
initially along a chosen path. The local flow isomorphism
preserves rank $\nu$ in $s$. Since the variation parametrizes
each generic single-time fiber, the submersion onto the anchor
and triple image gives positive rank of the triple at generic
real times.

\paragraph{Monodromy of the variation.}
For a small generic pair $u,\upsilon$ impose also
\[
 (w_0+z_*+\upsilon)/2\text{ ordinary for every deleted time }w_0 .
\]
Only countably many $\upsilon$ are excluded. Fix $z_*+\upsilon$
and move the first endpoint from $z_*+u$ to a small circle about
$w_0$, once around it and back along the reversed path. Perturb
the connecting path off the additional discrete set forbidden
by the midpoint, preserving its original homotopy class.

The midpoint loop is null-homotopic for a sufficiently small
circle. The monodromy theorem applies since the flow germ
continues along every ordinary path. Conjugating the first
endpoint monodromy by the initial flow produces a map $B_0$
fixing $\mathbf e$ and preserving $A$ by single-time transport.
Transport of the midpoint graph now yields
\[
  \mathfrak m(B_0x,y)=\mathfrak m(x,y)\quad\Longrightarrow\quad B_0x=x
\]
by local injectivity. Each loop lies in a rectangle compactly
contained in the strip with only finitely many punctures.
By the van Kampen theorem the conjugates of the small loops
generate its fundamental group. Hence $Y_s(w)$ is single-valued
at ordinary times and conjugation of paths proves reality.
Uniqueness gives the flow equation and $Y_0=Y$.

\paragraph{Translations and persistence.}
For $q\in N_{\mathrm{cyc}}^{-1}\Z$ take a generic real pair $u,\upsilon$
such that $u+q,\upsilon-q$ is generic too. The original
endpoint tuples are permuted by $P_q,P_{-q}$ and the
midpoint unchanged. Hence the endpoint permutations identify
the two algebraic fibers, including the single-time projections.
On $A$ the maps
\[
 B_{q,u}=\varphi_{u+q}^{-1}P_q\varphi_u|_A,\qquad
 B_{-q,\upsilon}=\varphi_{\upsilon-q}^{-1}P_{-q}\varphi_\upsilon|_A
\]
are local isomorphisms fixing $\mathbf e$. Trivial monodromy
on $A$ makes their definitions independent of the paths.
The two midpoint graphs give
\[
 \mathfrak m(B_{q,u}x,B_{-q,\upsilon}y)=\mathfrak m(x,y)
   \quad\Longrightarrow\quad B_{q,u}x=x\qquad(y=\mathbf e).
\]
Consequently $Y_s(z_*+u+q)=P_qY_s(z_*+u)$ for generic $u$.
The identity theorem applied to each Taylor coefficient in
$s$ extends the relation to the ordinary strip, giving
periodicity for $q=1$.

Under $(a,t)\mapsto(a+t,a-t)$ the slice observation gives a
generic pair for all but countably many $a$ at each $t$ outside
a countable set, independently of the polynomial relation.
For any relation $H$ in (2), translation by $a$ preserves
vanishing on the original three-time closure. At $w=z_*+a$
the logarithmic midpoint formula gives
\[
 H\big(Y_s(w),Y_{s+\eta}(w+t),Y_{s-\eta}(w-t)\big)=0 .
\]
The Taylor coefficients in $s,\eta$ are holomorphic off the
three discrete deleted sets in $w$. The identity theorem on
their connected complement proves (2).

\paragraph{Nonsingular algebraic systems.}
For a square polynomial system $H(X)=0$ over a field $K$
of meromorphic germs the K\"ahler differential criterion gives
\[
 \det\partial_X H\ne0
 \quad\Longrightarrow\quad
 (\partial_X H)\,\dd X=0,\quad \dd X=0,\quad
 \operatorname{trdeg}_K K(X)=0 .
\]
Indeed the differentials of the coordinates generate the module
of relative differentials. Its dimension is the transcendence
degree by finite generation and characteristic zero.

Denote by $\mathcal Y_a(s)=Y_s(z_*+a)$ the tuple at displacement
$a$. For a generic real pair $a,b$ and $u=(a+b)/2$ the
three-time fiber before transport has parametrization
\[
       \big(\mathcal Y_a(p),\mathcal Y_b(q),
                            \mathcal Y_u((p+q)/2)\big).
\]
Projection to any two blocks is a local isomorphism onto the
product of their smooth algebraic fiber germs. Hence no nonzero
tangent vector is supported on one block. For each output block
the corresponding Jacobian columns of the basis relations at
the fixed anchors have rank $n_{\mathrm{jet}}$, since a kernel
vector extended by zeros would be such a tangent vector.
We select $n_{\mathrm{jet}}$ independent rows for each output.

By slicing in $(u,(a-b)/2)$ a generic real $u$ admits such
a pair. Let $B(s)=\mathcal Y_u(s)$ and $w_*=z_*+u$. The
nonsingular systems successively determine the following
outputs from the indicated inputs,
\begin{align*}
 (\mathcal Y_b(0),B(s))&\longmapsto \mathcal Y_a(2s),&
 (\mathcal Y_a(0),B(t))&\longmapsto\mathcal Y_b(2t),\\
 (\mathcal Y_a(2s),\mathcal Y_b(2t))&\longmapsto B(s+t),\\
 (\mathcal Y_a(2s),B(0))&\longmapsto\mathcal Y_b(-2s),&
 (\mathcal Y_a(0),\mathcal Y_b(-2s))&\longmapsto B(-s).
\end{align*}
The criterion and transitivity prove algebraicity of addition
and inversion. The combined Jacobians are block triangular
with invertible diagonal blocks. They remain invertible for
small inputs, including fixed small translations.

On $\C^\nu$ or a fixed complex linear subspace restrict the
inputs before solving, preserving the output Jacobians at zero.
For $m=1$ the coordinates of $B(ms)$ belong to $\C(B(s))$.
If $B(ms)$ is algebraic over $\C(B(s))$ for some $m\ge1$,
the addition system at $(ms,s)$ and transitivity give
\[
 B((m+1)s)\in\operatorname{acl}\big(\C(B(ms),B(s))\big)
                =\operatorname{acl}\big(\C(B(s))\big)
\]
coordinatewise. Here algebraic closure is taken
in an algebraic closure of the field of meromorphic germs.
On any prescribed bounded ball choose $k\ge1$ large enough
that $B(s/k)$ is holomorphic near its closure. Applying the
multiplication formula to $s/k$ proves the ball assertion.

\paragraph{Uniform equations in time.}
By slicing, choose $u$ also forming a generic pair with
generic real $\upsilon$. We use the last-block system at
\[
 \upsilon=2(w-z_*)-u,\qquad
  \big(B(2s),\mathcal Y_\upsilon(0)\big)\longmapsto Y_s(w).
\]
Fix equations with invertible output Jacobian at $s=0$ for
one generic pair. Their coefficients at the fixed anchors are
periodic meromorphic in $w$ on a narrower strip, since the
samples are real and the varying arguments have slopes one
and two. The identity theorem in $w$ applied to each Taylor
coefficient in $s$ at nearby generic real times gives the
joint equations.

Restricting $s$ to any fixed complex linear subspace before
elimination leaves the output Jacobian at $s=0$ unchanged.
The determinant is a nonzero meromorphic function of $w$
since the reference pair is regular. The nonsingular system
criterion and algebraicity of $B(2s)$ over $\C(B(s))$ give
the asserted algebraicity with $w$ free.

For each coordinate $f(w,s)$ clear denominators. We get
$\sum_j c_j(w,s)f(w,s)^j=0$, with $c_j$ polynomial in the
restricted $B(s)$ and meromorphic in $w$. Connectedness
extends the identity coefficientwise in $s$ to the ordinary
strip. For ordinary $w_0$ let $h_{\mathrm{ord}}=\min_j\operatorname{ord}_{w_0}c_j$,
taking orders over $\C(B(s))$. Then
\[
  \sum_j\big([(w-w_0)^{h_{\mathrm{ord}}}]c_j(w,s)\big) f(w_0,s)^j=0 .
\]
Indeed $f$ is holomorphic near $(w_0,0)$. At least one
coefficient is nonzero and the degree cannot increase.
\end{proof}

\subsection{The rank of the variation}

Let $Y_s(u)$ be the variation of positive dimension $\nu$
from Lemma~\ref{lem:vertical-affine}. Since $3\mid N_{\mathrm{cyc}}$,
translation by $1/3$ acts by the prescribed permutation.
With $F_j(u,s)=F_{j,s}(u)$
the triple $\mathcal F(u,s)=(F_0(u,s),F_1(u,s),F_2(u,s))$
satisfies
\[
  \mathcal F(u,0)=F(u),\qquad
  \mathcal F(u+1/3,s)=S_{\mathrm{cyc}}\mathcal F(u,s),\qquad
  (S_{\mathrm{cyc}}\mathsf v)_j=\mathsf v_{j+1}.
\]
Lemma~\ref{lem:vertical-affine}(2) preserves the zero sum,
so $\mathcal F$ takes values in
$V=\{\mathsf v\in\C^3:\sum_j\mathsf v_j=0\}$.
For generic real $t$ the persistence property also preserves
every zero-tangent determinant identity at $t$ on replacing the center
and endpoints by
\begin{equation}\label{eq:rank-triples}
  \mathcal F(u,s),\qquad \mathcal F(u+t,s+\eta),\qquad
                              \mathcal F(u-t,s-\eta).
\end{equation}
Indeed multiplication by $P$ yields a polynomial relation
with constant matrix entries and offsets. For $t\ne0$ modulo
one no denominator vanishes identically at $s=\eta=0$ by the
least period of $v$. The variables $s,\eta$ vary independently
near zero in $\C^\nu$.

\begin{lemma}[Rank of the triple]\label{lem:rank-tests}
Under the preceding hypotheses the differential in $s$
of $\mathcal F(u,s)$ has rank at most one everywhere
on the ordinary germs and rank one on a nonempty open set.
\end{lemma}

\begin{proof}
At $t=1/3$ and $\eta=0$ the differences of the two endpoints
in \eqref{eq:rank-triples} from the center have differential
in $s,\eta$ given by
\[
 (\mathsf v,w)\longmapsto
 \big((S_{\mathrm{cyc}}-I)\mathsf v+S_{\mathrm{cyc}}w,\quad
      (S_{\mathrm{cyc}}^2-I)\mathsf v-S_{\mathrm{cyc}}^2w\big).
\]
Here $\mathsf v=\mathcal F_s\,\delta s$ and
$w=\mathcal F_s\,\delta\eta$. At a point of rank two for
$\mathcal F_s$ both inputs fill $V$ independently. Denote
the two outputs by $Z_+,Z_-$. On $V$ we have
\begin{align*}
 S_{\mathrm{cyc}}^2 Z_+ + S_{\mathrm{cyc}} Z_-
   &=(2I-S_{\mathrm{cyc}}-S_{\mathrm{cyc}}^2)\mathsf v=3\mathsf v,\\
 w&=S_{\mathrm{cyc}}^2 Z_+-(I-S_{\mathrm{cyc}}^2)\mathsf v .
\end{align*}
Hence some fourth-order minor is nonzero. Fix the ordinary
time $u$ at the rank-two point. Some Taylor coefficient of
the minor at $s=\eta=0$ is nonzero at $t=1/3$. It is
single-valued and holomorphic in $t$ where $u\pm t$ are
ordinary. The strip minus a discrete set is connected, so
the identity theorem excludes at most countably many real
$t$. The holomorphic submersion theorem gives open image
in $V\times V$ for generic $t$.

Fix the equal ranks on an infinite subset. Lemma~\ref{lem:ret-param}
supplies the identity for all but finitely many $t$, so we
can also impose the open image property. The cleared identity
then holds for arbitrary independent differences.

Choose $\mathsf v^\pm\in V$ with nonzero entries, making one
retained entry arbitrarily small and keeping all others away
from zero. At differences $\mathsf v^\pm/\epsilon$ we obtain
\[
 G_r=\epsilon\sum_{(j,\sigma)\in I}
      \frac{1}{\mathsf v_j^\sigma+\epsilon a_{r,j,\sigma}}
     =\epsilon h_{\mathrm{sum}}+O(\epsilon^2),\qquad
 h_{\mathrm{sum}}=\sum_{(j,\sigma)\in I}1/\mathsf v_j^\sigma\ne0
\]
for fixed vectors and offsets. Lemma~\ref{lem:ret-coeff}
excludes the common coefficient. By Lemma~\ref{lem:vertical-affine}(1)
the rank is positive somewhere, hence one on a nonempty open set.
\end{proof}

\subsection{Poles at finite values of the variation}

\paragraph{Pole-graph scale parameters.}
Consider a graph $y=\chi$ of poles and the restriction
$\chi_{\mathrm{line}}$ of the graph function to a line in
the base variables parametrized by time $x$. On a smaller
closed disk where $|\chi_{\mathrm{line}}''|$ stays bounded above and
away from zero, Taylor's theorem yields
\[
 0<|2\chi_{\mathrm{line}}(x)-\chi_{\mathrm{line}}(x+\delta)
       -\chi_{\mathrm{line}}(x-\delta)|\asymp_{\chi_{\mathrm{line}}}|\delta|^2
       \ll_1 |\delta|\ll_1 1
\]
for small nonzero $\delta$, uniformly in nearby directions.
The comparison constants depend on the bounds for
$|\chi_{\mathrm{line}}''|$ and each $\ll_1$ means a ratio
tending to zero. Here $\delta$ measures displacement from a
cyclic shift. With the center and one endpoint on the graph,
the second difference measures the normal displacement of the
other endpoint. For an affine graph it vanishes and all three
normal distances can be taken comparable.

The cyclic identity and positive rank make each coordinate
nonconstant in $s$ for generic $x$, now denoting time.
By Lemma~\ref{lem:ret-param} and the persistence property,
for generic real $t$ we have \eqref{eq:alg-det} with $p=0$
at the arguments \eqref{eq:rank-triples}. The matrices are
fixed for each $t$ and need no uniform bounds in $t$.

\begin{lemma}[Finite variation parameters]\label{lem:vertical-interior}
For all but countably many real $x$ no branch of
$\mathcal F(x,s)$ accessible from $s=0$ has a pole over a
hypersurface in $\C^\nu$. Here a pole means a negative power
in a Puiseux expansion transverse to the hypersurface at a
general smooth point.
\end{lemma}

\begin{proof}
Fix a ball of positive integral radius about zero in $\C^\nu$.
By Lemma~\ref{lem:vertical-affine}(3) and transitivity, each
coordinate satisfies a monic minimal equation $P_j(F_j)=0$
over the meromorphic field of the product of the time strip
and the ball. Let
\[
 E=\bigcup_{j=0}^2\big(\{\text{poles of the coefficients of }P_j\}
               \cup\operatorname{supp}\operatorname{div}(\operatorname{disc}P_j)\big).
\]
Off $E$ separability and the implicit function theorem give
locally holomorphic roots. Thus every polar hypersurface at
time $x$ lies in $E_x=\{s:(x,s)\in E\}$.

Stratify $E$ in countably many charts by complex manifolds of
constant rank over time, separating the singular loci and the
intersections of distinct components. Each connected rank-zero stratum projects to one time, so the
rank-zero strata exclude only countably many times. For each rank-one stratum $S$,
\[
 \dim_\C S_x=\dim_\C S-1\le\nu-2
       \qquad\text{if }\operatorname{codim}_{(x,s)} S\ge2
\]
whenever $S_x$ is nonempty. Hence off the excluded times neither
singular loci nor intersections of distinct components can contain
a hypersurface in the slice. A general point of a polar hypersurface
therefore belongs to a single smooth component transverse to the
time slice. The exclusions remain countable over all
integral radii and a path reaching any given branch lies in
one of the balls.

Permute the variation coordinates to write $s=(w,y)$,
$w\in\C^{\nu-1}$ and the local equation as $y=\chi(x,w)$.
Let $e_y$ be the last coordinate vector. When $\nu=1$ omit $w$.
The substitution
\[
                    y-\chi(x,w)=\tau^q,\qquad q\ge1 ,
\]
kills the local monodromy for $q$ a common multiple of
the three permutation orders. Since the coefficients have
at most poles along the graph, Cauchy's root bound on smaller
charts gives polynomial growth in $|\tau|^{-1}$. Thus
\[
 F_j(x,w,\chi(x,w)+\tau^q)
   =\sum_{n\ge n_j^{\mathrm{ord}}} A_{j,n}(x,w)\tau^n
\]
on each determination, with holomorphic coefficients and
finite principal part. Each nontrivial leading coefficient
vanishes only on a proper analytic subset of the graph.
Applying the slice dimension bound to these proper subsets excludes
at most countably many more times. At a general point of the chosen
slice we may thus shrink the joint chart so that all nontrivial
leading coefficients stay nonzero and all pole orders stay fixed.

A path of regular germs from near zero to a point just off
the graph can be perturbed off $E_x$ within a finite chain
of continuation neighborhoods. The implicit function theorem
on the compact perturbed path continues the chosen determination
for every nearby complex $x$. All subsequent
pole calculations are therefore identities with $x$ free.

\paragraph{Independent choices in the three normal coordinates.}
We use only $t=k/3+\delta$ for $k=0,1,-1$ and small generic
real $\delta$, imposing the three generic conditions together.
In the equation at cyclic center $\iota$ the coordinates in slot
$(j,\sigma)$ are
\[
 F_{j+\iota}(x,s),\qquad F_{j+\iota+\sigma k}(x+\sigma\delta,s+\sigma\eta).
\]
The offsets remain $a_{r,j,\sigma}$. The cyclic rule reduces
the three continuations at $\eta=0$ to the chosen path at
times $x,x\pm\delta$. Compactness produces a common finite chain
of continuation neighborhoods for sufficiently small $\delta$.
The cleared equation thus persists as a germ in $(x,s,\eta)$
at the endpoint off the graph.

For fixed nearby $x,\delta$ take a small convex polydisk
$U_{\mathrm{gr}}$ in the graph chart. The domain
\[
 \{(s,\eta):s,s+\eta,s-\eta\in U_{\mathrm{gr}}\}
\]
is convex. The complement of the three pulled-back graphs
is path connected and pairwise intersections have codimension
two, since any two arguments form independent coordinates.
After shrinking the $x,\delta$ ranges each graph has points
off the other two.

A small transverse circle at such a point, conjugated by an
approach path, multiplies only the corresponding root by
$\omega_q=\exp(2\pi i/q)$. Hence the cleared equation holds
for all choices
\[
 (\tau_0,\tau_+,\tau_-)\longmapsto
 (\omega_q^{a_0}\tau_0,\omega_q^{a_+}\tau_+,\omega_q^{a_-}\tau_-),
 \qquad a_0,a_+,a_-\in\Z/q\Z ,
\]
simultaneously at all cyclic centers. We take the loops before
restricting $s,\eta$, so a subsequent coincidence of graphs
does not restrict the choices. Each denominator is nonzero as
a germ by continuation back to the original tuple. We may
therefore divide before taking limits.

\paragraph{Three poles.}
Suppose all central coordinates are polar at
$\mathsf p=(w,\chi(x,w))$. Keep $w,\eta$ fixed with $\eta$
generic and small so that both shifted tuples are regular.
As $\tau\to0$, if the pole orders differ, the zero sum forces
the smallest order to be unique. A cyclic center placing that
coordinate at a retained slot gives a common nonzero leading
coefficient in every row, contradicting Lemma~\ref{lem:ret-coeff}.

For equal pole order $\mu$ denote the leading coefficients
by $A_j$ and the numbers of retained signs by $n_j$.
Lemma~\ref{lem:ret-coeff} gives
\[
 \sum_j n_j/A_{j+\iota}=0\qquad(\iota=0,1,2).
\]
If $(n_j)$ were nonconstant, its three translates would span
$\C^3$ by the discrete Fourier transform, since $\sum n_j>0$
and the two nontrivial Fourier coefficients are conjugate
and nonzero. Hence $n_j$ is constant and positive. Now
\[
 \sum_j A_j=0,\qquad
 \sum_{i<j} A_iA_j=A_0A_1A_2\sum_j A_j^{-1}=0
 \quad\Longrightarrow\quad A_j=A_{\mathrm{amp}}\xi^j
\]
for a primitive cube root $\xi$.

For a polar central entry $U_{\mathrm{pol}}$ and bounded shifted entry $V'$
the expansion
\[
    (a+V'-U_{\mathrm{pol}})^{-1}=-U_{\mathrm{pol}}^{-1}-(a+V')U_{\mathrm{pol}}^{-2}+O(|U_{\mathrm{pol}}|^{-3})
\]
shows that all coefficients of the returns below order
$2\mu$ are common to the rows. A first nonzero one would
contradict \eqref{eq:alg-leading}. At order $2\mu$ multiply
the coefficient at center $\iota$ by $A_{\mathrm{amp}}^2\xi^{2\iota}$.
Since $\xi^{-2j}=\xi^j$, apart from a row constant independent
of $\eta$ the result is
\[
   -\sum_{(j,\sigma)\in I}\xi^j
      F_{j+\iota+\sigma k}(x+\sigma\delta,\mathsf p+\sigma\eta).
\]
By \eqref{eq:alg-leading} the displayed common term satisfies
a monic equation independent of $\eta$, hence is locally
constant in $\eta$. Multiply by $\xi^\iota$ and average over $\iota$.
For $\Psi(x,s)=\tfrac13\sum_j\xi^j F_j(x,s)$ and
$N_\sigma=\#\{j:(j,\sigma)\in I\}$ we obtain constancy of
\[
 \sum_{\sigma=\pm1}N_\sigma\,\xi^{-\sigma k}
                    \Psi(x+\sigma\delta,\mathsf p+\sigma\eta).
\]
For $k=0,1$ use the same determinations. The coefficient
matrix of the weighted terms is invertible since
\[
 \det\begin{pmatrix}1&1\\ \xi^{-1}&\xi\end{pmatrix}
    =\xi-\xi^{-1}\ne0 .
\]
Some $N_\sigma>0$. Varying $x,\eta$ shows that
$\partial_s\Psi=0$ on an open set. Continue back to $s=0$
and use reality to get vanishing for the conjugate cyclic
component as well. By the zero sum the whole triple would
be independent of $s$, contrary to positive variation rank.

\paragraph{Two poles.}
The zero sum forces opposite leading coefficients at two
poles of equal order. Translating $x$ by a multiple of $1/3$,
we may take $F_0$ finite with value $\Lambda(x,w)$ at
$\mathsf p=(w,\chi(x,w))$ and $F_1,F_2$ polar. Choose any
retained index $j_0$ and take $\iota=-j_0$. In the central
limit at $\mathsf p$ with ordinary endpoints all $j\ne j_0$
slots disappear. The remaining variables are
\begin{equation}\label{eq:vert-pair}
 X_\sigma=
 F_{\sigma k}(x+\sigma\delta,\mathsf p+\sigma\eta)-\Lambda(x,w)
                         \qquad ((j_0,\sigma)\in I).
\end{equation}
Each shifted coordinate varies on the continued open set by
analytic continuation. Thus the denominators are generically
nonzero. For any nonempty sublist $J$ of the surviving signs,
test its rational determinant at $X_\sigma=1/\epsilon$. Then
\[
 \sum_{\sigma\in J}(a_{r,j_0,\sigma}+X_\sigma)^{-1}
   =|J|\epsilon+O(\epsilon^2).
\]
By Lemma~\ref{lem:ret-coeff} the determinant in the independent
variables is nonzero as a rational function. A single sign
would therefore confine the nonconstant $X_\sigma$ to finitely
many values. Both signs occur at every retained index.

\paragraph{An affine graph.}
Suppose $\chi$ is affine in $(x,w)$. Fix $w$ and let
$\mathsf p(x)=(w,\chi(x,w))$. For $k=1$ take the three arguments
\[
 \mathsf p(x)+\epsilon e_y,\qquad \mathsf p(x+\delta)+\rho\epsilon e_y,\qquad
 \mathsf p(x-\delta)+(2-\rho)\epsilon e_y,
\]
where affineness ensures the midpoint relation. For the common pole exponent
$m=\mu/q>0$ the three triples multiplied by $\epsilon^m$
have limits, before the center shift $\iota$,
\[
   A(x),\qquad \rho^{-m} S_{\mathrm{cyc}} A(x+\delta),\qquad
                       (2-\rho)^{-m} S_{\mathrm{cyc}}^{-1} A(x-\delta) .
\]
Here $A_0=0$ and $A_2=-A_1\ne0$. For generic $\rho$ all
leading differences are nonzero. Choose a cyclic center with
a retained positive edge from entry 1 to entry 2. At $\delta=0$
its leading difference has a simple zero on the determination
specified by
\[
 \rho_*=\exp(\pi i/m),\qquad \rho_*^{-m}=-1,\qquad
 \rho^{-m}A_2-A_1=-A_1(1+\rho^{-m}).
\]
Every other positive edge has only one nonzero endpoint.
For the reverse edge $|2-\rho_*|>1$ unless $\rho_*=1$, when
we take the independent determination $(2-\rho_*)^{-m}=1$.
Only the selected denominator vanishes, so the sum of the
reciprocals has a pole and is finite and nonzero at some
nearby $\rho$.

For that fixed $\rho$ the sum remains nonzero by continuity
for small generic $\delta$. It is the common coefficient at
order $\epsilon^m$ in every return, contradicting
Lemma~\ref{lem:ret-coeff}. We used $\delta=0$ only for the
leading differences.

\paragraph{A curved graph.}
If $\chi$ is not affine, polarization of the Hessian gives
$(z,w,\beta)$ with $\beta\in\C^{\nu-1}$ and
$\partial_{(1,\beta)}^2\chi(z,w)\ne0$. Work in a smaller
product of disks where the modulus stays bounded away from
zero. For $\nu=1$ use only direction $1$.

Denote the graph point over $(z,w)$ by $\mathsf p(z,w)$.
In \eqref{eq:vert-pair} take the central limit with $x=z+\delta$
and then move the positive endpoint to the graph. The midpoint
relation places the negative endpoint at
\[
 2\mathsf p(z+\delta,w+\delta\beta)-\mathsf p(z+2\delta,w+2\delta\beta)
       =(w,\chi(z,w)+D_{\mathrm{nor}}),
\]
where
\begin{align*}
 D_{\mathrm{nor}}=D_{\mathrm{nor}}(z,w,\beta,\delta)
   &=2\chi(z+\delta,w+\delta\beta)
     -\chi(z+2\delta,w+2\delta\beta)-\chi(z,w)\\
   &=-\delta^2\partial_{(1,\beta)}^2\chi(z,w)+O(\delta^3).
\end{align*}
The remainder is uniform on smaller closed disks by Taylor's
theorem, so the negative endpoint stays off the graph for
all sufficiently small nonzero $\delta$.

For $k=1,-1$ the positive variable $X_+$ diverges because
$F_k$ is polar. At every point where the surviving denominators
are nonzero we obtain the one-sign rational determinant in
$X_-$. The test $X_-=1/\epsilon$ established after
\eqref{eq:vert-pair} yields a nonzero rational function with
finitely many zeros.
If a denominator vanishes, $X_-$ is the negative of an offset.
For fixed $t$ the union of the zero set and the list of negated
offsets is finite, so holomorphy on a connected product of disks gives
\begin{equation}\label{eq:vert-coinc}
 F_{-k}(z,w,\chi(z,w)+D_{\mathrm{nor}})
        =\Lambda(z+\delta,w+\delta\beta)+c_{-k}(\delta),
                \qquad k=1,-1 .
\end{equation}
For each generic small $\delta$ the constants are independent
of $z,w,\beta$ and may depend on the determination. We use
the same determination of the entire triple at the negative
endpoint for both signs of $k$, as allowed by the independent
meridians before restriction. Since $D_{\mathrm{nor}}/\delta^2$ stays near a
nonzero value, the roots of $D_{\mathrm{nor}}$ can be chosen holomorphically on
a common polydisk for each small positive $\delta$.

Adding \eqref{eq:vert-coinc} for $k=\pm1$ and using the
zero sum, we obtain
\[
 F_0(z,w,\chi(z,w)+D_{\mathrm{nor}})
   +2\Lambda(z+\delta,w+\delta\beta)=-c_1(\delta)-c_{-1}(\delta).
\]
Subtract the identities at two points $(z,w)$ before letting
generic positive $\delta\downarrow0$. Since $F_0\to\Lambda$
on the selected branch, the difference satisfies
$3\Delta\Lambda=0$. Hence $\Lambda$ is constant. By
\eqref{eq:vert-coinc} and the zero sum, all three coordinates
at $y=\chi+D_{\mathrm{nor}}$ are constant in $(z,w,\beta)$
for fixed $\delta$.

If $\nu>1$, fix $(z,w)$ and use nonconstancy of $F_1$
in the normal variable. Constancy of the composition in
$\beta$ implies constancy of $D_{\mathrm{nor}}$ in $\beta$ by the open mapping
theorem on complex lines. Dividing by $\delta^2$ and passing to
zero shows that the linear and quadratic coefficients of
$\partial_{(1,\beta)}^2\chi$ in $\beta$ vanish. Hence
$\partial_z\partial_w\chi=0$ and
$\partial_w^2\chi=0$, giving
\[
       \chi(z,w)=\chi_0(z)+\alpha w,\qquad \chi_0''\ne0
\]
for a constant row $\alpha$. The formula holds also for
$\nu=1$ with the last term absent. In particular
\[
 D_{\mathrm{nor}}(z,\delta)
     =-\chi_0''(z)\delta^2-\chi_0'''(z)\delta^3+O_{\chi_0}(\delta^4).
\]

\paragraph{The normal expansion and the transport equation.}
For a polar coordinate with leading term
$A(z,w)(y-\chi)^{-m}$, $m=\mu/q>0$, use the discrete Fourier
projection on the determinations in \eqref{eq:vert-coinc}.
By character orthogonality,
\[
 \frac1q\sum_{j=0}^{q-1}\omega_q^{j\mu}(\omega_q^j\tau)^n
   =\mathbf 1_{\{q\mid n+\mu\}}\tau^n .
\]
Only powers differing from $-m$ by integers in $y-\chi$
remain. Each determination at $D_{\mathrm{nor}}$ is independent
of $(z,w)$. Multiplying the projection by $\delta^{2m}$ gives
the first two coefficients
\[
 A(z,w)(-\chi_0''(z))^{-m},\qquad
 -m A(z,w)(-\chi_0''(z))^{-m}\frac{\chi_0'''(z)}{\chi_0''(z)} .
\]
All higher retained powers contain at least one additional
factor $D_{\mathrm{nor}}=O_{\chi_0}(\delta^2)$. Choose the root of
$D_{\mathrm{nor}}/\delta^2$ continuously down to $\delta=0$. Comparing along generic $\delta\downarrow0$
shows that both coefficients are constant, the first nonzero.
Thus $\chi_0'''/\chi_0''=\gamma$ is constant.

The function $b_{\mathrm{aff}}(z)=\chi_0'(z)-\gamma\chi_0(z)$
is affine since $b_{\mathrm{aff}}''=0$. Its second difference
vanishes, giving $\partial_z D_{\mathrm{nor}}=\gamma D_{\mathrm{nor}}$. For
$f(z,w,y)=F_0(z,w,y)$ differentiate the constant value
$f(z,w,\chi(z,w)+D_{\mathrm{nor}})$ in $z$ at fixed $w,\delta$ to get
\[
 f_z=-\big(b_{\mathrm{aff}}(z)+\gamma(y-\alpha w)\big)f_y .
\]
For each fixed $(z,w)$ the identity first holds at
$y=\chi(z,w)+D_{\mathrm{nor}}(z,\delta)$ for generic small positive $\delta$.
The identity theorem in $\tau$ applies after clearing the
finite principal part, since $D_{\mathrm{nor}}(z,\cdot)$ is nonconstant and
tends to zero. The affine coefficients allow continuation of
the equation back along the original path to $s=0$ and then
to every ordinary time.

\paragraph{Periodicity excludes affine transport.}
Restrict to $w=0$ and denote the restriction by $g(z,y)$.
Since $g(z,0)=v(z)$ is nonconstant, the transport equation
implies $g_y\not\equiv0$. Subtracting at $z$ and $z+1$ gives
\[
 \big(b_{\mathrm{aff}}(z+1)-b_{\mathrm{aff}}(z)\big)g_y(z,y)=0 .
\]
Thus the affine function $b_{\mathrm{aff}}$ is constant,
$\chi_0''=\gamma\chi_0'$ and $\gamma\ne0$ by curvature.
Consequently
\[
 g_z=(c+\gamma_1 y)g_y,\qquad c=-b_{\mathrm{aff}},\quad
 \gamma_1=-\gamma .
\]
Both constants are real by the ratio $g_z/g_y$ on a real open
set. Also $c\ne0$ since $v$ varies.

At $w_*$ as in Lemma~\ref{lem:vertical-affine}(3) use the
characteristic $\Gamma(a)=c(e^{\gamma_1a}-1)/\gamma_1$.
Since $\Gamma'=c+\gamma_1\Gamma$ and $\Gamma(0)=0$,
\begin{align*}
 \frac{\dd}{\dd t}g(w_*+a-t,\Gamma(t))
     &=\big(-g_z+(c+\gamma_1\Gamma(t))g_y\big)(w_*+a-t,\Gamma(t))=0,\\
 v(w_*+a)&=g(w_*,\Gamma(a))
\end{align*}
as germs at $a=0$. On a disk about zero containing
$y_*=-c/\gamma_1$ the line restriction in
Lemma~\ref{lem:vertical-affine}(3) produces a polynomial relation
for $g(w_*,y)$ with meromorphic coefficients. Removing their
minimum order at $y_*$ gives $P_{\mathrm{tr}}$ holomorphic
there with $P_{\mathrm{tr}}(y_*,\cdot)\ne0$.

Since $\Gamma(a)$ stays in the disk for $\gamma_1a\le0$,
$P_{\mathrm{tr}}(\Gamma(a),v(w_*+a))=0$ continues
meromorphically along that half-line. For any real $a_0$,
\[
 a_n=a_0-n\operatorname{sgn}\gamma_1,\qquad
 \Gamma(a_n)\to y_*,\qquad v(w_*+a_n)=v(w_*+a_0).
\]
Hence $P_{\mathrm{tr}}(y_*,v(w_*+a_0))=0$ for every $a_0$,
contrary to nonconstancy of $v$.
\end{proof}

\section{One-dimensional subgroups and the return determinant}\label{sec:one-dim}

\paragraph{Scale hierarchy guide.}
For a central argument $\varrho\to+\infty$ at a pole of fixed
exponent $\mu>0$ the consecutive ratios tend to zero in
\[
 0<\varrho^{-4\mu}\ll_\mu \varrho^{-2\mu}
          \ll_\mu \varrho^{-\mu}\ll_\mu 1 .
\]
A reciprocal has order $\varrho^{-\mu}$. For a bounded
second cyclic component its variation and the offsets enter
the full cyclic sum at order $\varrho^{-2\mu}$. The opposite
argument has size comparable to $\varrho$ in the additive
group and to $\varrho^2$ in the multiplicative group, with
contribution $O(\varrho^{-4\mu})$ in the multiplicative group.

The constants depend on the branches, regular arguments,
offsets and fixed frequency. We isolate the common coefficient
before taking any frequency limit.

\subsection{The obstruction on an additive or multiplicative group}

Let $H_{\mathrm{par}}$ be $(\C,+)$ or $(\C^\times,\cdot)$ with identity
$u_{\mathrm{id}}$. For $u,a\in H_{\mathrm{par}}$ denote the two
endpoints by $u_\sigma=u+\sigma a$ or $u_\sigma=u a^\sigma$,
respectively. As in \eqref{eq:rank-triples}, $S_{\mathrm{cyc}}$ shifts the index by one.
For a zero-sum triple $f$ and a primitive cube root $\xi$ the
two cyclic components $\Phi,\Psi$ are defined by
$f_j=\xi^j\Phi+\xi^{-j}\Psi$.

\begin{lemma}[Variation at the boundary]\label{lem:vertical-boundary}
Let $f(x,u)$ be a holomorphic zero-sum triple for $x$ in a disk
about a real point and $u$ near $u_{\mathrm{id}}$. Suppose that
for all but countably many real $x$ in the disk both cyclic
components vary in $u$ and the entries are integral over $\C[u]$ in the additive case or
$\C[u,u^{-1}]$ in the multiplicative case.
Fix $I\ne\varnothing$, the offsets and $1\le l\le b$.
For $k=0,1$ use the following central and shifted triples
in \eqref{eq:sp-G} at cyclic center $\iota$,
\begin{equation}\label{eq:group-three}
     S_{\mathrm{cyc}}^\iota f(x,u),\qquad
     S_{\mathrm{cyc}}^{\iota+\sigma k} f(x+\sigma\delta,u_\sigma)
                       \quad(\sigma=\pm1).
\end{equation}
It is impossible for both values of $k$ to admit nonzero real
$\delta$ arbitrarily close to zero for which the cleared
identity \eqref{eq:alg-det} holds as a germ in $x,u,a$ for
all three centers, with $x,x\pm\delta$ in the disk and
$(u,a)$ near $(u_{\mathrm{id}},u_{\mathrm{id}})$. Clearing means
multiplication by $P$ as in \eqref{eq:all-four-test}. Here $p=0$,
$RQ=I_l$ and $\operatorname{rank}C^2=\operatorname{rank}C$.
For each pair $k,\delta$ the matrices agree at all centers
and are independent of $x,u,a$.
\end{lemma}

\begin{proof}
Suppose there is such a sequence for each $k$. We may shrink the
time disk, dropping finitely many terms, since the cleared
identities continue on the intersection of the three time disks.

\paragraph{Uniform branches at an end.}
Let $\mathcal M_x$ be the meromorphic field of the time disk.
We first make the monic equations uniform in time. For
$d_0\ge1$ and $n\ge0$ test the inclusion of Taylor columns
at $u_{\mathrm{id}}$,
\[
 f_j^{d_0}\in\operatorname{span}_{\mathcal M_x}
 \{u^i f_j^h:0\le h<d_0,\ i\in I_n\},
\]
where $I_n=\{0,\ldots,n\}$ or $\{-n,\ldots,n\}$ in the
additive or multiplicative case, respectively.

Before and after adjoining the column, maximal minors of
positive rank remain nonzero off discrete sets. Rank zero
persists wherever specialization is defined. Thus if all
tests failed over $\mathcal M_x$ they would fail at a common
generic real $x$, contrary to integrality. Cramer's rule
gives the coefficients of a monic equation.

Since $\mathcal M_x[u]$ and $\mathcal M_x[u,u^{-1}]$ are
integrally closed, the monic minimal polynomials over
$\mathcal M_x(u)$ have coefficients in the respective rings.

On the $u$ sphere delete the ends and the discriminant zeros
of the minimal polynomials. The finite punctures are roots of
one square-free polynomial over $\mathcal M_x$. Avoiding its
discriminant zeros, degree drops and coefficient poles, shrink
about a regular real time. The punctures move holomorphically
without collisions.

Near $u_{\mathrm{id}}$ take the simultaneous continuation
orbit of the initial triple from a regular base point.
Uniqueness of simple roots makes the permutations locally
constant along continuously deformed loops.

In the multiplicative case take a loop $\gamma$ of winding
one in the punctured group. For the order $m_{\mathrm{cov}}$
of its permutation, pull back by
\[
 (u,a)\longmapsto (u^{m_{\mathrm{cov}}},a^{m_{\mathrm{cov}}}).
\]
Lift $\gamma$ traversed $m_{\mathrm{cov}}$ times from near
the identity. The lift has winding one and fixes the initial
sheet. Use the orbit of the pulled-back triple with the
punctures pulled back as well. Since the power map is a local
isomorphism at the identity, \eqref{eq:group-three} and
variation of both cyclic components persist.

At a real time where variation holds, complete the chosen
orbit to a compact Riemann surface by filling each puncture
after a power substitution killing the local monodromy.
Cauchy's bound for the monic equations excludes poles over
the group and gives at most poles over the ends. A nonconstant
entry must have a pole by compactness. If necessary in the
multiplicative case invert $u,a$ simultaneously to place a pole
over infinity, reversing the stabilizing loop to restore
winding one.

An approach path specifies the polar sheet at nearby times.
On a common exterior annulus a fixed power substitution kills
monodromy. The monic root bounds are uniform on compact time
subdisks, so Cauchy's formula gives convergent Laurent--Puiseux
expansions at infinity with holomorphic coefficients in $x$.

Continue in the annulus to a sector about the positive ray.
A polar coefficient remains nonzero. Shrinking about a nearby
real time off zeros of leading coefficients fixes the orders
of all nonzero entries and components.

\paragraph{Independent continuation.}

The three projections to $u,u_+,u_-$ pull back each finite
set of exceptional group values to smooth curves. Curves from
different projections meet only at isolated points. Thus a
meridian of one curve away from the others fixes the other
two sheets.

Use product coordinates $(u,a)$ for the center or $(u_\sigma,u)$
for an endpoint. Lift an approach path to a general point near
the selected curve and perturb it off the other curves without
changing its projected homotopy class. Conjugating the meridian
by the lifted path preserves the trivial actions in the other
two projections.

By the van Kampen theorem these conjugates generate the
fundamental group of the punctured plane in the additive case.
In the multiplicative case they generate the kernel of winding
number. The kernel acts transitively on the orbit. Indeed a
small change of base point transports the stabilizing loop
$\gamma_*$ by conjugacy, so for any loop $\gamma$ we have
\[
 \operatorname{wind}(\gamma_*^{-\operatorname{wind}(\gamma)}\gamma)=0
\]
and traversing the correction first preserves the final sheet.
We may therefore reach any regular triple of arguments in the
connected complement of the curves and then choose the three
sheets independently. All cyclic identities continue together,
with the entries of each triple on a single sheet.

\paragraph{The common leading term.}
Along the chosen determination at infinity let
\[
 f_j(x,\varrho)=\varrho^\mu(\mathsf U_j(x)+o(1)),\qquad
       \mu\in\mathbb Q_{>0},\quad \sum_j \mathsf U_j=0,\quad \mathsf U\ne0.
\]
Take $u=\varrho$ and $a=\varrho\eta$, $-1<\eta<1$, in the additive
case or $a=\eta>0$ in the multiplicative case. Let
$r_\sigma=1+\sigma\eta$ or $r_\sigma=\eta^\sigma$ respectively
and $y_\sigma=r_\sigma^\mu$. On the corresponding determinations
at the two endpoints the increments divided by $\varrho^\mu$
tend to
\begin{equation}\label{eq:vertical-increments}
 y_\sigma \mathsf U_{j+\iota+\sigma k}(x+\sigma\delta)-\mathsf U_{j+\iota}(x).
\end{equation}
If all limits on $I$ are nonzero, the sum of their reciprocals
is the coefficient of $\varrho^{-\mu}$ in every return.
Lemma~\ref{lem:ret-coeff} forces the sum to vanish at fixed
$\delta$. Letting $\delta\to0$ in the scalar sum gives
\[
 \sum_{(j,\sigma)\in I}
   \frac1{y_\sigma\mathsf U_{j+\iota+\sigma k}(x)-\mathsf U_{j+\iota}(x)}=0
\]
wherever the denominators are nonzero. No matrix limit is needed.

For $k=1$ the limits at $\delta=0$ are nonzero for generic
$\eta$ since at most one component of $\mathsf U$ vanishes. If a
component vanished, choose a retained slot $(j,\sigma)$ and
place the zero at $j+\iota$. Let $r_\sigma\downarrow0$.
The selected reciprocal diverges. The opposite ratio tends to
$2$ or to infinity and the two nonzero entries of $\mathsf U$ are
opposite, so all other reciprocals remain bounded.
Thus no component vanishes.

Denote by $N_\sigma$ the number of slots of sign $\sigma$
and by $S_\sigma$ the sum of $1/\mathsf U_j$ over these slots.
For $k=\iota=0$ the limiting identity becomes
\[
                  \frac{S_+}{y_+-1}+\frac{S_-}{y_--1}=0 .
\]
In the multiplicative case $S_+=\eta^\mu S_-$ for all
$\eta>0$ other than $1$, forcing both sums to vanish. In
the additive case use
\[
  (y_\sigma-1)^{-1}
   =\frac{\sigma}{\mu\eta}-\frac{\mu-1}{2\mu}+O_\mu(\eta).
\]
The two sums again vanish unless $\mu=1$. A nonempty vanishing
sum requires all three slots since no two entries are opposite.
The zero sum of the entries and of their reciprocals then gives
$\mathsf U_j=\mathsf U_0\xi^j$ for a primitive cube root $\xi$.

In the remaining additive case $\mu=1$ sum the $k=1$
identities over the three centers. We obtain
\[
 \sum_{\sigma=\pm1} N_\sigma\sum_{j=0}^2
 \frac1{(1+\sigma\eta)\mathsf U_j-\mathsf U_{j-\sigma}}=0 .
\]
The rational identity extends from $-1<\eta<1$ to the sphere.
At infinity the coefficient of $\eta^{-1}$ is
$(N_+-N_-)\sum_j1/\mathsf U_j$. If $N_+=N_-=N_{\mathrm{slot}}$,
the coefficient at $\eta^{-2}$ is
\[
 N_{\mathrm{slot}}\sum_j\frac{\mathsf U_{j-1}+\mathsf U_{j+1}-2\mathsf U_j}{\mathsf U_j^2}
                 =-3N_{\mathrm{slot}}\sum_j 1/\mathsf U_j .
\]
In both cases $\sum_j1/\mathsf U_j=0$, giving the geometric triple
again. At center zero the two denominators after dividing by
$\mathsf U_j$ are $(1+\eta)\xi-1$ and $(1-\eta)\xi^{-1}-1$.
Their roots are distinct, so each $S_\sigma=0$ by taking
residues. Every retained sign is therefore full in all cases.

\paragraph{The second cyclic component.}
The orientation $\xi=\mathsf U_1/\mathsf U_0$ is constant on a smaller disk by
continuity. On that disk the two cyclic components satisfy
\[
 \Phi(x,\varrho)\sim \mathsf U_0(x)\varrho^\mu,\qquad
 \Psi(x,\varrho)\sim \mathsf U_{\mathrm{sub}}(x)\varrho^\kappa,\qquad \kappa<\mu .
\]
Here $\kappa$ is finite and rational with $\mathsf U_{\mathrm{sub}}(x)\ne0$ after
shrinking the disk, since a zero germ of $\Psi$ would continue
back to a zero initial germ. Use $\iota=0$, $k=1$ in
\eqref{eq:group-three}. The two component increments are
\begin{align*}
 D_\sigma &=\xi^\sigma\Phi(x+\sigma\delta,u_\sigma)-\Phi(x,\varrho),\\
 J_\sigma &=\xi^{-\sigma}\Psi(x+\sigma\delta,u_\sigma)-\Psi(x,\varrho).
\end{align*}
For $|D_\sigma|\to\infty$ and $J_\sigma=o(D_\sigma)$ the sum for a
retained sign in row $m$ is
\begin{equation}\label{eq:infty-row}
 \sum_{j=0}^2
 \frac{1}{\xi^jD_\sigma+\xi^{-j}J_\sigma+a_{m,j,\sigma}}
 =
 \frac{-3J_\sigma-\sum_j\xi^{-2j}a_{m,j,\sigma}}{D_\sigma^2}
 +O\left(\frac{(1+|J_\sigma|)^2}{|D_\sigma|^3}\right).
\end{equation}
The terms of order $1/D_\sigma$ cancel since $\sum_j\xi^{-j}=0$.
The linear terms in $J_\sigma$ add since $\xi^{-3j}=1$.
The geometric series bounds the three remainders uniformly
for the fixed offsets once $(1+|J_\sigma|)/|D_\sigma|$ is small.

For $\kappa>0$ take $u_\sigma=\varrho r_\sigma$ as in
\eqref{eq:vertical-increments}. Since $0<\kappa<\mu$ the
offset and remainder contributions in \eqref{eq:infty-row}
satisfy
\[
 \frac{O(\varrho^{-2\mu})+O(\varrho^{2\kappa-3\mu})}
      {\varrho^{\kappa-2\mu}}
   =O(\varrho^{-\kappa}+\varrho^{\kappa-\mu})=o(1).
\]
Lemma~\ref{lem:ret-coeff} makes the common coefficient at
order $\varrho^{\kappa-2\mu}$ vanish. Letting $\delta\to0$
and cancelling $-3\mathsf U_{\mathrm{sub}}(x)/\mathsf U_0(x)^2$ gives
\[
 \sum_{\sigma:N_\sigma>0}
 \frac{\xi^{-\sigma}r_\sigma^\kappa-1}
      {(\xi^\sigma r_\sigma^\mu-1)^2}=0 .
\]
At $\eta_*=0$ in the additive case and $\eta_*=1$ in the
multiplicative case, $r_\sigma=1$ and $r_\sigma'=\sigma$.
A single summand is nonzero there. For two signs use
$(\xi^\sigma-1)^2=-3\xi^\sigma$ to obtain
\begin{align*}
 \left.\frac{\dd}{\dd\eta}
 \frac{\xi^{-\sigma}r_\sigma^\kappa-1}
      {(\xi^\sigma r_\sigma^\mu-1)^2}\right|_{\eta=\eta_*}
 &=\frac{\sigma\kappa\xi^{-\sigma}}{(\xi^\sigma-1)^2}
   -\frac{2\sigma\mu\xi^\sigma(\xi^{-\sigma}-1)}{(\xi^\sigma-1)^3}\\
 &=\tfrac13\sigma(2\mu-\kappa)\xi^\sigma .
\end{align*}
The derivative of the sum is
$(2\mu-\kappa)(\xi-\xi^{-1})/3\ne0$, again a contradiction.

For $\kappa\le0$ let $\mathsf U_{\mathrm{lim}}(x)$ be the limiting value of
$\Psi(x,\varrho)$, possibly zero. Fix one sufficiently small
$\delta$ from the sequence for $k=1$. Keep a retained endpoint
$\sigma$ on the initial germ and take
\[
 u=\varrho,\qquad u_\sigma=z,\qquad
 u_{-\sigma}=2\varrho-z\quad\text{or}\quad\varrho^2/z ,
\]
where $z$ varies near $u_{\mathrm{id}}$ and the opposite
endpoint uses the polar branch. Choose $x$ generic at all
three times. Independent continuation permits these sheets
for large $\varrho$, initially away from the finitely many
deleted endpoint values. In the multiplicative case take
$\arg z$ close to zero. Then
\begin{align*}
 \varrho^{-\mu}D_\sigma&\longrightarrow-\mathsf U_0(x),\\
 J_\sigma&\longrightarrow\xi^{-\sigma}\Psi(x+\sigma\delta,z)
                        -\mathsf U_{\mathrm{lim}}(x),\\
 J_{-\sigma}&\longrightarrow\xi^\sigma\mathsf U_{\mathrm{lim}}(x-\sigma\delta)
                        -\mathsf U_{\mathrm{lim}}(x).
\end{align*}
In the additive case $\varrho^{-\mu}D_{-\sigma}$ tends to
$2^\mu\xi^{-\sigma}\mathsf U_0(x-\sigma\delta)-\mathsf U_0(x)$,
nonzero even at $\delta=0$. In the multiplicative case
$|D_{-\sigma}|$ has order $\varrho^{2\mu}$ at fixed $z$.
Consequently \eqref{eq:infty-row} gives
\[
 G_m=\varrho^{-2\mu}
 \left(c_m-\frac{3\xi^{-\sigma}}{\mathsf U_0(x)^2}
                     \Psi(x+\sigma\delta,z)+o(1)\right)
\]
with $c_m$ independent of $z$. By Lemma~\ref{lem:ret-coeff}
the variable part must satisfy a monic polynomial independent
of $z$ because $RQ=I_l$. The open mapping theorem contradicts
the nonconstancy of the initial component $\Psi(x+\sigma\delta,\cdot)$.
\end{proof}

\subsection{Algebraization of the variation}

\begin{lemma}[Infinite transcendence degree]\label{lem:change-group}
Suppose $d_v=\infty$. For fixed $I$, offsets and $1\le l\le b$,
only finitely many real frequencies admit \eqref{eq:alg-det}
with $p=0$, $RQ=I_l$ and $\operatorname{rank}C^2=\operatorname{rank}C$.
\end{lemma}

\begin{proof}
Suppose infinitely many distinct frequencies admit the identity.
Fix the equal ranks on an infinite subset. By
Lemma~\ref{lem:ret-param} the rank-constrained identities then
hold off a finite set. Lemmas~\ref{lem:alg-cover},
\ref{lem:jet-cosets}, \ref{lem:jet-midpoint}
and~\ref{lem:vertical-affine} give a nontrivial variation.
Lemmas~\ref{lem:rank-tests} and~\ref{lem:vertical-interior}
give generic rank one in $s$ and exclude accessible polar
hypersurfaces at generic real times.

\paragraph{One group for all ordinary times.}
Choose $B(s)=Y_s(w_*)$ as in Lemma~\ref{lem:vertical-affine}(3).
Projection of the smooth algebraic germ to $\nu$ coordinates
with independent differentials yields a holomorphic chart
$\psi$ on $(\C^\nu,+)$ at zero. The remaining coordinates
of $B$ are algebraic in $\psi$ by the algebraic implicit
function theorem. In the chart the local addition map
\[
        (\psi(s),\psi(t))\longmapsto\psi(s+t)
\]
is holomorphic and algebraic. Restrict the inputs to a product
of balls whose image stays in the chart. The domain is
semialgebraic, so the map is complex Nash. Conjugation by any
group element is the identity since the group is abelian.
Both hypotheses of Baro, de Vicente and Otero~\cite[Fact~3.1]{BVO}
therefore hold. Translates of a restricted chart equip
$(\C^\nu,+)$ with a locally complex Nash structure.

The underlying complex Lie group is simply connected and
abelian. By algebraization \cite[Theorem~5.10 and Corollary~5.11]{BVO}
there is a covering homomorphism $\pi\colon\C^\nu\to\mathcal G$
onto a connected commutative complex algebraic group, compatible
with the locally Nash structures. Analytic local sections are
locally Nash by \cite[Proposition~3.7]{BVO}.

Use regular local coordinates with independent differentials
at the identity of $\mathcal G$. The local section through
zero followed by $\psi$ is algebraic. Hence for each ordinary
$x$, Lemma~\ref{lem:vertical-affine}(3) gives
\[
 F_j(x,s)\text{ algebraic over }\C(B(s)),\qquad
 B(s)\text{ algebraic over }\pi^*\C(\mathcal G).
\]
Thus all entries are algebraic over a single pullback field,
with $\mathcal G$ and $\pi$ independent of $x$.

\paragraph{Regularity on the whole group.}
Fix an ordinary real $x$ as in
Lemma~\ref{lem:vertical-interior}. Identify $\C(\mathcal G)$
with its pullback. Let $p_x\colon X_x\to\mathcal G$ be the
normalization in the field generated by the three initial germs
over $\C(\mathcal G)$. The joint field produces an irreducible
$X_x$ and finiteness of normalization for complex varieties
makes $p_x$ finite.

Suppose a coordinate has a polar divisor $D_{\mathrm{pol}}$
on $X_x$. Finiteness preserves its dimension. At general
points the ambient varieties are smooth by normality, both
divisors are smooth and the restricted map is unramified
by separability. Away from the other components of the
preimage, a local equation for the image pulls back to
$\tau^q$ times a unit.

Absorb a holomorphic $q$th root of the unit into $\tau$ and
pull back the tangential coordinates. The local forms are
\[
 p_x(w,\tau)=(w,\tau^q),\qquad
 F_j=\tau^{-m}h_{\mathrm{pol}}(w,\tau),\qquad m>0,\quad
 h_{\mathrm{pol}}(w,0)\ne0
\]
for a polar entry $F_j$. Off the branch locus and the images
of all polar divisors the preimage is a nonempty Zariski open
subset of the irreducible $X_x$, hence analytically path connected.

At a general initial point a primitive element of the joint
field separates the sheets and selects the original one.
Reach a punctured transverse disk from that sheet and approach
the divisor along the disk. The projected path lifts under
$\pi$ starting near zero. By compactness the lift including
its endpoint lies in a bounded ball. Local biholomorphicity
of $\pi$ preserves the exponent $-m/q$, contrary to
Lemma~\ref{lem:vertical-interior}.

Normality now makes each coordinate regular on $X_x$,
so finiteness gives integrality on every affine open of the base.
The coefficients of the monic minimal polynomial over
$\C(\mathcal G)$ are regular on $\mathcal G$ since they are
integral symmetric functions of the conjugates and the base
is normal.

\paragraph{A direction detected by both cyclic components.}
Over $\C$ the Barsotti--Chevalley theorem and the structure of
commutative affine groups in characteristic zero
\cite[Theorem~8.27 and Corollary~16.15]{Milne} give an exact
sequence
\[
  1\longrightarrow \mathbb G_a^{n_a}\times\mathbb G_m^{n_m}
   \longrightarrow\mathcal G\longrightarrow A_{\mathrm{ab}}
   \longrightarrow 1
\]
with $A_{\mathrm{ab}}$ an abelian variety.
Choose a real $x_0$ as in the regularity argument at which the
triple varies and both cyclic components have nonzero
$s$-differential as germs. Such times exist since on the real
locus the components are conjugate and the triple varies.
The identity theorem removes the exceptional times of a nonzero
Taylor coefficient of each differential.

A varying entry $F_j$ has a monic minimal polynomial
$P_{\mathrm{min}}$ with a nonconstant coefficient. If all
invariant derivations along the affine factors killed that
coefficient, it would be constant on connected fibers.
Local holomorphic sections of the quotient submersion would
then give a holomorphic function on the compact abelian
variety, necessarily constant.

Choose a factor whose standard invariant derivation
$\partial$ acts nontrivially on the coefficient. In the factor
coordinate $u$ we have $\partial=\partial_u$ on $\mathbb G_a$
or $\partial=u\partial_u$ on $\mathbb G_m$. Its lift is a
fixed nonzero vector $v_*\in\C^\nu$. Since $P_{\mathrm{min}}$
is monic, the implication
\[
 \partial_{v_*}F_j=0\quad\Longrightarrow\quad
 (\partial P_{\mathrm{min}})(F_j)=0,\qquad
 0\le\deg(\partial P_{\mathrm{min}})<\deg P_{\mathrm{min}}
\]
would contradict minimality.

Fix a common polydisk about $(x_0,0)$ and the two cyclic
translates. Choose $s_0$ arbitrarily near zero with
$\partial_{v_*}F_j\ne0$ and both cyclic differentials nonzero.
These three conditions are open and dense. By Lemma~\ref{lem:rank-tests}
the differentials are proportional, so
\[
 \partial_{v_*}\Phi(x_0,s_0)\ne0,\qquad
 \partial_{v_*}\Psi(x_0,s_0)\ne0 ,
\]
where $\Phi,\Psi$ denote the cyclic components of $\mathcal F$.
Shrinking the time disk preserves both inequalities. The
factor translated by $\pi(s_0)$ has local lift
\[
       s(u)=s_0+u v_* \quad\text{or}\quad s(u)=s_0+v_*\log u
\]
near the identity, by the lifting property for one-parameter
subgroups. For each generic real $x$ the
regular monic equations hold there by analytic continuation
from $s=0$. Their restrictions to the translated factor are
monic with polynomial or Laurent polynomial coefficients
even when a discriminant vanishes identically on the factor.
Hence $f(x,u)=\mathcal F(x,s(u))$ satisfies both hypotheses
on the triple in Lemma~\ref{lem:vertical-boundary}.

For $k=0,1$ choose $t=k/3+\delta$ arbitrarily close to $k/3$
in the generic set of Lemma~\ref{lem:vertical-affine}(2)
outside the finite exceptional set of Lemma~\ref{lem:ret-param}.
In \eqref{eq:rank-triples} take $s=s(u)$. Near the identity,
\begin{align*}
 s(u)+\sigma a v_* &=s(u+\sigma a) &&\text{on }\mathbb G_a,\\
 s(u)+\sigma(\log a)v_* &=s(ua^\sigma) &&\text{on }\mathbb G_m .
\end{align*}
For small $|\delta|$ the common polydisk allows continuation
of the cleared relations from $(s,\eta)=(0,0)$ to $(s_0,0)$.
Cyclic covariance gives \eqref{eq:group-three} at all three
centers with unchanged matrices. Lemma~\ref{lem:vertical-boundary}
excludes both sequences.
\end{proof}

\subsection{Uniform bounds for the return determinant}

\begin{lemma}[Return determinant]\label{lem:return}
Fix a line of Lemma~\ref{lem:four-lines}, an admissible size $b$,
a nonempty set of edges $I$, an offset list and $K>0$ as in
\eqref{eq:all-four-test}. Outside a finite set of frequencies $t$,
the function in \eqref{eq:all-four-test} is not identically zero
in $x$ for any of the allowed matrix and tangent parameters.

For any $\epsilon>0$ its supremum norm on $\T$ has a positive
lower bound after omitting a set of frequencies of measure less than
$\epsilon$. The lower bound is uniform for bounded $b$ and a
bounded number of lists in a fixed compact offset box, with $v,K$ fixed. The
retained frequencies may depend on the lists and can be chosen
by a condition closed jointly in frequency and offsets.
\end{lemma}

\begin{proof}
Discard $t=0$ and the finite exceptional set of
\eqref{eq:edge-independence}. Any identity reduces to
\eqref{eq:active-det}, impossible at one site by
\eqref{eq:edge-independence}. Thus $b>1$ and admissibility
forces three movers. In \eqref{eq:sp-G} we get
\eqref{eq:alg-det} with
\[
 Q=V_{\mathrm{act}},\qquad R=V_{\mathrm{act}}^{\mathsf t},\qquad
 p\text{ the transform of }\zeta/\tau,\qquad 1\le l\le b .
\]
We treat the finitely many values of $l$ separately.

By Lemma~\ref{lem:sheet-tangent} we may discard finitely many
more frequencies and assume $p=0$. Then $C$ is real diagonal,
so $\operatorname{rank} C^2=\operatorname{rank} C$.
Lemma~\ref{lem:change-group} settles $d_v=\infty$.
For $d_v<\infty$ admissibility gives $b=2$.

\paragraph{The two-row test.}
Suppose infinitely many frequencies remain for a fixed $l$.
Lemma~\ref{lem:alg-cover} supplies a finite cover of the triple.
Nullity two would require $l=2$ and $C=0$, giving the nonzero
meromorphic determinant $G_1G_2$ by \eqref{eq:edge-independence}.
Hence $\dim\ker C\le1$. If the triple has no pole over the cylinder,
Lemma~\ref{lem:bounded-kernel} applies since $V_{\mathrm{act}}$ is a real isometry.

If there is a pole, consider the real polynomial
\[
 \det(C-V_{\mathrm{act}}^{\mathsf t}\operatorname{diag}(X,Y)V_{\mathrm{act}})
   =\alpha XY-\beta X-\gamma Y+\delta .
\]
For $l=1$ let $(q_1,q_2)^{\mathsf t}=V_{\mathrm{act}}$.
For $l=2$ conjugate by $V_{\mathrm{act}}$ and denote
$B=V_{\mathrm{act}}CV_{\mathrm{act}}^{\mathsf t}$. Then
\begin{align*}
 l=1:\quad(\alpha,\beta,\gamma,\delta)&=(0,q_1^2,q_2^2,C_{11}),
 & \alpha\delta-\beta\gamma&=-q_1^2q_2^2,\\
 l=2:\quad(\alpha,\beta,\gamma,\delta)&=(1,B_{22},B_{11},\det B),
 & \alpha\delta-\beta\gamma&=-B_{12}^2 .
\end{align*}
Equality to zero would force one return to be constant,
since the polynomial would depend on one variable or factor
into two univariate linear factors. Consequently
\[
 G_2=\frac{\beta G_1-\delta}{\alpha G_1-\gamma},\qquad
 \alpha\delta-\beta\gamma<0 .
\]
The denominator is nonzero as a meromorphic function by
nonconstancy of $G_1$ and the strict inequality. Lemma~\ref{lem:ramified-two}
allows such a relation at only finitely many frequencies, a contradiction.

\paragraph{Uniformity in the offsets.}
By Lemma~\ref{lem:four-lines} there are finitely many line
classes for fixed $v$. For each line class, $b,I$ and offset
list $\mathbf a_{\mathrm{off}}$ denote the minimum of the
supremum norm in \eqref{eq:all-four-test} by
$m(t,\mathbf a_{\mathrm{off}})$. We minimize over the original
compact parameter set before dividing by $\tau$ or positive
$\mathscr L_\ell$, thus including limits in which an active
row disappears.

Polynomial dependence gives joint continuity of $m$.
If the sublevel measures did not tend uniformly to zero,
compactness would give lists $\mathbf a_n\to\mathbf a_\infty$
and $h_n\downarrow0$ with measures bounded away from zero.
But
\[
 \mathbf 1_{\{m(t,\mathbf a_n)<h_n\}}\longrightarrow0
 \qquad\text{for all }t\notin\{t:m(t,\mathbf a_\infty)=0\}.
\]
The exceptional set is finite by the first part, contradicting
dominated convergence. The inequalities $m\ge h$ give jointly
closed conditions. A finite union bound over the lists proves
the assertion.
\end{proof}

\section{Counting visits of a common rotation}\label{sec:counting}

\paragraph{Scale hierarchy guide.}
Let $k=2d$, $\alpha_{\mathrm{cut}}=1/(20k^2)$ and let $D\ge1$
be an integer depending only on $d$. For a sufficiently large
orbit radius $L_{\mathrm{orb}}$, define
$H_{\mathrm{lift}}=2L_{\mathrm{orb}}+2$ and
$M_{\mathrm{lat}}=\lceil L_{\mathrm{orb}}^{253/500}\rceil$, so that
\[
 H_{\mathrm{lift}}^{-4D}<H_{\mathrm{lift}}^{-\alpha_{\mathrm{cut}}}<1
 <\sqrt{L_{\mathrm{orb}}}<M_{\mathrm{lat}}<L_{\mathrm{orb}}<H_{\mathrm{lift}} .
\]
The integer lift lies in the cube of radius $H_{\mathrm{lift}}$.
Consecutive denominators straddling $\sqrt{L_{\mathrm{orb}}}$
reduce the search radius to $M_{\mathrm{lat}}$. Parameter cubes
of side $H_{\mathrm{lift}}^{-\alpha_{\mathrm{cut}}}$ control Taylor
remainders. Within $H_{\mathrm{lift}}^{-4D}$ of a relative boundary
in the original lift we reduce the dimension.

All complexity exponents and implicit constants in the orbit
count depend only on $d$ unless further dependencies are indicated.
A lower bound $H_{\mathrm{lift}}^{-O_d(1)}$ means at least
$H_{\mathrm{lift}}^{-a_d}$ for an exponent $a_d>0$ depending
only on $d$. The threshold for $L_{\mathrm{orb}}$ may absorb
constants from the arithmetic and the finite family of projections.

\subsection{The geometric tests}

A real arc is the image of a compact nondegenerate interval under
a real analytic map into $\R^d$ that is defined on a neighborhood
of the interval, injective on it and has nonvanishing derivative.
All distances and diameters in the count are Euclidean, including on
imaginary translates of $\R^d$.

We measure the degree of an affine complex algebraic curve by the
degree of its projective closure. The complexity of a semialgebraic
set is the least sum of $1+\deg P$ over lists of real polynomials
$P$ whose sign conditions describe the set by a Boolean combination.

\begin{remark}
The line test alone fails already for quadrics in $d=4$. Given an
irrational $\omega$, take consecutive convergent denominators
$q\le\sqrt{L_{\mathrm{orb}}}<q'$ and the convergent $p/q$. Let
\[
 \alpha_{\mathrm{sph}}=q\omega-p,\qquad
 J_{\mathrm{sph}}=\lfloor\sqrt{L_{\mathrm{orb}}}/4\rfloor,\qquad
 \theta=(1/2,\ldots,1/2).
\]
For $n=qb$, $b\in\{1,\ldots,J_{\mathrm{sph}}\}^d$ we have
\begin{align*}
 0<|\alpha_{\mathrm{sph}}|&<1/q',&
 \|n\|_\infty&\le L_{\mathrm{orb}}/4,\\
 \|\alpha_{\mathrm{sph}}b\|_\infty&<1/4,&
 \{\theta+n\omega\}&=\theta+\alpha_{\mathrm{sph}}b .
\end{align*}
Since $\|b\|_2^2$ assumes at most $dJ_{\mathrm{sph}}^2$ integer
values, some sphere $\|x-\theta\|_2^2=\alpha_{\mathrm{sph}}^2 s$
receives at least
\[
 J_{\mathrm{sph}}^d/(dJ_{\mathrm{sph}}^2)
 \ge c_d L_{\mathrm{orb}}^{(d-2)/2}
\]
visits for large $L_{\mathrm{orb}}$. Its intersection with the cube
has bounded complexity and contains no segment. A uniform bound
must allow the sphere to depend on $L_{\mathrm{orb}}$ and $\omega$.
\end{remark}

We use the fixed-dimensional bounds of real algebraic geometry as
in \cite[Section~4.1]{BK} and Basu, Pollack and Roy~\cite{BPR}.
Cylindrical algebraic decomposition gives
at most $B^{O_d(1)}$ cells of complexity $B^{O_d(1)}$ for a list
of total complexity $B$ in a number of variables bounded in terms
of $d$. In particular only polynomially many sign patterns
are realized, even for an arbitrary Boolean combination of the
tests.

By fixed-dimensional quantifier elimination in the
Tarski--Seidenberg theorem, projections have polynomial complexity.
The number and complexity of connected components as well as the
complexity of closures and relative boundaries are polynomially
bounded. The relative boundary of a semialgebraic subset of a smooth semialgebraic
manifold of dimension $j$ has dimension at most $j-1$.

\subsection{Degree and direction choices}

Choose $D$ as the least positive integer satisfying
\begin{equation}\label{eq:three-degree}
 2\binom{r_{\mathrm{Tay}}+j-2}{j-1}\le\binom{D+j}{j}\quad(1\le j\le k),
 \qquad r_{\mathrm{Tay}}=80k^2D,\qquad D'_* = D^{k-3}.
\end{equation}
The choice is possible because for each $j$ the two sides
are polynomials in $D$ of degrees $j-1$ and $j$.
Fix a finite family $\mathcal A$ of real $2\times d$
matrices of rank two. Denote by $a_A,b_A\in(\R^d)^*$ the rows of
$A\in\mathcal A$ and assume
\begin{equation}\label{eq:three-span}
 \operatorname{span}_{\R}\{a_A\wedge b_A:A\in\mathcal A\}
      =\bigwedge\nolimits^2(\R^d)^* .
\end{equation}
The matrices act on $\C^d$ by complex linear extension.
Take all coordinate pair projections for $d=3$. For $d=4$
the count holds for every family satisfying \eqref{eq:three-span}.

For a polynomial $Q$ denote by $\operatorname{ht}(Q)$ the maximum absolute value
of its coefficients.

The determinant method reduces the dimension near relative
boundaries. In the interior, a projection of rank at least three
produces a forbidden arc. Rank two constrains the remaining
integer variables to a conic.

\subsection{The integer lift and a reduction in dimension}

To increase the Jacobian rank by one at each reduction we construct
a polynomial involving only the prescribed free coordinates.

\begin{lemma}[A cut in prescribed coordinates]\label{lem:count-cut}
Let $1\le j\le k$ and let $I$ consist of $j$ coordinate indices.
For $B_0\ge2$ suppose $Z\subset[-2H_{\mathrm{lift}},2H_{\mathrm{lift}}]^k$
is semialgebraic of dimension at most $j-1$ and complexity at most $B_0$.
For $H_{\mathrm{lift}}$ sufficiently large depending only on $d$,
the integer points $p\in[-H_{\mathrm{lift}},H_{\mathrm{lift}}]^k$
at Euclidean distance at most $H_{\mathrm{lift}}^{-4D}$
from $Z$ are covered by at most $\Const B_0^\Const H_{\mathrm{lift}}^{1/(20k)}$
zero sets
\[
 Q(p_I)=0,\qquad 0\ne Q\in\Z[X_1,\ldots,X_j],\qquad
 \deg Q\le D,\qquad \operatorname{ht}(Q)\le H_{\mathrm{lift}}^\Const ,
\]
where $\Const$ depends only on $d$.
\end{lemma}

\begin{proof}
After a fixed affine rescaling into the unit cube, decompose
$Z/H_{\mathrm{lift}}$ into $B_0^{O_d(1)}$ realizable sign conditions.
The equations and strict inequalities for each condition have total
degree at most $B_0+O_d(1)$. Applying the quantitative Yomdin--Gromov
lemma \cite[Theorem~1]{BN} in each dimension yields a covering by
$\Const B_0^\Const$ charts
\[
 \psi:(0,1)^u\longrightarrow Z/H_{\mathrm{lift}},\qquad
 0\le u\le j-1,\qquad
 \max_{|\beta|_1\le r_{\mathrm{Tay}}}\|\partial^\beta\psi\|_\infty\ll_d1 .
\]
Here $r_{\mathrm{Tay}}$ depends only on $d$, so the normalized
bounds control ordinary derivatives. A point produces a constant chart.

Partition each parameter cube into cubes of side at most
$H_{\mathrm{lift}}^{-\alpha_{\mathrm{cut}}}$, using one for $u=0$.
For every $p$ under consideration choose a chart and a cube
containing $v$ such that
\begin{align*}
 \#\{\text{cubes per chart}\}
 &\ll_d H_{\mathrm{lift}}^{\alpha_{\mathrm{cut}}u}
 \le H_{\mathrm{lift}}^{1/(20k)},\\
 \|p/H_{\mathrm{lift}}-\psi(v)\|_2
 &\le 2H_{\mathrm{lift}}^{-4D-1}.
\end{align*}
The factor two allows for a nonclosed $Z$.

For a fixed map and subcube consider the rows
\[
 \mathscr V(p)=\big((p_I/H_{\mathrm{lift}})^\nu\big)_{|\nu|_1\le D}
         \in\R^\ell,\qquad \ell=\binom{D+j}{j}.
\]
At one common point of the subcube, expand the monomials composed
with the chart through order $r_{\mathrm{Tay}}-1$. Taylor's theorem
and $\alpha_{\mathrm{cut}}r_{\mathrm{Tay}}=4D$ put each image row
within $O_d(H_{\mathrm{lift}}^{-4D})$ of the span of the coefficient
vectors. The monomials are uniformly Lipschitz on the bounded
cube, so the estimate holds for $\mathscr V(p)$ as well.
By \eqref{eq:three-degree} the coefficient vectors number at most
\[
 \binom{r_{\mathrm{Tay}}+u-1}{u}
 \le \binom{r_{\mathrm{Tay}}+j-2}{j-1}\le \ell/2 .
\]
By multilinearity every nonzero term in the determinant of
$\ell$ rows contains at least $\ell/2$ error rows. All other
rows are bounded. Multiplying column $\nu$ by
$H_{\mathrm{lift}}^{|\nu|_1}$ thus gives
\[
 \left|\det(p_{h,I}^\nu)_{h,\nu}\right|
 \ll_d H_{\mathrm{lift}}^{D\ell}
       (H_{\mathrm{lift}}^{-4D})^{\ell/2}
 =H_{\mathrm{lift}}^{-D\ell}<1
\]
for sufficiently large $H_{\mathrm{lift}}$. Integrality forces
every such minor to vanish.

Hence the scaled rows have rank $b<\ell$, also for fewer than
$\ell$ rows. For a nonempty family choose $b$ independent rows,
$b$ columns giving a nonzero minor and one more column. The signed
maximal minors, extended by zeros on unused columns, give
\[
 0\ne(c_\nu)_\nu\in\Z^\ell,\qquad
 \max_\nu|c_\nu|\le\ell!H_{\mathrm{lift}}^{D\ell},\qquad
 Q(p_I)=\sum_\nu c_\nu p_I^\nu=0 .
\]
Indeed the selected rows span the row space. Summation over the
charts and cubes proves the lemma.
\end{proof}

With representatives $\omega\in(0,1)$ and $\theta\in[0,1)^d$,
the lift and its linear projection are
\[
 p=(n,\lfloor\theta+n\omega\rfloor)
   \in[-H_{\mathrm{lift}},H_{\mathrm{lift}}]^k\cap\Z^k,
 \qquad \pi_\omega(x,y)=\omega x-y .
\]
Here $n\in[-L_{\mathrm{orb}},L_{\mathrm{orb}}]^d\cap\Z^d$.
The map $n\mapsto p$ is injective and
$\theta+\pi_\omega p=\{\theta+n\omega\}$. We keep the bound on
$n$ throughout, even when counting inside larger algebraic sets.

For $0\le j\le k$ consider connected components $V$ of sets
\begin{equation}\label{eq:count-V}
 F_1=\cdots=F_{k-j}=0,\qquad
 \Delta_J=\det\partial_J F\ne0 ,
\end{equation}
where $J$ consists of $k-j$ coordinate indices and $F=(F_s)$
is a list of integer polynomials of degree at most $D$
and height at most $H_{\mathrm{lift}}^{\Const_1}$. Choose $\Const_1=\Const_1(d)$
to include all polynomials from Lemma~\ref{lem:count-cut} and their
partial derivatives through order $D$. Such a
choice is uniform because differentiation increases the height
by a factor bounded in terms of the degree.

The empty system has determinant one and gives $\R^k$.
The implicit function theorem gives each component the structure
of a real analytic manifold of dimension $j$, with free local
coordinates $I=J^c$. The number and semialgebraic complexity of
the components are bounded in terms of $d$ alone, regardless
of the coefficients. Coordinate changes used in counting will
always be undone before making another cut.

Let $B\ge2$ bound the complexity of the set tested against the orbit.
On a component $V$ of positive dimension $j$, a \emph{cut} covers
integer points within $H_{\mathrm{lift}}^{-4D}$ of a specified
semialgebraic set of dimension at most $j-1$ and complexity at most
$\Const B^\Const$. Since the points lie in
$[-H_{\mathrm{lift}},H_{\mathrm{lift}}]^k$, restricting the specified
set to $[-2H_{\mathrm{lift}},2H_{\mathrm{lift}}]^k$ does not affect
the distance test.

Apply Lemma~\ref{lem:count-cut} with the free coordinates
$I=J^c$. At a zero of $Q(x_I)$ choose a multi-index $\beta$
of least order with $\partial^\beta Q\ne0$ there and $i$ with
$\beta_i>0$. Then
\[
 1\le|\beta|_1\le D,\qquad
 Q_{\mathrm{cut}}=\partial^{\beta-e_i}Q=0,\qquad
 \partial_i Q_{\mathrm{cut}}=\partial^\beta Q\ne0
\]
at the point, including $Q_{\mathrm{cut}}=Q$ at a simple zero.
Since $\partial_J Q_{\mathrm{cut}}=0$,
\[
 \det\partial_{J\cup\{i\}}(F,Q_{\mathrm{cut}})
 =\pm\Delta_J\partial_i Q_{\mathrm{cut}}\ne0 .
\]
Each new component meeting $V$ lies in $V$ by connectedness
and nonvanishing of $\Delta_J$. All equations come directly from
the determinant estimate in the original coordinates, preserving
the degree and height bounds.

Taking all derivatives and connected components yields at most
$\Const B^\Const H_{\mathrm{lift}}^{1/(20k)}$ manifolds of
dimension $j-1$ as in \eqref{eq:count-V}. A single cut suffices for
a union of boundedly many lower-dimensional sets.

\subsection{The visit bound}

\begin{lemma}[Orbit count]\label{lem:three-count}
There are positive integers $R_{\mathrm{dio}},T_{\mathrm{dio}},\Const_0$ and a
constant $\Const$ depending only on $d$ with the following property.
For each $\varepsilon>0$ one can choose $0<c<1$ so that the compact
set of frequencies given by
\begin{align}
 \|q\omega\|_{\T}&\ge c q^{-101/100} &&(q\in\N),\notag\\
 |P(\omega)|&\ge c(1+\operatorname{ht}(P))^{-T_{\mathrm{dio}}}
       &&(0\ne P\in\Z[X],\ \deg P\le R_{\mathrm{dio}})\label{eq:three-dio}
\end{align}
has complement of measure less than $\varepsilon$ in $(0,1)$.
For any fixed family $\mathcal A$ satisfying \eqref{eq:three-span}
there is a threshold $L_*=L_*(d,c,\mathcal A)$ uniform over
all retained $\omega$. For $L_{\mathrm{orb}}\ge L_*$, $\theta\in\R^d$
and $B\ge2$ let $S\subset[0,1]^d$ be semialgebraic of complexity
at most $B$. Impose two conditions on $S$.
\begin{enumerate}
\item It contains no straight segment of length at least $L_{\mathrm{orb}}^{-\Const_0}$.
\item It contains no real arc of diameter at least
$L_{\mathrm{orb}}^{-\Const_0}$ on an
irreducible complex algebraic curve of degree at most $D'_*$ on
which $z\mapsto Az$ is constant for some $A\in\mathcal A$.
\end{enumerate}
Then
\begin{equation}\label{eq:joint-count}
 \#\{n\in[-L_{\mathrm{orb}},L_{\mathrm{orb}}]^d\cap\Z^d:\{\theta+n\omega\}\in S\}
       \le \Const B^\Const L_{\mathrm{orb}}^{9/10}.
\end{equation}
For $d=3$ every fiber of $A$ is a complex line, so any such real
arc is a segment. Hence the first condition suffices and one may
use the coordinate pair projections with $L_*=L_*(d,c)$.
The estimate also holds after translating both the unit
cube and the orbit by a fixed $i\vartheta$, $\vartheta\in\R^d$,
measuring complexity in the real coordinates of the slice.
\end{lemma}

\begin{proof}
We first choose the arithmetic degree. For $F$ in
\eqref{eq:count-V} and $w=(u,\widetilde u)$ consider
\begin{align*}
 W(F,p)&=\{w:\|w\|_2=1,\ F(p+\xi w)\equiv0\text{ in }\xi\},\\
 E_i(F,p)&=\{\widetilde u_i/u_i:w\in W(F,p),\ 16d\,u_i^2\ge1\}.
\end{align*}
Apply quantifier elimination to $E_i(F,p)$, keeping $p$ and the
coefficients of $F$ free. By \eqref{eq:three-degree} the number
of parameters is bounded in terms of $d$. Take $R_{\mathrm{dio}}\ge3$
at least the maximum degree of all resulting integer sign tests
over all dimensions and indices.

After specialization at an integer lift $p$, discard identically
zero tests, whose signs are fixed. The remaining polynomials satisfy
\[
 0\ne P\in\Z[X],\qquad \deg P\le R_{\mathrm{dio}},\qquad
 \operatorname{ht}(P)\le H_{\mathrm{lift}}^{O_d(1)}
\]
by the input height bounds. Take
$T_{\mathrm{dio}}=R_{\mathrm{dio}}(R_{\mathrm{dio}}+4)$.
For $l\ge0$ there are $O_d(2^{(R_{\mathrm{dio}}+1)l})$
polynomials in the range $2^l\le\operatorname{ht}(P)<2^{l+1}$.
Constants exclude nothing. Since the leading coefficient has
modulus at least one, factorization gives
\[
 |P(\omega)|<c\,2^{-lT_{\mathrm{dio}}}
 \ \Longrightarrow\
 \min_{P(\zeta)=0}|\omega-\zeta|
 \le(c\,2^{-lT_{\mathrm{dio}}})^{1/R_{\mathrm{dio}}}
 \qquad(\deg P>0).
\]
As $R_{\mathrm{dio}}+1-T_{\mathrm{dio}}/R_{\mathrm{dio}}=-3$,
the measure excluded by \eqref{eq:three-dio} is at most
\[
 2c\sum_{q\ge1}q^{-101/100}
 +\Const c^{1/R_{\mathrm{dio}}}\sum_{l\ge0}2^{-3l}
 <\varepsilon
\]
for sufficiently small $c=c(d,\varepsilon)>0$. The closed
conditions at $q=1$ keep the retained frequencies in $[c,1-c]$,
proving compactness.

Throughout the proof a set of bounded complexity has complexity
bounded in terms of $d$ alone, uniformly in the coefficients.

\paragraph{Coordinates from two successive convergents.}

By periodicity we may take $\theta\in[0,1)^d$ and count the lifted
points $p=(n,m)$ with $m=\lfloor\theta+n\omega\rfloor$ and
$\theta+\pi_\omega p\in S$, which in particular satisfy
$|n_i|\le L_{\mathrm{orb}}$ and $|\omega n_i-m_i|\le1$. Since
\eqref{eq:three-dio} forces $\omega$ to be irrational, there exist
consecutive convergents $p_1/q_1, p_2/q_2$ of $\omega$ satisfying
$q_1\le\sqrt{L_{\mathrm{orb}}}<q_2$.
The identity $q_1p_2-q_2p_1=\pm1$ yields the unimodular substitution
\begin{equation}\label{eq:three-basis}
 n=q_1 a+q_2 b,\qquad m=p_1 a+p_2 b,\qquad
 \pi_\omega p=\alpha_1(a+t b),\quad
 \alpha_i=q_i\omega-p_i,\quad t=\alpha_2/\alpha_1.
\end{equation}
The continued fraction inequalities and \eqref{eq:three-dio} give
$|\alpha_2|<|\alpha_1|<1/q_2$,
$|\alpha_1|\ge c q_1^{-101/100}$ and
$q_2\le c^{-1}L_{\mathrm{orb}}^{101/200}$. Inverting the substitution
and using $|\omega n_i-m_i|\le1$ gives
\[
 |a_i|\le q_2+L_{\mathrm{orb}}|\alpha_2|,\qquad
 |b_i|\le q_1+L_{\mathrm{orb}}|\alpha_1|,\qquad
 \|a\|_\infty,\|b\|_\infty\le M_{\mathrm{lat}}=\lceil L_{\mathrm{orb}}^{253/500}\rceil
\]
once $L_{\mathrm{orb}}$ is large in terms of $c$, since
$L_{\mathrm{orb}}|\alpha_i|<\sqrt{L_{\mathrm{orb}}}$ and
$101/200<253/500$. We use the original coordinates for cuts
and either coordinate system on $V$.
The change and its inverse have entries $H_{\mathrm{lift}}^{O_d(1)}$ and preserve
bounded complexity. Denote by $\Pi_s$ the map $(a,b)\mapsto a+s b$.

\paragraph{The absence of lines in the lift.}
Start with $V=\R^k$ and the empty system. On each component
of dimension $j\ge1$ we have
\[
 A_V=\{x\in V:\theta+\pi_\omega x\in S\},\qquad
 \dim\partial_V A_V\le j-1,\qquad
 \operatorname{complexity}(\partial_V A_V)\le\Const B^\Const .
\]
Reserve the lifts within $H_{\mathrm{lift}}^{-4D}$ of $\partial_V A_V$
for a cut. For every remaining $p\in A_V$ the set
$V\cap B(p,H_{\mathrm{lift}}^{-4D})$ misses the relative boundary.
Its intersection with $A_V$ is relatively open and closed, hence
contains the whole component of $p$.

No remaining integer point $p$ lies on an affine line germ in $V$,
meaning an open straight segment through $p$. In fact, a line germ
is equivalent to the existence of a real unit vector
$w=(u,\widetilde u)$ in the original coordinates with
\[
                 F_i(p+\xi w)\equiv0\qquad(1\le i\le k-j).
\]
Necessity follows by polynomial uniqueness and sufficiency
from $\Delta_J(p)\ne0$. Suppose $W(F,p)$ is nonempty. For any
$w\in W(F,p)$ the reverse triangle inequality gives
\[
 \|u\|_2\le1/3
 \quad\Longrightarrow\quad
 \|\pi_\omega w\|_2\ge\|\widetilde u\|_2-\|u\|_2
 \ge(\sqrt8-1)/3.
\]
Otherwise some $i$ satisfies $16d\,u_i^2\ge1$. The compact
nonempty set $E_i(F,p)$ has a maximum $\zeta$. At $\zeta$ some
nonzero sign test $P$ must vanish, since otherwise all signs
would persist on a neighborhood of $\zeta$.

As $\omega,\zeta\in[-4\sqrt d,4\sqrt d]$, the degree and height
bounds give $\sup_{|x|\le4\sqrt d}|P'(x)|\le H_{\mathrm{lift}}^{O_d(1)}$.
Thus \eqref{eq:three-dio} and the mean value theorem yield
\begin{align*}
 H_{\mathrm{lift}}^{-O_d(1)}
 &\le |P(\omega)-P(\zeta)|
 \le H_{\mathrm{lift}}^{O_d(1)}|\omega-\zeta|,\\
 \|\pi_\omega w\|_2
 &\ge |u_i|\,|\omega-\zeta|
 \ge |\omega-\zeta|/(4\sqrt d)
 \ge H_{\mathrm{lift}}^{-O_d(1)}
\end{align*}
for a direction attaining $\zeta$.

In either case choose such a $w$. By integrality in \eqref{eq:count-V}
we have $|\Delta_J(p)|\ge1$. For some $a_*=a_*(d)\ge4D$
we have
\begin{align*}
 \sup_{B(p,1)}\|\nabla\Delta_J\|_2&\le H_{\mathrm{lift}}^{a_*},\\
 |\Delta_J(p+\xi w)|&\ge1-|\xi|H_{\mathrm{lift}}^{a_*}\ge1/2
 \qquad (|\xi|\le H_{\mathrm{lift}}^{-a_*}/2).
\end{align*}
The segment belongs to $A_V$ by connectedness. Its projection
into $S$ has length at least $H_{\mathrm{lift}}^{-O_d(1)}$,
contrary to the first hypothesis for $\Const_0$ large enough.

The locus $W(F,p)\ne\varnothing$ is relatively closed in $V$
by the polynomial characterization and compactness of the unit
sphere. Thus the absence of line germs persists near each
remaining lift.

\paragraph{Counting in dimensions one and two.}
We recall Jarn\'ik's convex-arc argument. Let $Y$ be a set of
dimension at most one and bounded semialgebraic complexity in
$[-M_{\mathrm{lat}},M_{\mathrm{lat}}]^k$, $M_{\mathrm{lat}}\ge2$.
We count only integer points without affine line germs in $Y$.
Cylindrical decomposition gives boundedly many point cells and
graphs over open coordinate intervals, with possible endpoints
among the point cells.

Subdivide the smooth algebraic branches according to the signs
of the second derivatives, using fixed-dimensional quantifier
elimination. Each dependent coordinate is affine, strictly convex
or strictly concave. An affine graph contributes nothing.
Otherwise projecting to the independent coordinate and one
nonlinear coordinate gives an injective strictly convex or
concave plane graph.

Order the integer points by the first coordinate. The consecutive
chord vectors $v_h\in\Z^2$ are distinct since their slopes are
strictly monotone. The second coordinate changes monotonicity
at most once. Consequently
\begin{align*}
 \sum_h\|v_h\|_2
 &\le 2M_{\mathrm{lat}}+4M_{\mathrm{lat}},\\
 \#\{h:\|v_h\|_2>M_{\mathrm{lat}}^{1/3}\}
 &\le 6M_{\mathrm{lat}}^{2/3},\\
 \#\{h:\|v_h\|_2\le M_{\mathrm{lat}}^{1/3}\}
 &\le(2M_{\mathrm{lat}}^{1/3}+1)^2.
\end{align*}
Hence $Y$ contributes $O_d(M_{\mathrm{lat}}^{2/3})$ points
in any ambient dimension at most $k$.

For $j=1,2$ choose $j$ coordinates in \eqref{eq:three-basis}
with independent differentials on $V$. The boundedly many choices
give an open semialgebraic cover of bounded complexity. On each
piece fix the first $j-1$ chosen coordinates at integer values.
The fibers have dimension one and bounded complexity. Clipping
to the lattice box preserves the degree bounds and cannot create
a line germ. The resulting count is
\[
 O_d(M_{\mathrm{lat}}^{j-1})\,O_d(M_{\mathrm{lat}}^{2/3})
 =O_d(M_{\mathrm{lat}}^{j-1+2/3}).
\]

\paragraph{Ranks of the projection.}
Suppose $j\ge3$ and some lift remains outside the cut. Define
\[
 r_0=\min\{3,\max_{z\in V,\,s\in\R}
                    \operatorname{rank}(\Pi_s|_{T_zV})\}.
\]
Since $(\Pi_0,\Pi_1)$ is injective on the ambient space,
\[
 j\le\operatorname{rank}(\Pi_0|_{T_zV})
     +\operatorname{rank}(\Pi_1|_{T_zV})\quad(z\in V),
 \qquad r_0\ge2.
\]
At a point and parameter of rank at least $r_0$ choose $r_0$
rows of $\dd\Pi_s$ independent modulo the rows of $\dd F$.
Complete to a basis with coordinate rows $\dd w$, where $w$
lists $j-r_0$ auxiliary coordinates. Fix the rows on $V$.
Permuting $a,b$ simultaneously, we have
\[
 x_i=a_i+s b_i\quad(1\le i\le r_0),\qquad
 \Delta_s=\det\dd_{a,b}(F,x_1,\ldots,x_{r_0},w)
          =\sum_{h=0}^{r_0}\delta_h(a,b)s^h .
\]
Reserve the common zero set of the $\delta_h$ for the cut.
The set has bounded complexity and dimension less than $j$ by
the identity theorem on the connected real analytic manifold
$V$, since one coefficient is nonzero at the chosen point.

At any remaining integer lift, composition of $F$ with the
integral change \eqref{eq:three-basis} gives
$\Delta_s\in\Z[s]\setminus\{0\}$ of height
$H_{\mathrm{lift}}^{O_d(1)}$. Consider
\[
 P(X)=\sum_{h=0}^{r_0}\delta_h(a,b)
         (q_2X-p_2)^h(q_1X-p_1)^{r_0-h}.
\]
Unimodularity makes the fractional linear substitution
nonconstant, so $P\ne0$. As $\deg P\le3\le R_{\mathrm{dio}}$
and $\operatorname{ht}(P)\le H_{\mathrm{lift}}^{O_d(1)}$,
\eqref{eq:three-dio} gives
\[
 |\Delta_t|\ge|\alpha_1^{r_0}\Delta_t|=|P(\omega)|
 \ge H_{\mathrm{lift}}^{-O_d(1)}
\]
since $|\alpha_1|\le1$.

Fix one remaining point $p$. For the selected coordinate projection
$Q:\R^d\to\R^{r_0}$ let
\[
                 G(a,b)=(F(a,b),Q\Pi_t(a,b),w).
\]
Denote the new coordinates of the original point $p$ by $\widehat p$.
The adjugate formula, the lower bound on $|\Delta_t|$ and the
coefficient bounds give a common upper bound
$\Const_{\mathrm{map}}=H_{\mathrm{lift}}^{O_d(1)}\ge1$ for
$\|(\dd G(\widehat p))^{-1}\|$ and the norm of $\dd^2G$ on
$B(\widehat p,1)$. For $\|y-G(\widehat p)\|_2\le
(8\Const_{\mathrm{map}}^3)^{-1}$ the map
\[
        z\longmapsto z+(\dd G(\widehat p))^{-1}(y-G(z))
\]
moves the center by at most half the radius of the closed ball of
radius $(4\Const_{\mathrm{map}}^2)^{-1}$ about $\widehat p$ and
has Lipschitz constant at most $1/4$ there. The Banach fixed point
theorem yields a unique preimage in the ball, within
$2\Const_{\mathrm{map}}\|y-G(\widehat p)\|_2$ of $\widehat p$.
The differential of $G$ stays invertible by the contraction bound,
so the analytic inverse function theorem makes the branch analytic.

Reducing the target radius by a further power of $H_{\mathrm{lift}}$
absorbs the norm of \eqref{eq:three-basis} and the derivative bound
for $\Delta_J$. The original coordinates then stay within
$H_{\mathrm{lift}}^{-4D}$ of $p$ with $\Delta_J\ne0$. At $F=0$
and fixed $w=w(\widehat p)$ the branch yields a connected patch in
$A_V$ over a ball of radius $H_{\mathrm{lift}}^{-O_d(1)}$ in
the selected output coordinates.

\paragraph{Three independent output coordinates.}
Suppose $r_0=3$. In either dimension we
replace the three selected coordinate rows by two rows from a
single $A\in\mathcal A$ and a third linear form. Only the original coordinate rows require the arithmetic
bound \eqref{eq:three-dio} on the minor.

In the new coordinates consider
\[
 T_{\mathrm{ker}}=\ker\dd F(\widehat p)\cap\ker\dd w,\qquad
 T_{\mathrm{im}}=\Pi_t T_{\mathrm{ker}} .
\]
By invertibility of $\dd G(\widehat p)$ both spaces have
dimension three and $Q|_{T_{\mathrm{im}}}$ is an isomorphism.
For every orthonormal three-frame $U$ some $AU$ has rank two.
Indeed otherwise all two-forms in \eqref{eq:three-span} vanish
on the frame, contradicting the spanning property.

By continuity of the smaller singular value $\sigma_2$ and
compactness of the space of frames,
\[
 \gamma_{\mathcal A}
 =\min_{U^{\mathsf t}U=\mathrm{Id}_3}
       \max_{A\in\mathcal A}\sigma_2(AU)>0 .
\]
Fix an isometry $U_{\mathrm{fr}}:\R^3\to T_{\mathrm{im}}$ and a
maximizer $A$ for $U_{\mathrm{fr}}$. Let $\ell$ be the inner
product with a unit vector in $\ker A\cap T_{\mathrm{im}}$. Then
\[
       Q'z=(Az,\ell z),\qquad
       |\det(Q'U_{\mathrm{fr}})|\ge\gamma_{\mathcal A}^2,\qquad
       \|Q'\|\le1+\max_{A\in\mathcal A}\|A\|.
\]
Indeed the third row of $Q'U_{\mathrm{fr}}$ is a unit vector
orthogonal to the first two. Completing a basis of $T_{\mathrm{ker}}$
to an ambient basis and expanding along the first three columns
cancels the factor from $\Pi_t:T_{\mathrm{ker}}\to T_{\mathrm{im}}$,
giving
\[
 \frac{|\det\dd(F,Q'\Pi_t,w)(\widehat p)|}
      {|\det\dd(F,Q\Pi_t,w)(\widehat p)|}
 =\frac{|\det(Q'U_{\mathrm{fr}})|}{|\det(QU_{\mathrm{fr}})|}
 \ge\gamma_{\mathcal A}^2
\]
since $|\det(QU_{\mathrm{fr}})|\le1$. The contraction estimate
for $(F,Q'\Pi_t,w)$ therefore produces a ball of radius
$H_{\mathrm{lift}}^{-O_d(1)}$ once $L_*$ absorbs the fixed
constants of $\mathcal A$.

On the new patch fix $A\Pi_t$ and $w$ and vary $\ell\Pi_t$
over a central closed interval of half the radius. The $j-1$
affine constraints together with $F=0$ have independent
differentials at $\widehat p$. The complex implicit function
theorem gives a smooth curve germ. The identity theorem keeps
the path on its unique irreducible component $C_{\mathrm{arc}}$.

For $\rho=\theta+\alpha_1\Pi_t$ the image is nonconstant by
variation of $\ell\Pi_t$. Its Zariski closure is an irreducible
curve and
\[
 \deg\overline{\rho(C_{\mathrm{arc}})}^{\,\mathrm{Zar}}
 \le\deg C_{\mathrm{arc}}\le D^{k-j}\le D'_* .
\]
Indeed Chevalley's constructibility theorem leaves at most
finitely many points of the closure outside the image. A generic
hyperplane section thus consists of distinct image points lifting
to distinct points of one hyperplane section of $C_{\mathrm{arc}}$.
The second bound follows from the affine B\'ezout inequality for
components of the expected dimension.

The image closure lies in the fiber $Az=A(\theta+\pi_\omega p)$.
Along the projected path $z=\rho(a,b)$,
\[
 \ell z=\ell\theta+\alpha_1\ell\Pi_t(a,b),\qquad
 |\alpha_1|\ge c L_{\mathrm{orb}}^{-101/200}.
\]
Thus the path is injective with nonvanishing derivative. Since
$\|\ell\|=1$, the resulting real arc in $S$ has diameter at
least $H_{\mathrm{lift}}^{-O_d(1)}$, contrary to the second
hypothesis.

\paragraph{Rank two and spatial curvature.}
If $r_0=2$, the rank of $\Pi_s|_V$ is at most two for
\emph{every} real $s$. Near $(t,\widehat p)$ we may adjoin $s$
as a coordinate and use
\[
        (s,x_1,x_2,w),\qquad x_i=a_i+s b_i\quad(i=1,2)
\]
on $\R\times V$. The other output coordinates are independent of
$w$ locally, since their differentials at fixed $s$ lie in the
span of $\dd x_1,\dd x_2$. Thus on a product neighborhood
\begin{equation}\label{eq:three-graph}
         a_l+s b_l=\varphi_l(s,x_1,x_2)\qquad(3\le l\le d)
\end{equation}
with real analytic $\varphi_l$. Only a local joint parametrization is needed.

At $s=t$ and $w=w(\widehat p)$ the local inverse
of $(F,x_1,x_2,w)$ extends the graph over the full disk
of radius $H_{\mathrm{lift}}^{-O_d(1)}$, whose image under
$\theta+\alpha_1\Pi_t$ lies in $S$.

We show that for at least one of the finitely many scalar functions
\[
        \varphi=\varphi_l\ (3\le l\le d)\quad\text{or}\quad
        \varphi=\varphi_l+\varphi_{l'}\ (3\le l<l'\le d)
\]
the spatial Hessian $H_x=\dd_x^2 \varphi$ is nonsingular somewhere
arbitrarily close to the center at $s=t$. Otherwise all the
individual Hessians and their pairwise sums have zero determinant
on a smaller disk. Wherever one Hessian has rank one, all the
Hessians have a common kernel direction. Indeed, two rank-one
symmetric matrices with different kernels have an invertible sum,
as follows by writing each as a nonzero multiple of
$\xi\xi^{\mathsf t}$.

If all the Hessians vanish identically, the graph is affine.
In the other case take a rank-one point arbitrarily near the
center and a component $f=\varphi_l(t,\cdot)$ of rank-one Hessian
there. Interchange the variables if necessary to have
$f_{11}\ne0$ on a neighborhood. In the coordinates
$z=f_1(x_1,x_2)$, $y=x_2$, the derivative of $f_2$ in $y$ at
fixed $z$ equals $f_{22}-f_{12}^2/f_{11}=0$. Hence $f_2=g(z)$
locally and
\[
       \left.\frac{\partial x_1}{\partial y}\right|_z
         =-\frac{f_{12}}{f_{11}}=-g'(z).
\]
Each level of $z$ is locally a line with constant direction
$v=(-g'(z),1)$ in the common kernel. Along the line,
\[
 \frac{\dd^2}{\dd h^2}\varphi_l(t,x+hv)
 =v^{\mathsf t}\dd_x^2\varphi_l(t,x+hv)v=0
 \qquad(3\le l\le d).
\]
The real analytic identity theorem on the fixed-$w$ graph
extends the affine identities to the entire chord.

A rank-one point in the central half yields a closed subsegment
of length at least half the disk radius. For an affine graph use
a central chord. Scaling by $\alpha_1$ and translating by $\theta$
produces a segment in $S$ of length at least $H_{\mathrm{lift}}^{-O_d(1)}$,
contrary to the first hypothesis.

\paragraph{Rank two and the conic of velocities.}
Choose a point with $\det H_x\ne0$ at $s=t$ on the fixed-$w$
graph, close enough to the center for \eqref{eq:three-graph} to
hold and for $V$ to have no line germs near the lift.

Fix $(s,x_1,x_2)$ there and vary $w$ locally. For each resulting
$(a,b)$ we can instead hold $(a,b)$ fixed and differentiate
\eqref{eq:three-graph} in $s$ along $x_i(s)=a_i+s b_i$.
The first and second derivatives give
\begin{align}
 b_l&=\partial_s \varphi_l+b_1\partial_1 \varphi_l+b_2\partial_2 \varphi_l
                 \qquad(3\le l\le d),\label{eq:three-velocity}\\
 0&=(1,b_1,b_2)\,H_{\mathrm{vel}}\,(1,b_1,b_2)^{\mathsf t},
                  \qquad H_{\mathrm{vel}}=\dd^2_{s,x_1,x_2}\varphi .\label{eq:three-null}
\end{align}
The derivatives are evaluated at one common $(s,x_1,x_2)$
throughout the local fiber. Both identities hold in every
chart with $\Delta_s\ne0$ by the rank bound for all $s$.

Projection to $\mathbf b=(b_1,b_2)^{\mathsf t}$ has an affine
left inverse on the fiber. Indeed \eqref{eq:three-velocity}
recovers the other $b_l$ and $a=\Pi_s(a,b)-sb$ with fixed output.
The projection is thus an immersion into the zero set of the
quadratic in \eqref{eq:three-null} with nonsingular quadratic
part $H_x$. Hence $1\le j-2\le1$ and $j=3$.

For $\beta=\partial_s\nabla_x\varphi$, completing the square in
\eqref{eq:three-null} and using the Schur complement gives
\[
 (\mathbf b+H_x^{-1}\beta)^{\mathsf t}H_x
   (\mathbf b+H_x^{-1}\beta)
 =\beta^{\mathsf t}H_x^{-1}\beta-\partial_s^2\varphi
 =-\frac{\det H_{\mathrm{vel}}}{\det H_x}.
\]
If $\det H_{\mathrm{vel}}=0$, the real locus is a point or two
intersecting lines. A point cannot contain an immersed curve.
In the second case a segment away from the intersection lifts
affinely to a line germ in $V$. Thus $\det H_x\det H_{\mathrm{vel}}\ne0$
at the chosen point.

\paragraph{Integer velocities on a conic.}
If $H_{\mathrm{vel}}$ is a real symmetric $3\times3$ matrix with both
$H_{\mathrm{vel}}$ and its lower right $2\times2$ block nonsingular, then
\begin{equation}\label{eq:three-conic}
 \#\{(X,Y)\in[-M_{\mathrm{lat}},M_{\mathrm{lat}}]^2\cap\Z^2:
 (1,X,Y)H_{\mathrm{vel}}(1,X,Y)^{\mathsf t}=0\}
       \le \Const_\nu M_{\mathrm{lat}}^\nu\qquad(\nu>0).
\end{equation}
Uniformity in the coefficients is essential. With at most four
points the bound is immediate. Otherwise the evaluation matrix
of the six monomials of degree at most two at any five distinct
points has rank five. Indeed a second independent equation would
contradict B\'ezout's theorem since the nonsingular projective
conic is irreducible over $\C$.

The signed maximal minors give a proportional integral equation
of height at most $5!M_{\mathrm{lat}}^{10}$. The quadratic part
is nonzero on at least one of $(1,0),(0,1),(1,1)$. Completing
such a vector to a bounded unimodular basis gives
\begin{align*}
 A_1X^2+B_1XY+C_1Y^2+D_1X+E_1Y+F_1&=0,\qquad A_1\ne0,\\
 \Delta_{\mathrm{con}}&=B_1^2-4A_1C_1\ne0 .
\end{align*}
With $J_1=2B_1D_1-4A_1E_1$ and $K_1=D_1^2-4A_1F_1$, completion of
squares gives
\[
 (2\Delta_{\mathrm{con}} Y+J_1)^2-\Delta_{\mathrm{con}}\big[2(2A_1X+B_1Y+D_1)\big]^2
        = J_1^2-4\Delta_{\mathrm{con}} K_1\ne0.
\]
The two linear expressions give an invertible affine change
over $\R$ since $A_1\Delta_{\mathrm{con}}\ne0$. A zero right side would thus
make the conic singular. The integer points inject into solutions of
$X_{\mathrm{sq}}^2-\Delta_{\mathrm{con}} Y_{\mathrm{sq}}^2=N_1\ne0$ with all
quantities bounded in absolute value by $M_{\mathrm{lat}}^{O(1)}$.

Absorb the square part of $\Delta_{\mathrm{con}}$ into
$Y_{\mathrm{sq}}$, leaving a squarefree integer $d_1$. For $d_1=1$
apply the divisor bound to $X_{\mathrm{sq}}\pm Y_{\mathrm{sq}}$.
Otherwise divide both coordinates by their greatest common
divisor $g$. Then
\[
 g^2\mid N_1,\qquad x^2-d_1 y^2=n_1=N_1/g^2,\qquad
 \gcd(y,n_1)=\gcd(y,x^2)=1 .
\]
The primitive solution determines a residue
$z=x/y\bmod |n_1|$, with one class for $|n_1|=1$.
By the Chinese remainder theorem,
\[
 z^2\equiv d_1\pmod{|n_1|},\qquad
 \#\{z\bmod |n_1|:z^2\equiv d_1\}
 \le4\cdot 2^{\#\{p\text{ prime}:p\mid n_1\}} .
\]
Indeed $p\mid\gcd(d_1,n_1)$ implies $p\mid x$, $p\nmid y$ and
$\operatorname{ord}_p(n_1)=1$ by squarefreeness, leaving only
the root zero. For units, factoring the difference of squares
gives at most two roots at an odd prime power and four at a
power of two.

For primitive solutions $(x,y),(x',y')$ with the same $n_1,z$,
the congruences $x\equiv zy$, $x'\equiv zy'$ and $z^2\equiv d_1$
give
\[
 \frac{x+y\sqrt{d_1}}{x'+y'\sqrt{d_1}}
 =\frac{xx'-d_1yy'+(x'y-xy')\sqrt{d_1}}{n_1}
 \in\Z[\sqrt{d_1}].
\]
The quotient has norm one. For $d_1<0$ the ring contains at
most four units of norm one. For $d_1>1$ any such unit $\lambda$
with $|\lambda|>1$ satisfies
\[
 |\lambda|+|\lambda|^{-1}=|\operatorname{Tr}\lambda|\ge4,\qquad
 |\lambda|\ge2+\sqrt3
\]
since half the trace is integral. The nonzero integral product of
the two conjugates gives
\[
 M_{\mathrm{lat}}^{-O(1)}
 \le |x\pm y\sqrt{d_1}|\le M_{\mathrm{lat}}^{O(1)}.
\]
Geometric spacing up to sign gives $O(\log M_{\mathrm{lat}})$
solutions per class. Both the number of possible $g$ and
$2^{\#\{p\text{ prime}:p\mid n_1\}}$ are bounded by the number
of positive divisors $\tau(|N_1|)$. Thus the count is
\[
 \ll_1 \tau(|N_1|)^2\log M_{\mathrm{lat}}
 \ll_\eta |N_1|^{2\eta}\log M_{\mathrm{lat}}
 \ll_\nu M_{\mathrm{lat}}^\nu
\]
by the elementary divisor estimate with $\eta>0$ sufficiently
small in terms of $\nu$. The last estimate proves \eqref{eq:three-conic}.

\paragraph{One integer parameter per component.}
The nondegenerate conic was found at a real point, possibly
nonintegral. Fix the selected scalar output $\varphi$ and the
coordinates used to obtain it. In the polynomial chart
\[
       \Phi(s,a,b)=(s,F(a,b),x_1,x_2,w)
\]
the Jacobian determinant is $\Delta_s$. Wherever $\Delta_s\ne0$,
Cramer's rule gives first derivatives of the local inverse
$\Psi$ with denominator $\Delta_s$. Differentiating
$\Phi\circ\Psi=\mathrm{id}$ again gives
\[
 \dd^2\Psi[\xi,\eta]=
 -(\dd\Phi)^{-1}\dd^2\Phi[\dd\Psi\,\xi,\dd\Psi\,\eta].
\]
Since the selected output is polynomial in $(s,a,b)$ before
composition with $\Psi$, every entry of $H_{\mathrm{vel}}$
has denominator dividing $\Delta_s^3$ in source coordinates.
Hence
\[
       P(a,b,s)=\Delta_s^{16}\det H_x\det H_{\mathrm{vel}}
\]
extends to a polynomial of bounded degree. The product of the
determinants has denominator dividing $\Delta_s^{3(2+3)}$,
so $P$ vanishes wherever the chart fails.

At the chosen point $P$ is nonzero for $s=t$, so it is also
nonzero for some $s_0\in\{0,\ldots,\deg_s P\}$. Fix $s_0$ on
all of $V$. By connectedness and real analyticity the zero set
of $P(\cdot,\cdot,s_0)$ in $V$ has dimension at most two and
bounded complexity. Reserve the zero set for the cut. On the
complement both Hessians are nonsingular in every local chart
of the selected type. No continuation of a branch from $t$ to
$s_0$ is required.

\paragraph{Counting the base and the fibers.}
At $s_0$ the selected outputs $x=(x_1,x_2)$ and $\varphi$ of
integer points are integers of size $O_d(M_{\mathrm{lat}})$.
Cover the open set $P(\cdot,\cdot,s_0)\ne0$ by the three conditions
$u^{\mathsf t}H_xu\ne0$ with $u=(1,0),(0,1),(1,1)$.
Complete $u$ to a bounded unimodular basis $(u,\widetilde u)$.
In the coordinates $x=\xi u+\eta\widetilde u$ there are
$O_d(M_{\mathrm{lat}})$ integer choices of $\eta$.

For fixed $\eta$ the image in the $(\xi,\varphi)$ plane has
bounded semialgebraic complexity by quantifier elimination.
Second countability of the source and local independence of
$\varphi$ from $w$ give a countable covering by graphs over
intervals in $\xi$. On each graph
\[
 \partial_\xi^2\varphi=u^{\mathsf t}H_xu\ne0 .
\]
Thus each graph meets every line in at most two points.
The image contains no segment and has dimension at most one.
Jarn\'ik's convex-arc bound on the required box yields
\[
 \#\{(\xi,\varphi)\text{ integral at fixed }\eta\}
 \ll_d M_{\mathrm{lat}}^{2/3},\qquad
 \#\{\text{bases }x\}\ll_d M_{\mathrm{lat}}^{5/3}.
\]

For fixed $x$ the fiber in the selected open subset of $V$
has boundedly many connected components. The product charts
allow $s$ to vary. As \eqref{eq:three-graph} is independent
of $w$, the outputs and their first and second derivatives
are locally constant along the fiber. On overlaps the derivatives
agree by uniqueness of the local inverse.

Each connected component therefore gives one conic
\eqref{eq:three-null} with both determinants nonzero. By
\eqref{eq:three-velocity} the pair $(b_1,b_2)$ determines the
remaining $b_l$, hence $a=\Pi_{s_0}(a,b)-s_0 b$. Applying
\eqref{eq:three-conic} with $\nu=1/100$ gives
\[
 \#\{\text{remaining lifts in }V\}
 \ll_d M_{\mathrm{lat}}^{5/3} M_{\mathrm{lat}}^{1/100}.
\]

\paragraph{Conclusion of the count.}
On each positive-dimensional component make one cut on the
union of the relative boundary and all sets reserved by the
rank tests. Return to the original coordinates before applying
Lemma~\ref{lem:count-cut}. The union has dimension at most $j-1$
and complexity at most $\Const B^\Const$ because the rank tests
contribute boundedly many sets of bounded complexity. The
coefficients of the tests need no height bound. Only the new
integer polynomials from the cut enter the child equations.

Outside the cut only dimensions one, two and three can contribute.
A zero-dimensional connected component contributes at most one
point. Starting at $V=\R^k$, each branch has at most $k$ cuts,
so the total number of components is bounded by
\[
 \sum_{i=0}^k
   \big(\Const B^\Const H_{\mathrm{lift}}^{1/(20k)}\big)^i
 \le \Const' B^{\Const'} H_{\mathrm{lift}}^{1/20}.
\]
All powers in the lower bounds for the projected
segments and arcs depend only on $d$. Choose $\Const_0$ larger
than those powers, increasing $L_*$ to absorb the constants.
The total is bounded by
\begin{align*}
 \Const B^\Const H_{\mathrm{lift}}^{1/20} M_{\mathrm{lat}}^{5/3+1/100}
 &\le \Const' B^{\Const'} L_{\mathrm{orb}}^{9/10},\\
 \frac1{20}+\frac{253}{500}\left(\frac53+\frac1{100}\right)
 &=\frac{134759}{150000}<\frac9{10}.
\end{align*}
A common imaginary translation preserves the degree and diameter
of the test arcs, the constancy of $Az$ and the length of every
segment, proving the assertion for imaginary translates as well.
\end{proof}

\section{Transverse sections and uniform sublevel bounds}\label{sec:families}

Choose $\Omega_*$ by Lemma~\ref{lem:three-count} with frequency
loss less than $\varepsilon/4$. The arithmetic tests
\eqref{eq:three-dio} are independent of the projection family
$\mathcal A$. We use two translation-invariant families of complex
test curves.
\begin{enumerate}
\item all lines $z=z^0+t p$ with $t\in\C$ and $p\in\R^d$
a unit vector,
\item for $d=4$, all irreducible algebraic curves of degree at
most $D'_*$ in a plane $Az=b$ with $A\in\mathcal A$, $b\in\C^2$.
\end{enumerate}
The degree $D'_*$ is fixed by \eqref{eq:three-degree}. On lines
the potential sum $W$ can be constant, which accounts for the
second-order return determinant in Lemma~\ref{lem:return}.
In four dimensions we choose $\mathcal A$ satisfying
\eqref{eq:three-span} so that $W$ alone controls sublevels on
every curve of the second kind. We call these section curves.

\subsection{Variation on generic sections}

We use cell decomposition and polynomial boundedness in
$\R_{\mathrm{an}}$ as in van den Dries and Miller~\cite[Sections~2 and~4]{DM}.
A function analytic near a compact real box is definable on
the box. Definability is preserved under quantification, Boolean
operations and bounded suprema and infima.

By cell decomposition, the number of connected components of a
fiber in a fixed definable family is uniformly bounded. If the
projection of a definable relation has interior, definable choice
and $C^3$ cell decomposition give a $C^3$ section over a nonempty
open subset. For a positive definable function $g_{\mathrm{def}}$
near $0^+$ we shall use the implication
\[
 1/g_{\mathrm{def}}(1/t)\le \Const t^A\quad(t\gg1)
 \quad\Longrightarrow\quad
 g_{\mathrm{def}}(s)\ge \Const^{-1}s^A\quad(0<s\ll_{g_{\mathrm{def}}}1),
\]
where the first inequality holds for some $A>0$ by polynomial
boundedness.

Fix, in terms of $v$ alone, a bounded open complex rectangle
$Q_{\mathrm{an}}$ containing $[0,2]$ whose closure lies in a strip
of holomorphy of $v$.

\begin{lemma}[Transverse planes]\label{lem:web}
For $d=4$ an open dense set of real rank-two matrices $A$
with complement of measure zero has the following property.
In $Q_{\mathrm{an}}^4$ there is no germ
of a complex algebraic curve of degree at most $D'_*$ on which both
$Az$ and $W(z)$ are constant. A finite family of such matrices
can be chosen to satisfy \eqref{eq:three-span}, together with
any finite list of open dense conditions on the individual matrices.
\end{lemma}

\begin{proof}
Finite Fourier support permits a direct comparison of exponentials.
For infinite support we vary the plane and derive a differential
equation incompatible with infinitely many harmonics.

\paragraph{Finite Fourier support.}
Let $X$ be the compact normalization of the projective closure
of the irreducible curve containing the germ and let $K_X$ be
its meromorphic function field. For $f_j\in K_X$ with
$f_i-f_j\notin\C$ for $i\ne j$, the germs $\exp(f_j)$ off the
poles are linearly independent over $K_X$. In fact, normalizing
a shortest relation by its first term and differentiating gives
\[
 1+\sum_{j>1}h_j\ee^{f_j-f_1}=0,\qquad
 \sum_{j>1}\big(\dd h_j+h_j\dd(f_j-f_1)\big)\ee^{f_j-f_1}=0 .
\]
Dividing by a nonzero meromorphic differential and using
minimality, we obtain $\dd h_j/h_j=-\dd(f_j-f_1)$ for $j>1$.
By compactness $f_j-f_1$ has a pole. There the right side has
pole order at least two whereas the logarithmic differential
has at most a simple pole.

Apply the independence to the exponents $2\pi\mathrm i k z_i$
modulo constants, using $z_i\in K_X$ and grouping the prescribed
level with the constant terms. Each nonconstant class cancels.
Join two moving indices whenever they have exponents in one
class. Along an edge we have
\[
 k\,\dd z_i=k'\,\dd z_{i'},\qquad
               kk'\ne0,\qquad \widehat v(k)\widehat v(k')\ne0.
\]
A spanning tree determines the ratios of the increments in
each component, up to a common factor, from finitely many
rational choices. Clearing denominators gives a finite list
of integral directions. A singleton is impossible since distinct
harmonics of a moving coordinate cannot cancel.

Thus the number of components is at most $\lfloor4/2\rfloor=2$.
Each germ lies in a translate of $V\otimes_{\R}\C$ for one of
finitely many real spaces $V$ of dimension at most two.
The condition $\operatorname{rank}(A|_V)<\dim V$ is proper
algebraic. Outside the union of the exceptional loci, the
constancy of $Az$ forces the germ to be constant.

\paragraph{Infinite Fourier support.}
Let $I\ne\varnothing$ be the set of moving coordinates and
$A_I$ the corresponding columns. The other coordinates add
constants to both equations. On the normalization take a
regular point in $Q_{\mathrm{an}}^4$ with $\dd z_i\ne0$ for
$i\in I$ and use $t=z_{i_0}$ as parameter for some $i_0\in I$.
By the hyperplane argument in Lemma~\ref{lem:three-count},
projection onto $(t,z_i)$ yields an irreducible equation
\[
 Q_i(t,z_i)=0,\qquad \deg Q_i\le D'_*
                 \qquad(i\in I\setminus\{i_0\}).
\]
Since both coordinates move and the characteristic is zero,
neither partial of $Q_i$ vanishes identically on the projected
curve. By B\'ezout's theorem the exceptional points are finite.
Moving the base point slightly, we may assume
$\partial_tQ_i\,\partial_{z_i}Q_i\ne0$ for all $i\ne i_0$.

It suffices to exclude, for generic $A$, the larger family of regular
germs in $Q_{\mathrm{an}}^I$ just described, with arbitrary complex constants
$b_0,u_0$ of the appropriate dimensions, satisfying
\begin{equation}\label{eq:web-germ}
       A_I f(t)=b_0,\qquad \sum_{i\in I}v(f_i(t))=u_0,
       \qquad f_{i_0}(t)=t .
\end{equation}
Only the equations $Q_i(t,f_i(t))=0$ and the two nonvanishing
partials at the chosen point are needed. We may drop irreducibility
of the $Q_i$ and allow complex local parametrizations.

Normalize the coefficients of each $Q_i$ to Euclidean norm one
and record $(t_0,f(t_0))$. In real and imaginary parts the
germ condition is definable in $\R_{\mathrm{an}}$. In fact, for every
small $\epsilon>0$ we require a $\delta>0$ such that
$|t-t_0|<\delta$ implies the existence of $z'\in Q_{\mathrm{an}}^I$
satisfying
\begin{align*}
 |z'-f(t_0)|&<\epsilon,\qquad z'_{i_0}=t,\qquad
                 Q_i(t,z'_i)=0\quad(i\ne i_0),\\
 A_Iz'&=b_0,\qquad \sum_{i\in I}v(z'_i)=u_0.
\end{align*}
For small $\epsilon,\delta$, simplicity of the roots and the
holomorphic implicit function theorem identify $z'$ with the
prescribed branch. Conversely the germ supplies $z'$ by
continuity. The finite quantifiers only involve $v$ on
$\overline{Q_{\mathrm{an}}}$.

Suppose the projection onto the matrix entries has interior.
Choose $C^3$ data on an open matrix box. Near a selected point
we first apply the holomorphic implicit function theorem with
independent complex polynomial coefficients. Substituting the
selected coefficients gives $f_i(t,A)$ on a common disk times
a real box, holomorphic in $t$ and $C^3$ in $A$.

Shrinking the product, we keep $t_0(A)$ in the disk and the
selected values in the uniqueness neighborhoods. By the identity
theorem \eqref{eq:web-germ} holds throughout the disk, with
$b_0=b_0(A)$ and $u_0=u_0(A)$. We may also keep
$\partial_t f_i\ne0$. For $i\ne i_0$, at $(t,f_i(t,A))$ we have
\[
 \partial_t f_i=-\frac{\partial_tQ_i}{\partial_{z_i}Q_i},
 \qquad
 \partial_B f_i=-\frac{\partial_B Q_i}{\partial_{z_i}Q_i},
\]
where $\partial_B Q_i$ differentiates the coefficients in
the real matrix direction $B$. For fixed $A$ all coefficient
derivatives are constant in $t$. Iterating the formulas proves
algebraicity in $t$ of all mixed derivatives through order three
without assuming holomorphic dependence on $A$.

\paragraph{Groups of dependent coordinates.}
For each moving index consider the real-linear functional on
matrix directions $B$ with complex values given by
\[
        \ell_i(B)=\partial_B f_i/\partial_t f_i .
\]
Choose $(t,A)$ maximizing the number $s$ of distinct maps
$\ell_i$. By continuity distinct maps stay distinct nearby and
maximality prevents any group of equal maps from splitting.
In each group $I_j$ take $g_j=f_{i_j}$ as representative.
Since $\partial_tg_j\ne0$, we can use $(g_j,A)$ as coordinates.
At fixed $g_j$,
\[
 \partial_B f_i-(\partial_t f_i)\frac{\partial_B g_j}{\partial_t g_j}
 =\partial_t f_i\big(\ell_i(B)-\ell_{i_j}(B)\big)=0
 \qquad(i\in I_j).
\]
By connectedness of the matrix box,
\[
       f_i=\psi_i(g_j)\quad(i\in I_j),\qquad
       \psi_{i_j}(w)=w ,
\]
where the $\psi_i$ are holomorphic germs independent of the
matrix. Fixing one matrix and locally inverting the nonconstant
algebraic function $t\mapsto g_j(t,A)$ shows that each $\psi_i$
is algebraic. Denote by $\mathcal V_j$ the sum of the profile values
within a group, so that
\[
        \mathcal V_j(w)=\sum_{i\in I_j}v(\psi_i(w)),\qquad
        \sum_{j=1}^s \mathcal V_j(g_j(t,A))=u_0(A).
\]

We claim $s\ge3$. The Zariski closure $C_j$ of
$(\psi_i(w))_{i\in I_j}$ is a fixed irreducible curve since all
the $\psi_i$ are algebraic and one equals $w$. For generic $A$
the image $A_{I_j}C_j$ is nonconstant, as killing a fixed
nonzero tangent imposes a proper real linear condition.
The choice of direction excludes $s=1$ by \eqref{eq:web-germ}.

For $s=2$, \eqref{eq:web-germ} gives infinitely many common
points on two irreducible plane curves. Thus, taking Zariski
closures, we obtain
\[
 \overline{A_{I_1}C_1}=b_0(A)+\overline{-A_{I_2}C_2}.
\]
Multiply $A_{I_1}$ alone on the left by real invertible matrices
near the identity, staying in the chosen box. Translations act
trivially at infinity, so the finite nonempty set of points at
infinity on the left must remain fixed. By continuity each point
is fixed by both shear groups
\[
 [u_1:u_2]\longmapsto[u_1+tu_2:u_2],\qquad
 [u_1:u_2]\longmapsto[u_1:u_2+tu_1]\qquad(t\in\R).
\]
The first requires $u_2=0$ and the second $u_1=0$, a contradiction.

\paragraph{The differential equations for a singleton.}
Since $3\le s\le |I|\le4$, some group, say $I_1$, is a
singleton and $\mathcal V_1=v$. Restrict the matrices to the
line $A=A_0+yB$ through the selected point. Outside finitely
many proper real linear subspaces of directions $B$, the ratios
$r_j=\partial_y g_j/\partial_t g_j$ are distinct there.
Fix such a $B$ and shrink the neighborhood to keep them distinct.

Let $n=s-1\le3$. Applying $\partial_t^{n-k}\partial_y^k$ to
the sum of the $\mathcal V_j(g_j)$ for $0\le k\le n$, we have
\[
 \sum_{j=1}^s(\partial_t g_j)^n r_j^k\mathcal V_j^{(n)}(g_j)
 =\mathbf1_{\{k=n\}}\partial_y^n u_0(A_0+yB)
   +\sum_{j=1}^s\sum_{l<n}b_{kjl}\mathcal V_j^{(l)}(g_j),
\]
where $0\le l<n$ and the coefficients $b_{kjl}$ are polynomials
in the derivatives of the $g_j$ by the iterated chain rule. The
determinant on the left is the Vandermonde determinant times
$\prod_j(\partial_tg_j)^n$, hence nonzero.

Denote $g_j(t,A_0+yB)$ by $g_j(t,y)$ on the line and restrict
to $y=0$ after differentiation. Let $K_{\mathrm{ext}}$ be the
extension of $\C(t)$ generated by the $g_j$ and their partial
derivatives through order $n$ at $y=0$. The extension is finite
by algebraicity and closed under
$\partial_t$ by implicit differentiation of minimal polynomials.
Inverting the Vandermonde system expresses each $\mathcal V_j^{(n)}(g_j)$
in the $K_{\mathrm{ext}}$-span of
\[
             1,\quad \mathcal V_j^{(l)}(g_j(t,0))
                    \qquad(1\le j\le s,\ 0\le l<n).
\]
Denote the span by $V_{\mathrm{der}}$. By the chain rule,
\[
 \partial_t V_{\mathrm{der}}\subseteq V_{\mathrm{der}},\qquad
 v^{(l)}(g_1)=\big((\partial_tg_1)^{-1}\partial_t\big)^l
                 v(g_1)\in V_{\mathrm{der}}\quad(l\ge0).
\]
The nonconstant algebraic function $g_1(t,0)$ satisfies a
polynomial relation necessarily involving $t$, so $K_{\mathrm{ext}}$
is finite over $\C(g_1)$. Hence the derivatives are linearly
dependent over $\C(g_1)$. Clearing denominators and using
$w=g_1(t,0)$ as local coordinate gives
\[
                   \sum_{l=0}^a P_l(w)v^{(l)}(w)=0
\]
for polynomials $P_l$ not all zero. Analytic continuation and
periodicity give $\sum_l P_l(w+m)v^{(l)}(w)=0$ throughout the
strip for every $m\in\N$. Let $d_0=\max_l\deg P_l$ and
$p_l=[w^{d_0}]P_l$. Comparing coefficients of $m^{d_0}$ and
taking Fourier coefficients yields
\[
 \sum_l p_lv^{(l)}=0,\qquad
 \widehat v(k)\sum_l p_l(2\pi\mathrm i k)^l=0\quad(k\in\Z).
\]
The nonzero polynomial $\sum_l p_lX^l$ would have infinitely
many roots, a contradiction.

For each choice of $I,i_0$ the projection onto matrix entries
therefore has empty interior. By the o-minimal dimension theorem
its closure has dimension less than eight and measure zero. Removing all these
closures and the rank-deficient locus produces the required set
for infinite Fourier support.

In either support case start with the six coordinate pair
projections. Perturb each slightly into the intersection of
the open dense sets, including the additional conditions in
the statement. The exterior products remain a basis under
sufficiently small perturbations.
\end{proof}

In dimension four choose $\mathcal A$ by Lemma~\ref{lem:web}
subject to the additional conditions
\[
 \det(Ap,Ae_j)\ne0\qquad(A\in\mathcal A),
\]
where $p$ is any triple direction of Lemma~\ref{lem:four-lines}
and $e_j$ its spectator axis. Each determinant is a nonzero
polynomial in the entries of $A$. Thus the finitely many open
dense conditions are compatible with \eqref{eq:three-span} and
Lemma~\ref{lem:web}, ensuring injectivity on each such plane. The arithmetic tests
\eqref{eq:three-dio} are independent of $\mathcal A$.

\subsection{The energy range and sublevel sets}

The normalized energy is $e=E/\lambda$. Let
$\Const_E=\|W\|_\infty+m_{\mathrm{int}}+2d+2$. For $\lambda\ge1$,
$\|\Delta_d\|\le2d$ gives
$\sigma(H/\lambda)\subset[-\Const_E+2,\Const_E-2]$. Every nonzero
polynomially bounded solution also satisfies $|e|\le \Const_E-1$.
Indeed, if $|e|>\Const_E-1$, its equation gives
\[
 |\psi(n)|\le\frac{2d}{2d+1}\max_{m\sim n}|\psi(m)|.
\]
Take $n_0$ with $\psi(n_0)\ne0$ and choose a maximizing neighbor
$n_{j+1}$ of $n_j$ at each step. Then
\[
 |\psi(n_j)|\ge(1+1/(2d))^j|\psi(n_0)|,\qquad
 |n_j|\le|n_0|+j\qquad(j\ge0),
\]
contradicting polynomial growth.

For $S\subset\C^d$ we use one-dimensional Hausdorff content
with the radius convention
\[
 \mathcal H(S)=\inf\left\{\sum_j t_j:
           S\subset\bigcup_j B(z_j,t_j)\right\},
\]
where the covers by open Euclidean balls are countable. The content is countably subadditive
and cannot increase under a $1$-Lipschitz map defined on the ambient
space. Projecting a connected set onto the line through any two of
its points yields an interval containing their projections. Hence a
connected set of diameter $t$ has content at least $t/2$.

\begin{lemma}[Sublevel content on sections]\label{lem:initial}
In dimension four fix $\mathcal A$ as in Lemma~\ref{lem:web}.
There are $c,\Const,\rho_0>0$ depending only on $v,m_{\mathrm{int}}$
and $\mathcal A$ such that for every section curve $\Gamma$,
every real $|u|\le\Const_E+m_{\mathrm{int}}$, every translate $I$
of the real unit cube and every $0<t<1$,
\begin{equation}\label{eq:initial-small}
 \mathcal H\{z\in\Gamma:\operatorname{Re}z\in I,\
      \|\operatorname{Im}z\|_\infty\le\rho_0,\
           |W(z)-u|\le t\}\le\Const t^c .
\end{equation}
\end{lemma}

\begin{proof}
Integer translation preserves both $W$ and the family of
curves, so we may suppose $I\subset[0,2]^4$. Fix $\rho_0>0$
so the closed box
\[
 K_{\mathrm{sec}}=\{z:\operatorname{Re}z\in[0,2]^4,\
                           \|\operatorname{Im}z\|_\infty\le\rho_0\}
\]
lies in $Q_{\mathrm{an}}^4$. Choose a coordinate projection
$\pi_A$ onto two coordinates which is an isomorphism on $\ker A$.
In the resulting affine coordinates on $Az=b$ each section
curve is a plane hypersurface. We allow all polynomials $P$,
including reducible ones, in the compact definable family
\[
 \deg P\le D'_*,\qquad \|\operatorname{coeff}P\|_2=1,\qquad
 b\in AK_{\mathrm{sec}},\qquad |u|\le\Const_E+m_{\mathrm{int}} .
\]

For any fixed parameters the system
\[
     Az=b,\qquad P(\pi_A z)=0,\qquad W(z)=u
\]
has finite fibers in $K_{\mathrm{sec}}$. A constant $P$ is
nonzero. Otherwise infinitely many distinct solutions on an
irreducible factor would have a convergent subsequence on its
normalization by properness. The identity theorem would make
$W$ constant on a germ of degree at most $D'_*$ in
$Q_{\mathrm{an}}^4$, contrary to Lemma~\ref{lem:web}.

By definable cell decomposition there is a common bound
$N_{\mathrm{sec}}\ge1$ on the cardinalities of the fibers.

For $r>0$ minimize $\max_i|W(z_i)-u|$ over the parameters and
$N_{\mathrm{sec}}+1$ points satisfying
\[
 z_i\in K_{\mathrm{sec}},\quad Az_i=b,\quad P(\pi_A z_i)=0,
 \qquad |z_i-z_j|\ge r\quad(i\ne j).
\]
Denote the minimum capped at one by $g_{\mathrm{sec}}(r)$, with
value one for empty constraints. The fiber bound and compactness
give positivity. By definability and polynomial boundedness
there exist $c_1,a_1>0$ independent of the parameters such that
\[
 r=(2t/c_1)^{1/a_1}
 \quad\Longrightarrow\quad
 g_{\mathrm{sec}}(r)\ge c_1r^{a_1}=2t
\]
for all sufficiently small $t>0$. Thus a maximal $r$-separated
subset of the sublevel in \eqref{eq:initial-small} contains at
most $N_{\mathrm{sec}}$ points. Its open radius-$r$ balls cover
the sublevel and their radii sum to at most $N_{\mathrm{sec}}r$.
One ball covering $K_{\mathrm{sec}}$ suffices for the remaining
$t$ after enlarging the constant.
\end{proof}

\section{Green functions on rectangles}\label{sec:green}

\paragraph{Scale hierarchy guide.}
Fix the exponents by
\begin{equation}\label{eq:msa-par}
 \delta=1/20,\quad \chi=1-\delta/4,\quad \mu=\delta/4,\quad
 \rho=\delta^2/64,\quad \kappa_{\mathrm{ms}}=2\rho,\quad
 0<\tau_{\mathrm{ms}}<\kappa_{\mathrm{ms}}\rho/4 .
\end{equation}
For a rectangle of large diameter $N$ we use intermediate diameters
$L$ down to $M_{\mathrm{cut}}-1$. The first three comparisons in
\[
  1\ll_{\tau_{\mathrm{ms}}} q_L=\lfloor L^{\tau_{\mathrm{ms}}}\rfloor
   \ll_{\kappa_{\mathrm{ms}},\tau_{\mathrm{ms}}} K_L=\lfloor L^{\kappa_{\mathrm{ms}}}\rfloor
   \ll_{\mu,\kappa_{\mathrm{ms}}} M_{\mathrm{cut}}=\lfloor N^\mu\rfloor\le L+1\le N+1
\]
have ratios tending to zero uniformly in $L$, since
\[
 q_L^{-1}=O(N^{-\mu\tau_{\mathrm{ms}}}),\quad
 \frac{q_L}{K_L}=O(N^{-\mu(\kappa_{\mathrm{ms}}-\tau_{\mathrm{ms}})}),\quad
 \frac{K_L}{M_{\mathrm{cut}}}=O(N^{\kappa_{\mathrm{ms}}-\mu}).
\]
At radius $q_L$ we bound the number of small singular values by
counting bad sites. At radius $K_L$ we seek one parameter where
all local Green functions satisfy the required bounds. A Schur
complement combines the two estimates at diameter $L$. The scale
$M_{\mathrm{cut}}$ determines when to stop bisecting distances.

The upper bound on $\tau_{\mathrm{ms}}$ in \eqref{eq:msa-par}
is independent of the counting constants. For $0<g<1$ take
$\lambda$ large enough that $\gamma_*=(g/4)\log\lambda\ge10$
and use
\[
 h=\lambda^{-1},\qquad \eta_{\mathrm{ms}}=\tau_{\mathrm{ms}}/4,\qquad
 \gamma_L=\gamma_*+L^{-\eta_{\mathrm{ms}}},\qquad G_*=1+\gamma_* .
\]
The estimates below hold for each such $g$ with explicit
dependence on $\gamma_*$ in the decay rate.

\subsection{The curve estimate and the exceptional sites}

A rectangle $Y$ is a product of $d$ finite integer intervals,
each with at least two sites. Denote its diameter in the maximum
norm by $L(Y)$ and the distance between lattice sites by
$\operatorname{dist}_\infty(x,y)=\|x-y\|_\infty$.
For normalized energy $e=E/\lambda$, let
\[
  T_Y(z)=\lambda^{-1}H_Y(z)-eI,\qquad R_Y(z)=T_Y(z)^{-1},
\]
where $H_Y$ is the Dirichlet restriction of \eqref{eq:model}.
When $z$ is complex we use the holomorphic periodic lift
of $W$. We keep the same interaction translate on a rectangle
and its subrectangles. At singular matrices we assign the value $+\infty$ to
$\|R_Y(z)\|$. Matrix norms are Euclidean operator norms.

For real $|e|\le\Const_E$ the strip of analyticity of $W$ and
\eqref{eq:complexity} give a fixed complex strip with
$\sup_{Y,z}\|T_Y(z)\|\le\Const$. The constants are uniform over
the energy range, all translates of every admissible interaction
and all test curves of Section~\ref{sec:families}.

For $L=L(Y)\ge1$, say that $Y$ is \emph{good} at $z$ when
\begin{align}
 \|R_Y(z)\|&\le \exp(L^\chi),\notag\\
 |R_Y(z)(x,y)|&\le\exp(-\gamma_L\operatorname{dist}_\infty(x,y))
 \qquad\big(\operatorname{dist}_\infty(x,y)\ge L/4\big).
 \label{eq:msa-good}
\end{align}
Relaxed goodness allows a factor of two on both right-hand sides.
Let $Q_{\mathrm{ph}}$ be a translate of $[0,1]^d$ in $\R^d$ and let $\Gamma$ be
a test curve in the chosen family. At diameter $L$ we test the strip of width
$s_L=\frac12h^{10}(1+1/L)$ on
\[
 Z_L(Q_{\mathrm{ph}},\Gamma)=\{z\in\Gamma:\ \operatorname{Re}z\in Q_{\mathrm{ph}},\
                              \|\operatorname{Im}z\|_\infty\le s_L\}.
\]
The curve estimate at diameter $L$ is the assertion
\begin{equation}\label{eq:msa-content}
 \mathcal H\{z\in Z_L(Q_{\mathrm{ph}},\Gamma):Y\text{ fails }\eqref{eq:msa-good}
                                      \text{ at }z\}
 \le\exp(-L^\rho)
\end{equation}
for every $Y$ of diameter $L$, every $Q_{\mathrm{ph}},\Gamma$ and every
translated background. In particular, \eqref{eq:msa-content}
bounds the exceptional length on any unit real line segment
by $2\exp(-L^\rho)$. The segment fits in a translate of the
unit cube and its complexification is a test line. Each
covering ball cuts the segment in length at most twice the radius.

For a site $n\in Y$ and integer radius $m_{\mathrm{box}}\ge1$
let $\mathcal Q(Y,n,m_{\mathrm{box}})$ consist of all rectangles
$B$ with
\[
 n\in B\subseteq Y\cap(n+[-m_{\mathrm{box}},m_{\mathrm{box}}]^d),
 \qquad m_{\mathrm{box}}\le L(B)\le2m_{\mathrm{box}}.
\]
At a fixed phase denote by $S_{m_{\mathrm{box}}}(Y)$ the sites
where some member of $\mathcal Q(Y,n,m_{\mathrm{box}})$ fails
relaxed goodness. Clipping a cube about $n$ to $Y$ leaves at
least two sites per axis. For $L(Y)\ge2m_{\mathrm{box}}$, a
longest axis allows $m_{\mathrm{box}}$ steps from $n$ in at
least one direction. Hence
\[
 Y\cap(n+[-m_{\mathrm{box}},m_{\mathrm{box}}]^d)
         \in\mathcal Q(Y,n,m_{\mathrm{box}}).
\]
For $n\in Y'\subseteq Y$ with $Y'$ a rectangle,
$\mathcal Q(Y',n,m_{\mathrm{box}})\subseteq\mathcal Q(Y,n,m_{\mathrm{box}})$.
In particular $S_{m_{\mathrm{box}}}(Y')\subseteq S_{m_{\mathrm{box}}}(Y)$,
so a single exceptional set controls all the clippings.

\subsection{One counting argument at all scales}

The norm and entry thresholds depend on the scale. To use the
orbit bound of Lemma~\ref{lem:three-count} at each scale, we
place a semialgebraic set between the two failure sets obtained
by doubling the prescribed thresholds.

\begin{lemma}[Counting bad sites]\label{lem:count-bad}
Fix $\omega\in\Omega_*$, a real energy $|e|\le\Const_E$ and
$\vartheta\in\R^d$ with $\|\vartheta\|_\infty$ less than half
the fixed strip width. For $n\in Y$ and
$B\in\mathcal Q(Y,n,m_{\mathrm{box}})$ prescribe upper bounds
on $\|R_B\|$ and the moduli of any selected entries, with
thresholds in
$[\exp(-4m_{\mathrm{box}}^2),\exp(4m_{\mathrm{box}}^2)]$.

At fixed $\lambda,e,\omega,\vartheta,L(Y),m_{\mathrm{box}}$
the thresholds and choice of entries
may depend only on the translated shape $B-n$ and the corresponding
interaction pattern. For each shape and pattern, after translating
$n$ to zero, suppose the set in $[0,1]^d+i\vartheta$ failing at
least one bound has length at most $a$ on every real line in the
slice and content at most $a$ on every section curve.

There exists $\Const_{\mathrm{cnt}}>1$ independent of the thresholds,
$g$ and $\tau_{\mathrm{ms}}$ with the following property.
For sufficiently large $m_{\mathrm{box}}$ and $L=L(Y)$ satisfying
\[
 \Const_{\mathrm{cnt}}m_{\mathrm{box}}^{\Const_{\mathrm{cnt}}}a
       < L^{-\Const_0}/2 ,
\]
at any fixed phase in the slice at most
$\Const_{\mathrm{cnt}}m_{\mathrm{box}}^{\Const_{\mathrm{cnt}}}L^{9/10}$
sites of $Y$ fail some bound with all thresholds doubled.
\end{lemma}

\begin{proof}
Translating $n$ to zero, the sampling phases and interaction
values at $j\in B-n$ become
\[
 y+j\omega+i\vartheta,\quad U(j+a_{\mathrm{tr}}+n),\qquad
 y=\{\operatorname{Re}z+n\omega\}.
\]
The $2d$ distances to the faces of $B$ determine its translated
shape. By \eqref{eq:complexity} on the containing cube, the
number of realized shape and pattern pairs is at most
$(m_{\mathrm{box}}+1)^{2d}(2m_{\mathrm{box}}+1)^{\Const_{\mathrm{int}}}$.

For $A\ge2$ and $w$ in the strip of half width, exponential
Fourier decay gives, uniformly in $w$,
\[
 \sum_{\|j\|_\infty>\Const_W A}
 |\widehat W(j)\ee^{2\pi\mathrm i j\cdot w}|\le\tfrac12\ee^{-A},
 \qquad
 \sum_j |\widehat W(j)\ee^{2\pi\mathrm i j\cdot w}|\le\Const_W .
\]
For the retained frequencies take $k=\lceil\Const'_W A\rceil$.
By Taylor's formula and Stirling's inequality, on $[0,1]^d$
\[
 \left|\ee^{2\pi\mathrm i j\cdot y}
      -\sum_{l=0}^k\frac{(2\pi\mathrm i j\cdot y)^l}{l!}\right|
 \le \ee^{\Const_W'' A}\frac{(\Const_W'' A)^{k+1}}{(k+1)!}
 \le\frac{\ee^{-A}}{2\Const_W}
\]
for $\Const'_W$ sufficiently large. Summing gives a degree
$O_W(A)$ polynomial approximation to $W(y+w)$ with error at
most $\ee^{-A}$.

With $A=100m_{\mathrm{box}}^2$ the diagonal approximation gives
a polynomial matrix $\widetilde T$ with
$\|\widetilde T-T_B\|\le\ee^{-A}$. Let $\widetilde F$ be the
failure set for the strict tests on $\widetilde T^{-1}$ with
thresholds multiplied by $3/2$, including the singular locus.
Off the singular locus the tests with original threshold $u$ read
\begin{align*}
 \|\widetilde T^{-1}\|<3u/2
 &\iff \widetilde T^*\widetilde T-(3u/2)^{-2}I>0,\\
 |\widetilde T^{-1}(i,j)|<3u/2
 &\iff |\operatorname{cof}_{ji}\widetilde T|^2
                  <(3u/2)^2|\det\widetilde T|^2 .
\end{align*}
By Sylvester's criterion on leading principal minors and
Cramer's rule, $\widetilde F$ is closed semialgebraic. For a
matrix of size $b\le(2m_{\mathrm{box}}+1)^d$ there are $O(b^2)$
inequalities of degrees $O_W(b m_{\mathrm{box}}^2)$.

If one of $R_B,\widetilde T^{-1}$ has norm at most
$2\exp(4m_{\mathrm{box}}^2)$, the Neumann series bounds the
other norm by twice as much. The resolvent identity then gives
\[
 \|R_B-\widetilde T^{-1}\|\le8\exp(-92m_{\mathrm{box}}^2)
          <\tfrac12\exp(-4m_{\mathrm{box}}^2).
\]
For $a'>0$ let $F(a')$ denote the failure set for $R_B$ with
thresholds multiplied by $a'$. The norm test ensures the Neumann
hypothesis both off $F(1)$ and off $\widetilde F$. Since the
error is less than half the smallest threshold, we have
\[
                 F(2)\subseteq\widetilde F\subseteq F(1).
\]
Let $F_{\mathrm{pol}}$ be the union of $\widetilde F$ over the
realized pairs. Its complexity is $m_{\mathrm{box}}^{O(1)}$.
By the second inclusion the length on each line and content on
each section curve are bounded by the number of pairs times $a$.

Choose $\Const_{\mathrm{cnt}}m_{\mathrm{box}}^{\Const_{\mathrm{cnt}}}$
to dominate both the number of pairs and the polynomial in the
total complexity in \eqref{eq:joint-count}. The strict hypothesis
excludes both obstructions of Lemma~\ref{lem:three-count}, since
an arc of diameter $t$ has content at least $t/2$.

For the lower corner $n_0$ of $Y$ the indices $n-n_0$ belong
to $[0,L]^d\cap\Z^d$. Apply Lemma~\ref{lem:three-count} at
$L_{\mathrm{orb}}=L\ge L_*$ with initial phase
$\operatorname{Re}z+n_0\omega$ on the slice $i\vartheta$.
By the first inclusion each site failing a doubled bound
contributes a visit to $F_{\mathrm{pol}}$, proving the count.
\end{proof}

Since $1-\delta>9/10$, fix $\tau_*\in(0,1/2)$ with
$9/10+\Const_{\mathrm{cnt}}\tau_*<1-\delta$.
Henceforth we restrict the exponent in \eqref{eq:msa-par}
to $\tau_{\mathrm{ms}}<\tau_*$.

\begin{corollary}[Sparsity of exceptional sites]\label{lem:sparse}
At $\omega\in\Omega_*$ and real $|e|\le\Const_E$, let $Y$ have sufficiently large diameter
$L$ and take $\|\operatorname{Im}z\|_\infty\le s_L$.
If $(\log\lambda)^2\le m_{\mathrm{box}}\le L^{\tau_*}$ and
$m_{\mathrm{box}}^\rho\ge(\log L)^2$,
the validity of \eqref{eq:msa-content} at the given energy for
every integer diameter from $m_{\mathrm{box}}$ to $2m_{\mathrm{box}}$ implies
$|S_{m_{\mathrm{box}}}(Y)|\le L^{1-\delta}$.
\end{corollary}

\begin{proof}
For $m_{\mathrm{box}}\le\ell\le2m_{\mathrm{box}}$ and large $L$,
\[
 2m_{\mathrm{box}}\le L,\quad s_L\le s_\ell,\qquad
 \gamma_\ell\le1+\tfrac14\log\lambda\le m_{\mathrm{box}},
 \quad \max(\ell^\chi,\ell\gamma_\ell)\le2m_{\mathrm{box}}^2 .
\]
Thus the thresholds of \eqref{eq:msa-good} are admissible in
Lemma~\ref{lem:count-bad}. For each translated shape and pattern,
\eqref{eq:msa-content} gives $a=2\exp(-m_{\mathrm{box}}^\rho)$
for lines and sections, since a ball cuts a line in length at
most twice its radius. By the scale restrictions,
\begin{align*}
 \Const_{\mathrm{cnt}}m_{\mathrm{box}}^{\Const_{\mathrm{cnt}}}a
 &\le 2\Const_{\mathrm{cnt}}L^{\tau_*\Const_{\mathrm{cnt}}}
                 \exp(-(\log L)^2)=o(L^{-\Const_0}),\\
 \Const_{\mathrm{cnt}}m_{\mathrm{box}}^{\Const_{\mathrm{cnt}}}L^{9/10}
 &\le \Const_{\mathrm{cnt}}L^{9/10+\tau_*\Const_{\mathrm{cnt}}}
      \le L^{1-\delta}.
\end{align*}
The doubled tests are precisely relaxed goodness.
\end{proof}

\subsection{From local Green functions to small singular values}

\begin{lemma}[Small singular values from clipped rectangles]\label{lem:msa-rank}
Suppose $L=L(Y)\ge2m_{\mathrm{box}}$. The matrix $T_Y$ may have
any complex diagonal and hopping $h\Delta_d$. Its subrectangles
carry the corresponding Dirichlet restrictions.
For some $U_{\mathrm{box}}>0$, $a_{\mathrm{exit}}\ge0$ and
$S\subseteq Y$, suppose that for each $n\in Y\setminus S$ the
clipped cube $B_n=Y\cap(n+[-m_{\mathrm{box}},m_{\mathrm{box}}]^d)$
satisfies
\[
 \|R_{B_n}\|\le U_{\mathrm{box}},\qquad
 |R_{B_n}(n,u)|\le a_{\mathrm{exit}}\quad
  (u\in B_n\text{ adjacent to }Y\setminus B_n).
\]
If
$2d(2m_{\mathrm{box}}+1)^d a_{\mathrm{exit}}\le1/2$, at most
$|S|$ singular values of $T_Y$ are less than
$(4(L+1)^{d/2}U_{\mathrm{box}})^{-1}$.
If $S$ is empty, $\|R_Y\|\le 2(L+1)^{d/2}U_{\mathrm{box}}$.
In particular, for relaxed goodness and sufficiently large
$m_{\mathrm{box}}$ the threshold is
\begin{equation}\label{eq:msa-sigma}
 \sigma=\left(8(L+1)^{d/2}\exp((2m_{\mathrm{box}})^\chi)\right)^{-1}
\end{equation}
and one can take $S=S_{m_{\mathrm{box}}}(Y)$ or just the sites
where $B_n$ fails relaxed goodness.
\end{lemma}

\begin{proof}
For $n\notin S$, restricting $T_Y f$ to $B_n$ and applying
$R_{B_n}$ yields the finite-volume Poisson formula
\[
 f(n)=\big[R_{B_n}((T_Y f)|_{B_n})\big](n)
    -h\!\sum_{\substack{u\in B_n,\,v'\in Y\setminus B_n\\u\sim v'}}
                  R_{B_n}(n,u)f(v').
\]
Each exit edge satisfies $|n-u|=m_{\mathrm{box}}$ and
$|n-v'|=m_{\mathrm{box}}+1$. Counting at most $2d|B_n|$ edges
gives
\begin{equation}\label{eq:msa-row}
 |f(n)|\le U_{\mathrm{box}}\|T_Y f\|_2+
 h\,2d(2m_{\mathrm{box}}+1)^d a_{\mathrm{exit}}\|f\|_\infty .
\end{equation}
If $f|_S=0$ and $f\ne0$, a maximum of $|f|$ occurs outside $S$.
Using $h\le1$ in \eqref{eq:msa-row}, we obtain
\begin{align*}
 \|f\|_\infty&\le U_{\mathrm{box}}\|T_Yf\|_2
                            +\tfrac12\|f\|_\infty,\\
 \|f\|_2&\le (L+1)^{d/2}\|f\|_\infty
           \le2(L+1)^{d/2}U_{\mathrm{box}}\|T_Yf\|_2.
\end{align*}
The min--max principle for $T_Y^*T_Y$ on the subspace of
codimension $|S|$ proves both assertions also for complex
phases. Under relaxed goodness, $m_{\mathrm{box}}\le L(B_n)
\le2m_{\mathrm{box}}$ allows the choices
\[
 U_{\mathrm{box}}=2\exp((2m_{\mathrm{box}})^\chi),\qquad
 a_{\mathrm{exit}}=2\exp(-\gamma_*m_{\mathrm{box}}).
\]
As $\gamma_*\ge10$, the exit term is absorbed for large
$m_{\mathrm{box}}$, yielding \eqref{eq:msa-sigma}.
\end{proof}

\section{Initial estimates from the return determinant}\label{sec:initial}

\paragraph{Scale hierarchy guide.}
The induction needs both a bound on the number of bad sites
at each phase and a nearby fiber on which all sheets admit
Green function estimates at a larger diameter.
For $h=\lambda^{-1}\to0$ and fixed $0<\beta<1/100$ each ratio
of consecutive phase scales tends to zero in the chain
\[
       h^{10}\ll_\beta h^6\ll_\beta h^{5\beta}\ll_\beta h^{4\beta}
         \ll_\beta h^{3\beta}\ll_\beta h^\beta\ll_\beta 1 .
\]
The imaginary parts at the center are bounded by $h^{10}$.
For Cartan's estimate we need a reference fiber at projection
radius $h^6$. A preliminary estimate gives such fibers over a
disk of radius comparable to $h^{5\beta}$. To shrink the disk
we count zeros up to radius $h^{4\beta}$ using a Schur
complement holomorphic up to radius $h^{3\beta}$.

The cutoff $h^\beta$ separates the eliminated regular sites
from the retained resonant sites. On each resonant block the
second-order return competes with the transverse variation on
the scale $M_{\mathrm{row}}$ of \eqref{eq:sp-normalized}.

\subsection{The number of spectator sites}

For $d_v<\infty$ the only admissible block size larger than
one in Lemma~\ref{lem:return} is two. To exclude three nearby spectator resonances we
use the following property of the field of translates.

\begin{lemma}[Three spectator sites]\label{lem:finite-translates}
Let $d_v<\infty$. For distinct integers $0,j,l$ and any real
offsets $a,b$ there are only finitely many $\omega\in\T$ for
which some $y\in\T$ satisfies
\[
   v(y+j\omega)-v(y)=a,\qquad
   v(y+l\omega)-v(y)=b .
\]
Given a compact offset interval, a finite index set, a bound
on the number of tests and $\epsilon>0$, there is $\eta_{\mathrm{sp}}>0$
depending only on these data and $v$ such that for any such
list of tests one can discard an open set of frequencies of
measure less than $\epsilon$ so that in every test the larger
absolute error is at least $\eta_{\mathrm{sp}}$ for all $y$.
\end{lemma}

\begin{proof}
Suppose infinitely many distinct frequencies admit solutions.
Order the three indices as $j_0<j_1<j_2$. Pass to a
convergent subsequence of pairs $(y,\omega)$ and use real lifts
$x_i=y+j_i\omega$ near the limiting pair. Subtracting the offset
at the first index gives
\begin{equation}\label{eq:ftr-arc}
 v(x_i)=\xi+a_i,\quad a_0=0,\qquad
 x_1=(1-\alpha_{\mathrm{mid}})x_0+\alpha_{\mathrm{mid}}x_2,\quad
 \alpha_{\mathrm{mid}}=\frac{j_1-j_0}{j_2-j_0}\in(0,1).
\end{equation}
Each fixed level has only finitely many preimages in the chosen
lifts. Since $x_2-x_0=(j_2-j_0)\omega$, we may take distinct
levels tending to $\xi_0$ from one side. At each limiting lift
$x_i^0$ we have
\[
 v(x)-v(x_i^0)=(x-x_i^0)^{m_i}g_i(x),\qquad
 m_i\ge1,\quad g_i(x_i^0)\ne0 .
\]
Inverting $(x-x_i^0)g_i(x)^{1/m_i}$ locally gives finitely
many branches analytic in $(\xi-\xi_0)^{1/\operatorname{lcm}(m_0,m_1,m_2)}$.
Fix the branches on a subsequence. By analytic uniqueness the
linear relation in \eqref{eq:ftr-arc} persists on an open
interval of regular levels, where $x_i'=1/v'(x_i)\ne0$ and
$x_2-x_0$ is nonconstant.

If $x_2'/x_0'=c$ were constant, we would have
\[
 x_2=c x_0+c',\qquad v(c x_0+c')=v(x_0)+a_2
                                               \quad(x_0\in\R)
\]
by analytic continuation. Comparing least periods gives
$|c|=1$. The choice $c=1$ makes $x_2-x_0$ constant. For
$c=-1$, the slope of $x_1$ in $x_0$ is $1-2\alpha_{\mathrm{mid}}$
of modulus less than one. Thus $v(x_1)$ is constant or has a
different least period, contrary to \eqref{eq:ftr-arc}.
We complexify the regular interval locally.

\paragraph{An algebraic local addition law.}
For $m=d_v$ choose a transcendence basis of real translates
\[
       \mathfrak g(z)=(v(z),v(z+b_2),\ldots,v(z+b_m)).
\]
Its image on every open real interval is Zariski dense in
$\C^m$ by the identity theorem. Independent copies are dense
in the corresponding products of affine spaces.

We claim that $\mathfrak g_i(z+w)$ is algebraic over
$\C(\mathfrak g(z),\mathfrak g(w))$. For each real $w$ the
choice of transcendence basis implies a dependence in $z$
among the monomials
\[
 \mathfrak g(z)^\gamma \mathfrak g_i(z+w)^k,
             \qquad |\gamma|+k\le D_{\mathrm{add}}
\]
for some degree $D_{\mathrm{add}}$. By uncountability a fixed
degree works for infinitely many $w\in[0,1]$. Every full
evaluation minor at real samples is analytic in $w$ and hence
vanishes identically at that degree.

Choose a maximal minor not identically zero in $w$. Adjoin an
unused column and a variable row at $z$, then expand in the
last row. We obtain
\[
 \sum_{\gamma,k}c_{\gamma k}(w)\mathfrak g(z)^\gamma
                   \mathfrak g_i(z+w)^k=0 .
\]
The coefficient of the adjoined column equals the chosen
minor up to sign. All coefficients are polynomial in finitely
many real translates of $v(w)$, hence algebraic over
$\C(\mathfrak g(w))$. By density, $\mathfrak g(z)$ is
algebraically independent over functions of $w$. Thus the
polynomial in $\mathfrak g_i(z+w)$ is nonzero and the claim
follows by transitivity.

The Zariski closure of
$(\mathfrak g(z),\mathfrak g(w),\mathfrak g(z+w))$ is irreducible
of dimension $2m$. Each projection to two blocks is dominant
by a linear change of arguments, hence generically finite and
separable. By the Jacobian criterion, near a generic real pair
$(w_0,w_1)$ there is a holomorphic algebraic germ $\Phi$ with
\[
                   \Phi(\mathfrak g(z),\mathfrak g(w))=\mathfrak g(z+w)
\]
with both partial differentials invertible. Here generic pairs
avoid the pullbacks of finitely many proper algebraic loci,
which have empty interior by density.

We use algebraic charts at smooth points. A nonsingular
polynomial system gives algebraic output germs by the
K\"ahler differential criterion in characteristic zero.
Keeping all auxiliary variables gives block triangular
Jacobians, so compositions, local inverses and nonsingular
implicit solutions remain algebraic even after restricting
the inputs to a smooth algebraic germ. Differentiation preserves
algebraicity by implicit differentiation.

Let $\mathfrak h(s)=\mathfrak g(w_0+w_1+s)$ and
$\mathfrak e=\mathfrak h(0)$. The maps
$\Phi(\cdot,\mathfrak g(w_1))$ and $\Phi(\mathfrak g(w_0),\cdot)$
have local algebraic inverses $\Lambda_1,\Lambda_2$ at $\mathfrak e$.
The operation $P*P'=\Phi(\Lambda_1(P),\Lambda_2(P'))$ satisfies
\[
 P*\mathfrak e=\mathfrak e*P=P,\qquad
 \mathfrak h(s)*\mathfrak h(t)=\mathfrak h(s+t).
\]
Commutativity and associativity hold on independent copies of
$\mathfrak h$ and hence as germs. In fact, if an algebraic germ
vanishes on a Zariski dense subset, the constant term of its
minimal polynomial vanishes there after clearing denominators.
For a nonzero germ the constant term is nonzero. Inversion
is algebraic by the implicit function theorem.

Differentiating in the second input at $\mathfrak e$ gives an
algebraic invariant frame. The vector fields commute by
commutativity, so the dual forms are closed. By the holomorphic
Poincar\'e lemma and invariance we obtain a local logarithm
\[
 \ell(\mathfrak e)=0,\qquad \dd\ell_{\mathfrak e}=I,\qquad
 \ell(P*P')=\ell(P)+\ell(P').
\]
Only $\dd\ell$ is known to be algebraic. Since $\mathfrak h$
is a nonconstant one-parameter subgroup,
$\ell(\mathfrak h(s))=su$ for some $u\ne0$.

\paragraph{The algebraic germ of the two endpoints.}
Choose $w_0,w_1$ and a real level $\xi_*$ so that each pair
$(w_0+w_1,x_i(\xi_*)-w_0-w_1)$ is also generic. These choices
are simultaneous since each pair map has rank two on the
regular arc. Denoting the branch of the addition law at the
$i$th pair by $\Phi_i$, we obtain local algebraic isomorphisms
\[
   \Psi_i(P)=\Phi_i\big(P,\mathfrak g(x_i(\xi_*)-w_0-w_1)\big)
\]
at $\mathfrak e$. Their first coordinates $V_i$ are submersions
satisfying $V_i(\mathfrak h(s))=v(x_i(\xi_*)+s)$.

We can require that $(\mathfrak g(x_0(\xi_*)),\mathfrak g(x_2(\xi_*)))$
be smooth on the irreducible Zariski closure of the endpoint
arc. Its pullback $X_{\mathrm{arc}}$ by $(\Psi_0,\Psi_2)$ is a smooth
algebraic germ containing
\[
       (P_0,P_2)=(\mathfrak h(s_0),\mathfrak h(s_2)),\qquad
           s_i=s_i(\xi)=x_i(\xi)-x_i(\xi_*).
\]
An algebraic germ on $X_{\mathrm{arc}}$ vanishing on a subarc
vanishes identically. In fact, its composition with the local
inverse of $(\Psi_0,\Psi_2)$ is algebraic over the function
field of the endpoint closure. For a nonzero germ the constant
coefficient of its minimal polynomial is a nonzero rational
function. Vanishing on a subarc would force the coefficient
to vanish on a Zariski dense set by analytic continuation. The logarithmic average
\[
 \ell(B(P_0,P_2))=(1-\alpha_{\mathrm{mid}})\ell(P_0)
                                  +\alpha_{\mathrm{mid}}\ell(P_2)
\]
defines an algebraic map $B$ because $\alpha_{\mathrm{mid}}$ is
rational. In fact, integer multiplication is algebraic and
multiplication by the positive denominator has invertible
differential. Thus \eqref{eq:ftr-arc} gives on $X_{\mathrm{arc}}$
\begin{equation}\label{eq:ftr-level}
       V_0(P_0)-a_0=V_2(P_2)-a_2=V_1(B(P_0,P_2))-a_1 .
\end{equation}

We claim that $X_{\mathrm{arc}}$ equals the smooth hypersurface
defined by the first equality in \eqref{eq:ftr-level}. Let
$\mathcal J=(\ell,\ell)$ and let $\mathcal V$ be the linear span
of $\mathcal J(X_{\mathrm{arc}})$. The tangent to the image of
the endpoint arc gives
\[
 (s_0'u,s_2'u)\in\mathcal V,\qquad
 s_2'/s_0'\ \text{nonconstant}
 \quad\Longrightarrow\quad (u,0),(0,u)\in\mathcal V .
\]
Since $\mathcal J(\mathfrak e,\mathfrak e)=0$, integration
shows that the tangent spaces to $\mathcal J(X_{\mathrm{arc}})$
span $\mathcal V$. Choose $k\le2m$ points arbitrarily near
$(\mathfrak e,\mathfrak e)$ whose image tangent spaces span
$\mathcal V$. For the componentwise group sum $\Sigma_k$ on
$X_{\mathrm{arc}}^k$, additivity gives
\begin{align*}
 \mathcal J(\Sigma_k(P_1,\ldots,P_k))&=\sum_{i=1}^k\mathcal J(P_i),\\
 \operatorname{rank}\dd\Sigma_k&\le\dim\mathcal V
      \quad\text{with equality at the chosen tuple}.
\end{align*}
If $\dim\mathcal V<2m$, the differential criterion in
independent local chart coordinates produces a nonzero polynomial
relation among the $2m$ algebraic outputs of $\Sigma_k$.
By the submersion theorem the image contains a relative open
subset of $\mathcal J^{-1}(\mathcal V)$. The identity theorem
extends the relation to the connected germ.

But $\mathcal J(\mathfrak h(s),\mathfrak h(t))=(su,tu)\in\mathcal V$
for independent $s,t$, contradicting Zariski density. Thus
$\mathcal V=\C^{2m}$. In particular the components of
$\dd\mathcal J$ on $X_{\mathrm{arc}}$ are independent over the
constants, since a constant relation integrates to a linear
equation on $\mathcal V$.

Apply $2m-2$ independent constant rows annihilating $(u,0),(0,u)$
to $\dd\mathcal J$. The resulting closed algebraic forms
annihilate the arc tangent $\partial_\xi$. Suppose they are
dependent over the field of meromorphic algebraic germs on
$X_{\mathrm{arc}}$. In a minimal dependence express one form as
$\sum_j c_j\omega_j$ with the $\omega_j$ independent.
Exterior differentiation and contraction give
\[
 0=\sum_j\dd c_j\wedge\omega_j
 \quad\Longrightarrow\quad
 \sum_j\frac{\dd c_j}{\dd\xi}\omega_j=0
\]
as covectors on $X_{\mathrm{arc}}$ along a regular subarc.
By density we can take the subarc where the denominators and
one nonzero rank minor of the $\omega_j$ do not vanish.
Thus $\dd c_j/\dd\xi=0$ for every $j$. By density in
$X_{\mathrm{arc}}$ each $c_j$ is constant as a germ,
contradicting independence of the forms over the constants.

The $2m-2$ forms annihilate a nonzero tangent, whereas the
first equality in \eqref{eq:ftr-level} cuts out a smooth
hypersurface. Thus
\[
 2m-1\le\dim X_{\mathrm{arc}}\le2m-1,
\]
also for $m=1$ with an empty list of forms. The equality of
smooth germs follows.

\paragraph{The level hyperplanes.}
The points $P_0,P_2$ now vary independently on the levels
$V_i(P_i)=\xi+a_i$ for each nearby $\xi$. Denote the logarithmic
coordinates by $w_i=\ell(P_i)$ and let $F_i=V_i\circ\ell^{-1}$.
Differentiating \eqref{eq:ftr-level} along either level gives
\[
 \ker\dd F_i(w_i)\subseteq
 \ker\dd F_1\big((1-\alpha_{\mathrm{mid}})w_0+\alpha_{\mathrm{mid}}w_2\big)
 \qquad(i=0,2),
\]
since both coefficients of the average are nonzero. The
inclusions are equalities by submersivity. Fixing $P_2$ gives
a common normal on the first level. At the base point the
pairing with $u$ equals $v'(x_0(\xi_*))\ne0$. Using the section
$\mathfrak h(s_0(\xi))$, normalize to a holomorphic row
$n(\xi)$ with $n(\xi)u=1$. Thus $V_0(P)=\xi$ is open in
\[
                          n(\xi)\ell(P)=s_0(\xi).
\]
The invariant vector field $D_u$ of logarithmic direction $u$
has algebraic coefficients and $D_uV_0$ does not vanish near
$\mathfrak e$.

To see that the normals are constant, fix $\xi$ and a point
$P$ on its level. Let $t_P(\eta)$ solve
$V_0(P*\mathfrak h(t_P(\eta)))=\eta$ with $t_P(\xi)=0$.
The level equation gives
\[
                 n(\eta)\ell(P)=s_0(\eta)-t_P(\eta).
\]
Every derivative $t_P^{(k)}(\xi)$ ($k\ge1$) is algebraic on the
fixed level set, since differentiating the implicit relation yields
$t_P'(\xi)=1/D_uV_0(P)$. Since translation by $\mathfrak h$
is the flow of $D_u$, the chain rule iterates as
\[
 t_P^{(k)}(\xi)=
   \left[\big((D_uV_0)^{-1}D_u\big)^{k-1}
                     (D_uV_0)^{-1}\right](P).
\]
Each differentiation takes place before restriction to the level.
Consequently $n^{(k)}(\xi)\ell(P)$ is algebraic there for
all $k\ge0$. The rows $n^{(k)}(\xi)$ span all nearby
$n(\eta)$ by holomorphy and finite dimensionality.

Translation by $\mathfrak h(-s_0(\xi))$ takes the level to the
algebraic germ $K_\xi=\{P:n(\xi)\ell(P)=0\}$ at $\mathfrak e$.
Since translation adds a constant to $\ell$, each nearby
$n(\eta)\ell$ remains algebraic on $K_\xi$.

If $n(\xi)\ne n(\eta)$, normalization gives
$\ker n(\xi)+\ker n(\eta)=\C^m$. Thus the map
\[
 K_\xi\times K_\eta\to\C^m,\qquad(P,P')\mapsto P*P'
\]
admits a local algebraic section by choosing independent
input coordinates at the identity. By additivity,
$(n(\xi)-n(\eta))\ell$ would be algebraic near $\mathfrak e$.
It vanishes on $\mathfrak h(s)$ by normalization and hence
identically by density, contradicting its nonzero differential
at $\mathfrak e$.

For the common normal $n$, the hyperplane equation gives
\[
 n\ell(P)=s_0(V_0(P)),\qquad
 D_uV_0(P)=1/s_0'(V_0(P)),\qquad
 \dd(D_uV_0)\wedge\dd V_0=0.
\]
By the differential criterion $V_0,D_uV_0$ are algebraically
dependent. Restriction to $\mathfrak h(s)$ and analytic
continuation show that $v'$ is algebraic over $\C(v)$.

\paragraph{The extreme poles.}
Let $\mathscr X$ be the smooth projective model of
$\C(v,1/v')$ with coordinate functions $V,f$. The set
\[
       S_{\mathrm{pole}}=\{V(P): P\in\mathscr X,\ f(P)=\infty,\
                                            V(P)\ne\infty\}
\]
is finite and nonempty. Indeed, approaching a real maximum of
$v$ through regular points makes $1/v'$ unbounded while $v$
has a finite limit. Compactness of $\mathscr X$ gives a pole
above that limit.

By \eqref{eq:ftr-arc} the derivatives $f_i=\dd x_i/\dd\xi$
are branches of $f$ at $V=\xi+a_i$ and satisfy
\[
             f_1=(1-\alpha_{\mathrm{mid}})f_0+\alpha_{\mathrm{mid}} f_2.
\]
On the smooth projective model of the compositum of the
three fields $\C(\xi,f_i)$ the finite projections to $\mathscr X$
are surjective. Thus the finite $\xi$-values below the poles
of $f_i$ form precisely $S_{\mathrm{pole}}-a_i$, with
\[
 \max\operatorname{Re}(S_{\mathrm{pole}}-a_i)
    =\max\operatorname{Re} S_{\mathrm{pole}}-a_i,\quad
 \min\operatorname{Re}(S_{\mathrm{pole}}-a_i)
    =\min\operatorname{Re} S_{\mathrm{pole}}-a_i .
\]
If the real offsets differ, either their minimum or their
maximum occurs once. The corresponding translate then has an
extreme real part attained by neither of the other two.
A pole over such a value occurs in only one term of the
relation among the $f_i$, impossible since all coefficients
are nonzero.

Consequently $a_i=a_0=0$ and the $f_i$ are conjugate over
$\C(\xi)$. Let $\mathcal G$ be the Galois group of a finite
normal closure. At any point $P$ of its smooth model off
the poles the vectors $b_i=(\sigma(f_i)(P))_{\sigma\in\mathcal G}$
are permutations of one another. By strict convexity,
\begin{align*}
 \alpha_{\mathrm{mid}}(1-\alpha_{\mathrm{mid}})\|b_0-b_2\|^2
 &=(1-\alpha_{\mathrm{mid}})\|b_0\|^2+\alpha_{\mathrm{mid}}\|b_2\|^2
      -\|b_1\|^2=0.
\end{align*}
Thus $f_0=f_2$ as functions, contrary to the nonconstancy of
$x_2-x_0$.

For uniformity consider the continuous minimum
\[
 m_{a,b}(\omega)=\min_{y\in\T}
   \max\{|v(y+j\omega)-v(y)-a|,|v(y+l\omega)-v(y)-b|\}.
\]
For $(a_n,b_n)\to(a,b)$ and $t_n\downarrow0$, the indicators
of $\{m_{a_n,b_n}<t_n\}$ tend to zero off the finite zero set
of $m_{a,b}$. Dominated convergence and compactness of the
offset box give uniform convergence of the sublevel measures
to zero. Taking a finite union of these open sublevels proves
the assertion.
\end{proof}

\subsection{Line coordinates and frequency selection}

Fix real $|e|\le\Const_E$. Suppressing the translate of the
interaction, denote the normalized values by $u_n=hU(n)$ and
their alphabet by $\mathcal U_{\mathrm{int}}=\{hU_j:1\le j\le N_{\mathrm{int}}\}$.
The normalized matrix in Section~\ref{sec:green} takes the form
\[
   \phi_n(z)=W_v(z+n\omega)+u_n-e,\qquad
   T_Y(z)=h\Delta_Y+\operatorname{diag}_{n\in Y}\phi_n(z).
\]
Each site has a retained edge in every coordinate direction
up to sign since every coordinate interval of $Y$ has at
least two sites.

By Lemma~\ref{lem:four-lines} the real constant lines give
a finite, possibly empty list in the moving coordinates.
After relabeling the coordinates, a member has the form
\[
  \mathcal L:\quad (b_1+p_1x,\ldots,b_r+p_rx)\pmod{\Z^r},
    \qquad p\in\Z^r\ \text{primitive},\quad p_i\ne0 .
\]
Here $r=d$ or $(d,r)=(4,3)$. Extend $p$ by zero on the
spectator coordinate if present. Denote by $\mathcal C_{\mathcal L}$
the subset of the full torus with moving phases on $\mathcal L$
and unrestricted spectator phase. For each moving set we
identify duplicate lines in the moving torus.

For a local real or complex lift $z'$ of the moving phases let
\[
 x=(z'_1-b_1)/p_1,\qquad a_i=z'_i-b_i-p_ix\quad(1\le i\le r).
\]
Thus $a_1=0$ and the $a_i$ are affine in $z'$. Primitivity
embeds the line modulo one, so finitely many charts suffice
and $|a|=\|a\|_\infty$ is comparable with distance to the line
in a small real tube. With $M_{\mathrm{row}}=\max(h^2,|a|)$ and
$\zeta=a/M_{\mathrm{row}}$ as in \eqref{eq:sp-normalized}, the
Taylor bound preceding \eqref{eq:return-def} gives on a fixed strip
\begin{equation}\label{eq:deform-mass}
 A(x,a)=\sum_{i=1}^r v(b_i+p_ix+a_i),\qquad
 \frac{A(x,a)}{M_{\mathrm{row}}}=T_\zeta(x)+O_v(|a|).
\end{equation}

\paragraph{Imaginary parts on sections.}
When $(d,r)=(4,3)$ each $A_{\mathrm{sec}}\in\mathcal A$
chosen in Section~\ref{sec:families} is injective on the
plane spanned by the triple direction and its spectator axis.
On the section $A_{\mathrm{sec}}z=A_{\mathrm{sec}}z_0$ with
$\|\operatorname{Im}z_0\|_\infty\le h^{10}$ the injectivity gives
\begin{equation}\label{eq:block-im}
 \|\operatorname{Im}z\|_\infty
       \le\Const_{\mathrm{im}}(|a|+h^{10}) .
\end{equation}
In fact, subtracting the imaginary intercept errors, extended
by zero on the spectator, from $\operatorname{Im}z$ leaves a
vector in that plane with image of norm $O(|a|+h^{10})$.
Real site translations do not affect the estimate. We take
$\Const_{\mathrm{im}}\ge1$ common to the finite lists and set
it equal to one if no such plane occurs.

\paragraph{Choice of frequency.}
All frequency tests are independent of the energy, phase,
arrangement of the interaction values and lattice scale.
Their margins are uniform in the ordered alphabet, padded by
repetitions to length $\lceil 2^{\Const_{\mathrm{int}}}\rceil$
in $[-m_{\mathrm{int}},m_{\mathrm{int}}]$ by \eqref{eq:complexity}.
The retained frequencies may depend on the alphabet.

First consider parallel lines with intercepts $b,b'$ in a common
moving torus, allowing $b=b'$. For $0<\|k\|_1\le2$ we have
$k\notin\R p$ since $p$ is primitive and $\|p\|_1\ge3$.
Choose an integral row $a_{\mathrm{ann}}$ with $a_{\mathrm{ann}}p=0$
and $a_{\mathrm{ann}}k\ne0$. A collision implies
\[
 b+k\omega\in b'+\R p+\Z^r
 \quad\Longrightarrow\quad
 (a_{\mathrm{ann}}k)\omega\equiv a_{\mathrm{ann}}(b'-b)\pmod1.
\]
Only finitely many frequencies satisfy these congruences.
By continuity a fixed small positive separation costs less
than $\varepsilon/4$ in measure. At $k=0$ distinct parallel
lines are already separated.

Without spectator lines take $b_*=1$. Otherwise we bound
the size of any increasing chain of spectator indices with
successive gaps at most two satisfying at a common $y\in\T$
\[
   |v(y+j\omega)+u_j-e|\le\epsilon_{\mathrm{sp}},
                     \qquad u_j\in\mathcal U_{\mathrm{int}} .
\]
For $d_v<\infty$ we take $b_*=2$. For three successive indices
$j_0<j_1<j_2$, subtracting the first resonance from the other two
and writing $y'=y+j_0\omega$ gives
\[
 |v(y'+(j_i-j_0)\omega)-v(y')-(u_{j_0}-u_{j_i})|
         \le2\epsilon_{\mathrm{sp}}\quad(i=1,2).
\]
The relative indices are distinct in $[1,4]$ and both offsets
belong to $\mathcal U_{\mathrm{int}}-\mathcal U_{\mathrm{int}}$.
By Lemma~\ref{lem:finite-translates} the larger error is at
least $\eta_{\mathrm{sp}}$ for all such tests outside a set of
measure less than $\varepsilon/4$. Take
$2\epsilon_{\mathrm{sp}}<\eta_{\mathrm{sp}}$.

For $d_v=\infty$, the finiteness of the zero set of $v'$ gives
a uniform bound $N_v$ on real level cardinalities. Let
\[
 b_*=N_v\lceil 2^{\Const_{\mathrm{int}}}\rceil,\qquad
 \min_{1\le q\le2b_*}\|q\omega\|_{\T}
                   \ge c(2b_*)^{-101/100}
\]
by \eqref{eq:three-dio}. Among $b_*+1$ successive indices,
$N_v+1$ share an offset. Their phases have the displayed
separation. By compactness of the phases and levels, errors
tending to zero would give $N_v+1$ distinct points on one level.
Hence a uniform $\epsilon_{\mathrm{sp}}>0$ suffices without
further exclusion.

Let $D_v$ bound $|v'|$ on a fixed smaller strip. Apply
Lemma~\ref{lem:return} with $K=K_{\mathrm{pert}}=
2\Const_{\mathrm{im}}(1+D_v)$ to every listed line, every
nonempty common edge set and all offsets from
$\mathcal U_{\mathrm{int}}-\mathcal U_{\mathrm{int}}$.
Use $1\le b\le b_*$ for a triple with a spectator and $b=1$
otherwise. All sizes are admissible since $b_*=2$ in the
spectator case with $d_v<\infty$.

The line list, $b_*$ and the alphabet bound control the number
of tests. Thus we can fix a common supremum norm lower bound
$\eta_{\mathrm{ret}}>0$ at total cost less than $\varepsilon/4$,
taking $\eta_{\mathrm{ret}}=1$ for an empty list.

Let $\Omega_{\mathrm{loc}}$ be defined by the finite tests and
the first inequality of \eqref{eq:three-dio} for $1\le q\le2b_*$.
Its graph in the alphabet and frequency is compact and definable
in $\R_{\mathrm{an}}$, since the closed tests quantify over compact
sets and the cleared determinants are polynomial in the denominators.
Thus the margins persist when interaction values coalesce.
Adding $|\T\setminus\Omega_*|<\varepsilon/4$ gives
\[
 \Omega_0=\Omega_{\mathrm{loc}}\cap\Omega_*,\qquad
 |\Omega_0|>1-\varepsilon,\qquad
 g=\frac1{32(1+4b_*)}.
\]
The orbit counts and spacing use $\Omega_0$, whereas the local
block estimates require only $\Omega_{\mathrm{loc}}$. In
particular $g$ depends only on $d,v,\Const_{\mathrm{int}}$.

\subsection{The local matrix and its transverse scale}

Fix $\omega\in\Omega_{\mathrm{loc}}$ and a rational
$0<\beta<1/(100(b_*+1))$. At a real center $z^c$ split $Y$ into
\[
 \mathcal R=\{n\in Y:|\phi_n(z^c)|\le h^\beta\},\qquad
 Q_{\mathrm{reg}}=Y\setminus\mathcal R .
\]
Throughout $B(z^c,2h^{3\beta})$ the uniform derivative bound gives
\[
 |\phi_n(z)|\ge h^\beta-\Const h^{3\beta}\ge h^\beta/2
                    \quad(n\in Q_{\mathrm{reg}}).
\]
Suppose $\mathcal R$ is partitioned into an exceptional set $X$
and blocks of sizes $1\le b\le b_*$ at graph distance at least
three from the rest of $\mathcal R$. In each block the moving
indices agree and $|a(z^c)|\le\Const h^\alpha$ for one listed line
and fixed $\alpha>0$. Successive spectator gaps are at most two.
Blocks without a spectator are singletons.

At fixed moving indices write $\psi_j=v(y+j\omega)+u_j-e$
for spectator position $j$ relative to the first site, whose
spectator phase is $y$. Here $u_j$ abbreviates the value
at the site with those moving indices. Without a spectator
take $\psi=u_n-e$. The block diagonal entries of $T_Y$
are $\psi_j+A(x,a)$. Define a complex symmetric matrix
\begin{equation}\label{eq:block-C}
 C=\operatorname{diag}(\psi_j)+h\Delta_{\mathrm{sp}}
       -h^2\sum_w\psi_w^{-1}d_w d_w^{\mathsf t}.
\end{equation}
Here $\Delta_{\mathrm{sp}}$ is adjacency within the block.
Include each regular spectator neighbor $w$ once if
$|\psi_w(z^c)|\ge h^\beta/2$, with $d_w$ its incidence vector
on the block. The list remains fixed throughout the ball,
where $|\psi_w|\ge h^\beta/3$ for every included neighbor.
Thus $C$ is holomorphic there and independent of $x,a$.
Both spectator terms are absent without a spectator.

For each block the moving neighbors are regular by separation.
Each row has the same nonempty set of moving directions by the
rectangular geometry. Freezing $a$ and the spectator phase
when present, we define
\begin{align}
 G_j^h(x)&=\sum_{w\sim j\ {\mathrm{moving}}}\phi_w(x)^{-1},
 \qquad P_h(x)=\prod_{j,w\sim j\ {\mathrm{moving}}}\phi_w(x),\notag\\
 \mathscr M(x)&=C+A(x,a) I_b-h^2\operatorname{diag}(G_j^h(x)).
 \label{eq:block-L}
\end{align}
The product is over edges with multiplicities. For a moving
step of sign $\sigma$ along axis $i$ the denominator is
\[
 \phi_w(x)=\psi_j+A(x,a)+u_w-u_j
       +v(b_i+p_ix+a_i+\sigma\omega)-v(b_i+p_ix+a_i).
\]

For the singular values $s_i(C)$ define the pointwise weights
\begin{align*}
 H_C&=(CC^*+M_{\mathrm{row}}^2 I_b)^{1/2},\\
 W_C&=\sum_{k=0}^b M_{\mathrm{row}}^{b-k}
              \sum_{|I|=|J|=k}|\det C_{I,J}|
       \asymp_{b_*}\det H_C
       \asymp_{b_*}\prod_{i=1}^b\max(M_{\mathrm{row}},s_i(C)).
\end{align*}
The empty minor is one. In fact $W_C$ is uniformly comparable
to the maximum modulus in the holomorphic list
\begin{equation}\label{eq:weight-minors}
 \det C_{I,J}\,\varpi_1\cdots\varpi_{b-k},
 \qquad |I|=|J|=k,\quad 0\le k\le b,\qquad
 \varpi_i\in\{h^2,a_2,\ldots,a_r\}.
\end{equation}
Order the singular values decreasingly. By the exterior power
formula and $b\le b_*$ we have
\begin{align*}
 \max_{|I|=|J|=k}|\det C_{I,J}|
 &\asymp_{b_*}\|\textstyle\bigwedge^k C\|=\prod_{i=1}^k s_i(C),\\
 \max_{0\le k\le b}M_{\mathrm{row}}^{b-k}\prod_{i=1}^k s_i(C)
 &=\prod_{i=1}^b\max(M_{\mathrm{row}},s_i(C)).
\end{align*}
The singular value decomposition yields the comparisons with
$\det H_C$ as well as $\|H_C^{-1}C\|\le1$ and
$\|H_C^{-1}\|\le M_{\mathrm{row}}^{-1}\le h^{-2}$.
Denote by $H_{\mathcal R}$ the direct sum of $H_C$ on the blocks
and the identity on $X$.

For $m\in Y$ let $d_m(n)=|n-m|$ off the blocks. On each block use
the distance from a fixed representative to $m$. Then the weight
$h^{-gd_m(n)}$ commutes with $H_{\mathcal R}$ and
\[
 \big|d_m(n)-|n-m|\big|\le2b_*,\qquad
 |d_m(n)-d_m(n')|\le1+4b_*\quad(n\sim n').
\]

\begin{lemma}[Reduction and block test]\label{lem:block-reduce}
Let $S$ be the Schur complement on $\mathcal R$ after eliminating
$Q_{\mathrm{reg}}$. The following estimates hold throughout
$B(z^c,2h^{3\beta})$ both ordinarily and after conjugation
by the diagonal weights $h^{-g d_m(n)}$.
\begin{enumerate}
\item $\|H_{\mathcal R}^{-1}S\|\le\Const h^{-\beta}$. On block
rows $H_{\mathcal R}^{-1}S$ differs from the direct sum of
$H_C^{-1}\mathscr M$, extended by zero on columns of $X$,
by $O(h^{1/2})$ in operator norm.
\item At a phase with $\|\operatorname{Im}z\|_\infty\le h^{10}$
or on a section satisfying \eqref{eq:block-im} for each
block with a spectator, freeze the transverse and spectator
data of each block. The cleared functions
\begin{equation}\label{eq:block-cleared}
                        P_h(x)\det\mathscr M(x)/W_C
\end{equation}
form a precompact family on a fixed narrower strip in $x$
as $h\downarrow0$ and have supremum norm bounded below on
$\T$ by a fixed positive constant.

On each horizontal line
with sufficiently small imaginary part, the sublevel of modulus
at most $h^\beta$ is covered modulo one by boundedly many
intervals of length $O(h^{c\beta})$ for some $c>0$.
At the actual phase, if $x$ is outside the sublevel then
$H_C^{-1}\mathscr M$ has least singular value at least
$h^{(b_*+1)\beta}$ for sufficiently small $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the original and weighted norms, the Schur test bounds the
hopping operator by $2dh^{31/32}$ since $g(1+4b_*)=1/32$.
As $4dh^{31/32-\beta}=o(1)$, the Neumann series gives
\[
 \|T_{Q_{\mathrm{reg}}}^{-1}\|\le3h^{-\beta},\qquad
 \|T_{Q_{\mathrm{reg}}}^{-1}
   -\operatorname{diag}_{Q_{\mathrm{reg}}}(\phi_n^{-1})\|
       \le\Const h^{31/32-2\beta}.
\]
Denote the hopping blocks from $Q_{\mathrm{reg}}$ to $\mathcal R$
and back by $J_{12},J_{21}$. Using two additional hopping factors,
we obtain
\begin{align*}
 S&=T_{\mathcal R}-J_{12}T_{Q_{\mathrm{reg}}}^{-1}J_{21}\\
  &=T_{\mathcal R}-J_{12}\operatorname{diag}_{Q_{\mathrm{reg}}}(\phi_n^{-1})J_{21}
       +O(h^{93/32-2\beta}).
\end{align*}
Every two-step path from a block through a regular site back to
$\mathcal R$ ends in the same block by separation. The endpoint
weights coincide. Since the moving indices agree, the path
retraces a moving edge, giving the exact return in
\eqref{eq:block-L}, or uses two spectator edges.

For a spectator neighbor included in \eqref{eq:block-C},
$\phi_w=\psi_w+A$ yields
\[
 h^2\|H_C^{-1}\|\,|\phi_w^{-1}-\psi_w^{-1}|
 \le \frac{h^2 |A|}{M_{\mathrm{row}}|\phi_w\psi_w|}
 \le \Const h^{2-2\beta}\frac{|a|}{M_{\mathrm{row}}}
 \le \Const h^{2-2\beta}.
\]
For an omitted regular spectator neighbor the two cutoffs give
$|A(z^c)|\ge h^\beta/2$. Hence throughout the ball
$\Const |a|\ge |A|\ge h^\beta/3$ by the derivative bound, so
\[
 h^2\|H_C^{-1}\|\,|\phi_w^{-1}|
 \le 2h^{2-\beta}/M_{\mathrm{row}}\le \Const h^{2-2\beta}.
\]
Both corrections are block diagonal with bounded block sizes.
The normalized Neumann error is
$O(h^{93/32-2-2\beta})=O(h^{1/2})$. Moreover,
\[
 \|H_C^{-1}\mathscr M\|
 \le 1+\frac{|A|+h^2\max_j|G_j^h|}{M_{\mathrm{row}}}
 \le 1+\Const+4d h^{-\beta}.
\]
On the rows of $X$ the normalization is the identity and the
norm is at most $\|T_{\mathcal R}\|+3(2dh^{31/32})^2 h^{-\beta}
=O(1)$ with or without conjugation. The bounds on the block
rows and the rows of $X$ prove (1).

\paragraph{The finite-scale determinant.}
For (2) replace the spectator phase in $C$ by its real part
keeping the inclusion list fixed. Denote the resulting real
symmetric matrix by $C_0$, taking $C_0=C$ without a spectator.
For a spectator the segment to the real phase stays in the
ball. At most
$2b_*$ included terms with $\|d_w\|^2\le2$
and $|\psi_w|\ge h^\beta/3$ give
\[
 \|\partial_y C\|\le D_v(1+36b_*h^{2-2\beta})\le2D_v.
\]
By the strip hypothesis or \eqref{eq:block-im}, the perturbation
$\mathscr E=(C-C_0)/M_{\mathrm{row}}$ satisfies
\[
 \|\mathscr E\|\le K_{\mathrm{pert}}(\|\zeta\|_\infty+h^8),
      \qquad \zeta=a/M_{\mathrm{row}},
\]
since $M_{\mathrm{row}}\ge h^2$. Truncate $\mathscr E$ radially
to the closed ball of radius $K_{\mathrm{pert}}\|\zeta\|_\infty$.
For the resulting matrix $\mathscr E_0$ we have
\[
 \|\mathscr E-\mathscr E_0\|\le K_{\mathrm{pert}}h^8,\qquad
 a=0\ \Longrightarrow\ \mathscr E_0=0.
\]
In \eqref{eq:sp-normalized} take
\[
 C_0=Q\operatorname{diag}(s_i^0)Q^{\mathsf t},\quad
 m_i=\max(M_{\mathrm{row}},|s_i^0|),\quad \tau=h^2/M_{\mathrm{row}}.
\]
Ordering $|s_i^0|$ decreasingly and using $\|\zeta\|_\infty\le1$,
we obtain from Weyl's inequality
\[
 \big|s_i(C)-|s_i^0|\big|\le\|C-C_0\|\le 2K_{\mathrm{pert}}M_{\mathrm{row}},
 \qquad W_C\asymp_{b_*,K_{\mathrm{pert}}}\prod_i m_i .
\]
Denote by $F_{\mathrm{ret}}$ the function in \eqref{eq:all-four-test}
for these data with $\mathscr E_0$, $t=\omega$ and offsets
$u_w-u_j$. Both maximum conditions and the perturbation bound
hold, whence
\[
 \omega\in\Omega_{\mathrm{loc}}\quad\Longrightarrow\quad
 \|F_{\mathrm{ret}}\|_{L^\infty(\T)}\ge\eta_{\mathrm{ret}}.
\]

The center resonances and the derivative bound give
\[
 |\psi_j(z^c)|\le h^\beta+\Const h^\alpha,\qquad
 \sup_{B(z^c,2h^{3\beta})}(|\psi_j|+|a|)=O(h^\beta+h^\alpha).
\]
With transverse data frozen, each moving denominator following
\eqref{eq:block-L} differs from its counterpart in
\eqref{eq:return-def} by $O(h^\beta+h^\alpha)$ on a fixed strip
in $x$. Using \eqref{eq:deform-mass}, the estimate on
$\mathscr E-\mathscr E_0$ and the polynomial dependence after
row division in \eqref{eq:sp-normalized}, we obtain
\begin{equation}\label{eq:finite-return}
 \frac{P_h\det\mathscr M}{W_C}
  =\frac{\prod_i m_i}{W_C}
     \left(F_{\mathrm{ret}}+O(h^\alpha+h^\beta+h^8)\right).
\end{equation}
Each moving denominator is nonzero at the actual phase by
regularity. We change the denominator also in its factor of $P_h$.
The cleared polynomial has bounded derivatives on the bounded
set of arguments, even for simultaneous zeros. For
$F_h=P_h\det\mathscr M/W_C$ it follows from \eqref{eq:finite-return}
that
\[
 \|F_h\|_{\mathrm{strip}}\le\Const,\qquad
 \|F_h\|_{L^\infty(\T)}
 \ge c\big(\eta_{\mathrm{ret}}-\Const(h^\alpha+h^\beta+h^8)\big)
 \ge c\eta_{\mathrm{ret}}/2
\]
for small $h$. By periodicity and Montel's theorem the family
is precompact on a narrower strip. The error in \eqref{eq:finite-return}
need only be small compared with $\eta_{\mathrm{ret}}$ and can exceed $h^\beta$.
We therefore estimate the sublevels of $F_h$ itself.

By analytic uniqueness, compactness of the product of the
limiting family with $\T$ and Cauchy's estimates, finitely many
local tests suffice. On each test interval a real or imaginary
component $F$ satisfies $|F^{(l)}|\ge c$ for some bounded
$l\ge0$. The tests persist on nearby horizontal lines for small
$h$, since a sequence of exceptions approaching $\T$ would have
a convergent subsequence.

For $l=0$ the sublevel is empty. For $l\ge1$ we enlarge it to
$\{|F|\le h^\beta\}$. By Rolle's theorem each level $\pm h^\beta$
has at most $l$ preimages. On a component of length $t>0$ the
mean value theorem for divided differences at $l+1$ equally
spaced points gives, for some intervening $x'$,
\[
 c/l!\le |F^{(l)}(x')|/l!\le \Const_l h^\beta t^{-l}
       \quad\Longrightarrow\quad t\le\Const_l' h^{\beta/l}.
\]
At the actual phase outside the sublevel, $|P_h|\le\Const$
and $\det H_C\asymp_b W_C$ imply
$|\det(H_C^{-1}\mathscr M)|\ge c h^\beta$. By (1) and the block
norm estimate,
\[
 s_{\min}(H_C^{-1}\mathscr M)
 \ge \frac{c h^\beta}{\Const h^{-(b-1)\beta}}
 =c'h^{b\beta}\ge h^{(b_*+1)\beta}
\]
for small $h$.
\end{proof}

\subsection{Reference estimates before shrinking the disk}

The section sublevel bound already controls the second family
of curves. For real lines the direction need only approach a
constant direction as $h\to0$. In that case both the transverse
displacement and the spectator phase can move, so a bound for
the frozen determinant alone does not control the line.

\begin{lemma}[Alignment with a constant line]\label{lem:block-align}
For each rational $0<\beta<1/(100(b_*+1))$ there is a
rational $0<\alpha<\beta$ with the following property. On a bounded
real interval let $z(t)=z^0+tq$, $z^0,q$ real, $|q|_2=1$.
Up to a union of boundedly many intervals of length $O(h^\alpha)$,
every $t$ with $|W_v(z(t))+u-e|\le3h^\beta$ satisfies
\[
 \operatorname{dist}(z(t),\mathcal C_{\mathcal L})\le h^\alpha,
 \quad
 \min_{\sigma=\pm1}|q-\sigma p/|p|_2|_2\le h^\alpha
\]
for some listed line. The constants are uniform for bounded $u,e$
and intervals of bounded length.
\end{lemma}

\begin{proof}
Translate to a fixed compact interval and reduce $z^0$ modulo
one. On the resulting compact parameter box, for $0\le\ell\le1$
define
\begin{align*}
 F_{\mathrm{lin}}(t,\ell)&=\max_{0\le s\le\ell}|W_v(z(t+s))+u-e|,\\
 G_{\mathrm{lin}}(t,\ell)&=\min\left\{\ell,\min_{\mathcal L}
    \max\left(\operatorname{dist}(z(t),\mathcal C_{\mathcal L}),
          \min_{\sigma=\pm1}|q-\sigma p/|p|_2|_2\right)\right\},
\end{align*}
with the minimum over an empty list equal to one. Both functions
are continuous and definable in $\R_{\mathrm{an}}$.
For $\ell=0$ we have $G_{\mathrm{lin}}=0$. For $\ell>0$ and
$F_{\mathrm{lin}}=0$, Lemma~\ref{lem:four-lines} gives one line
class for which both distances vanish. Thus the compact subanalytic
\L{}ojasiewicz inequality gives $G_{\mathrm{lin}}\le
\Const F_{\mathrm{lin}}^c$ for some $c>0$.

Take a rational $0<\alpha<\min(1,c)\beta$. If $[t,t+h^\alpha]$
lies in the sublevel, then
\[
 G_{\mathrm{lin}}(t,h^\alpha)\le\Const(3h^\beta)^c=o(h^\alpha),
\]
so both distance tests hold at $t$. By cell decomposition the
exceptional subset has a uniformly bounded number of components.
A component of length greater than $2h^\alpha$ would contain
such an interval, a contradiction.
\end{proof}

We first normalize the slowly varying analytic factors in
\eqref{eq:weight-minors}, allowing their orders of vanishing
to vary.

Let $K_{\mathrm{par}}\subset\R^q$ and $J_{\mathrm{par}}\subset\R$ be
compact and let $F_1,\ldots,F_b$ be holomorphic on a common complex
neighborhood of $J_{\mathrm{par}}\times K_{\mathrm{par}}$. The constants depend
only on $J_{\mathrm{par}},K_{\mathrm{par}}$ and $F_1,\ldots,F_b$.

\begin{lemma}[Uniform jets]\label{lem:slow-jets}
There is an integer $L_{\mathrm{jet}}\ge0$ with the following property. Let
$A_{ij}(u,\zeta_{\mathrm{jet}})=\partial_1^j F_i(u,\zeta_{\mathrm{jet}})/j!$. For $u\in J_{\mathrm{par}}$,
$\zeta_{\mathrm{jet}}\in K_{\mathrm{par}}$, $0<s\le1$ define
\[
 M_{\mathrm{jet}}=\max_{1\le i\le b,\ 0\le j\le L_{\mathrm{jet}}}
                 |A_{ij}(u,\zeta_{\mathrm{jet}})|s^j .
\]
If $M_{\mathrm{jet}}=0$, all germs $F_i(\cdot,\zeta_{\mathrm{jet}})$ at $u$ vanish
identically. Otherwise for every fixed $R_{\mathrm{jet}}>0$, uniformly on
$|t|\le R_{\mathrm{jet}}$ as $s\downarrow0$,
\begin{equation}\label{eq:slow-jets}
 \frac{F_i(u+st,\zeta_{\mathrm{jet}})}{M_{\mathrm{jet}}}
   =\sum_{j=0}^{L_{\mathrm{jet}}}\frac{A_{ij}(u,\zeta_{\mathrm{jet}})s^j}{M_{\mathrm{jet}}}t^j+O_{R_{\mathrm{jet}}}(s).
\end{equation}
Thus along any sequence with $s\to0$, $M_{\mathrm{jet}}>0$, a subsequence
converges locally uniformly in $t$ to a vector of polynomials
of degree at most $L_{\mathrm{jet}}$, some possibly zero, with maximum absolute
coefficient one.
\end{lemma}

\begin{proof}
Fix $i$ and a point of $J_{\mathrm{par}}\times K_{\mathrm{par}}$.
By Noetherianity of the local ring of holomorphic germs the
ideals $(F_i,\partial_1 F_i,\ldots,\partial_1^l F_i)$ stabilize.
Thus on a neighborhood, for some $l$ and holomorphic $b_{ij}$,
\[
 \partial_1^{l+1}F_i=\sum_{j=0}^l b_{ij}\partial_1^jF_i.
\]
Differentiating and substituting for $\partial_1^{l+1}F_i$
gives corresponding identities at all higher orders. Shrink
to relatively compact neighborhoods, take a finite cover and
choose $L_{\mathrm{jet}}$ at least as large as every $l$.

By compactness a common $r_{\mathrm{jet}}>0$ ensures each disk
$|z-u|\le r_{\mathrm{jet}}$ at fixed $\zeta_{\mathrm{jet}}$
lies in one of the original neighborhoods. On the disk the
vector $Y_i=(\partial_1^jF_i)_{0\le j\le L_{\mathrm{jet}}}$
satisfies $Y_i'=B_iY_i$ with $B_i$ holomorphic and
$\|B_i\|\le\Const$.

Integration along segments and Gronwall's inequality give
\[
 \sup_{|z-u|\le r_{\mathrm{jet}}}|F_i(z,\zeta_{\mathrm{jet}})|
        \le \Const'\max_{j\le L_{\mathrm{jet}}}|A_{ij}(u,\zeta_{\mathrm{jet}})|.
\]
If $M_{\mathrm{jet}}=0$ the last maximum vanishes. Otherwise,
for $|t|\le R_{\mathrm{jet}}$ and
$R_{\mathrm{jet}}s<r_{\mathrm{jet}}/2$, Cauchy's estimates give
\[
 \frac{1}{M_{\mathrm{jet}}}
 \sum_{j>L_{\mathrm{jet}}}|A_{ij}(u,\zeta_{\mathrm{jet}})(st)^j|
 \le 2\Const's^{-L_{\mathrm{jet}}}
    (R_{\mathrm{jet}}s/r_{\mathrm{jet}})^{L_{\mathrm{jet}}+1}
 =O_{R_{\mathrm{jet}}}(s).
\]
The tail estimate proves \eqref{eq:slow-jets}. The vector of normalized
coefficients has maximum norm one and hence a convergent
subsequence with the same norm.
\end{proof}

\begin{lemma}[Preliminary reference estimate]\label{lem:block-base}
For the fixed $g$ there is $c_0>0$ such that for all sufficiently
small $h>0$ and every rectangle $Y$ of diameter $K_{\mathrm{box}}$
one has
\begin{equation}\label{eq:block-base}
 \|R_Y(z)\|\le h^{-4},\qquad
 |R_Y(z)(n,m)|\le h^{-4}h^{g\operatorname{dist}_\infty(n,m)}
\end{equation}
outside the following exceptions, uniformly for $|e|\le\Const_E$,
$\omega\in\Omega_{\mathrm{loc}}$ and every translated interaction.
\begin{enumerate}
\item On $z=z^0+tq+i\vartheta$ with $z^0,q,\vartheta$ real, $|q|_2=1$,
$\|\vartheta\|_\infty\le h^{10}$, the exceptional length on each
real interval of length at most $2\sqrt d$ is $O((K_{\mathrm{box}}+1)^d h^{c_0})$.
\item On a section curve in a sufficiently small fixed strip
the exceptional content per unit cube is $O((K_{\mathrm{box}}+1)^d h^{c_0})$.
\end{enumerate}
\end{lemma}

\begin{proof}
On a section discard the sets $\{|\phi_n|\le h^{1/2}\}$.
By Lemma~\ref{lem:initial} on each translated curve, with
$|e-u_n|\le\Const_E+m_{\mathrm{int}}$ and $h^{1/2}<1$, their
union has content $O((K_{\mathrm{box}}+1)^d h^{c/2})$ in the
fixed strip per unit cube. For a fixed column $m$ conjugate by
$h^{-g|n-m|}$. In both norms the Neumann series gives
\[
 \|R_Y\|\le\frac{h^{-1/2}}{1-2dh^{1/2-g}}\le2h^{-1/2}
\]
since the hopping norm is at most $2dh^{1-g}$ and
$2dh^{1/2-g}<1/2$ for small $h$. Undoing the weight proves
\eqref{eq:block-base}.

\paragraph{Aligned blocks.}
On a line let $\beta_0=1/(200(b_*+1))$ in
Lemma~\ref{lem:block-reduce} and take $\alpha_0$ from
Lemma~\ref{lem:block-align}. At $z^c=z^0+tq$ form $\mathcal R$
with cutoff $h^{\beta_0}$. Applying Lemma~\ref{lem:block-align}
at $z^c+n\omega$ for each site, we discard a total length
$O((K_{\mathrm{box}}+1)^d h^{\alpha_0})$.

Off the exceptional set the finite list allows only one
direction up to sign and hence a common set of moving coordinates.
By frequency separation two resonant sites at graph distance at
most two have the same moving indices and line label. Joining
such sites gives blocks with $X=\varnothing$. For each block,
\[
 |\psi_j|\le |\phi_j|+|A|\le h^{\beta_0}+\Const h^{\alpha_0}
         \le\Const' h^{\alpha_0}.
\]
With a spectator the last bound is less than
$\epsilon_{\mathrm{sp}}$ for small $h$, so the chain bound applies.
For an empty list $\mathcal R=\varnothing$ off the exceptional
set and the regular Neumann estimate suffices.

\paragraph{Intervals of small determinant.}
We estimate the length on which the modulus in
\eqref{eq:block-cleared} at the real center is at most
$h^{\beta_0}$. Fix a site. A local configuration specifies
the line chart, relative spectator indices, offsets at the
sites and neighbors, retained directions and included
denominators in \eqref{eq:block-C}. After absorbing the first
site translation into the initial phase, a block has
\[
 0=j_1<\cdots<j_b\le2(b_*-1),\qquad j_{i+1}-j_i\le2
\]
in spectator coordinates when present. All remaining displacements
are bounded, so there are boundedly many configuration types.

Allow the alphabet and $\omega\in\Omega_{\mathrm{loc}}$ to vary
jointly with the fixed finite margins. Impose the resonance and
alignment inequalities, regularity of the prescribed moving
neighbors and the spectator cutoffs of \eqref{eq:block-C}.
Every actual block satisfies the local tests. Conversely the
comparison in \eqref{eq:finite-return} uses only the local
data and margins.

Fix the interval length bound before reducing initial phases
modulo one. The powers of $h$ are rational, all arguments vary in
compact intervals and the formula for $W_C$ uses finitely many
minors. Hence the enlarged families are definable in
$\R_{\mathrm{an}}$ and cell decomposition bounds the component
counts uniformly.

Let $l_{\mathrm{bad}}(h)$ be the supremum of failure interval
lengths over the configurations, with value zero for the empty
family. Definable monotonicity gives continuity for small
$h>0$. If $l_{\mathrm{bad}}(h)\to0$, extend by zero at $h=0$.
The compact subanalytic \L{}ojasiewicz inequality then gives
$l_{\mathrm{bad}}(h)\le\Const h^{c_1}$ for some $c_1>0$.

Otherwise there would be intervals of uniformly positive length
for $h\downarrow0$ in a single chart and configuration type.
Passing to convergent endpoints produces a common open subinterval
of positive length on which all local conditions and the sublevel
test hold. Translating its midpoint to $t=0$ gives the lifts
\[
 x(t)=x_0+\upsilon t,\qquad a(t)=a^0+t a^1,\qquad
                  y(t)=y^0+\upsilon_{\mathrm{sp}} t
\]
with the spectator expression omitted if absent. Pass to
limits of the compact data, in particular $x_0\to x_{0,\infty}$.
Since $q\to\pm p/|p|_2$ and $p_1\ne0$,
\[
 a^0,a^1,\upsilon_{\mathrm{sp}}\to0,\qquad
 \upsilon=q_1/p_1\to\upsilon_\infty\ne0 .
\]
Let $Q_{\mathrm{clr}}(t)=\prod_w\psi_w(t)$ over the included
neighbors in \eqref{eq:block-C}, with empty product one.
In each minor the coefficient of $\psi_w^{-1}$ is a restriction
of $-h^2d_wd_w^{\mathsf t}$ and has rank at most one.
By multilinearity as in \eqref{eq:all-four-test}, one factor
per neighbor clears every minor even for coincident denominators.
The holomorphic list
\begin{equation}\label{eq:block-slow}
 \big\{Q_{\mathrm{clr}}(t) B(t):
                        B\text{ belongs to }\eqref{eq:weight-minors}\big\}
\end{equation}
has sum of moduli comparable to $|Q_{\mathrm{clr}}|W_C$.
For the jet estimate take $s=\max(h,|a^1|,|\upsilon_{\mathrm{sp}}|)$,
omitting absent terms. With $u=st$ we have
\[
 a(t)=a^0+u(a^1/s),\qquad
 y(t)=y^0+u(\upsilon_{\mathrm{sp}}/s).
\]
Both normalized slopes, the initial arguments and $h$ lie in
fixed compact sets. After clearing, the list is holomorphic in
a common complex neighborhood even if a limiting denominator
vanishes. The term $h^{2b}Q_{\mathrm{clr}}$ is nonzero at the
midpoint before passage to the limit.

By Lemma~\ref{lem:slow-jets} at $u=0$ we have a common
normalization $\mathcal J_{\mathrm{jet}}>0$ and a subsequence
on which the normalized list converges locally uniformly to
polynomials in $t$ with at least one nonzero component.

\paragraph{Separating the fast variable.}
Allow $x$ to vary independently and form
\[
           \mathcal P_h(t,x)=Q_{\mathrm{clr}}(t)P_h(t,x)\det \mathscr{M}(t,x)/\mathcal J_{\mathrm{jet}} .
\]
Expand the determinant in the diagonal entries of
$\mathscr M-C$. A term with a $k$-row principal minor has
$b-k$ remaining factors, each contributing either a term
$-h^2/\phi_w(x)$ or a summand in the integral representation
\[
 A(x,a)=\sum_{i>1}a_i\int_0^1 v'(b_i+p_ix+s'a_i)\,\dd s'.
\]
Each moving reciprocal cancels its own factor in $P_h$.
Thus each term is a normalized member of \eqref{eq:block-slow}
times an analytic factor. Since the spectator phase and the
transverse error have vanishing slopes, these factors converge
locally uniformly on a fixed strip of $x$ to one-periodic
functions independent of $t$. Hence
\[
 \mathcal P_h(t,x)\longrightarrow
 \mathcal P(t,x)=\sum_{l=0}^{L_{\mathrm{jet}}} b_l(x)t^l,
 \qquad b_l(x+1)=b_l(x)
\]
with analytic coefficients. On the common interval we have
\[
 |\mathcal P_h(t,x_0+\upsilon t)|
 \le h^{\beta_0}|Q_{\mathrm{clr}}|W_C/\mathcal J_{\mathrm{jet}}
 =O(h^{\beta_0}).
\]
By analytic uniqueness, $\mathcal P(t,x_{0,\infty}+\upsilon_\infty t)=0$
for every real $t$. Thus for fixed $x\in\R$, periodicity gives
\[
 \mathcal P\big((x-x_{0,\infty}+j)/\upsilon_\infty,x\big)=0
      \quad(j\in\Z)\qquad\Longrightarrow\qquad
 \mathcal P(\cdot,x)=0.
\]
Choose $t_*$ in the interval where some limiting polynomial
of the normalized list is nonzero. By the comparison in
\eqref{eq:block-slow} and \eqref{eq:finite-return},
\[
 \sup_{x\in\T}|\mathcal P_h(t_*,x)|
 \ge c\eta_{\mathrm{ret}}
   \frac{|Q_{\mathrm{clr}}(t_*)|W_C(t_*)}{\mathcal J_{\mathrm{jet}}}
 \ge c'\eta_{\mathrm{ret}}>0,
\]
contradicting uniform convergence to zero.

For an empty family take $c_1=1$. Choose $c_0$ as the minimum
of $\alpha_0,c_1$ and, in dimension four, half the section
sublevel exponent. Summation over at most $(K_{\mathrm{box}}+1)^d$
sites yields the required exceptional length.

Off the exceptional set, Lemma~\ref{lem:block-reduce} gives
in both norms, since $X=\varnothing$,
\begin{align*}
 s_{\min}(H_{\mathcal R}^{-1}S)
 &\ge h^{(b_*+1)\beta_0}-\Const h^{1/2}
      \ge\tfrac12h^{(b_*+1)\beta_0},\\
 \|S^{-1}\|&\le2 h^{-(b_*+1)\beta_0}\|H_{\mathcal R}^{-1}\|
           \le2h^{-2-(b_*+1)\beta_0}.
\end{align*}
The triangular factors in block inversion differ from the
identity by $O(h^{31/32-\beta_0})=o(1)$. Before undoing the
weights, the resolvent identity absorbs the diagonal perturbation
from $i\vartheta$ since $h^{10-2-(b_*+1)\beta_0}=o(1)$.

Each endpoint changes distance by at most $2b_*$. Thus restoring
the original distances costs at most $h^{-4b_*g}$ and
$2+(b_*+1)\beta_0+4b_*g<4$ proves \eqref{eq:block-base}.
\end{proof}

\subsection{Partition of the resonant sites}

From here on we take $\omega\in\Omega_0$. Both the orbit
count and the spacing of sites on a long lattice line require
the full arithmetic bounds in \eqref{eq:three-dio}.

\begin{lemma}[Partition into separated blocks]\label{lem:msa-partition}
Take $0<\beta<1/(100(b_*+1))$ rational and choose
$\alpha$ as in Lemma~\ref{lem:block-align}. There is
$A_{\mathrm{part}}$ such that for any fixed $A>A_{\mathrm{part}}$,
all sufficiently large $\lambda$ and
$(\log\lambda)^{A_{\mathrm{part}}}\le K_{\mathrm{fib}}=L(Y)\le(\log\lambda)^A$,
the resonant sites at any real center $z^c$ admit a partition
as in Lemma~\ref{lem:block-reduce} with
\begin{equation}\label{eq:block-size}
              |\mathcal R|\le\Const K_{\mathrm{fib}},\qquad |X|\le\Const K_{\mathrm{fib}}^{1-\delta}.
\end{equation}
The constants in \eqref{eq:block-size} are independent of
$\alpha,\beta,A$. For each listed line the blocks have common
transverse affine functions and boundedly many spectator indices.
\end{lemma}

\begin{proof}
Let $X_0$ consist of the sites of $\mathcal R$ at phase distance
$>2h^\alpha$ from every $\mathcal C_{\mathcal L}$. Approximate the
diagonal functions $F_u(z)=W_v(z)+u-e$ as in
Lemma~\ref{lem:count-bad} with exponent $\beta\log\lambda+\log4$.
The phases of $X_0$ belong to the closed semialgebraic set
\begin{align*}
 E_{\mathrm{far}}&=\{z\in[0,1]^d:
       \min_{u\in\mathcal U_{\mathrm{int}}}|P_u(z)|\le2h^\beta,\
       \operatorname{dist}(z,\mathcal C_{\mathcal L})
          \ge 3h^\alpha/2\ \text{for all }\mathcal L\},\\
 \|P_u-F_u\|_\infty&\le h^\beta/4,\qquad
 E_{\mathrm{far}}\subset\{\min_u|F_u|\le 3h^\beta\}.
\end{align*}
The finite list of integer directions gives bounded tube complexity,
hence total complexity $(\log\lambda)^{O(1)}$.

Since $E_{\mathrm{far}}$ misses the $h^\alpha$-tubes,
Lemmas~\ref{lem:block-align} and~\ref{lem:initial} bound the line
length and section content respectively by
\[
 O(h^\alpha)+O(h^{c\beta})=o(K_{\mathrm{fib}}^{-\Const_0}).
\]
The diameter bound for connected sets excludes every forbidden
segment and arc. With the lower corner of $Y$ as origin,
\eqref{eq:joint-count} yields
\[
 |X_0|\le\Const(\log\lambda)^{\Const_{\mathrm{deg}}}K_{\mathrm{fib}}^{9/10}
 \le K_{\mathrm{fib}}^{1-\delta},\qquad
 A_{\mathrm{part}}(1/10-\delta)>\Const_{\mathrm{deg}},
\]
upon choosing $A_{\mathrm{part}}$ large. For an empty list
$X=\mathcal R=X_0$ suffices.

For two sites in one tube denote the difference of their moving
indices by $k$. For each row $a'$ in a fixed integral basis of
the annihilator of $p$, a nonzero $a'k$ would give by
\eqref{eq:three-dio}
\[
 c_{a'}K_{\mathrm{fib}}^{-101/100}
 \le\|(a'k)\omega\|_{\T}\le\Const_{a'}h^\alpha
 =o(K_{\mathrm{fib}}^{-101/100}),
\]
since $|a'k|=O_{a'}(K_{\mathrm{fib}})$. Thus $k\in\Z p$ by
primitivity. Shifting $x$ by the corresponding multiples of
$\omega$ gives lifts with common transverse affine functions
$a$ satisfying $\sup_{B(z^c,2h^{3\beta})}|a|\le\Const h^\alpha$.

For each spectator offset, compactness of translates and levels
of $v$ and the divided differences in Lemma~\ref{lem:block-reduce}(2)
give
\[
 |v(y+j\omega)+u_j-e|\le\Const h^\alpha
 \quad\Longrightarrow\quad
 y+j\omega\in\bigcup_{\nu=1}^{N_{\mathrm{sp}}} I_\nu,\qquad
 N_{\mathrm{sp}}=O(1),\quad |I_\nu|=O(h^{c\alpha}).
\]
Each interval contains at most one such phase by
\eqref{eq:three-dio}. Hence for small $h$ the number of
lattice lines is bounded independently of $\alpha$ and
$|\mathcal R|\le|X_0|+O(1)(K_{\mathrm{fib}}+1)$,
as required in \eqref{eq:block-size}.

\paragraph{Separation of the components.}
For each label join sites with identical moving indices and
spectator gaps one or two. Without a spectator take singleton
components. Otherwise the chain bound applies since
$\Const h^\alpha\le\epsilon_{\mathrm{sp}}$, giving component
size at most $b_*$.

Mark multiply labeled sites, both endpoints of pairs of
different labels at distance at most two and all sites within
two steps of $X_0$. Parallel lines of different labels are
excluded by separation. For nonparallel lines at angle
$\theta$, the part of one within Euclidean distance two of the
other has length at most $4/|\sin\theta|=O(1)$ by finiteness of
the directions. Adjoin to $X_0$ every component meeting a mark.
The resulting set $X$ satisfies
\[
 |X|\le|X_0|+O(b_*)(1+|X_0|)=O(K_{\mathrm{fib}}^{1-\delta}).
\]

Consider a surviving site and a resonant neighbor within two
steps. A neighbor in $X_0$ or with a different label would
have marked the site. For the same label, frequency separation
excludes a nonzero moving displacement of at most two steps.
Hence both sites belong to one surviving component, proving
separation and \eqref{eq:block-size}.

\end{proof}

\subsection{Finite projections and products over the sheets}

Let $\mathbb D_r(w)$ denote the open disk of radius $r$ about
$w$ in $\C$ and abbreviate $\mathbb D_r(0)$ to $\mathbb D_r$.

The projection below allows a holomorphic determinant to be
tested on all local branches at once. On an affine line
$z=z_0+tq$ of unit direction $q$ we always use the coordinate
$t$, so every fiber is a singleton.

\begin{lemma}[Finite projection]\label{lem:projection}
Fix $d\ge1$ and an integer $D_{\mathrm{pr}}\ge1$. There are constants
$0<c<1/10$ and $\Const\ge1$ depending only on $d,D_{\mathrm{pr}}$
with the following property. Let $\Gamma\subset\C^d$ be an
irreducible affine algebraic curve of degree at most $D_{\mathrm{pr}}$.
For $z\in\Gamma$ and one or two prescribed positive radii, one
can choose a single complex linear functional $\pi$ of norm one
such that for each prescribed radius $r_{\mathrm{pr}}$ the map
$p(x)=\pi(x-z)$ and its domain
\[
 U_{\mathrm{pr}}=\Gamma\cap B(z,r_{\mathrm{pr}})\cap
                 p^{-1}(\mathbb D_{4cr_{\mathrm{pr}}})
\]
satisfy $\Gamma\cap B(z,cr_{\mathrm{pr}})\subset U_{\mathrm{pr}}$.
The map $p:U_{\mathrm{pr}}\to\mathbb D_{4cr_{\mathrm{pr}}}$ is
proper and finite of degree $1\le m_{\mathrm{pr}}\le D_{\mathrm{pr}}$. Outside
finitely many values it is a covering. For every holomorphic $f$
on $U_{\mathrm{pr}}$ the product
\[
 \mathcal P_f(w)=\prod_{\substack{x\in U_{\mathrm{pr}}\\p(x)=w}}f(x)
\]
over the regular sheets extends holomorphically to
$\mathbb D_{4cr_{\mathrm{pr}}}$. At every exceptional value the
formula holds with positive integer multiplicities summing to $m_{\mathrm{pr}}$.
In particular $\mathcal P_f(w)=0$ precisely when $f$ vanishes at
some point of the fiber over $w$.

For $|w_0|\le 2cr_{\mathrm{pr}}$ and $0<\delta_{\mathrm{pr}}\le cr_{\mathrm{pr}}$,
\begin{equation}\label{eq:projection-cover}
 U_{\mathrm{pr}}\cap p^{-1}(\mathbb D_{\delta_{\mathrm{pr}}}(w_0))
 \subseteq \bigcup_{\substack{y\in U_{\mathrm{pr}}\\p(y)=w_0}}
 B\big(y,\Const r_{\mathrm{pr}}(\delta_{\mathrm{pr}}/r_{\mathrm{pr}})^{1/D_{\mathrm{pr}}}\big).
\end{equation}
\end{lemma}

\begin{proof}
For a line take $\pi(x)=\sum_i\bar q_i x_i$. The conclusions
follow directly from $p(z+tq)=t$ for any $0<c<1/10$,
with $c=1/16$ when $d=1$. For the remaining curves $d\ge2$.
Translation and dilation reduce the argument for one radius to
$z=0$ and $r_{\mathrm{pr}}=1$. We first choose $\pi$ so that
\begin{equation}\label{eq:projection-gap}
 |\pi(x)|\ge 5c\qquad(x\in\Gamma,\ |x|=1).
\end{equation}

\emph{Complexity of the sphere trace.}
For $q$ off the projective closure $\overline\Gamma$, choose
hyperplanes through $q$ so that
\[
 \varnothing\ne\overline\Gamma\cap\{H_1=0\}\ \text{is finite},\qquad
 \overline\Gamma\cap\{H_1=H_2=0\}=\varnothing .
\]
For $H_0(q)\ne0$ the map $[H_0:H_1:H_2]$ has no base point on
$\overline\Gamma$ and misses $[1:0:0]$ there. The ratio $H_1/H_2$
has a zero without vanishing identically. A generic line pulls
back to a hyperplane section, so the plane image has degree
at most $D_{\mathrm{pr}}$.

Pulling back the plane equation separates $q$ from the curve.
A basis of the dehomogenized equations as $q$ varies gives
\[
 \Gamma=\{P_1=\dots=P_s=0\},\qquad
 s\le\binom{d+D_{\mathrm{pr}}}{d},\qquad \deg P_j\le D_{\mathrm{pr}}.
\]
Real and imaginary parts therefore give bounded semialgebraic
complexity for the sphere trace.

\emph{Choice of direction.}
A two-dimensional trace would contain an open piece of the
smooth locus by semialgebraic cell decomposition. A regular
holomorphic parametrization $x(u)$ there would give
\[
 0=\Delta|x(u)|^2=4|x'(u)|^2>0.
\]
Subdividing smooth graph cells by derivative signs gives
boundedly many points and coordinatewise monotone arcs.
Each arc has length at most $2\cdot2d=4d$ by total variation.
Thus a $c$-net of the trace has size $O_{d,D_{\mathrm{pr}}}(c^{-1})$.

For a unit complex linear functional chosen uniformly on the unit
sphere of the dual space and any fixed unit vector $v$, unitary
invariance gives
\[
 \mathbb P\{|\pi(v)|<s\}=1-(1-s^2)^{d-1}\le (d-1)s^2
                 \qquad(0<s<1).
\]
In fact, normalizing independent standard complex Gaussians
yields the beta law with parameters $1,d-1$ for the squared
modulus of the first coordinate. The union bound on the two
rescaled nets gives
\[
 \mathbb P\{\min_{\text{net points }v}|\pi(v)|<6c\}
 \le O_{d,D_{\mathrm{pr}}}(c^{-1})(d-1)(6c)^2<1
\]
for small $c$. Functionals constant on $\Gamma$ form a null
subspace. A remaining choice produces \eqref{eq:projection-gap}
at both scales since $\|\pi\|=1$ and $6c-c=5c$.

\emph{Properness and multiplicities.}
Since $\|\pi\|=1$, $\Gamma\cap B(0,c)\subset U_{\mathrm{pr}}$.
For compact $K\subset\mathbb D_{4c}$, \eqref{eq:projection-gap}
gives
\[
 U_{\mathrm{pr}}\cap p^{-1}(K)
 =\Gamma\cap\overline{B(0,1)}\cap p^{-1}(K).
\]
Thus $p$ is proper with at most $D_{\mathrm{pr}}$ points per
fiber by B\'ezout's theorem.

The singular points and critical points on the smooth locus are
finite since criticality is algebraic and $\mathrm dp$ is
generically nonzero in characteristic zero. Off their images
$p$ is a proper local biholomorphism. Its image is open, closed
and nonempty since finitely many finite fibers cannot cover an
open part of $\Gamma$. Connectedness gives a covering of degree
$1\le m_{\mathrm{pr}}\le D_{\mathrm{pr}}$.

At an exceptional $w_0$ take neighborhoods of the fiber points
$y$ with disjoint closures. Properness confines nearby fibers
to their union. The sheet count $m_y$ in each neighborhood is
constant on a small punctured disk, positive by density of
ordinary points and unchanged upon shrinking by properness.
Local labeling and symmetry give holomorphy off $w_0$ with
\[
 \lim_{w\to w_0}\mathcal P_f(w)=\prod_{p(y)=w_0} f(y)^{m_y},
 \qquad \sum_{p(y)=w_0}m_y=m_{\mathrm{pr}},
\]
where the fiber lies in $U_{\mathrm{pr}}$. Riemann's removable
singularity theorem yields the extension.

\emph{Lifting disks.}
For any unit complex linear functional $\ell$ consider
\[
 A_\ell(w,T)=
 \prod_{\substack{y\in U_{\mathrm{pr}}\\p(y)=w}}(T-\ell(y))
\]
with the multiplicities just established. For each $|T|\le1$
the product is holomorphic in $w$ and bounded by $2^{D_{\mathrm{pr}}}$.
Cauchy's derivative estimate on disks of radius $c/2$ centered
in $|w|\le3c$ gives
$|\partial_w A_\ell(w,T)|\le \Const_{d,D_{\mathrm{pr}}}$.
If $x\in U_{\mathrm{pr}}$ and $|p(x)-w_0|<\delta_{\mathrm{pr}}$, the segment
from $p(x)$ to $w_0$ lies in $|w|\le3c$. Taking $T=\ell(x)$
makes $A_\ell(p(x),T)=0$, hence
\[
 \prod_{\substack{y\in U_{\mathrm{pr}}\\p(y)=w_0}}
             |\ell(x-y)|\le \Const_{d,D_{\mathrm{pr}}}\delta_{\mathrm{pr}}.
\]
Apply the unit sphere estimate to at most $D_{\mathrm{pr}}$
directions $(x-y)/|x-y|$ with $y\ne x$ to choose $\ell$ with
$|\ell(x-y)|\ge c_{d,D_{\mathrm{pr}}}|x-y|$ throughout the
fiber $F_0=U_{\mathrm{pr}}\cap p^{-1}(w_0)$. Hence
\begin{align*}
 (c_{d,D_{\mathrm{pr}}}\operatorname{dist}(x,F_0))^{m_{\mathrm{pr}}}
 &\le \Const_{d,D_{\mathrm{pr}}}\delta_{\mathrm{pr}},\\
 \operatorname{dist}(x,F_0)
 &\le\Const'_{d,D_{\mathrm{pr}}}\delta_{\mathrm{pr}}^{1/m_{\mathrm{pr}}}
 \le\Const'_{d,D_{\mathrm{pr}}}\delta_{\mathrm{pr}}^{1/D_{\mathrm{pr}}}
\end{align*}
since $\delta_{\mathrm{pr}}<1$. Rescaling and increasing the
constant produces \eqref{eq:projection-cover}.
\end{proof}

\paragraph{Comparison of weights on a fiber.}

\begin{lemma}[Products over the sheets]\label{lem:slow-weights}
Use the finite projection $p_{\mathrm{pr}}$ on $U_{\mathrm{pr}}$ of
Lemma~\ref{lem:projection}, with bounded curve degree and base
disk containing $\mathbb D_{16r_{\mathrm{base}}}$. Consider a bounded number
of continuous nonnegative weights $W$ on the domain, each
uniformly comparable to $\max_j |P_j(z)|$ for a bounded
list of polynomials of bounded degree. Denote the product by
\[
 N_W(w)=\prod_{p_{\mathrm{pr}}(z)=w,\ z\in U_{\mathrm{pr}}} W(z)
\]
with all sheet multiplicities. For every $0<\epsilon<1$, on a
common subset of $\mathbb D_{r_{\mathrm{base}}}$ of relative area at least
$1-\epsilon$,
\begin{equation}\label{eq:slow-weights}
              N_W(w)\ge c_\epsilon\max_{|w'|\le8r_{\mathrm{base}}}N_W(w')
                       \qquad\text{for every }W .
\end{equation}
Estimate \eqref{eq:slow-weights} also holds on a common subset of $[-r_{\mathrm{base}},r_{\mathrm{base}}]$ of relative
length at least $1-\epsilon$, with complex maxima over $|w'|\le8r_{\mathrm{base}}$.
The constant $c_\epsilon>0$ is independent of the scale, the
curve, the polynomial coefficients and the individual weights
once the bounds in the hypotheses are fixed.
\end{lemma}

\begin{proof}
Bounded fiber size allows us to take $W=\max_j|P_j|$.
Omit $N_W\equiv0$ and choose a maximizing fiber over
$|w|\le8r_{\mathrm{base}}$ by continuity with multiplicities.
The unit sphere estimate in Lemma~\ref{lem:projection}
excludes measure $O(c^2)$ per nonzero vector of values, so
for small $c$ there exists
\[
 P=\sum_j a_jP_j,\qquad \sum_j|a_j|^2=1,\qquad
 |P(z)|\ge cW(z)\quad\text{on the maximizing fiber}.
\]
The holomorphic product $G=\mathcal P_P$ therefore satisfies
\[
 |G(w)|\le \Const N_W(w),\qquad
 \max_{|w|\le8r_{\mathrm{base}}}|G(w)|\ge c\max_{|w|\le8r_{\mathrm{base}}}N_W(w).
\]

We claim that every nonconstant $G$ has bounded valency.
Denote by $\Sigma$ the plane image closure of $(p_{\mathrm{pr}},P)$
on the original curve $\Gamma$. Since $p_{\mathrm{pr}}$ is
nonconstant, $\Sigma$ is an irreducible curve. Chevalley's
theorem leaves only finitely many missing points. A generic
line avoids them, so B\'ezout's theorem on the pullback gives
\[
 \deg\Sigma\le(\deg\Gamma)\max(1,\deg P).
\]
Let $t_1,\ldots,t_a$ be the roots over an algebraic closure of
$\C(w)$ of the plane equation in the second variable.
For generic $w$ all sheet values of $P$ occur among the roots.
With $m$ the fiber degree, $G$ is therefore a root of
\[
 \prod_{(i_1,\ldots,i_m)\in\{1,\ldots,a\}^{m}}
       (X-t_{i_1}\cdots t_{i_m}),
\]
where ordered tuples permit repetitions. The coefficients are
symmetric in the roots, hence rational in $w$ of bounded degree
by the elementary symmetric function formulas. Clearing
denominators gives a bounded-degree equation for $G$.

Choose an irreducible factor $Q_{\mathrm{alg}}$ vanishing on
the graph. Nonconstancy excludes a factor $X-b$ for any constant
$b$, whence
\[
 0\not\equiv Q_{\mathrm{alg}}(w,b)
 =Q_{\mathrm{alg}}(w,b)-Q_{\mathrm{alg}}(w,G(w))
 =(b-G(w))H_b(w)
\]
with $H_b$ holomorphic. Every zero of $G-b$ is a zero of
$Q_{\mathrm{alg}}(\cdot,b)$ of at least the same multiplicity,
so the preimage count is at most $\deg Q_{\mathrm{alg}}$.

For the normalization
\[
 \mathfrak f(t)=\frac{G(r_{\mathrm{base}}t)}
                     {\max_{|w|\le r_{\mathrm{base}}}|G(w)|}
\]
and $|a|=2$, all zeros of $\mathfrak f-a$ lie outside
$\overline{\mathbb D}_1$. Denote circular means by
$\langle\cdot\rangle$. Jensen's formula at radius $12$ and
averaging over $a$ give
\begin{align*}
 \langle\log|\mathfrak f-a|\rangle_{|t|=12}
 &\le\log3+\Const\log12,\\
 \langle\log\max(2,|\mathfrak f|)\rangle_{|t|=12}
 &\le\log3+\Const\log12.
\end{align*}
By the Poisson inequality for $\log^+|\mathfrak f|$,
\[
 \max_{|t|\le10}\log^+|\mathfrak f(t)|
 \le\frac{12+10}{12-10}(\log3+\Const\log12).
\]
The bounds include constant $\mathfrak f$.

By Montel's theorem every sequence admits a locally uniformly
convergent subsequence on $\mathbb D_{10}$. The limit has
maximum modulus one on $\overline{\mathbb D}_1$, hence only
finitely many zeros there. By dominated convergence along such
subsequences, the relative area on $\mathbb D_1$ and relative
length on $[-1,1]$ of $\{|\mathfrak f|<\epsilon_{\mathrm{sub}}\}$
tend uniformly to zero as $\epsilon_{\mathrm{sub}}\downarrow0$.

The bound at radius ten compares the maxima at radii one and
eight. Rescaling and taking the finite union of exceptional
sets proves both versions of \eqref{eq:slow-weights}.
\end{proof}

For $W_C$, every member $F$ of \eqref{eq:weight-minors}
is holomorphic and uniformly bounded on the polydisk of radius
$c h^\beta$ about $z^c$ since the included spectator denominators
have modulus at least $h^\beta/4$ for small fixed $c$.
Cauchy's estimates for the Taylor polynomial $T_lF$ give
\[
 \sup_{B(z^c,2h^{3\beta})}|F-T_lF|
 \le\Const_l h^{2\beta(l+1)}=o(h^{2b_*}),\qquad
 2\beta(l+1)>2b_* .
\]
The empty minor gives $\max_F|F|\ge h^{2b}$, so
$\max_F|T_lF|\asymp_1 W_C$ uniformly even at repeated eigenvalues.
The degree $l$ may depend on $\beta$ and remains fixed throughout
the projection argument.

\subsection{Passing to a smaller base disk}

\paragraph{A disk estimate with a prescribed zero count.}
For a holomorphic product over the sheets, its size at one point
controls the zero-free factor. The number of zeros controls the
additional loss when the disk shrinks.

\begin{lemma}[A lower bound away from zeros]\label{lem:msa-scalar}
Suppose $f$ is holomorphic near $\overline{\mathbb D}_4$,
$|f|\le1$ there and $|f(\zeta_*)|\ge\ee^{-J}$ at some
$|\zeta_*|\le1/2$, where $J\ge1$. Let $a_1,\ldots,a_k$ be
its zeros in $\overline{\mathbb D}_2$, with multiplicities.
Then $k\le J/\log(3/2)$ and for $0<\epsilon_{\mathrm{zero}}\le1$
\begin{equation}\label{eq:msa-scalar}
 |f(\zeta)|\ge\ee^{-5J}(\epsilon_{\mathrm{zero}}/5)^k
 \qquad
 \left(\zeta\in\overline{\mathbb D}_1\setminus
        \bigcup_{j=1}^k\mathbb D_{\epsilon_{\mathrm{zero}}}(a_j)\right).
\end{equation}
\end{lemma}

\begin{proof}
Use the disk Blaschke factors
\[
 B_a(\zeta)=\frac{4(\zeta-a)}{16-\bar a\zeta},\qquad
 f_0=f\Big/\prod_{j=1}^k B_{a_j}.
\]
Since $|B_a|=1$ on $|\zeta|=4$, the maximum modulus principle
gives $|f_0|\le1$ on $\overline{\mathbb D}_4$. In particular
\[
 \ee^{-J}\le |f(\zeta_*)|\le(10/15)^k=(2/3)^k,
 \qquad k\le J/\log(3/2).
\]
For $u_0=-\log|f_0|$, nonnegative harmonic on $\mathbb D_2$,
Harnack's inequality gives
\[
 \max_{|\zeta|\le1}u_0(\zeta)\le3u_0(0)
 \le3\cdot\tfrac53u_0(\zeta_*)\le5J .
\]
On the unit disk $|16-\bar a\zeta|\le18$, so
$|B_a(\zeta)|\ge|\zeta-a|/5$. Multiplication proves
\eqref{eq:msa-scalar} also for $k=0$.
\end{proof}

Fix a rational $0<\beta<1/(100(b_*+1))$ with $10\beta<c_0$
and take $\alpha$ from Lemma~\ref{lem:block-align}.
For a test curve through $z_0$ with
$\|\operatorname{Im}z_0\|_\infty\le h^{10}$ choose a single
projection at radii $h^{3\beta}$ and $h^6$ by
Lemma~\ref{lem:projection}. Denote the projection constant by
$c_*$ and the degree bound by $D_{\mathrm{pr}}$, taking degree
one if only lines are used.

For a tested line $z=z_0+wq$ of unit real direction take
the orthogonal coordinate $w$ and measure exceptions by length
on the real diameter, even for lines in the second family.
For every other curve use area on the full base disk.
Holomorphic estimates always use complex disks.

Work on the larger projection domain, contained in
$B(\operatorname{Re}z_0,2h^{3\beta})$. For a rectangle $Y$
of diameter $K_{\mathrm{fib}}$ the required estimates on a fiber are
\begin{equation}\label{eq:block-bridge}
 \|R_Y(z)\|\le h^{-gK_{\mathrm{fib}}/8},\qquad
 |R_Y(z)(n,m)|\le h^{-gK_{\mathrm{fib}}/8}h^{g\operatorname{dist}_\infty(n,m)}
       \qquad(n,m\in Y).
\end{equation}
Both inequalities must hold at every point over the base parameter.

\begin{lemma}[Shrinking the projection disk]\label{lem:msa-shrink}
Let $0<\xi<\beta$ and $0<r_{\mathrm{base}}\le (c_*/8)h^{5\beta}$.
Assume $(\log\lambda)^{A_{\mathrm{part}}}\le K_{\mathrm{fib}}\le(\log\lambda)^A$
with $A$ fixed as in Lemma~\ref{lem:msa-partition}. For
\[
 k_{\mathrm{clip}}=\lfloor K_{\mathrm{fib}}^{\delta/3}\rfloor,\qquad
 Y_n=Y\cap(n+[-k_{\mathrm{clip}},k_{\mathrm{clip}}]^d),
\]
suppose each clipped rectangle $Y_n$ satisfies
\eqref{eq:block-bridge} on every sheet, with its own diameter,
off a set of relative measure at most $h^\xi$ in the base
disk of radius $r_{\mathrm{base}}$. The exceptional set may
depend on $n$. In the disk of radius $r_{\mathrm{base}}h^\xi$,
outside a set of relative measure at most $h^\xi$, every
sheet satisfies
\[
 \|R_Y(z)\|\le h^{-D_{\mathrm{loss}}},\qquad
 |R_Y(z)(n,m)|\le h^{-D_{\mathrm{loss}}}h^{g|n-m|},\qquad
 D_{\mathrm{loss}}=\Const_{\mathrm{inv}}(\beta+\xi/\beta)K_{\mathrm{fib}}+4 .
\]
The constant $\Const_{\mathrm{inv}}$ is independent of
$\alpha,\beta,\xi,A$. The threshold for $\lambda$ may depend on
the four exponents.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:msa-partition} at $z^c=\operatorname{Re}z_0$
and let $S$ be the holomorphic Schur complement on $\mathcal R$.
If $\mathcal R$ is empty the weighted Neumann estimate implies the result.
Otherwise define
\[
 \mathfrak h_{\mathrm{det}}(w)=\mathcal P_{\det S}(w),\qquad
 \mathcal N(w)=\prod_{p_{\mathrm{pr}}(z)=w}\prod_{\text{blocks}} W_C(z)
\]
where $p_{\mathrm{pr}}$ denotes the larger projection and both
products count multiplicities. Only $\mathfrak h_{\mathrm{det}}$
is required to be holomorphic. We use the positive function
$\mathcal N$ for pointwise comparisons.

\paragraph{Counting zeros on the larger disk.}
The regular inverse and original matrix bounds give
$\|S\|\le\Const$, hence
$|\mathfrak h_{\mathrm{det}}|\le\Const^{D_{\mathrm{pr}}|\mathcal R|}$.
For small $h$ the projection domain lies in the fixed strip of
Lemma~\ref{lem:block-base} with real parts in a single unit cube.
At radius $r_{\mathrm{ref}}=(c_*/8)h^{5\beta}$ discard parameters
where \eqref{eq:block-base} fails on any sheet.

Projection is $1$-Lipschitz. Summing squared covering radii for
sections and using fixed imaginary part along the real diameter
for lines gives
\begin{align*}
 \frac{\text{discarded area}}{\pi r_{\mathrm{ref}}^2}
 &\le\Const(K_{\mathrm{fib}}+1)^{2d}h^{2(c_0-5\beta)}\le h^\xi,\\
 \frac{\text{discarded length}}{2r_{\mathrm{ref}}}
 &\le\Const(K_{\mathrm{fib}}+1)^d h^{c_0-5\beta}\le h^\xi,
\end{align*}
since $5\beta+\xi<10\beta<c_0$ and $K_{\mathrm{fib}}$ is
polylogarithmic. At any retained $w_*$ the compression formula
on each sheet gives
\[
 \|S^{-1}\|\le\|R_Y\|\le h^{-4}
 \quad\Longrightarrow\quad
 |\mathfrak h_{\mathrm{det}}(w_*)|\ge h^{4D_{\mathrm{pr}}|\mathcal R|}.
\]

For small $h$ we have
\begin{align*}
 \overline{\mathbb D}_{8r_{\mathrm{base}}}
 &\subset\overline{\mathbb D}_{h^{4\beta}}
 \subset\mathbb D_{2h^{4\beta}}(w_*),\\
 \overline{\mathbb D}_{c_*h^{3\beta}}(w_*)
 &\subset\mathbb D_{4c_*h^{3\beta}},\qquad
 \log\frac{c_*h^{3\beta}}{2h^{4\beta}}
 \ge\tfrac\beta2\log(1/h).
\end{align*}
Thus Jensen's formula centered at $w_*$ and \eqref{eq:block-size}
bound the zero count $k_{\mathrm{out}}$ in $|w|\le h^{4\beta}$ by
\[
 k_{\mathrm{out}}\le
 \frac{D_{\mathrm{pr}}|\mathcal R|(\log\Const+4\log(1/h))}
      {(\beta/2)\log(1/h)}
 \le\Const K_{\mathrm{fib}}/\beta .
\]

\paragraph{A common fiber for the weights and the clipped rectangles.}

There are boundedly many distinct weights in the product
defining $\mathcal N$. On each lattice line the transverse affine
functions are common, the spectator indices belong to the
list from Lemma~\ref{lem:msa-partition} and there are boundedly many offset,
boundary and inclusion patterns. By Lemma~\ref{lem:slow-weights}
with the Taylor polynomial comparison for $W_C$, on
at least half the disk or real diameter of radius $r_{\mathrm{base}}$ we have
\[
               \mathcal N(w')\le\Const_\beta^{|\mathcal R|}\mathcal N(w)
                       \qquad (|w'|\le8r_{\mathrm{base}}).
\]
In fact, the projection base contains $\mathbb D_{16r_{\mathrm{base}}}$ for
small $h$ since $16r_{\mathrm{base}}\le2c_*h^{5\beta}$. Repeated weights require
only one test per distinct weight.

The clipped rectangles cost relative measure at most
$(K_{\mathrm{fib}}+1)^d h^\xi=o(1)$. Choose $w_1$ where the
weight comparison and all clipped estimates hold. Since
$2k_{\mathrm{clip}}\le K_{\mathrm{fib}}$, we have
$k_{\mathrm{clip}}\le L(Y_n)\le2k_{\mathrm{clip}}$.
At exit distance $k_{\mathrm{clip}}$, \eqref{eq:block-bridge}
provides the data of Lemma~\ref{lem:msa-rank}
\[
 m_{\mathrm{box}}=k_{\mathrm{clip}},\qquad
 U_{\mathrm{box}}=h^{-g k_{\mathrm{clip}}/4},\qquad
 a_{\mathrm{exit}}=h^{3g k_{\mathrm{clip}}/4}.
\]
Since $2d(2k_{\mathrm{clip}}+1)^d a_{\mathrm{exit}}=o(1)$ and
no sites are exceptional, each sheet above $w_1$ satisfies
\[
 \|R_Y\|\le2(K_{\mathrm{fib}}+1)^{d/2}h^{-g k_{\mathrm{clip}}/4}
 \le h^{-\Const k_{\mathrm{clip}}}.
\]

Lemma~\ref{lem:block-reduce}(2) applies on each sheet by
\eqref{eq:block-im} for sections and the fixed imaginary part
for lines. Fix a lattice line and a block pattern including
spectator indices. All parameters of \eqref{eq:block-cleared}
except $\operatorname{Re}x$ are common. At distinct moving
indices, \eqref{eq:three-dio} gives
\[
 \|\operatorname{Re}(x-x')\|_{\T}=\|j\omega\|_{\T}
 \ge c K_{\mathrm{fib}}^{-101/100},\qquad
 0<|j|\le\Const K_{\mathrm{fib}} .
\]
Each interval in Lemma~\ref{lem:block-reduce}(2) has length $o(K_{\mathrm{fib}}^{-2})$,
hence contains at most one such phase. Only boundedly many
blocks can fail.

Let $P_{\mathrm{good}}$ project onto the successful blocks and
$B=H_{\mathcal R}^{-1}S$. For $u=P_{\mathrm{good}}u$,
Lemma~\ref{lem:block-reduce}(1) gives
\begin{align*}
 \|Bu\|&\ge\|P_{\mathrm{good}}Bu\|
 \ge(h^{(b_*+1)\beta}-\Const h^{1/2})\|u\|\\
 &\ge\tfrac12h^{(b_*+1)\beta}\|u\|.
\end{align*}
Since $\operatorname{rank}(I-P_{\mathrm{good}})\le|X|+O_\beta(1)$,
the min--max principle bounds the number of smaller singular
values by $|X|+O_\beta(1)$, also when $P_{\mathrm{good}}=0$.
For every singular value we have
\[
 s_j(B)\ge\|S^{-1}H_{\mathcal R}\|^{-1}
 \ge(\Const\|R_Y\|)^{-1}\ge h^{\Const k_{\mathrm{clip}}}
\]
by compression and $\|H_{\mathcal R}\|=O(1)$.
As $k_{\mathrm{clip}}\le K_{\mathrm{fib}}^{\delta/3}$,
\[
 k_{\mathrm{clip}}(|X|+O_\beta(1))
     =O_\beta(K_{\mathrm{fib}}^{1-2\delta/3})=o(\beta K_{\mathrm{fib}}).
\]
Thus the loss in the logarithm from these small singular values
is $o(\beta K_{\mathrm{fib}}\log(1/h))$.
For the other singular values the loss is at most
$\Const\beta K_{\mathrm{fib}}\log(1/h)$ by \eqref{eq:block-size}.
Multiplying over the sheets and using $\det H_C\asymp_b W_C$
yields the lower bound for $|\mathfrak h_{\mathrm{det}}(w_1)|$.
The upper bound holds even on
the complex disk for a line, since Lemma~\ref{lem:block-reduce}(1)
imposes no further condition on imaginary parts.
\[
 |\mathfrak h_{\mathrm{det}}(w_1)|\ge \mathcal N(w_1)h^{\Const\beta K_{\mathrm{fib}}},\qquad
 \max_{|w|\le8r_{\mathrm{base}}}|\mathfrak h_{\mathrm{det}}(w)|\le \mathcal N(w_1)h^{-\Const\beta K_{\mathrm{fib}}}.
\]
For the upper bound each sheet contributes at most
$(\Const h^{-\beta})^{|\mathcal R|}\det H_{\mathcal R}$.
Use the comparison of $\mathcal N(w)$ with $\mathcal N(w_1)$.
The factors
$\Const_\beta^{|\mathcal R|}$, including those in the comparison of
$W_C$ and $\det H_C$, can be absorbed in $h^{-\beta |\mathcal R|}$
once $h$ is small enough for the fixed $\beta$.

\paragraph{Shrinking the disk and recovering the entries.}
For a fixed sufficiently large $\Const_1$ use
Lemma~\ref{lem:msa-scalar} with
\begin{align*}
 f(\zeta)&=h^{\Const_1\beta K_{\mathrm{fib}}}
       \mathfrak h_{\mathrm{det}}(2r_{\mathrm{base}}\zeta)/\mathcal N(w_1),
 &\zeta_*&=w_1/(2r_{\mathrm{base}}),\\
 J&=2\Const_1\beta K_{\mathrm{fib}}\log(1/h),
 &\epsilon_{\mathrm{zero}}&=h^{3\xi}/2 .
\end{align*}
The determinant estimates give $|f|\le1$ on
$\overline{\mathbb D}_4$ and $|f(\zeta_*)|\ge\ee^{-J}$ with
$|\zeta_*|\le1/2$. Since $4r_{\mathrm{base}}\le h^{4\beta}$,
the count in \eqref{eq:msa-scalar} satisfies
$k\le k_{\mathrm{out}}\le\Const K_{\mathrm{fib}}/\beta$.

In the $w$ coordinate the excluded radii equal
$r_{\mathrm{base}}h^{3\xi}$. Relative to radius
$r_{\mathrm{base}}h^\xi$ the area and length losses are at most
\[
 k h^{4\xi}\le k h^{2\xi}\le h^\xi
\]
by polylogarithmic growth of $K_{\mathrm{fib}}$. On the retained
set $\epsilon_{\mathrm{zero}}/5\ge h^{4\xi}$ for small $h$.
Thus \eqref{eq:msa-scalar} and the weight comparison give
\begin{align*}
 \frac{|\mathfrak h_{\mathrm{det}}(w)|}{\mathcal N(w)}
 &\ge \Const_\beta^{-|\mathcal R|}
 h^{-\Const_1\beta K_{\mathrm{fib}}}\ee^{-5J}h^{4\xi k}
 \ge h^{\Const(\beta+\xi/\beta)K_{\mathrm{fib}}}.
\end{align*}
By comparison of $\det H_C$ and $W_C$,
\[
 \Const^{-D_{\mathrm{pr}}|\mathcal R|}
 \le\frac{\mathcal N(w)}{|\mathfrak h_{\mathrm{det}}(w)|}
       \prod_{p_{\mathrm{pr}}(z)=w}|\det(H_{\mathcal R}^{-1}S)(z)|
 \le\Const^{D_{\mathrm{pr}}|\mathcal R|}.
\]
Lemma~\ref{lem:block-reduce}(1) bounds each determinant by
$h^{-\Const\beta K_{\mathrm{fib}}}$. Dividing by the other
at most $D_{\mathrm{pr}}-1$ factors gives on every sheet
\[
 |\det(H_{\mathcal R}^{-1}S)|\ge
 h^{\Const(\beta+\xi/\beta)K_{\mathrm{fib}}}.
\]

The diagonal weight commutes with $H_{\mathcal R}$, hence
conjugation preserves the normalized determinant. For either
the ordinary or conjugated matrix $B$ the singular value
decomposition and Lemma~\ref{lem:block-reduce}(1) yield
\[
 \|B^{-1}\|\le\frac{\|B\|^{|\mathcal R|-1}}{|\det B|}
 \le h^{-\Const_{\mathrm{inv}}(\beta+\xi/\beta)K_{\mathrm{fib}}}.
\]
Here $\Const_{\mathrm{inv}}$ is independent of $\alpha,\beta,\xi,A$
by uniformity in \eqref{eq:block-size} and absorption of factors
depending only on $\beta$.

Undoing normalization costs $h^{-2}$. The weighted Neumann
estimate bounds both triangular factors and gives regular
inverse norm $O(h^{-\beta})$. Restoring distances costs
$h^{-4b_*g}$ in the entries. Thus the remaining loss is at most
\[
 \Const h^{-2-\beta-4b_*g}\le h^{-4},
\]
which produces the asserted $D_{\mathrm{loss}}$.
\end{proof}

\subsection{Inputs for the induction}

The counting and projection estimates use different lower
exponents for the diameters. The exponents are fixed before
choosing a common upper exponent.

\begin{proposition}[Initial estimates]\label{prop:core-inputs}
For every $\tau_{\mathrm{ms}}$ satisfying \eqref{eq:msa-par}
and $\tau_{\mathrm{ms}}<\tau_*$ there are positive exponents
$A_{\mathrm{sp}},A_{\mathrm{fib}},\xi$ with the following property.
For any fixed $A>\max(A_{\mathrm{sp}},A_{\mathrm{fib}})$ and
sufficiently large $\lambda$ both estimates hold uniformly
for $\omega\in\Omega_0$, $|e|\le\Const_E$ and every translated
interaction.
\begin{enumerate}
\item Let $(\log\lambda)^{A_{\mathrm{sp}}}\le L\le(\log\lambda)^A$,
$m_{\mathrm{box}}=\lfloor L^{\tau_{\mathrm{ms}}}\rfloor$ and
$\|\operatorname{Im}z\|_\infty\le h^{10}$. In a rectangle $Y$
of diameter $L$ at most $L^{1-\delta}$ sites $n$ admit a
rectangle $B$ containing $n$, contained in
$Y\cap(n+[-m_{\mathrm{box}},m_{\mathrm{box}}]^d)$ and of diameter
$\ell\in[m_{\mathrm{box}},2m_{\mathrm{box}}]$ failing
\begin{equation}\label{eq:block-sparse}
 \|R_B(z)\|\le 2h^{-4},\qquad
 |R_B(z)(x,y)|\le 2h^{(g/2)\operatorname{dist}_\infty(x,y)}
             \quad(\operatorname{dist}_\infty(x,y)\ge\ell/4).
\end{equation}
\item Let $z_0$ lie on a test curve $\Gamma$ with
$\|\operatorname{Im}z_0\|_\infty\le h^{10}$. There is a
projection of Lemma~\ref{lem:projection} at radius $h^6$
with constant $c_*$, independent of the rectangle, the energy
and the background. For any rectangle $Y$ of diameter
\[
 (\log\lambda)^{A_{\mathrm{fib}}}\le K_{\mathrm{fib}}\le(\log\lambda)^A
\]
one may discard a set of relative area at most $h^\xi$ in
$\mathbb D_{c_*h^6/8}$ so that on every sheet of the projection
domain above the remaining parameters
the estimates \eqref{eq:block-bridge} hold.
For a tested line use orthogonal projection onto the unit
direction and relative length on the real diameter.
\end{enumerate}
\end{proposition}

\begin{proof}
For part~(1) choose $A_{\mathrm{sp}}\tau_{\mathrm{ms}}>2$.
At $L\ge(\log\lambda)^{A_{\mathrm{sp}}}$ each allowed $B$
satisfies $\ell\ge m_{\mathrm{box}}\ge(\log\lambda)^2$.
Since $g\ell/8\ge4$, \eqref{eq:block-base} gives
\eqref{eq:block-sparse} with the two factors of two removed.
The halved thresholds in \eqref{eq:block-sparse} are admissible
in Lemma~\ref{lem:count-bad}
since
\[
 4\log\lambda\le4m_{\mathrm{box}}^2,\qquad
 (g/2)\ell\log\lambda\le g m_{\mathrm{box}}\log\lambda
 \le4m_{\mathrm{box}}^2 .
\]
Real segments in the unit cube have length at most $\sqrt d$.
Thus Lemma~\ref{lem:block-base} gives for both tests
\[
 a=\Const(2m_{\mathrm{box}}+1)^d h^{c_0},\qquad
 \Const_{\mathrm{cnt}}m_{\mathrm{box}}^{\Const_{\mathrm{cnt}}}a
 =o(L^{-\Const_0})
\]
uniformly in the fixed polylogarithmic range.
Since $\tau_{\mathrm{ms}}<\tau_*$ the exceptional count is at most
$\Const_{\mathrm{cnt}}m_{\mathrm{box}}^{\Const_{\mathrm{cnt}}}L^{9/10}
 \le L^{1-\delta}$.

For part~(2) the constant $\Const_{\mathrm{inv}}$ in
Lemma~\ref{lem:msa-shrink} is uniform in the exponents. Fix
an admissible rational $\beta$ sufficiently
small that $10\beta<c_0$ and $\Const_{\mathrm{inv}}\beta<g/32$ in
Lemma~\ref{lem:msa-shrink}. Next choose an integer
$J_{\mathrm{disk}}$ so large that
\[
 \xi=(6-5\beta)/J_{\mathrm{disk}}<\beta,\qquad
 \Const_{\mathrm{inv}}\xi/\beta<g/32 .
\]
Use the common projection at $h^{3\beta}$ and $h^6$ fixed for
Lemma~\ref{lem:msa-shrink}. For $0\le j\le J_{\mathrm{disk}}$
define the radii and lower exponents by
\[
 \varrho_j=(c_*/8)h^{5\beta+j\xi},\qquad
 A_{\mathrm{disk},j}=A_{\mathrm{part}}(4/\delta)^j .
\]
Here $A_{\mathrm{part}}$ comes from Lemma~\ref{lem:msa-partition}
at the chosen $\beta$. Take
$A_{\mathrm{fib}}=A_{\mathrm{disk},J_{\mathrm{disk}}}$.
Fix the upper exponent $A$ and then increase $\lambda$ to meet
the finitely many thresholds for the two estimates.

On the larger projection domain we prove \eqref{eq:block-bridge}
with relative loss at most $h^\xi$ at radius $\varrho_j$ for
\[
 (\log\lambda)^{A_{\mathrm{disk},j}}\le K_{\mathrm{fib}}\le(\log\lambda)^A .
\]
At $j=0$ project the exceptional sets of Lemma~\ref{lem:block-base}
as in the proof of Lemma~\ref{lem:msa-shrink} at radius
$\varrho_0$. The resulting loss for \eqref{eq:block-base} is at
most $h^\xi$. Moreover
$h^{-4}\le h^{-gK_{\mathrm{fib}}/8}$ since
$K_{\mathrm{fib}}\ge(\log\lambda)^{A_{\mathrm{part}}}$.

For $1\le j\le J_{\mathrm{disk}}$ the clipped radii
$k_{\mathrm{clip}}=\lfloor K_{\mathrm{fib}}^{\delta/3}\rfloor$ satisfy
\[
 (\log\lambda)^{A_{\mathrm{disk},j-1}}\le k_{\mathrm{clip}}
 \le 2k_{\mathrm{clip}}\le K_{\mathrm{fib}}
\]
since $A_{\mathrm{disk},j}\delta/3=4A_{\mathrm{disk},j-1}/3$.
Each clipped rectangle has at least two sites per axis and
diameter in $[k_{\mathrm{clip}},2k_{\mathrm{clip}}]$. Thus the
induction hypothesis supplies the clipped estimates at
$r_{\mathrm{base}}=\varrho_{j-1}$. Lemma~\ref{lem:msa-shrink}
gives relative loss at most $h^\xi$ with
\[
 \varrho_{j-1}h^\xi=\varrho_j,\qquad
 D_{\mathrm{loss}}\le gK_{\mathrm{fib}}/16+4\le gK_{\mathrm{fib}}/8.
\]
At $j=J_{\mathrm{disk}}$ we have $\varrho_j=c_*h^6/8$.
Restricting the same functional to the smaller projection
domain at radius $h^6$ preserves the fiber estimates.
\end{proof}

\section{Green function estimates at every large scale}\label{sec:msa}

\paragraph{Scale hierarchy guide.}
Fix $\tau_{\mathrm{ms}}<\tau_*$ as in \eqref{eq:msa-par} and
$g=1/(32(1+4b_*))$ as in Section~\ref{sec:initial}.
We take $\lambda$ large enough that $\gamma_*\ge10$. For
each large integer diameter $N$ we use the scales
\[
  1\ll_{\tau_{\mathrm{ms}}} q_L
   \ll_{\kappa_{\mathrm{ms}},\tau_{\mathrm{ms}}} K_L
   \ll_{\mu,\kappa_{\mathrm{ms}}} M_{\mathrm{cut}}=\lfloor N^\mu\rfloor
     \le L+1\le N+1
\]
of Section~\ref{sec:green}. The first three ratios tend to zero
uniformly in $L$. The radius $q_L$ controls the number
of small singular values at the center of a test, while $K_L$
supplies a projection fiber with a uniform Green function bound.
Together they give a norm estimate at diameter $L$ for both
phase and frequency parameters. Bisection down to the distance
$M_{\mathrm{cut}}$ converts the intermediate norm bounds into
decay at diameter $N$.

\subsection{Reduction to a scalar holomorphic function}

At each center we restrict the determinant to the spaces of
small singular vectors. The resulting holomorphic function
takes values in the unit disk independently of the matrix size.

\begin{lemma}[Holomorphic compression]\label{lem:msa-schur}
Let $T$ be a finite square matrix holomorphic on a ball of fixed
radius about $z_0$, with a fixed operator norm bound there. Suppose
at most $s$ singular values of $T(z_0)$ are below $\sigma$, where
$s\ge1$ and $0<\sigma\le1/2$. For $0<r_{\mathrm{Sch}}\le c_{\mathrm{Sch}}\sigma$ and
$V_{\mathrm{ref}}\ge1+\log(1/\sigma)$ there is a holomorphic function
$f$ on $B(z_0,10r_{\mathrm{Sch}})$ bounded by one, such that
\begin{align}
 \|T(z)^{-1}\|\le \ee^{V_{\mathrm{ref}}}
    &\quad\Longrightarrow\quad |f(z)|\ge \ee^{-sV_{\mathrm{ref}}},\notag\\
 \|T(z)^{-1}\|>\ee^{H_{\mathrm{lev}}}
    &\quad\Longrightarrow\quad |f(z)|\le \ee^{-H_{\mathrm{lev}}/2}
             \qquad(H_{\mathrm{lev}}\ge 4V_{\mathrm{ref}}).
 \label{eq:msa-schur}
\end{align}
The constants depend only on the ball radius, the norm bound and
the dimension of the parameter space.
\end{lemma}

\begin{proof}
Fix singular vector bases for $T(z_0)$ in the domain and range,
with the $k\le s$ singular values below $\sigma$ first.
The blocks $A_{ij}(z)$ in these bases are holomorphic.
On the concentric half-ball, Cauchy's estimate between unit
vectors gives
\[
 \|T(z)-T(z_0)\|\le\Const|z-z_0|
\]
uniformly in the matrix size. Choose $0<c_{\mathrm{Sch}}\le1$
so that $B(z_0,10r_{\mathrm{Sch}})$ lies in the half-ball
and $10\Const c_{\mathrm{Sch}}\le1/4$. On $B(z_0,10r_{\mathrm{Sch}})$,
the singular value decomposition and the Neumann series yield
\begin{align*}
 \|T(z)-T(z_0)\|&\le\sigma/4,
 &\|A_{11}\|&\le5\sigma/4,\\
 \max(\|A_{12}\|,\|A_{21}\|)&\le\sigma/4,
 &\|A_{22}^{-1}\|&\le4/(3\sigma).
\end{align*}
For $k=0$ take $f=1$ since $4/(3\sigma)<\ee^{4V_{\mathrm{ref}}}$.
For $k>0$ the Schur complement satisfies
\[
 F=A_{11}-A_{12}A_{22}^{-1}A_{21},\qquad
 \|F\|\le5\sigma/4+\sigma/12=4\sigma/3\le2/3 .
\]
We omit the correction for an empty second block.
Thus $f=\det F$ has modulus at most one and vanishes precisely
at the singular points of $T$ by block elimination.

For invertible $T$ the upper left block of $T^{-1}$ is $F^{-1}$.
The block inverse formula gives
\begin{align*}
 \|F^{-1}\|\le\|T^{-1}\|
 &\le \|A_{22}^{-1}\|+
 (1+\|A_{22}^{-1}A_{21}\|)(1+\|A_{12}A_{22}^{-1}\|)\|F^{-1}\|\\
 &\le 4/(3\sigma)+(4/3)^2\|F^{-1}\|
 \le 2/\sigma+2\|F^{-1}\|.
\end{align*}
For $\|T^{-1}\|\le\ee^{V_{\mathrm{ref}}}$ every singular value
of $F$ is at least $\ee^{-V_{\mathrm{ref}}}$, whence
$|f|\ge\ee^{-kV_{\mathrm{ref}}}\ge\ee^{-sV_{\mathrm{ref}}}$.

If $\|T^{-1}\|>\ee^{H_{\mathrm{lev}}}$ with
$H_{\mathrm{lev}}\ge4V_{\mathrm{ref}}$, then
$2/\sigma\le\ee^{H_{\mathrm{lev}}}/2$. Hence
\[
 |f|\le s_{\min}(F)\le4\ee^{-H_{\mathrm{lev}}}
              \le\ee^{-H_{\mathrm{lev}}/2},
\]
since all other singular values are at most one.
For singular $T$ we have $s_{\min}(F)=0$, completing \eqref{eq:msa-schur}.
\end{proof}

\subsection{A Cartan estimate along a curve}

\begin{lemma}[Cartan estimate on a projection]\label{lem:msa-cartan}
Under the hypotheses of Lemma~\ref{lem:msa-schur}, let
$\Gamma$ be an irreducible affine algebraic curve through $z_0$
in the parameter space, of degree at most $D'_*$. Apply
Lemma~\ref{lem:projection} at $z_0$ with radius $r_{\mathrm{Sch}}$ and denote
its projection constant by $c_*$. Suppose that for some
$|w_1|\le c_*r_{\mathrm{Sch}}/8$ one has $\|T(z)^{-1}\|\le \ee^{V_{\mathrm{ref}}}$
at \emph{every} point $z$ of the projection domain above $w_1$.
Then for $H_{\mathrm{lev}}\ge \Const sV_{\mathrm{ref}}$,
\begin{align}
 &\mathcal H\{z\in\Gamma\cap B(z_0,c_*r_{\mathrm{Sch}}/4):
                   \|T(z)^{-1}\|>\ee^{H_{\mathrm{lev}}}\}\notag\\
 &\hspace{45mm}\le \Const r_{\mathrm{Sch}} sV_{\mathrm{ref}}
                 \exp(-c H_{\mathrm{lev}}/(sV_{\mathrm{ref}})).
 \label{eq:msa-cartan}
\end{align}
The constants may also depend on the ambient dimension and $D'_*$.
In one complex variable take $\Gamma=\C$, $p(z)=z-z_0$ and
$c_*=1/16$. In that case twice the right side of
\eqref{eq:msa-cartan} bounds the exceptional length on the
real diameter.
\end{lemma}

\begin{proof}
For the function $f$ of Lemma~\ref{lem:msa-schur}, form the
holomorphic product $\mathcal P_f$ on $\mathbb D_{4c_*r_{\mathrm{Sch}}}$
of Lemma~\ref{lem:projection}. The first bound in
\eqref{eq:msa-schur} and the sum of the multiplicities give
\[
 |\mathcal P_f|\le1,\qquad
 |\mathcal P_f(w_1)|\ge \ee^{-D'_*sV_{\mathrm{ref}}} .
\]
Every point $z$ in the exceptional set of \eqref{eq:msa-cartan}
belongs to the projection domain. At its image $w$ the product
contains $f(z)$ as a factor, so $|\mathcal P_f(w)|\le \ee^{-H_{\mathrm{lev}}/2}$
by the second bound in \eqref{eq:msa-schur}.

To apply Lemma~\ref{lem:msa-scalar} let
\[
 g_{\mathrm{pr}}(\zeta)=\mathcal P_f(c_*r_{\mathrm{Sch}}\zeta/2),
 \qquad \zeta_*=\frac{2w_1}{c_*r_{\mathrm{Sch}}},\qquad
 J=D'_*sV_{\mathrm{ref}} .
\]
Indeed $|\zeta_*|\le1/4$, $|g_{\mathrm{pr}}(\zeta_*)|\ge\ee^{-J}$
and the closed disk $|\zeta|\le4$ maps strictly inside the base disk.
For $H_{\mathrm{lev}}\ge40J$ choose
$\epsilon_{\mathrm{zero}}=5\exp(-\log(3/2)H_{\mathrm{lev}}/(4J))<1$.
The number $k$ of zeros in $|\zeta|\le2$, with multiplicities,
is at most $J/\log(3/2)$. Outside their $\epsilon_{\mathrm{zero}}$-disks,
\eqref{eq:msa-scalar} gives for $|\zeta|\le1$
\[
 |g_{\mathrm{pr}}(\zeta)|\ge\exp(-5J-k\log(3/2)H_{\mathrm{lev}}/(4J))
      \ge\exp(-5J-H_{\mathrm{lev}}/4)>\ee^{-H_{\mathrm{lev}}/2}.
\]

The exceptional images satisfy $|w|\le c_*r_{\mathrm{Sch}}/4$.
They lie in the $k$ disks obtained by rescaling the zero disks, with
\[
 |w_0|\le c_*r_{\mathrm{Sch}},\qquad
 \delta_{\mathrm{pr}}=c_*r_{\mathrm{Sch}}\epsilon_{\mathrm{zero}}/2 .
\]
By \eqref{eq:projection-cover} with $D_{\mathrm{pr}}=D'_*$,
each lift is covered by at most $D'_*$ balls of radius
\[
 \Const r_{\mathrm{Sch}}(\delta_{\mathrm{pr}}/r_{\mathrm{Sch}})^{1/D'_*}
 \le \Const r_{\mathrm{Sch}}\exp(-c'H_{\mathrm{lev}}/(sV_{\mathrm{ref}})).
\]
Summing the radii proves \eqref{eq:msa-cartan}. For the identity
projection each disk cuts the real diameter in length at most twice its radius.
\end{proof}

\subsection{A common norm estimate for phase and frequency}

\begin{lemma}[Norm bound from two radii]\label{lem:common-norm}
Let $Y$ have sufficiently large diameter $L$ with
$q_L\ge(\log\lambda)^2$ and $2K_L\le L/2$.
Let $E_{\mathrm{par}}\subset\Gamma$ have bounded diameter, where
$\Gamma$ is a test curve in $\C^d$ or the line $\C$.
On a neighborhood of fixed radius about $E_{\mathrm{par}}$
let $T(z)$ on $Y$ be holomorphic and uniformly bounded,
with hopping $h\Delta_d$ and an arbitrary complex diagonal.
For $B\subseteq Y$ denote the Dirichlet restriction by $T_B(z)$.

For all centers use one of the two pairs
$(\sigma,r_{\mathrm{Sch}})$ below, requiring
$r_{\mathrm{Sch}}\le c_{\mathrm{Sch}}\sigma$ with
$c_{\mathrm{Sch}}$ from Lemma~\ref{lem:msa-schur}.
In the second pair $0<c_{\mathrm{step}}\le c_{\mathrm{Sch}}$ is fixed.
\begin{align*}
 \sigma_{\mathrm{in}}&=\frac{h^4}{8(L+1)^{d/2}},
 &r_{\mathrm{in}}&=h^6,\\
 \sigma_{\mathrm{step}}&=\big(8(L+1)^{d/2}
                       \exp((2q_L)^\chi)\big)^{-1},
 &r_{\mathrm{step}}&=c_{\mathrm{step}}\sigma_{\mathrm{step}}.
\end{align*}
Suppose that each $z_0\in E_{\mathrm{par}}$ satisfies the following conditions.
\begin{enumerate}
\item At most $s=\lceil L^{1-\delta}\rceil$ singular values of
$T(z_0)$ lie below $\sigma$.
\item For a projection from Lemma~\ref{lem:projection} at $z_0$
of radius $r_{\mathrm{Sch}}$ with a fixed projection constant
$c_*$ independent of the center, there is
$|w_1|\le c_*r_{\mathrm{Sch}}/8$ such that on the entire fiber over
$w_1$ every clipped rectangle $B_n=Y\cap(n+[-K_L,K_L]^d)$,
$n\in Y$, satisfies
\[
 \|T_{B_n}(z)^{-1}\|\le h^{-gK_L/4},\qquad
 |T_{B_n}(z)^{-1}(n,u)|\le2\exp(-\gamma_* K_L)
\]
for every $u\in B_n$ adjacent to $Y\setminus B_n$.
\end{enumerate}
Then
\begin{equation}\label{eq:msa-norm}
 \mathcal H\{z\in E_{\mathrm{par}}:\|T(z)^{-1}\|>\exp(L^\chi)\}
 \le\exp(-L^{\delta/2}).
\end{equation}
For $E_{\mathrm{par}}\subset\R$ use $\Gamma=\C$, $p(z)=z-z_0$
and $c_*=1/16$. The exceptional real outer length is at most
$2\exp(-L^{\delta/2})$. The lower threshold on $L$ may also depend
on the diameter bound, neighborhood radius, matrix norm bound
and $c_{\mathrm{step}}$.
\end{lemma}

\begin{proof}
On the full reference fiber apply Lemma~\ref{lem:msa-rank} with
\[
 m_{\mathrm{box}}=K_L,\quad S=\varnothing,\quad
 U_{\mathrm{box}}=h^{-gK_L/4},\quad
 a_{\mathrm{exit}}=2\exp(-\gamma_*K_L).
\]
Since $2K_L\le L/2$ and $2d(2K_L+1)^da_{\mathrm{exit}}=o(1)$,
we obtain
\[
 \|T(z)^{-1}\|\le2(L+1)^{d/2}h^{-gK_L/4}
       \le\exp(V_{\mathrm{ref}}),\qquad
 V_{\mathrm{ref}}=\Const_{\mathrm{ref}}K_L\log\lambda
\]
at every point of the fiber. A fixed $\Const_{\mathrm{ref}}$ gives
$V_{\mathrm{ref}}\ge1+\log(1/\sigma)$ for either pair, since
$\log L=o(K_L)$ and $q_L^\chi\le K_L$.
From $\log\lambda\le q_L^{1/2}\le L^{\delta/16}$ and
$\kappa_{\mathrm{ms}}=2\rho<\delta/8$ we obtain
\begin{equation}\label{eq:msa-balance}
 \frac{L^\chi}{sV_{\mathrm{ref}}}\ge
 c\,\frac{L^{3\delta/4-\kappa_{\mathrm{ms}}}}{\log\lambda}
 \ge c L^{9\delta/16}.
\end{equation}
For either radius,
$\log(1/r_{\mathrm{Sch}})=O(q_L^\chi+\log L)
=o(K_L^\rho)$ because $\tau_{\mathrm{ms}}\chi<\kappa_{\mathrm{ms}}\rho$
and $\chi>1/2$.

By \eqref{eq:msa-balance} the level $H_{\mathrm{lev}}=L^\chi$
satisfies Lemma~\ref{lem:msa-cartan}. A maximal
$c_*r_{\mathrm{Sch}}/8$-separated subset of $E_{\mathrm{par}}$
has size $O(r_{\mathrm{Sch}}^{-2d})$ by Euclidean volume
comparison. The balls of radius $c_*r_{\mathrm{Sch}}/4$ about
the selected centers cover $E_{\mathrm{par}}$, regardless of
whether it has interior. Summing \eqref{eq:msa-cartan} bounds
the content by
\[
 \Const r_{\mathrm{Sch}}^{1-2d}s V_{\mathrm{ref}}
        \exp(-cL^{9\delta/16})\le\exp(-L^{\delta/2}),
\]
since $\log(sV_{\mathrm{ref}})=O(\log L)$ and
$\kappa_{\mathrm{ms}}\rho<\delta/2<9\delta/16$.
The real length bound follows by intersecting the covering
balls with the real axis.
\end{proof}

\subsection{Decay from intermediate norm bounds}

\begin{lemma}[Decay by bisection]\label{lem:msa-decay}
Assume $\lambda\ge1$ and $\gamma_*\ge10$.
Let the rectangle $X$ have diameter $N$ and let
$m_{\mathrm{box}},M_{\mathrm{cut}}$ be sufficiently large
integers with $2m_{\mathrm{box}}\le M_{\mathrm{cut}}-1$ and $2M_{\mathrm{cut}}<N/4$. Assume
\begin{equation}\label{eq:msa-middle}
 \|R_Y\|\le 2\exp(L(Y)^\chi)\qquad
   (Y\subseteq X\text{ a rectangle},\ L(Y)\ge M_{\mathrm{cut}}-1).
\end{equation}
If $|S_{m_{\mathrm{box}}}(X)|\le N^{1-\delta}$, then for
$R_{\mathrm{root}}=\operatorname{dist}_\infty(x,y)\ge N/4$,
\begin{align}
 |R_X(x,y)|&\le\exp\{-R_{\mathrm{root}}(\gamma_{2m_{\mathrm{box}}}-\Const G_*\mathcal
 L_{\mathrm{dec}})\},\notag\\
 \mathcal L_{\mathrm{dec}}
 &=\frac{\log(m_{\mathrm{box}}+1)}{m_{\mathrm{box}}}+\frac{m_{\mathrm{box}}}{M_{\mathrm{cut}}}+M_{\mathrm{cut}}^{\chi-1}+M_{\mathrm{cut}} N^{-\delta}.
 \label{eq:msa-decay}
\end{align}
\end{lemma}

\begin{proof}
Start at $(X,x,y)$ and form a binary tree of triples $(Y,u,v)$
satisfying $\ell=\operatorname{dist}_\infty(u,v)\ge L(Y)/4$.
At a node with $\ell>2M_{\mathrm{cut}}$ define
\[
 a_{\mathrm{cut}}=\lfloor(\ell-2)/2\rfloor,\qquad
 A_t=Y\cap(t+[-a_{\mathrm{cut}},a_{\mathrm{cut}}]^d)
       \quad(t\in\{u,v\}).
\]
A coordinate in which $u,v$ differ by $\ell$ shows that both
diameters belong to $[a_{\mathrm{cut}},2a_{\mathrm{cut}}]$ and the mutual
distance is at least two. Since $a_{\mathrm{cut}}\ge M_{\mathrm{cut}}-1$, all three
rectangles satisfy \eqref{eq:msa-middle}.

Let $\mathcal A_Y(A)$ denote the edges $(p,p')$ with $p\in A$,
$p'\in Y\setminus A$ and $p\sim p'$. The geometric resolvent
identity across $A_u$ introduces $R_Y(p',v)$ with $p'\notin A_v$.
Applying the identity across $A_v$ on the right now gives
\[
 R_Y(u,v)=\lambda^{-2}
 \sum_{(p,p')\in\mathcal A_Y(A_u)}
 \sum_{(q,q')\in\mathcal A_Y(A_v)}
 R_{A_u}(u,p) R_Y(p',q') R_{A_v}(q,v).
\]
Each edge set has cardinality at most $\Const_d(\ell+1)^d$.
Denote the set of first endpoints of the edges in $\mathcal A_Y(A)$
by $\partial_*A$. Since $L(Y)\le4\ell$, we obtain
\begin{equation}\label{eq:msa-split}
 |R_Y(u,v)|\le \Const(\ell+1)^{2d}\exp((4\ell)^\chi)
 \max_{\substack{p\in\partial_* A_u\\ q\in\partial_* A_v}}
 |R_{A_u}(u,p)|\,|R_{A_v}(q,v)|.
\end{equation}
Choose a maximizing pair $(p,q)$ and retain the children
$(A_u,u,p)$ and $(A_v,q,v)$. Every exit crosses a face of
the clipping cube inside $Y$, so both child distances equal
$a_{\mathrm{cut}}$, at least half the corresponding diameter.

Stop at distance $\ell\le2M_{\mathrm{cut}}$. As the root has distance greater
than $2M_{\mathrm{cut}}$, all leaf distances lie in $[M_{\mathrm{cut}}-1,2M_{\mathrm{cut}}]$
and all leaf
diameters lie in $[M_{\mathrm{cut}}-1,4M_{\mathrm{cut}}]$. The leaf rectangles are disjoint
because two siblings are disjoint. If there are $J$ leaves, there
are $J-1$ splits, each losing two or three units of distance.
Consequently
\[
 J\le R_{\mathrm{root}}/(M_{\mathrm{cut}}-1),\qquad
 R_{\mathrm{root}}-3(J-1)\le\sum_{\mathrm{leaves}}\ell\le R_{\mathrm{root}}.
\]
The common distance at each splitting level satisfies
\[
 \ell_{\mathrm{tree},0}=R_{\mathrm{root}},\qquad
 \ell_{\mathrm{tree},j+1}=\lfloor(\ell_{\mathrm{tree},j}-2)/2\rfloor,
 \qquad 2^j\ell_{\mathrm{tree},j}\le R_{\mathrm{root}}.
\]
At level $j$ the $2^j$ factors in \eqref{eq:msa-split}
cost $O_d(2^j\ell_{\mathrm{tree},j}^\chi)$ in the logarithm.
Since the distances at least double in reverse order, the total cost is at most
\[
 \Const R_{\mathrm{root}}\sum_{j:\ell_{\mathrm{tree},j}>2M_{\mathrm{cut}}}\ell_{\mathrm{tree},j}^{\chi-1}
 \le \Const_\chi R_{\mathrm{root}} M_{\mathrm{cut}}^{\chi-1}.
\]

By disjointness at most $N^{1-\delta}$ leaves meet
$S_{m_{\mathrm{box}}}(X)$. On those leaves use \eqref{eq:msa-middle}.
For each other leaf $(Y,u,v)$ and every $z\in Y$,
$L(Y)\ge M_{\mathrm{cut}}-1\ge2m_{\mathrm{box}}$ gives
\[
 B_z=Y\cap(z+[-m_{\mathrm{box}},m_{\mathrm{box}}]^d)
 \in\mathcal Q(Y,z,m_{\mathrm{box}})
 \subseteq\mathcal Q(X,z,m_{\mathrm{box}}).
\]
Thus $B_z$ satisfies relaxed goodness at every $z\in Y$.
For the weighted maximum principle take
\[
 \widetilde\gamma=\gamma_{2m_{\mathrm{box}}}-
     \frac{(d+2)\log(m_{\mathrm{box}}+1)}{m_{\mathrm{box}}},\qquad
 \mathcal M_v=\max_{z\in Y}
     \ee^{\widetilde\gamma |z-v|}|R_Y(z,v)|.
\]
For large $m_{\mathrm{box}}$ we have $0<\widetilde\gamma\le
G_*\le\log\lambda$ since $\gamma_*=(g/4)\log\lambda\ge10$ and $g<1$.
At a maximizer with $|z-v|>m_{\mathrm{box}}$, the equation for
$R_Y(\cdot,v)$ has zero source on $B_z$. Each exit starts at
distance $m_{\mathrm{box}}\ge L(B_z)/4$ from $z$ and ends at
distance $m_{\mathrm{box}}+1$. The geometric resolvent identity,
relaxed goodness and the triangle inequality imply
\begin{align*}
 \mathcal M_v
 &\le\Const_d(m_{\mathrm{box}}+1)^d h\ee^{\widetilde\gamma}
   \exp[-(\gamma_{2m_{\mathrm{box}}}-\widetilde\gamma)m_{\mathrm{box}}]\mathcal M_v\\
 &\le\Const_d(m_{\mathrm{box}}+1)^{-2}\mathcal M_v .
\end{align*}
Since the column indexed by $v$ is nonzero, $\mathcal M_v>0$,
which rules out such a maximizer for large $m_{\mathrm{box}}$.
Using \eqref{eq:msa-middle} within distance $m_{\mathrm{box}}$ of $v$ gives
\[
 |R_Y(u,v)|\le 2\exp(-\widetilde\gamma\ell+\widetilde\gamma m_{\mathrm{box}}+(4M_{\mathrm{cut}})^\chi).
\]
Summing over the leaves costs at most $2\widetilde\gamma M_{\mathrm{cut}}$ in lost decay for
each exceptional leaf. Including the splitting factors gives
\begin{align*}
 \log |R_X(x,y)|
 &\le -\widetilde\gamma R_{\mathrm{root}}+3\widetilde\gamma(J-1)+J(\log 2+\widetilde\gamma m_{\mathrm{box}}+(4M_{\mathrm{cut}})^\chi)\\
 &\qquad{}+2\widetilde\gamma M_{\mathrm{cut}} N^{1-\delta}+\Const_\chi R_{\mathrm{root}} M_{\mathrm{cut}}^{\chi-1},
\end{align*}
where $\log 0=-\infty$. Division by $R_{\mathrm{root}}\ge N/4$
and the bound on $J$ give \eqref{eq:msa-decay} using $\widetilde\gamma\le G_*$.
\end{proof}

\subsection{Induction on the diameter}

\paragraph{Choice of the first diameter.}
With $A_{\mathrm{sp}},A_{\mathrm{fib}}$ from
Proposition~\ref{prop:core-inputs} choose an integer $A_0$ and
then the upper exponent $A$ so that
\[
 A_0\mu>\max\{A_{\mathrm{sp}},A_{\mathrm{fib}}/\kappa_{\mathrm{ms}},
                    3/\tau_{\mathrm{ms}}\},\qquad
 A>5A_0/(\mu\tau_{\mathrm{ms}}).
\]
In particular $A>\max(A_{\mathrm{sp}},A_{\mathrm{fib}})$.
For $\lambda$ above the resulting threshold let
\[
 L_0=\lceil(\log\lambda)^{A_0}\rceil,\qquad
 N_{\mathrm{init}}=\lfloor L_0^{4/(\mu\tau_{\mathrm{ms}})}\rfloor .
\]

\begin{proposition}[Green function estimate at all large diameters]\label{prop:msa-ldt}
For all sufficiently large $\lambda$, every $\omega\in\Omega_0$
and every real $|e|\le\Const_E$, estimate \eqref{eq:msa-content}
holds for every integer diameter $N\ge L_0$ and every translate
of the interaction.
\end{proposition}

\begin{proof}
Fix $|e|\le\Const_E$ and $\omega\in\Omega_0$. We induct on $N\ge L_0$
simultaneously for all translates, rectangles and test data.
Given $X,Q_{\mathrm{ph}},\Gamma$ at diameter $N$, take
\[
 Y\subseteq X,\quad M_{\mathrm{cut}}-1\le L=L(Y)\le N,\qquad
 T=T_Y,\quad E_{\mathrm{par}}=Z_L(Q_{\mathrm{ph}},\Gamma).
\]
The case $Y=X$ is included. In Lemma~\ref{lem:common-norm}
the set $E_{\mathrm{par}}$ has bounded diameter and $s_L\le h^{10}$
leaves a fixed neighborhood in the strip of bounded holomorphy.
For large $\lambda$ the choice of $A_0$ gives
\[
 L\ge\tfrac12 N^\mu\ge\tfrac12(\log\lambda)^{A_0\mu},
 \qquad q_L\ge(\log\lambda)^2,\quad 2q_L\le2K_L\le L/2 .
\]
In verifying the first hypothesis we also establish
$|S_{q_L}(Y)|\le L^{1-\delta}$ at every $z_0\in E_{\mathrm{par}}$.
We keep $z_0$ fixed for both verifications.

\paragraph{Initialization, including $N=L_0$.}
For $L_0\le N\le N_{\mathrm{init}}$ the strict inequalities for
$A_0,A$ absorb the rounding errors and yield
\[
 L\ge(\log\lambda)^{A_{\mathrm{sp}}},\qquad
 K_L\ge(\log\lambda)^{A_{\mathrm{fib}}},\qquad
 2K_L\le L\le N_{\mathrm{init}}\le(\log\lambda)^A.
\]
Since $s_L\le h^{10}$, Proposition~\ref{prop:core-inputs}(1)
applies at $z_0$. For $q_L\le\ell\le2q_L$ we have
\[
 4\log\lambda\le q_L^\chi,\qquad
 \gamma_\ell\le(g/2)\log\lambda .
\]
Hence \eqref{eq:block-sparse} implies relaxed goodness off the
exceptional sites of the proposition and $|S_{q_L}(Y)|\le L^{1-\delta}$.

On a clipped rectangle of radius $q_L$ every exit starts at
distance $q_L\ge\ell/4$. In Lemma~\ref{lem:msa-rank} take the
exceptional sites of Proposition~\ref{prop:core-inputs}(1) and
\[
 m_{\mathrm{box}}=q_L,\qquad U_{\mathrm{box}}=2h^{-4},\qquad
 a_{\mathrm{exit}}=2h^{gq_L/2}.
\]
As $4d(2q_L+1)^dh^{gq_L/2}=o(1)$, the threshold
$(4(L+1)^{d/2}U_{\mathrm{box}})^{-1}=\sigma_{\mathrm{in}}$
verifies condition~(1) of Lemma~\ref{lem:common-norm}.

For condition~(2), $r_{\mathrm{in}}/\sigma_{\mathrm{in}}
=8h^2(L+1)^{d/2}=o(1)$ since $L\le(\log\lambda)^A$.
Apply Proposition~\ref{prop:core-inputs}(2) with the common
projection for all $B_n$, $K_L\le L(B_n)\le2K_L$.
The relative loss in length on a real diameter or in area
on the disk is at most $(L+1)^dh^\xi=o(1)$.

Choose $w_1$ outside the union. On every sheet above $w_1$,
\eqref{eq:block-bridge} gives for each exit site $u$
\[
 \|R_{B_n}\|\le h^{-gK_L/4},\qquad
 |R_{B_n}(n,u)|\le h^{gK_L-g(2K_L)/8}=\exp(-3\gamma_*K_L).
\]
Both conditions therefore hold throughout $[L_0,N_{\mathrm{init}}]$.

\paragraph{Induction beginning at $N_{\mathrm{init}}+1$.}
For $N\ge N_{\mathrm{init}}+1$ assume \eqref{eq:msa-content} at
all integer diameters in $[L_0,N-1]$. The strict inequality
$N>L_0^{4/(\mu\tau_{\mathrm{ms}})}$ gives
\[
 q_L\ge c N^{\mu\tau_{\mathrm{ms}}}\ge c L_0^4>L_0,
 \qquad 2K_L\le L/2\le N-1 .
\]
Thus the two diameter intervals $[q_L,2q_L]$ and $[K_L,2K_L]$
lie in the range of the induction hypothesis even for
$L=M_{\mathrm{cut}}-1$ or $L=N$. We have $q_L\le L^{\tau_*}$
and $q_L^\rho\ge(\log L)^2$ for all sufficiently large $L$.
Corollary~\ref{lem:sparse} gives $|S_{q_L}(Y)|\le L^{1-\delta}$.
At $m_{\mathrm{box}}=q_L$ the threshold \eqref{eq:msa-sigma}
equals $\sigma_{\mathrm{step}}$, proving condition~(1) of
Lemma~\ref{lem:common-norm}.

Choose $c_{\mathrm{step}}=c_{\mathrm{Sch}}$. By
$\tau_{\mathrm{ms}}\chi<\kappa_{\mathrm{ms}}\rho$ and
$\log\lambda\le q_L^{1/2}=o(q_L^\chi)$,
\begin{align*}
 \log(1/r_{\mathrm{step}})&=O(q_L^\chi+\log L)=o(K_L^\rho),\\
 r_{\mathrm{step}}&=o(h^{10}/L),&
 s_{2K_L}-s_L&\ge h^{10}/(2L).
\end{align*}
Here $2K_L\le L/2$. Thus $B(z_0,r_{\mathrm{step}})$
lies in every strip tested on $[K_L,2K_L]$ and its real parts
fit in one translate of the unit cube.

Let $F$ be the union in $\Gamma\cap B(z_0,r_{\mathrm{step}})$
of the failure sets for the $B_n$. For the projection $p$
of Lemma~\ref{lem:projection} at radius $r_{\mathrm{step}}$,
the norm-one property and \eqref{eq:msa-content} give
\[
 \mathcal H(p(F))\le\mathcal H(F)
 \le (L+1)^d\exp(-K_L^\rho)=o(r_{\mathrm{step}}).
\]
Since a disk has content at least its radius, we may take
$w_1\notin p(F)$ with $|w_1|\le c_*r_{\mathrm{step}}/8$.
Each $B_n$ is good on the entire fiber. By \eqref{eq:msa-good},
for $u$ at exit distance $K_L\ge L(B_n)/4$,
\[
 \|R_{B_n}\|\le\exp((2K_L)^\chi)\le h^{-gK_L/4},\qquad
 |R_{B_n}(n,u)|\le\exp(-\gamma_*K_L),
\]
using $\chi<1$, $\gamma_*\ge10$ and $\gamma_{L(B_n)}\ge\gamma_*$.
The two inequalities verify condition~(2) of Lemma~\ref{lem:common-norm}.

\paragraph{Decay at the root.}
In both ranges Lemma~\ref{lem:common-norm} gives
\eqref{eq:msa-norm} for each $Y$ on $Z_L(Q_{\mathrm{ph}},\Gamma)$.
Since $Z_N(Q_{\mathrm{ph}},\Gamma)\subseteq Z_L(Q_{\mathrm{ph}},\Gamma)$, a union bound
over the at most $(N+1)^{2d}$ subrectangles gives
\eqref{eq:msa-middle} with factor one, including the norm at $X$,
outside a set of content at most
\[
 (N+1)^{2d}\exp(-(M_{\mathrm{cut}}-1)^{\delta/2})
           \le\exp(-N^\rho).
\]
Indeed $\mu\delta/2=8\rho>\rho$. The count proved for $Y=X$
gives $|S_{q_N}(X)|\le N^{1-\delta}$ at every tested phase.

For large $N$ we have $2q_N\le M_{\mathrm{cut}}-1$ and
$2M_{\mathrm{cut}}<N/4$. At $m_{\mathrm{box}}=q_N$ the four
inverse powers of $N$ in the loss \eqref{eq:msa-decay} have exponents
\[
 \tau_{\mathrm{ms}},\quad \mu-\tau_{\mathrm{ms}},\quad
 \mu(1-\chi)=4\rho,\quad \delta-\mu ,
\]
where the first, carrying a logarithm, is the smallest by
\eqref{eq:msa-par}. Since $G_*=O(N^{1/A_0})$ and
$1/A_0<\mu\tau_{\mathrm{ms}}/3$, we obtain
\[
 G_*\mathcal L_{\mathrm{dec}}=
 O(N^{1/A_0-\tau_{\mathrm{ms}}}\log N)
 =o(N^{-\tau_{\mathrm{ms}}\eta_{\mathrm{ms}}}),\qquad
 \gamma_{2q_N}-\gamma_N=(2^{-\eta_{\mathrm{ms}}}+o(1))N^{-\tau_{\mathrm{ms}}\eta_{\mathrm{ms}}}.
\]
Hence Lemma~\ref{lem:msa-decay} gives rate $\gamma_N$ at every
distance at least $N/4$ wherever the intermediate norm bounds
hold. The norm at $L=N$ and the decay bound prove
\eqref{eq:msa-content} and close the induction.
\end{proof}

\section{Energy elimination and full localization}\label{sec:elim}

\paragraph{Scale hierarchy guide.}
Fix $\lambda$ as in Proposition~\ref{prop:msa-ldt}, $\theta\in\T^d$
and an admissible interaction $U$. For a distant cube of radius
$N\in\N$ take
\begin{equation}\label{eq:elim-scales}
 M_{\mathrm{cut}}=\lfloor(2N)^\mu\rfloor,\qquad
 X_{\mathrm{cen}}=N^{4/\delta}=N^{80},\qquad
 K_{\mathrm{far}}=K_{\mathrm{far}}(N)=\lceil\exp(N^{4\rho})\rceil .
\end{equation}
For all intermediate diameters $M_{\mathrm{cut}}-1\le L\le2N$,
successive ratios tend to zero uniformly as $N\to\infty$ at fixed
$\lambda$ in the hierarchy
\begin{align*}
 L_0&\ll_\lambda q_L\ll_{\tau_{\mathrm{ms}}} K_L
       \ll_1\log K_{\mathrm{far}}\ll_1 M_{\mathrm{cut}}\ll_1 N\\
    &\ll_1 N^3\ll_1 X_{\mathrm{cen}}\ll_1 K_{\mathrm{far}} .
\end{align*}
Starting at diameter $L_0$ we use the two radii of the induction
without change. The $q_L$-boxes bound the number of small
singular values and the $K_L$-boxes supply a common reference
point. Bisection stops at distances of order $M_{\mathrm{cut}}$.
An annulus of half-width $N^3$ inside the central cube of radius
$X_{\mathrm{cen}}$ gives the required spectral accuracy.
Near distance $K_{\mathrm{far}}$ a frequency change of order
$1/K_{\mathrm{far}}$ moves the phase by order one.

The choice $\kappa_{\mathrm{ms}}=2\rho$ in \eqref{eq:msa-par}
allows us to freeze the frequency on the $K_L$-boxes and sum
the exceptional sets over all distant centers. Indeed,
\begin{equation}\label{eq:elim-gap}
 K_L\le(2N)^{2\rho},\qquad
 \log K_{\mathrm{far}}\sim N^{4\rho},\qquad
 L^{\delta/2}\ge (M_{\mathrm{cut}}-1)^{\delta/2}
                       \sim(2N)^{8\rho}.
\end{equation}
For the first use of the curve estimate take $N$ so large that
\[
 (\log\lambda)^2\le L_0\le q_L\le L^{\tau_*},\qquad
 q_L^\rho\ge(\log L)^2,\qquad 2K_L\le L/2 .
\]
All three bounds hold uniformly since $M_{\mathrm{cut}}-1\to\infty$,
$0<\tau_{\mathrm{ms}}<\min(\tau_*,\kappa_{\mathrm{ms}})$ and
$\kappa_{\mathrm{ms}}<1$. Thus Proposition~\ref{prop:msa-ldt}
on $[q_L,2q_L]$ yields the hypothesis of Corollary~\ref{lem:sparse}
for every real phase, $\omega\in\Omega_0$ and $|e|\le\Const_E$.

\subsection{Central eigenvalues and distant cubes}

Denote the integer cube of radius $\ell$ by
$\Lambda_\ell=[-\ell,\ell]^d\cap\Z^d$. For fixed phase $\theta$
write $H_Y(\theta;z)$ for the Dirichlet restriction with frequency
$z$. We use a real lift of the frequency and, on the indicated
local disks, the holomorphic periodic extension of $W$.

\begin{lemma}[Elimination of the energy]\label{lem:elim}
For every sufficiently large integer $N$ there is a measurable
set $\mathcal B_N\subset\T$ with
\begin{equation}\label{eq:elim-cost}
                     |\mathcal B_N|\le\exp(-N^{4\rho}/2).
\end{equation}
For $\omega\in\Omega_0\setminus\mathcal B_N$ take $e\in\R$ with $|e|\le\Const_E-1$
and suppose
\begin{equation}\label{eq:elim-near}
 \operatorname{dist}\big(e,\sigma(H_{\Lambda_{R_{\mathrm{cen}}}}/\lambda)\big)
       \le \exp(-N^2)
       \quad\text{for some integer }1\le R_{\mathrm{cen}}\le X_{\mathrm{cen}} .
\end{equation}
Then for every $k\in\Z^d$ with $K_{\mathrm{far}}/2\le|k|\le4K_{\mathrm{far}}$
the cube $V=k+\Lambda_N$ satisfies
\begin{equation}\label{eq:elim-decay}
 |R_V(x,y)|\le\exp\big(-\tfrac12\gamma_*|x-y|\big)
       \qquad (x,y\in V,\ |x-y|\ge N/2).
\end{equation}
The set $\mathcal B_N$ works simultaneously for all such energies
and all translations of $U$, even if the central and distant
translations are chosen independently.
\end{lemma}

\begin{proof}
We label the central eigenvalues on cells of length $1/K_{\mathrm{far}}$.
The cells excluded by collisions will be counted once for all
distant centers. On each retained cell we apply
Lemma~\ref{lem:common-norm} along the eigenvalue branches.

\paragraph{A partition determined by the central patterns.}
For each $1\le R_{\mathrm{cen}}\le X_{\mathrm{cen}}$ and each
central pattern, partition $[0,1]$ into
$J_{\mathrm{cen}}=\lceil\Const_W X_{\mathrm{cen}}\rceil$ equal intervals.
At a midpoint $b$ consider
\[
 A_{\mathrm{cen}}(z)=\lambda^{-1}H_{\Lambda_{R_{\mathrm{cen}}}}(\theta;z),
 \qquad P_b(z)=\sum_{j=0}^{N^3}
           \frac{A_{\mathrm{cen}}^{(j)}(b)}{j!}(z-b)^j .
\]
For $|z-b|\le4/J_{\mathrm{cen}}$ the phase shifts have imaginary
parts bounded by $4X_{\mathrm{cen}}/J_{\mathrm{cen}}\le4/\Const_W$.
Choose $\Const_W$ so that $A_{\mathrm{cen}}$ is holomorphic and
uniformly bounded there. On the real axis $P_b$ is Hermitian.
For $|z-b|\le 1/J_{\mathrm{cen}}$, Cauchy's estimates give
\[
 \|A_{\mathrm{cen}}(z)-P_b(z)\|\le\Const\sum_{j>N^3}4^{-j}
 \le\ee^{-N^3},\qquad \|P_b'(z)\|\le\Const J_{\mathrm{cen}}.
\]

Factor in $\C[z,u]$ and remove persistent multiplicities by taking
\[
 \det(uI-P_b(z))=\prod_j F_j(z,u)^{m_j},\qquad
 F_{\mathrm{red}}=\prod_j F_j,\qquad
 \deg F_{\mathrm{red}}\le (2R_{\mathrm{cen}}+1)^dN^3 .
\]
The distinct irreducible factors $F_j$ may be taken monic in $u$
since their leading coefficients multiply with multiplicity to one.
By separability over $\C(z)$ and the Sylvester resultant formula,
\[
 \Delta_{\mathrm{red}}=\operatorname{disc}_u F_{\mathrm{red}}\ne0,
 \qquad \deg_z\Delta_{\mathrm{red}}\le2(\deg F_{\mathrm{red}})^2 .
\]
For degree one in $u$ the discriminant is one.

Partition $[0,1]$ into $K_{\mathrm{far}}$ equal cells, omitting
the endpoints. Discard a cell of midpoint $\omega_c$ if
\[
 |\omega_c-\operatorname{Re}z|\le 5/K_{\mathrm{far}},\qquad
 \Delta_{\mathrm{red}}(z)=0
\]
for some $z$, $b$, radius and central pattern.
Each zero removes at most eleven cells. By \eqref{eq:complexity}
the discarded length is bounded by
\[
 \frac{22J_{\mathrm{cen}}}{K_{\mathrm{far}}}
 \sum_{R_{\mathrm{cen}}=1}^{X_{\mathrm{cen}}}
 (2R_{\mathrm{cen}}+1)^{\Const_{\mathrm{int}}+2d}N^6
 \le\Const N^\Const/K_{\mathrm{far}}.
\]

For a retained cell choose $b$ nearest to $\omega_c$. Since
$J_{\mathrm{cen}}=o(K_{\mathrm{far}})$,
\[
 |z-\omega_c|<4/K_{\mathrm{far}}
 \quad\Longrightarrow\quad
 |z-b|\le4/K_{\mathrm{far}}+1/(2J_{\mathrm{cen}})\le1/J_{\mathrm{cen}} .
\]
On the cell disk $F_{\mathrm{red}}$ has only simple roots and
monicity keeps the roots bounded on compact subdisks. The implicit
function theorem and monodromy theorem give holomorphic branches
$\xi_{\mathrm{cen}}(z)$. Each belongs to a fixed $F_j$, hence has
constant multiplicity $m_j$ in the characteristic polynomial.

We have $|\xi_{\mathrm{cen}}(z)|\le\|P_b(z)\|$ even for complex $z$.
On the real diameter the index in the ordered spectrum is fixed
because distinct branches cannot meet. Compression gives
$\|A_{\mathrm{cen}}(z)\|\le\Const_E-2$ there by Section~\ref{sec:families}.
Thus Weyl's inequality, the Taylor error and the derivative bound
give for real $z,z'$ in the disk
\begin{equation}\label{eq:elim-variation}
 |\xi_{\mathrm{cen}}(z)|\le\Const_E-1,\qquad
 |\xi_{\mathrm{cen}}(z)-\xi_{\mathrm{cen}}(z')|\le\Const X_{\mathrm{cen}}|z-z'| .
\end{equation}

\paragraph{The two local tests along a moving eigenvalue.}
Fix a remaining cell, one branch, a distant cube $V=k+\Lambda_N$,
a pattern on $V$ and a rectangle $Y\subseteq V$ with
$M_{\mathrm{cut}}-1\le L=L(Y)\le2N$. Consider
\begin{align*}
 z(t)&=\omega_c+t/K_{\mathrm{far}},\qquad
 I_c=\{t\in(-1/2,1/2):z(t)\in\Omega_0\},\\
 T_{\mathrm{mov}}(t)&=H_Y(\theta;z(t))/\lambda
                            -\xi_{\mathrm{cen}}(z(t))I .
\end{align*}
For $t_0\in I_c$ and $|t-t_0|<a_{\mathrm{freq}}<1$ we have
\[
 |z(t)-\omega_c|<4/K_{\mathrm{far}},\qquad
 \max_{x\in Y}|x|\,|\operatorname{Im}z(t)|
 \le\frac{|k|+N}{K_{\mathrm{far}}}|\operatorname{Im}t|
 \le5a_{\mathrm{freq}} .
\]
Choosing $5a_{\mathrm{freq}}$ inside the strip of boundedness of $W$
produces a uniformly bounded holomorphic $T_{\mathrm{mov}}$ on all such disks.
At $t_0$ the frequency $z_0=z(t_0)$ belongs to $\Omega_0$ and the
energy $\xi_{\mathrm{cen}}(z_0)$ is admissible by \eqref{eq:elim-variation}.
Corollary~\ref{lem:sparse} at $q_L$ and \eqref{eq:msa-sigma}
give at most $\lceil L^{1-\delta}\rceil$ singular values below
\[
 \sigma_{\mathrm{step}}=\big(8(L+1)^{d/2}\exp((2q_L)^\chi)\big)^{-1}.
\]
With $c_{\mathrm{step}}$ fixed in $(0,c_{\mathrm{Sch}}]$ for
the preceding strip and norm bounds, take
\[
 r_{\mathrm{Sch}}=c_{\mathrm{step}}\sigma_{\mathrm{step}},
 \qquad p(t)=t-t_0,\qquad c_*=1/16 .
\]
The real interval $|t-t_0|\le c_*r_{\mathrm{Sch}}/8$ maps into
the branch disk even when the interval extends beyond the cell.
Since $2K_L\le L/2$, the clipped boxes satisfy
\[
 B_x=Y\cap(x+\Lambda_{K_L}),\qquad
 K_L\le L(B_x)\le2K_L\qquad (x\in Y).
\]
In $B_x$ freeze the energy at $\xi_{\mathrm{cen}}(z_0)$ and replace the phase at
$x+n$ by
\[
 \theta+xz(t)+nz_0
     =\theta+xz_0+(x/K_{\mathrm{far}})(t-t_0)+nz_0.
\]
Translation by $-x$ gives another translate of $U$ at the fixed
frequency $z_0$. Since $|x-k|\le N=o(K_{\mathrm{far}})$, the phase
segment has speed and length satisfying
\[
 \frac13\le\frac{\|x\|_2}{K_{\mathrm{far}}}\le5\sqrt d,\qquad
 \frac{\|x\|_2}{K_{\mathrm{far}}}\frac{c_*r_{\mathrm{Sch}}}{4}\le1 .
\]
As $K_L\ge L_0$, Proposition~\ref{prop:msa-ldt} and the line bound
following \eqref{eq:msa-content} apply to each frozen box.
For $F_x$ the set of real parameters in the interval where
\eqref{eq:msa-good} fails for the frozen box, we obtain
\begin{align*}
 |F_x|&\le 6\exp(-K_L^\rho),\\
 \left|\bigcup_{x\in Y}F_x\right|
   &\le 6(L+1)^d\exp(-K_L^\rho)=o(r_{\mathrm{Sch}}).
\end{align*}
Indeed $\tau_{\mathrm{ms}}\chi<\kappa_{\mathrm{ms}}\rho$ gives
$\log(1/r_{\mathrm{Sch}})=O(q_L^\chi+\log L)=o(K_L^\rho)$.
The interval has length $c_*r_{\mathrm{Sch}}/4$, so we may
choose $t_1$ outside the union. Only $z_0$ needs to lie in $\Omega_0$.
At $t_1$ the norm of the change from a frozen matrix to the
corresponding restriction of $T_{\mathrm{mov}}(t_1)$ is at most
\[
 \epsilon_{\mathrm{fr}}=
       \Const (X_{\mathrm{cen}}+K_L)/K_{\mathrm{far}},
\]
by \eqref{eq:elim-variation}, bounded real derivatives of $W$
and $|n|\le K_L$. By \eqref{eq:elim-gap} and
$\log X_{\mathrm{cen}}=O(\log N)$ we have
$\epsilon_{\mathrm{fr}}\exp((2K_L)^\chi)<1/2$ for large $N$.
If $G_x$ denotes the frozen Green function, the Neumann series
and the resolvent identity give
\[
 \big\|\big(T_{\mathrm{mov}}(t_1)|_{B_x}\big)^{-1}-G_x\big\|
 \le 2\exp\big(2(2K_L)^\chi\big)\epsilon_{\mathrm{fr}}
       =o\big(\exp(-2G_*K_L)\big).
\]
Here $\lambda$ is fixed and $K_L=o(\log K_{\mathrm{far}})$
uniformly in $L$. For $u\in B_x$ adjacent to $Y\setminus B_x$
we have $|u-x|=K_L\ge L(B_x)/4$. Hence for large $L$,
\begin{align*}
 \|(T_{\mathrm{mov}}(t_1)|_{B_x})^{-1}\|
    &\le2\exp((2K_L)^\chi)\le h^{-gK_L/4},\\
 |(T_{\mathrm{mov}}(t_1)|_{B_x})^{-1}(x,u)|
    &\le\exp(-\gamma_* K_L)+o(\exp(-2G_*K_L))
       \le2\exp(-\gamma_*K_L).
\end{align*}

\paragraph{One exceptional set for all energies.}
The two tests of Lemma~\ref{lem:common-norm} now hold at every
$t_0\in I_c$ with the same thresholds and radius. Taking
$E_{\mathrm{par}}=I_c$ and $\Gamma=\C$ in \eqref{eq:msa-norm}
and using the real length estimate gives
\[
 \big|\{t\in I_c:\|T_{\mathrm{mov}}(t)^{-1}\|>\exp(L^\chi)\}\big|
      \le 2\exp(-L^{\delta/2})\le 2\exp(-c' N^{8\rho}).
\]
The failure set is $I_c\cap\{t:s_{\min}(T_{\mathrm{mov}}(t))<
\exp(-L^\chi)\}$, measurable by continuity of the least singular
value and measurability of $I_c$. The change of variable $t\mapsto z(t)$ contributes a factor
$1/K_{\mathrm{far}}$, canceling the number of cells.

Within each cell the number of branches over all radii and patterns
is at most
\[
 \sum_{R_{\mathrm{cen}}=1}^{X_{\mathrm{cen}}}
 (2R_{\mathrm{cen}}+1)^{\Const_{\mathrm{int}}+d}
 \le X_{\mathrm{cen}}(2X_{\mathrm{cen}}+1)^{\Const_{\mathrm{int}}+d}
 \le N^\Const .
\]
Each $V$ has at most $(2N+1)^{2d}$ rectangles and
$(2N+1)^{\Const_{\mathrm{int}}}$ patterns. Take $\mathcal B_N$ to
be the union of the discarded cells, all partition endpoints and
the frequency images of the failure sets over all $O_d(K_{\mathrm{far}}^d)$ distant
centers. Since the discarded cells depend only on the
central data, we count them once and obtain
\[
 |\mathcal B_N|\le \frac{\Const N^\Const}{K_{\mathrm{far}}}
       +\Const N^\Const K_{\mathrm{far}}^d\exp(-c' N^{8\rho})
       \le \exp(-N^{4\rho}/2).
\]
The last inequality follows from $\log N=o(N^{4\rho})$
and \eqref{eq:elim-gap}.

\paragraph{Returning to the prescribed energy.}
Fix $\omega\in\Omega_0\setminus\mathcal B_N$ and suppose
\eqref{eq:elim-near} holds. Weyl's inequality for the central
Taylor approximation implies a branch with
\[
           |\xi_{\mathrm{cen}}(\omega)-e|\le\exp(-N^2)+\exp(-N^3).
\]
At $t=K_{\mathrm{far}}(\omega-\omega_c)$ all distant rectangles
$Y$ with $M_{\mathrm{cut}}-1\le L(Y)\le2N$ satisfy
\begin{align*}
 \|T_{\mathrm{mov}}(t)^{-1}\|&\le\exp(L(Y)^\chi),\\
 |\xi_{\mathrm{cen}}(\omega)-e|\,\|T_{\mathrm{mov}}(t)^{-1}\|
   &\le 2\exp(-N^2+(2N)^\chi)<1/2.
\end{align*}
The Neumann series at $e$ gives
$\|R_Y\|\le2\exp(L(Y)^\chi)$, proving \eqref{eq:msa-middle} in $V$.
At the prescribed energy, Corollary~\ref{lem:sparse} for $L=2N$
also gives $|S_{q_{2N}}(V)|\le(2N)^{1-\delta}$. We have
$2q_{2N}\le M_{\mathrm{cut}}-1$ and $2M_{\mathrm{cut}}<(2N)/4$
for large $N$.

In Lemma~\ref{lem:msa-decay} use the root diameter
$2N$ and radius $q_{2N}$. All four losses in \eqref{eq:msa-decay}
tend to zero since $\tau_{\mathrm{ms}}<\mu<\delta$ and $\chi<1$.
As $\gamma_{2q_{2N}}\ge\gamma_*$ and $G_*$ is fixed, the rate
exceeds $\gamma_*/2$ at distances at least $(2N)/4=N/2$.
\end{proof}

\subsection{From Green functions to full localization}

The Poisson formula on a central annulus supplies the approximate
eigenvalue in \eqref{eq:elim-near}. On the distant cubes,
\eqref{eq:elim-decay} allows iteration of the formula out to
distances comparable with $K_{\mathrm{far}}$.
\begin{proof}[Proof of Theorem~\ref{thm:core}(i)]
Fix $\lambda$ as in Proposition~\ref{prop:msa-ldt},
a phase $\theta$ and an admissible $U$. By \eqref{eq:elim-cost},
$\sum_N|\mathcal B_N|<\infty$ since $N^{4\rho}/\log N\to\infty$.
The first Borel--Cantelli lemma gives
\[
 \Omega=\Omega_0\setminus\limsup_{N\to\infty}\mathcal B_N,
 \qquad |\Omega_0\setminus\Omega|=0,\qquad
 |\T\setminus\Omega|<\varepsilon .
\]
For every $\omega\in\Omega$ there is $N_\omega$ such that
Lemma~\ref{lem:elim} applies at all integers $N\ge N_\omega$.
The choice of $\Omega$ precedes the choice of translation,
energy and solution. Taking limits in $N$ at fixed coupling
imposes no further restriction on the coupling threshold.

Fix $\omega\in\Omega$ and any translation of $U$. We prove for
every polynomially bounded solution $\psi$ of $H\psi=E\psi$ that
\begin{equation}\label{eq:elim-eigen}
       |\psi(k)|\le \Const_\psi\exp(-c_{\mathrm{loc}}(\log\lambda)|k|),
       \qquad c_{\mathrm{loc}}=g/400 .
\end{equation}
The estimate is immediate for the zero solution. Otherwise the
growth argument in Section~\ref{sec:families}
gives $|e|\le\Const_E-1$ with $e=E/\lambda$. Normalize
$|\psi(x_*)|=1$ at a site $x_*$ and take a polynomial bound
$|\psi(n)|\le\Const_{\mathrm{pol}}(1+|n|)^q$, $q\ge0$.

\paragraph{Poisson iteration.}
On a cube $B=x+\Lambda_\ell$ where $T_B$ is invertible,
application of $R_B$ to the restricted eigenvalue equation
gives the finite-volume Poisson bound
\begin{equation}\label{eq:elim-poisson}
 |\psi(x)|\le\lambda^{-1}
   \sum_{\substack{u\in B,\ u'\notin B\\u\sim u'}}
                 |R_B(x,u)|\,|\psi(u')|.
\end{equation}
Each edge in the sum has $|u-x|=\ell$ and $|u'-x|=\ell+1$.
If $|R_B(x,u)|\le2\exp(-\gamma_*\ell/2)$ on the inner endpoints,
the right side of \eqref{eq:elim-poisson} is at most
\[
 \Const_d(\ell+1)^d\exp(-\gamma_*\ell/2)
         \max_{|u'-x|=\ell+1}|\psi(u')|
 \le\exp(-\gamma_*\ell/4)\max_{|u'-x|=\ell+1}|\psi(u')|
\]
for all sufficiently large $\ell$ since $\gamma_*\ge10$.
Suppose the endpoint bound holds for every center within
$(J-1)(\ell+1)$ of $x$, $J\ge1$. Starting at $x_0=x$, choose
a maximizing site $x_{j+1}$ at each step. For $0\le j<J$,
\[
 |x_j-x|\le j(\ell+1),\qquad |x_{j+1}-x_j|=\ell+1,\qquad
 |\psi(x_j)|\le\ee^{-\gamma_*\ell/4}|\psi(x_{j+1})|.
\]
The first step yields the case $J=1$. Iteration and the polynomial
bound at $x_J$ give
\begin{equation}\label{eq:poisson-steps}
 |\psi(x)|\le\Const_{\mathrm{pol}}\big(1+|x|+J(\ell+1)\big)^q
                      \exp(-\gamma_*\ell J/4).
\end{equation}

\paragraph{A central approximate eigenvalue.}
Take any sufficiently large $N\ge N_\omega$. Since
$q_{2N}=(1+o(1))(2N)^{\tau_{\mathrm{ms}}}$ and
$\log(2X_{\mathrm{cen}})=O(\log N)$, we have
\[
 (\log\lambda)^2\le L_0\le q_{2N}
                  \le (2X_{\mathrm{cen}})^{\tau_*},\qquad
 q_{2N}^\rho\ge(\log(2X_{\mathrm{cen}}))^2.
\]
Proposition~\ref{prop:msa-ldt} on $[q_{2N},2q_{2N}]$
and Corollary~\ref{lem:sparse} imply
$|S_{q_{2N}}(\Lambda_{X_{\mathrm{cen}}})|
 \le (2X_{\mathrm{cen}})^{1-\delta}$ at phase $\theta$ and energy $e$.
Each exceptional site forbids at most $2N^3+1$ integer radii
within $N^3$ of its distance from the origin. Since
\[
 (2N^3+1)(2X_{\mathrm{cen}})^{1-\delta}
      =O(X_{\mathrm{cen}}/N)\qquad(X_{\mathrm{cen}}^\delta=N^4),
\]
there is an integer $X_{\mathrm{cen}}/2\le R_{\mathrm{cen}}\le3X_{\mathrm{cen}}/4$
such that the annulus $\{x:\big||x|-R_{\mathrm{cen}}\big|\le N^3\}$
has no exceptional sites.

For $\big||x|-R_{\mathrm{cen}}\big|\le N^3$ and $\ell=q_{2N}$
we have $B=x+\Lambda_\ell\subseteq\Lambda_{X_{\mathrm{cen}}}$
since $N^3+\ell\le X_{\mathrm{cen}}/4$.
The absence of exceptional sites gives relaxed goodness on $B$.
For each inner endpoint $u$,
\[
 |u-x|=\ell=L(B)/2,\qquad
 |R_B(x,u)|\le2\ee^{-\gamma_{2\ell}\ell}\le2\ee^{-\gamma_*\ell/2}.
\]
For $|x|=R_{\mathrm{cen}}+1$ use \eqref{eq:poisson-steps} with
\[
 \ell=q_{2N},\qquad J=\left\lfloor\frac{N^3}{2(\ell+1)}\right\rfloor .
\]
All intermediate centers stay in the annulus, as $1+J(\ell+1)\le N^3$.
Since $\ell J/N^3\to1/2$ and $\log X_{\mathrm{cen}}=O(\log N)$,
the exterior boundary values are bounded by $\exp(-\gamma_* N^3/16)$
for sufficiently large $N$, now allowed to depend on $\psi$.

On $\Lambda_{R_{\mathrm{cen}}}$ the restricted vector has norm at
least one since $x_*$ eventually lies inside. Its residual under
$T_{\Lambda_{R_{\mathrm{cen}}}}$ is supported on the inner boundary,
where each entry is a sum of at most $2d$ exterior boundary values
times $-\lambda^{-1}$. By the finite-dimensional spectral theorem,
\begin{align*}
 \operatorname{dist}\big(e,\sigma(H_{\Lambda_{R_{\mathrm{cen}}}}/\lambda)\big)
 &\le \frac{\|T_{\Lambda_{R_{\mathrm{cen}}}}(\psi|_{\Lambda_{R_{\mathrm{cen}}}})\|_2}
              {\|\psi|_{\Lambda_{R_{\mathrm{cen}}}}\|_2}\\
 &\le 2d(2X_{\mathrm{cen}}+1)^{d/2}\exp(-\gamma_*N^3/16)
       \le\exp(-N^2).
\end{align*}
Hence \eqref{eq:elim-near} holds at every sufficiently large $N$.

\paragraph{Decay at all large distances.}
Lemma~\ref{lem:elim} now yields \eqref{eq:elim-decay} on every
cube of radius $N$ centered at $K_{\mathrm{far}}/2\le |x|\le4K_{\mathrm{far}}$.
The distance from the center to each inner endpoint is $N\ge N/2$,
so the endpoint bound in the Poisson iteration holds. For
$K_{\mathrm{far}}\le|k|\le2K_{\mathrm{far}}$ apply
\eqref{eq:poisson-steps} at $k$ with
\[
       \ell=N,\qquad
       J=\left\lfloor K_{\mathrm{far}}/(4(N+1))\right\rfloor .
\]
Every intermediate center $x_j$ satisfies
\[
 |x_j-k|\le K_{\mathrm{far}}/4,\qquad
 3K_{\mathrm{far}}/4\le|x_j|\le9K_{\mathrm{far}}/4.
\]
Since $NJ/K_{\mathrm{far}}\to1/4$ and
$\log K_{\mathrm{far}}=o(K_{\mathrm{far}})$, \eqref{eq:poisson-steps} gives
\[
 |\psi(k)|\le\exp(-\gamma_*K_{\mathrm{far}}/20)
             \le\exp(-\gamma_*|k|/40).
\]
By the mean value theorem and rounding in \eqref{eq:elim-scales},
\[
 \frac{K_{\mathrm{far}}(N+1)}{K_{\mathrm{far}}(N)}
 =\exp\big(O(N^{4\rho-1})\big)
    \big(1+O(\exp(-N^{4\rho}))\big)\to1 .
\]
Thus the annuli cover all large distances.
Since $\gamma_*/100=c_{\mathrm{loc}}\log\lambda$, restoring the
original normalization and enlarging $\Const_\psi$ on the finite
remainder prove \eqref{eq:elim-eigen}.

\paragraph{Spectral type.}
Let $P_{\mathrm{spec}}$ be the spectral resolution of the bounded
self-adjoint operator $H$. For a fixed site $x$, define
$\nu_x(B)=\langle\delta_x,P_{\mathrm{spec}}(B)\delta_x\rangle$ with the inner product
linear in its second argument. For every site $y$ and bounded
Borel function $f$ the spectral theorem gives
\[
 |\langle\delta_y,f(H)\delta_x\rangle|
         \le\|f(H)\delta_x\|_2=\|f\|_{L^2(\nu_x)} .
\]
By density and the Riesz representation theorem there is
$\psi_y\in L^2(\nu_x)$ of norm at most one with
$\langle\delta_y,f(H)\delta_x\rangle=\int f(E)\psi_y(E)\,\dd\nu_x(E)$.
In particular $\psi_x=1$ almost everywhere. Testing
$Hf(H)\delta_x=(E f)(H)\delta_x$ at $y$ and using finite row
support shows
\[
                 \sum_z H(y,z)\psi_z(E)=E\psi_y(E)
\]
for $\nu_x$-almost every $E$, by taking $f$ to be indicators.
Intersecting the countably many sets of full $\nu_x$-measure
yields the equation for all $y$ at once.
Tonelli's theorem gives
\[
 \int\sum_y(1+|y|)^{-d-1}|\psi_y(E)|^2\,\dd\nu_x(E)
        \le\sum_y(1+|y|)^{-d-1}<\infty .
\]
For $\nu_x$-almost every $E$ the square root $B_x(E)$ of the
weighted sum is finite. Hence
\[
 \psi_x(E)=1,\qquad |\psi_y(E)|\le B_x(E)(1+|y|)^{(d+1)/2}
 \quad(y\in\Z^d).
\]
By \eqref{eq:elim-eigen} the solution belongs to $\ell^2(\Z^d)$.
The point spectrum $\sigma_{\mathrm p}(H)$ is countable by
separability and orthogonality of distinct eigenspaces. Consequently
\[
 \|P_{\mathrm{spec}}(\R\setminus\sigma_{\mathrm p}(H))\delta_x\|^2
 =\nu_x(\R\setminus\sigma_{\mathrm p}(H))=0\quad(x\in\Z^d).
\]
The complementary projection therefore vanishes.
By Lemma~\ref{lem:elim}, $\Omega$ works for all
$a_{\mathrm{tr}}\in\Z^d$ and $E\in\R$. The choice of $b_*$
in Section~\ref{sec:initial} makes $g/400$ depend only on
$d,v,\Const_{\mathrm{int}}$, which proves Theorem~\ref{thm:core}\,\textup{(i)}.
\end{proof}

\section{Pair Hamiltonian, dispersion and propagation}\label{sec:pair}

\paragraph{Scale hierarchy guide.}
In Theorem~\ref{thm:core}\,\textup{(ii)} fix $d,v,b_{\mathrm{sym}}$,
$\sigma,\theta$ and $\varepsilon$. The frequency restrictions
are independent of $M$ and $\lambda$.
The contact strength is $u=M\lambda$. For fixed
$M>1$ and $\lambda>M$, the relevant orders satisfy the strict
inequalities
\[
       0<\lambda^{-4}<\lambda^{-2}<u^{-1}
                <\lambda^{-1}<1<\lambda<u.
\]
Here $\lambda$ is the potential scale and $u$ separates the
pair contact from the other diagonal energies. After division
by $\lambda$ a single hop has size $\lambda^{-1}$. In physical
units two successive hops move the pair at speed comparable to
$u^{-1}$ while the spectator speed is $O_M(\lambda^{-2})$.
The scale $\lambda^{-4}$ measures a one-particle residual
used to estimate the length of the band. We first choose $M$
large and then increase $\lambda$ at fixed $M$ so that the two
speeds separate. All time limits are taken at fixed $M,\lambda$.

The symmetry $v(b_{\mathrm{sym}}+\sigma t)=-v(t)$ and $\|v\|_\infty=1$
give $v(\T)=[-1,1]$. The unitary relabeling
\[
 m=d-2,\qquad (n_1,n_2,n_3,\ldots,n_d)
      \longmapsto (n_1,j,l_1,\ldots,l_m),\qquad
 j=\sigma n_2,\quad l_a=n_{a+2}
\]
preserves nearest-neighbor adjacency. Since
$\theta_2+n_2\omega=b_{\mathrm{sym}}+\sigma(\theta_1+j\omega)$,
the first two potentials sum to
$\lambda[v(\theta_1+n_1\omega)-v(\theta_1+j\omega)]$.
They cancel on $n_1=j$, where the pair contact in
\eqref{eq:signed-model} contributes $u$.

The last $m$ particles are the spectators, with configuration
$\mathbf l=(l_1,\ldots,l_m)\in\Z^m$. The symbol
$\Delta_k$ denotes nearest-neighbor adjacency on $\Z^k$.
Inner products are linear in the second argument.

\subsection{The pair Hamiltonian and its dispersion}

Choose $r_{\mathrm p}>0$ depending only on $v$ so that $v$ is bounded
and holomorphic on $|\operatorname{Im}x|<r_{\mathrm p}$.
For $0<\nu\le r_{\mathrm p}$ let $\mathcal A_\nu$ be the Banach algebra of
bounded holomorphic functions of period one on
$|\operatorname{Im}x|<\nu$ with supremum norm $\|\cdot\|_\nu$.
The widths
\[
                  0<r_{\mathrm p}/4<r_{\mathrm p}/2<r_{\mathrm p}
\]
serve respectively for comparison in momentum, construction
of the limiting wave and the initial equation. Uniformly for
$\lambda\ge1$ choose the lower bound on $M\ge64$ in terms
of $\|v\|_{r_{\mathrm p}}$ so that
\[
 0<\frac{12}{u^2}<
 \rho_{\mathrm{pair}}:=\frac{4+2\lambda\|v\|_{r_{\mathrm p}}}{u}
             +\frac{12}{u^2}\le\frac14 .
\]
The first term in $\rho_{\mathrm{pair}}$ bounds the part
of the Hamiltonian off the diagonal after division by $u$.
The second allows complex energies $u+2\eta/u$ with
$|\eta|\le6$. The nested ranges $|\eta|\le9/2$, $|\eta|\le5$
and $|\eta|\le6$ allow real energy corrections, uniform
derivative bounds and holomorphic continuation, respectively.

\paragraph{Schur complement on the pair diagonal.}
For $x\in\T$ consider on $\ell^2(\Z^2)$ the operator
\[
 H^{\mathrm{pair}}_x=\Delta_2+\lambda V_x+uP_{\mathrm{diag}},
 \qquad V_x(n_1,j)=v(x+n_1\omega)-v(x+j\omega).
\]
The isometry $J\delta_n=\delta_{(n,n)}$ from $\ell^2(\Z)$
onto the diagonal subspace gives $P_{\mathrm{diag}}=JJ^*$.
For $Q_{\mathrm{off}}=I-P_{\mathrm{diag}}$ define
$B=Q_{\mathrm{off}}\Delta_2J$ and let $D_x$ be the compression
of $H^{\mathrm{pair}}_x$ to $\operatorname{ran}Q_{\mathrm{off}}$.
In the orthogonal decomposition determined by $J$ we have
\begin{equation}\label{eq:ac-pair-block}
 H^{\mathrm{pair}}_x(g,\psi)=(ug+B^*\psi,\ Bg+D_x\psi),
 \qquad B^*B=4I+2\Delta_1 .
\end{equation}
In two steps a diagonal site admits four returns and two paths
to each adjacent diagonal site. Thus $\|B\|^2=8$.
Moreover $B^*D_xB=0$. The hopping changes the parity of $n_1+j$
whereas the range of $B$ has odd parity. Interchanging $n_1$ and
$j$ fixes $B$ and negates $V_x$, so the potential contribution
also vanishes.

For $|\operatorname{Im}x|<r_{\mathrm p}$ both the absolute row sums and
the absolute column sums of $D_x$ are at most
$4+2\lambda\|v\|_{r_{\mathrm p}}\le u/4$. The Schur test and the definition
of $\rho_{\mathrm{pair}}$ give
\[
 \|D_x/u-2\eta I/u^2\|_{b\to b}
       \le\rho_{\mathrm{pair}}\le1/4
       \qquad(|\eta|\le6,\ b=2,\infty).
\]
For $|\eta|\le6$ let $E_{\mathrm{pair}}(\eta)=u+2\eta/u$.
The Neumann series for $(E_{\mathrm{pair}}(\eta)-D_x)^{-1}$
converges on both $\ell^2$ and $\ell^\infty$. By \eqref{eq:ac-pair-block},
the eigenvalue equation is equivalent to
\begin{align*}
 \psi&=(E_{\mathrm{pair}}(\eta)-D_x)^{-1}Bg,\\
 B^*\psi&=(2\eta/u)g .
\end{align*}
Eliminating $\psi$ gives $\mathcal L_x(\eta)g=\eta g$ with
\begin{equation}\label{eq:ac-pair-schur}
 \mathcal L_x(\eta)=\frac u2 B^*(E_{\mathrm{pair}}(\eta)-D_x)^{-1}B
   =\frac12 B^*\sum_{\ell\ge0}
      \big(D_x/u-2\eta I/u^2\big)^\ell B .
\end{equation}
Simultaneous translation of the two particle positions by $n$
increases the phase by $n\omega$. Thus
\[
 \mathcal L_x(\eta)(n,n+k)=A_k(x+n\omega,\eta),\qquad
 A_k(x,\eta)=\mathcal L_x(\eta)(0,k).
\]
For real $x,\eta$ the matrix is real symmetric, giving
$A_{-k}(x+k\omega,\eta)=A_k(x,\eta)$.
By \eqref{eq:ac-pair-block} the term $\ell=0$ equals
$2I+\Delta_1$, giving the leading effective operator
$uI+(4I+2\Delta_1)/u$ in physical units. The two paths in each
direction thus produce a hopping coefficient $2/u$.
Since $B^*D_xB=0$, the term $\ell=1$ reduces to $-\eta B^*B/u^2$.

Denote the $(0,k)$ entry of term $\ell$ in \eqref{eq:ac-pair-schur}
by $A_{k,\ell}$. Since $\|B\|^2=8$ and a path from $(0,0)$ to
$(k,k)$ requires $2|k|$ hops,
\[
 |A_{k,\ell}(x,\eta)|\le4\rho_{\mathrm{pair}}^\ell
       \mathbf1_{\{2|k|\le\ell+2\}}
 \qquad(|\operatorname{Im}x|<r_{\mathrm p},\ |\eta|\le6).
\]
Thus the row series converges absolutely on bounded waves.
Cauchy's estimate on disks of radius one gives
\[
 \sup_{|\eta|\le5}\|\partial_\eta^q A_{k,\ell}(\cdot,\eta)\|_{r_{\mathrm p}}
 \le4q!\rho_{\mathrm{pair}}^\ell\mathbf1_{\{2|k|\le\ell+2\}}
 \qquad(q=0,1,2).
\]
Uniform convergence through order two gives $C^2$ dependence in
$\mathcal A_{r_{\mathrm p}}$. Since
$\sum_{2|k|\le\ell+2}(1+|k|)^2\le(\ell+3)^3$, separating
$A_{k,0}=a_k=2\mathbf1_{\{k=0\}}+\mathbf1_{\{|k|=1\}}$
and the term $\ell=1$ yields
\begin{align}
 \delta_{\mathrm{ker}}
 &:=\sum_{k\in\Z}(1+|k|)^2\sum_{q=0}^2
 \sup_{|\eta|\le5}\|\partial_\eta^q(A_k(\cdot,\eta)-a_k)\|_{r_{\mathrm p}}\notag\\
 &\le\Const\left(u^{-2}+\sum_{\ell\ge2}(\ell+3)^3\rho_{\mathrm{pair}}^\ell\right)
     \le\Const_{v,r_{\mathrm p}}M^{-2} .\label{eq:ac-kernel}
\end{align}
For the translation $Tf(x)=f(x+\omega)$ and real momentum $p$,
seek a wave $g(n)=e^{\mathrm i pn}w(x+n\omega)$ with periodic
amplitude $w$ satisfying
\[
 L_p(\eta)w=\eta w,\qquad
 L_p(\eta)=\sum_{k\in\Z} A_k(\cdot,\eta)e^{\mathrm i kp}T^k.
\]
Evaluation at $x+n\omega$ and multiplication by
$e^{\mathrm i pn}$ give precisely the reduced equation in row $n$.
The weighted bound in \eqref{eq:ac-kernel} permits termwise
differentiation in $(p,\eta)$ through total order two, in
operator norm on each $\mathcal A_\nu$ and on $L^2(\T)$.
For the coefficients $a_k$ the constant wave $1$ has eigenvalue
$2+2\cos p$.

\paragraph{Small divisors for the two Fourier equations.}
Use $\mathrm{e}_{\T}(y)=\exp(2\pi\mathrm i y)$ and fix $\alpha=\pi/6$.
For $0<c_{\mathrm D}<1$ define the frequency set
$\Omega_{\mathrm D}\subset\T$ by the first inequality and
the momentum set $\mathcal P=\mathcal P(\omega)
\subset I_\alpha=[\alpha,\pi-\alpha]$ by the second inequality,
both imposed for every indicated index.
\begin{align}
 |\mathrm{e}_{\T}(n\omega)-1|&\ge c_{\mathrm D}(1+|n|)^{-2}
       &&(n\in\Z\setminus\{0\}),\notag\\
 |\mathrm{e}_{\T}(n\omega)-e^{-2\mathrm i p}|&\ge c_{\mathrm D}(1+|n|)^{-2}
       &&(n\in\Z).\label{eq:ac-dc}
\end{align}
Both sets are compact. For $n\ne0$, multiplication by $n$
on $\T$ preserves normalized Lebesgue measure. The map
$p\mapsto e^{-2\mathrm i p}$ traverses the unit circle once at
constant speed on $[0,\pi]$. In either test the loss for index
$n$ is therefore at most $\Const c_{\mathrm D}(1+|n|)^{-2}$.
By summability we can fix $c_{\mathrm D}$ in terms of
$\varepsilon$ so that
\[
  |\T\setminus\Omega_{\mathrm D}|<\varepsilon/3,\qquad
  |\mathcal P|\ge(\pi-2\alpha)/2
  \quad(\omega\in\Omega_{\mathrm D}).
\]
Every $\omega\in\Omega_{\mathrm D}$ is irrational.

Denote the mean of a periodic function by
$[f]=\int_\T f(x)\,\dd x$.

\begin{lemma}[Bloch waves]\label{lem:ac-newton}
Let $\omega\in\Omega_{\mathrm D}$ and
$A_k\in C^2([-5,5],\mathcal A_{r_{\mathrm p}})$ satisfy
$A_k(x,\eta)=A_{-k}(x+k\omega,\eta)\in\R$ for real $x,\eta$
with finite weighted perturbation norm $\delta_{\mathrm{ker}}$
defined in \eqref{eq:ac-kernel}.

There is a threshold $\delta_0=\delta_0(\alpha,c_{\mathrm D},r_{\mathrm p})>0$
such that if $\delta_{\mathrm{ker}}\le\delta_0$,
then for every $p\in\mathcal P$
there exist $\eta_p\in[-9/2,9/2]$ and $w_p\in\mathcal A_{r_{\mathrm p}/2}$
with $[w_p]=1$ satisfying
\begin{equation}\label{eq:ac-bloch}
 L_p(\eta_p)w_p=\eta_p w_p,\qquad
 |\eta_p-2-2\cos p|+\|w_p-1\|_{r_{\mathrm p}/2}
       \le \Const_{\alpha,c_{\mathrm D},r_{\mathrm p}}\delta_{\mathrm{ker}} .
\end{equation}
For $p,q\in\mathcal P$ the normalized waves satisfy
$\|w_p-w_q\|_{r_{\mathrm p}/4}\le\Const_{\alpha,c_{\mathrm D},r_{\mathrm p}}
\delta_{\mathrm{ker}}|p-q|$ and the reduced energies satisfy
\begin{equation}\label{eq:ac-secant-error}
 |\eta_p-\eta_q-2\cos p+2\cos q|
    \le\Const_{\alpha,c_{\mathrm D},r_{\mathrm p}}\delta_{\mathrm{ker}}|p-q| .
\end{equation}
In particular for $p<q$ one has
$\sin(\alpha)(q-p)\le\eta_p-\eta_q\le 3(q-p)$.
\end{lemma}

\begin{proof}
The Newton correction uses two first-order difference equations.
For a fixed $p\in\mathcal P\subset I_\alpha=[\alpha,\pi-\alpha]$,
let $s=e^{\mathrm i p}$ and $\vartheta=s^{-2}$, so
$|1-\vartheta|=2|\sin p|\ge2\sin\alpha$.
All constants in the proof depend only on $\alpha,c_{\mathrm D},r_{\mathrm p}$.

For $\zeta=\vartheta,1$ define
$G_\zeta$ by the Fourier multiplier $(\mathrm{e}_{\T}(n\omega)-\zeta)^{-1}$,
with the zero mode omitted for $\zeta=1$. We apply $G_1$
only to mean-zero functions. On these domains
$(T-\zeta)G_\zeta f=f$. For $0<\varsigma<\nu$ with
$\varsigma\le1$, Fourier decay on the strip and \eqref{eq:ac-dc}
give
\begin{equation}\label{eq:ac-loss}
 \|G_\zeta f\|_{\nu-\varsigma}
 \le c_{\mathrm D}^{-1}\sum_{n\in\Z}(1+|n|)^2
           e^{-2\pi|n|\varsigma}\|f\|_\nu
 \le\Const\varsigma^{-3}\|f\|_\nu .
\end{equation}
The lower bounds in \eqref{eq:ac-dc} give uniqueness for $T-\vartheta$
and uniqueness modulo constants for $T-1$. In particular
$G_1(T-1)f=f-[f]$.

\paragraph{Factorization by two shift differences.}
For a real energy parameter $|\eta|\le9/2$ and an approximate wave
$w\in\mathcal A_\nu$, $r_{\mathrm p}/2\le\nu\le r_{\mathrm p}$, denote the operator and
the residual by
\[
 K_{\mathrm{lin}}=L_p(\eta)-\eta I,\qquad F=K_{\mathrm{lin}}w,\qquad F_\eta=(\partial_\eta
 K_{\mathrm{lin}})w .
\]
Assume $\|w-1\|_\nu\le \epsilon_{\mathrm{w}}$ for a sufficiently small $0<\epsilon_{\mathrm{w}}<1/2$.
We use the holomorphic reflection $\bar f(x)=\overline{f(\bar x)}$
and denote multiplication by $f$ by $M_f$. For $|{\zeta}|=1$ the
Laurent polynomial
\[
 D_{k,\zeta}(X)=\frac{X^k-\zeta^k}{X-\zeta}
\]
has coefficient absolute sum $|k|$ for every $k\in\Z$, since
$D_{-k,\zeta}(X)=-(\zeta X)^{-k}D_{k,\zeta}(X)$ for $k>0$.
With $b_{k,\mathrm w}=A_k(\cdot,\eta)s^k(T^kw)$ and
$B_{\mathrm{div}}=\sum_k M_{b_{k,\mathrm w}}D_{k,1}(T)$ the difference
$K_{\mathrm{lin}}(wg)-(K_{\mathrm{lin}}w)g$
factors as
\begin{equation}\label{eq:ac-first}
 K_{\mathrm{lin}}(wg)=Fg+B_{\mathrm{div}}(T-1)g .
\end{equation}
For the second division introduce
\[
 R_{\mathrm{w}}=\bar w/w,\qquad \varkappa=(\vartheta T-1)R_{\mathrm{w}},\qquad
 D_{k,1}(X)=\sum_j d_{kj}X^j .
\]
Commuting all shifts in $B_{\mathrm{div}} M_\varkappa$ to the right by
$T^jM_\varkappa=M_{T^j\varkappa}T^j$ and expanding
$T^j=D_{j,\vartheta}(T)(T-\vartheta)+\vartheta^j I$ yields
\begin{align}
 B_{\mathrm{div}} M_\varkappa&=Q_{\mathrm{div}}(T-\vartheta)+M_{\bar F-R_{\mathrm{w}}F},\notag\\
 Q_{\mathrm{div}}&=\sum_{k,j}d_{kj}M_{b_{k,\mathrm w}(T^j\varkappa)}D_{j,\vartheta}(T).
 \label{eq:ac-second}
\end{align}
In fact, the multiplication term has coefficient
\begin{align*}
 \sum_k b_{k,\mathrm w} D_{k,1}(\vartheta T)\varkappa
   &=\sum_k b_{k,\mathrm w}\big((\vartheta T)^k-1\big)R_{\mathrm{w}}\\
   &=\sum_k A_k(\cdot,\eta)\bar s^k T^k\bar w
          - R_{\mathrm{w}} L_p(\eta)w
     =\bar F-R_{\mathrm{w}}F .
\end{align*}
Here $s\vartheta=\bar s$, $wR_{\mathrm{w}}=\bar w$ and the coefficient functions
are real on the real axis. In particular both remainders vanish at an
exact wave.

Each $k$ contributes at most $|k|^2\|b_{k,\mathrm w}\|_\nu\|\varkappa\|_\nu$
to the operator norm of $Q_{\mathrm{div}}$, since $\sum_j|j d_{kj}|\le |k|^2$.
For $w=1$ and $A_k=a_k$ only $k=-1$ contributes.
Using $D_{-1,\vartheta}(T)=-\vartheta^{-1}T^{-1}$ gives
$Q_{\mathrm{free}}=s(\vartheta-1)T^{-1}$. The triangle inequality therefore gives, for $0<\nu'\le\nu$,
\[
 \|\varkappa-(\vartheta-1)\|_{\nu'}+\|Q_{\mathrm{div}}-Q_{\mathrm{free}}\|_{\mathcal A_{\nu'}\to\mathcal A_{\nu'}}
 +\|F_\eta+1\|_{\nu'}\le \Const(\epsilon_{\mathrm{w}}+\delta_{\mathrm{ker}}).
\]
The estimate for $\varkappa$ follows from
$\|R_{\mathrm{w}}-1\|_\nu\le2\epsilon_{\mathrm{w}}/(1-\epsilon_{\mathrm{w}})$.
The bounds for $Q_{\mathrm{div}}-Q_{\mathrm{free}}$ and $F_\eta+1$ follow from the
weighted sum in \eqref{eq:ac-kernel}.

Since $\|Q_{\mathrm{free}}^{-1}\|\le(2\sin\alpha)^{-1}$,
the Neumann series gives
$Q_{\mathrm{div}}^{-1}=Q_{\mathrm{free}}^{-1}+O(\epsilon_{\mathrm{w}}+\delta_{\mathrm{ker}})$ on
every such strip. The inverses agree on restriction since
each term of the series commutes with restriction. Taking
$\epsilon_{\mathrm{w}}$ and $\delta_{\mathrm{ker}}$ small also
gives $|\varkappa|\ge\sin\alpha$ throughout the strip.

\paragraph{The mean condition and reality of the energy.}
To cancel $F$ to first order with a wave increment $wg$
and an energy increment $\beta$, consider
\[
        Q_{\mathrm{div}}(T-\vartheta)z=-(F+\beta F_\eta),\qquad
        (T-1)g=\varkappa z .
\]
The second equation requires $[\varkappa z]=0$. With
$\ell(f)=[\varkappa\,G_\vartheta Q_{\mathrm{div}}^{-1}f]$ the fixed strip loss
$\min(r_{\mathrm p}/4,1/2)<\nu$ in \eqref{eq:ac-loss} gives
\[
 |\ell(f)|\le \Const\|f\|_\nu,\qquad
 \ell(F_\eta)=-\frac1{s(1-\vartheta)}+O(\epsilon_{\mathrm{w}}+\delta_{\mathrm{ker}}).
\]
For the unperturbed coefficients, $Q_{\mathrm{free}}^{-1}$ takes $-1$ to
$-1/(s(\vartheta-1))$ and $G_\vartheta$ divides a constant by $1-\vartheta$.
The leading term has modulus at least $1/2$. Choose $\epsilon_{\mathrm{w}}$ and then
$\delta_{\mathrm{ker}}$ sufficiently small that $|\ell(F_\eta)|\ge1/4$.
The increments are now determined by
\begin{align*}
 \beta&=-\ell(F)/\ell(F_\eta),&
 z&=-G_\vartheta Q_{\mathrm{div}}^{-1}(F+\beta F_\eta),\\
 g&=G_1(\varkappa z),& h_{\mathrm{w}}&=wg,
\end{align*}
where $G_1$ acts on a mean-zero function because
$[\varkappa z]=-\ell(F+\beta F_\eta)=0$.
With $\mathfrak e=\|F\|_\nu$, $0<\varsigma\le1$ and
$\nu'=\nu-2\varsigma\ge r_{\mathrm p}/2$, two applications of
\eqref{eq:ac-loss} yield
\begin{align*}
 |\beta|&\le \Const\mathfrak e,&
 \|z\|_{\nu-\varsigma}&\le \Const\varsigma^{-3}\mathfrak e,\\
 \|g\|_{\nu'}+\|h_{\mathrm{w}}\|_{\nu'}&\le
               \Const\varsigma^{-6}\mathfrak e .
\end{align*}
By \eqref{eq:ac-first} and \eqref{eq:ac-second},
\begin{align*}
 J_{\mathrm{w}}&:=F+K_{\mathrm{lin}}h_{\mathrm{w}}+\beta F_\eta
         =Fg+(\bar F-R_{\mathrm{w}}F)z,\\
 \|J_{\mathrm{w}}\|_{\nu'}&\le\Const\varsigma^{-6}\mathfrak e^2 .
\end{align*}
To keep the iteration on the real energy interval, we need
a quadratic bound on $\operatorname{Im}\beta$. The adjoint of
$M_{A_k}s^kT^k$ on $L^2(\T)$ is
$M_{T^{-k}A_k}s^{-k}T^{-k}=M_{A_{-k}}s^{-k}T^{-k}$.
Thus $K_{\mathrm{lin}}$ and $\partial_\eta K_{\mathrm{lin}}$ are self-adjoint for real $\eta$.
Taking the inner product of the linearized residual with $w$ gives
\[
 \langle w,J_{\mathrm{w}}\rangle=\langle w,K_{\mathrm{lin}} w\rangle+
 \langle F,h_{\mathrm{w}}\rangle+\beta\langle w,(\partial_\eta K_{\mathrm{lin}})w\rangle .
\]
Since $\|\partial_\eta L_p\|_{L^2\to L^2}\le\delta_{\mathrm{ker}}$, the real
coefficient of $\beta$ is at most $-(1-\delta_{\mathrm{ker}})(1-\epsilon_{\mathrm{w}})^2$. Taking
imaginary parts therefore bounds $|\operatorname{Im}\beta|$ by
$\Const\varsigma^{-6}\mathfrak e^2$.

The updated energy $\eta'=\eta+\operatorname{Re}\beta$ stays real.
For $w'=w+h_{\mathrm{w}}$ and $|\eta'|\le5$, Taylor's formula in the
real parameter produces a constant $\Const_{\mathrm{N}}\ge1$ such that
\begin{align}
 |\eta'-\eta|+\|w'-w\|_{\nu'}&\le
       \Const_{\mathrm{N}}\varsigma^{-6}\mathfrak e,\notag\\
 \|(L_p(\eta')-\eta')w'\|_{\nu'}&\le
       \Const_{\mathrm{N}}\varsigma^{-6}\mathfrak e^2 .\label{eq:ac-step}
\end{align}
The linear terms sum to
$J_{\mathrm w}-\mathrm i(\operatorname{Im}\beta)F_\eta$.
The change of $K_{\mathrm{lin}}$ applied to $h_{\mathrm w}$
has norm at most $\Const|\beta|\|h_{\mathrm w}\|_{\nu'}$.
The second-order remainder on $w$ has norm at most
$\Const|\beta|^2\|w\|_\nu$ by \eqref{eq:ac-kernel}.
The increment bound follows directly from the estimates for
$\beta$ and $h_{\mathrm w}$ without any assumption on $\eta'$.

\paragraph{Newton iteration on nested strips.}
For step $j\ge0$ the two Fourier inversions each use width
$\varsigma_j=2^{-j}\min(r_{\mathrm p}/8,1/2)$. Since
$2\sum_{j\ge0}\varsigma_j\le r_{\mathrm p}/2$, the strip widths satisfy
\[
 r_{\mathrm p}/2\le \nu_{j+1}=\nu_j-2\varsigma_j<\nu_j\le\nu_0=r_{\mathrm p} .
\]
For the residual norm $\mathfrak e_j$ on the strip of width $\nu_j$ let
\[
 \mathfrak z_j=64\Const_{\mathrm N}\varsigma_j^{-6}\mathfrak e_j,\qquad
 \eta^{(0)}=2+2\cos p,\qquad w^{(0)}=1 .
\]
Then $|\eta^{(0)}|\le4$ and $\mathfrak e_0\le\delta_{\mathrm{ker}}$
by \eqref{eq:ac-kernel}. Choose $\delta_0$ so that
\[
 \mathfrak z_0\le1/2,\qquad
 2\mathfrak z_0/64<\min(\epsilon_{\mathrm w},1/2).
\]
Suppose $\mathfrak z_k\le\mathfrak z_0^{2^k}$ for $0\le k\le j$,
starting with equality at $j=0$. The increment estimate in
\eqref{eq:ac-step} holds before testing the proposed energy. Hence
\begin{align*}
 |\eta'-\eta^{(0)}|+\|w'-1\|_{\nu_{j+1}}
 &\le \tfrac1{64}\sum_{k=0}^j\mathfrak z_k
 \le\tfrac1{64}\sum_{k=0}^j\mathfrak z_0^{2^k}
 \le 2\mathfrak z_0/64 .
\end{align*}
Thus $|\eta'|\le9/2$ and $\|w'-1\|_{\nu_{j+1}}\le\epsilon_{\mathrm w}$.
The residual estimate in \eqref{eq:ac-step} now gives
\[
 \mathfrak z_{j+1}
 \le 64\Const_{\mathrm N}(64\varsigma_j^{-6})
         \Const_{\mathrm N}\varsigma_j^{-6}\mathfrak e_j^2
 =\mathfrak z_j^2\le\mathfrak z_0^{2^{j+1}} .
\]

The summable increments yield a limit $(\eta_p,\widetilde w_p)$
in $\R\times\mathcal A_{r_{\mathrm p}/2}$ within
$2\mathfrak z_0/64\le\Const\delta_{\mathrm{ker}}$ of the initial data.
By $\mathfrak e_j\to0$ and continuity in $\eta$,
\[
 (L_p(\eta_p)-\eta_p)\widetilde w_p=0,\qquad
 |[\widetilde w_p]-1|\le\Const\delta_{\mathrm{ker}} .
\]
Decreasing $\delta_0$ if necessary, $w_p=\widetilde w_p/[\widetilde w_p]$
satisfies \eqref{eq:ac-bloch} and $\|w_p-1\|_{r_{\mathrm p}/2}\le\epsilon_{\mathrm w}$.

\paragraph{Comparison by self-adjointness.}
To compare two momenta in $\mathcal P$, we use
self-adjointness in the identity
\[
 (\eta_p-\eta_q)\langle w_q,w_p\rangle
   =\langle w_q,(L_p(\eta_p)-L_q(\eta_q))w_p\rangle .
\]
For $L_p^0=2I+sT+s^{-1}T^{-1}$ and $D_p=L_p(\eta_p)-L_p^0$,
\eqref{eq:ac-kernel} and $|\ee^{\mathrm i kp}-\ee^{\mathrm i kq}|\le|k||p-q|$
give on both $L^2(\T)$ and $\mathcal A_{r_{\mathrm p}/2}$
\begin{align*}
 \|D_p-D_q\|&\le\delta_{\mathrm{ker}}(|p-q|+|\eta_p-\eta_q|),\\
 \|L_p^0-L_q^0\|&\le2|p-q|,\qquad
 (L_p^0-L_q^0)1=2\cos p-2\cos q .
\end{align*}
Since $\langle w_q,w_p\rangle=1+O(\delta_{\mathrm{ker}})$,
\[
 \eta_p-\eta_q=2\cos p-2\cos q+
       O\big(\delta_{\mathrm{ker}}(|p-q|+|\eta_p-\eta_q|)\big).
\]
Absorbing the term $\Const\delta_{\mathrm{ker}}|\eta_p-\eta_q|$
first gives $|\eta_p-\eta_q|\le\Const|p-q|$.
Substitution implies \eqref{eq:ac-secant-error}. By the mean
value theorem for $2\cos p$ on $I_\alpha$ the positive secant
slopes of $-2\cos p$ lie in $[2\sin\alpha,2]$. Decreasing
$\delta_0$ yields the asserted bounds for $-\eta_p$.

\paragraph{Comparison of normalized waves.}
At the exact wave $w_p$ use subscripts $p$ on $K_{\mathrm{lin}}$,
$Q_{\mathrm{div}}$, $\varkappa$ and $\vartheta$. For $g=w_q/w_p-1$ the remainder
terms in \eqref{eq:ac-first} and \eqref{eq:ac-second} vanish,
giving
\begin{align*}
 Q_{\mathrm{div},p}(T-\vartheta_p) M_{\varkappa_p}^{-1}(T-1)g
   &=K_{\mathrm{lin},p}(w_pg)=F_{pq},\\
 F_{pq}&=(K_{\mathrm{lin},p}-K_{\mathrm{lin},q})w_q .
\end{align*}
On the strip of width $r_{\mathrm p}/2$ the operator difference in $F_{pq}$
has norm $O(|p-q|)$, while its value on the constant $1$ has norm
$O(\delta_{\mathrm{ker}}|p-q|)$ by \eqref{eq:ac-secant-error}
and the perturbation bound. Thus
$\|F_{pq}\|_{r_{\mathrm p}/2}\le\Const\delta_{\mathrm{ker}}|p-q|$ by
\eqref{eq:ac-bloch}. The two inverse difference operators give
\[
 g-[g]=G_1 M_{\varkappa_p}G_{\vartheta_p} Q_{\mathrm{div},p}^{-1} F_{pq},
\]
since the input of $G_1$ is $(T-1)g$. Using \eqref{eq:ac-loss}
twice with loss $\min(r_{\mathrm p}/8,1/2)$ bounds
$\|g-[g]\|_{r_{\mathrm p}/4}$ by $\Const\delta_{\mathrm{ker}}|p-q|$.
Now $[w_pg]=[w_q-w_p]=0$ and $[w_p]=1$ give
$[g]=-[w_p(g-[g])]$. Multiplying $g$ by $w_p$ proves the
claimed Lipschitz bound for $w_q-w_p$.
\end{proof}

\paragraph{Superposition of the diagonal waves.}
The coefficients of \eqref{eq:ac-pair-schur} satisfy the
symmetry and differentiability hypotheses of
Lemma~\ref{lem:ac-newton}. By \eqref{eq:ac-kernel} we may choose
$M$ large in terms of $v,r_{\mathrm p},\alpha,c_{\mathrm D}$ to ensure
$\delta_{\mathrm{ker}}\le\delta_0$ uniformly in $\lambda\ge1$,
$x\in\T$ and $\omega\in\Omega_{\mathrm D}$. The diagonal
waves and their energies satisfy
\[
 g_p(n)=e^{\mathrm i pn}w_p(x+n\omega),\qquad
 \mathcal L_x(\eta_p)g_p=\eta_p g_p,\qquad
 E_p=E_{\mathrm{pair}}(\eta_p).
\]
On $\mathcal H_{\mathrm{pair}}=L^2(\mathcal P,\dd p/(2\pi))$
let $M_f$ denote multiplication by $f$. Define the superposition
operator $S$ by
\[
 (Sf)(n)=\int_{\mathcal P}g_p(n) f(p)\,\frac{\dd p}{2\pi}.
\]
The Lipschitz bound of Lemma~\ref{lem:ac-newton} implies
measurability of the integrand. Replacing $w_p$ by $1$ gives an
isometry $S_0$ by Parseval's identity for the zero extension to
$[0,2\pi]$. For the continuous Fourier coefficients $b_j(p)$ of
$w_p-1$, the strip bound and \eqref{eq:ac-kernel} give
\[
 \sup_{p\in\mathcal P}|b_j(p)|
 \le\Const_{v,\alpha,c_{\mathrm D},r_{\mathrm p}}M^{-2}\ee^{-\pi r_{\mathrm p}|j|}.
\]
The modulations are unimodular. Hence for large $M$,
\begin{align*}
 ((S-S_0)f)(n)
 &=\sum_{j\in\Z}\mathrm e_{\T}(j(x+n\omega))(S_0M_{b_j}f)(n),\\
 \|S-S_0\|&\le\sum_{j\in\Z}\sup_p|b_j(p)|<1/2 .
\end{align*}

\begin{lemma}[The absolutely continuous pair subspace]\label{lem:ac-channel}
For $\omega\in\Omega_{\mathrm D}$, $x\in\T$, $\lambda\ge1$ and
$M$ sufficiently large in terms of $v,r_{\mathrm p},\alpha,c_{\mathrm D}$,
there is a bounded map $\mathcal U$ from $\mathcal H_{\mathrm{pair}}$
to $\ell^2(\Z^2)$ with diagonal component $S$, satisfying
\[
 H^{\mathrm{pair}}_x\mathcal U=\mathcal U M_{E_p},
 \qquad \|\mathcal U f\|\ge\tfrac12\|f\|.
\]
Its range reduces $H^{\mathrm{pair}}_x$. The restriction is
unitarily equivalent to multiplication by energy on $L^2(K,\dd y)$
for the compact set $K=\{E_p:p\in\mathcal P\}$, with
\begin{equation}\label{eq:ac-size}
 K\subset[u,u+9/u],\qquad |K|\ge\nu_{\mathrm{pair}}/u,
 \qquad \nu_{\mathrm{pair}}=(\pi-2\alpha)\sin\alpha .
\end{equation}
\end{lemma}

\begin{proof}
In the coordinates of \eqref{eq:ac-pair-block} define the lift
\[
 R_{\mathrm{off}}=\sum_{\ell\ge0}D_x^\ell B S M_{E_p^{-\ell-1}},
 \qquad \mathcal U f=(Sf,R_{\mathrm{off}}f).
\]
Since $\|D_x\|\le u/4$ and $\inf_p E_p\ge u-9/u\ge u/2$,
\[
 \|D_x^\ell B S M_{E_p^{-\ell-1}}\|\le2\|B\|\,\|S\|2^{-\ell}/u .
\]
Norm convergence and a shift of index give
$BS+D_xR_{\mathrm{off}}=R_{\mathrm{off}}M_{E_p}$.

Each row of $B^*D_x^\ell B$ has finite support. By
$\|D_x\|_{\infty\to\infty}\le u/4$, the absolute row bounds
of four for $B,B^*$ and the uniform bound on $g_p$,
\[
 |(B^*D_x^\ell B g_p)(n)E_p^{-\ell-1}f(p)|
 \le \Const u^{-1}2^{-\ell}|f(p)|.
\]
Cauchy--Schwarz gives $f\in L^1(\mathcal P)$, so Fubini's
theorem permits summation inside each row integral. By \eqref{eq:ac-pair-schur},
\[
 B^*(E_p-D_x)^{-1}B g_p=(2\eta_p/u)g_p=(E_p-u)g_p .
\]
Integration yields $B^*R_{\mathrm{off}}=SM_{E_p-u}$ and therefore
\[
         H^{\mathrm{pair}}_x\mathcal U=\mathcal U M_{E_p},
         \qquad \|\mathcal U f\|\ge\|Sf\|\ge\tfrac12\|f\|.
\]

\paragraph{Polar decomposition and the energy measure.}
The lower norm bound makes $\operatorname{ran}\mathcal U$
closed. The intertwining identity makes it invariant under the bounded
self-adjoint operator $H^{\mathrm{pair}}_x$, hence reducing. Taking adjoints in the
intertwining relation gives
\[
  M_{E_p}\mathcal U^*\mathcal U
   =\mathcal U^*H^{\mathrm{pair}}_x\mathcal U
   =\mathcal U^*\mathcal U M_{E_p}.
\]
Since $\mathcal U^*\mathcal U\ge I/4$, its inverse square
root is bounded and commutes with $M_{E_p}$ by the continuous
functional calculus. The polar factor
$\mathcal U(\mathcal U^*\mathcal U)^{-1/2}$ thus gives a unitary
intertwiner onto the closed range of $\mathcal U$. For $p<q$ in $\mathcal P$, Lemma~\ref{lem:ac-newton} gives
\[
 \frac{2\sin\alpha}{u}(q-p)\le E_p-E_q\le\frac6u(q-p).
\]
Thus $p\mapsto E_p$ is a bi-Lipschitz bijection onto the compact set
$K=\{E_p:p\in\mathcal P\}$. Both directions preserve null sets. The pushforward of $\dd p/(2\pi)$ is therefore
equivalent to Lebesgue measure on $K$. The change of variable followed
by multiplication by the square root of the Radon--Nikodym density
identifies $M_{E_p}$ with multiplication by energy on $L^2(K,\dd y)$.

By \eqref{eq:ac-bloch},
$u(E_p-u)=4+4\cos p+O_{v,\alpha,c_{\mathrm D},r_{\mathrm p}}(M^{-2})$.
On $I_\alpha$ we have $0<4-4\cos\alpha\le4+4\cos p\le8$.
Thus for sufficiently large $M$ we have $0\le u(E_p-u)\le9$.
The map $E_p\mapsto p$ is $u/(2\sin\alpha)$-Lipschitz,
so $|K|\ge (2\sin\alpha/u)|\mathcal P|\ge(\pi-2\alpha)\sin\alpha/u$.
\end{proof}

\paragraph{Confinement to the contact line.}
For $f\in\mathcal H_{\mathrm{pair}}$ and every integer $a_{\mathrm{sep}}\ge1$,
\begin{equation}\label{eq:ac-confinement}
 \sup_{t\in\R}
 \|\mathbf1_{\{|n_1-j|\ge a_{\mathrm{sep}}\}}\,
     e^{-\mathrm i tH^{\mathrm{pair}}_x}\mathcal U f\|_2
 \le \Const u^{-1}2^{-a_{\mathrm{sep}}}\|f\|_2 .
\end{equation}
In fact, time evolution replaces $f$ by $e^{-\mathrm i tE_p}f$
without changing its norm. Each hop increases $|n_1-j|$ by
at most one, so $D_x^\ell B$ reaches $|n_1-j|\ge a_{\mathrm{sep}}$ only
for $\ell\ge a_{\mathrm{sep}}-1$. Summing the operator norm bounds
in $R_{\mathrm{off}}$ over $\ell\ge a_{\mathrm{sep}}-1$ yields \eqref{eq:ac-confinement}.

\subsection{Directional propagation of the pair}

We control the leakage of a moving packet and the loss of energy
measure under small shifts by one translation estimate.
All momentum and energy comparisons below are uniform in $x\in\T$,
$\omega\in\Omega_{\mathrm D}$ and $\lambda\ge1$ once $M$ exceeds
a threshold depending only on $v,r_{\mathrm p},\alpha,c_{\mathrm D}$.

\paragraph{Translations of momentum and energy.}
For $N_{\mathrm{mom}}\in\N$ let $\mathcal P_{N_{\mathrm{mom}}}\subset I_\alpha$
be defined by the momentum tests in \eqref{eq:ac-dc} for
$|n|\le N_{\mathrm{mom}}$. Each test deletes at most two intervals
of total length $\le\Const c_{\mathrm D}(1+|n|)^{-2}$. Hence
\[
 \mathcal P\subseteq\mathcal P_{N_{\mathrm{mom}}},\qquad
 \#\pi_0(\mathcal P_{N_{\mathrm{mom}}})\le\Const N_{\mathrm{mom}},\qquad
 |\mathcal P_{N_{\mathrm{mom}}}\setminus\mathcal P|
 \le\Const\sum_{|n|>N_{\mathrm{mom}}}(1+|n|)^{-2}\le\Const/N_{\mathrm{mom}},
\]
where $\#\pi_0$ counts connected components.

For $b(p)=p$ or $b(p)=u(E_p-u)$, Lemma~\ref{lem:ac-newton}
gives $\operatorname{Lip}(b)\le6$ on $\mathcal P$. Interpolate
affinely across interior gaps and constantly on the exterior
intervals. Inserting gap endpoints preserves the bound.
For $Y=b(\mathcal P)$ and $Y_{\mathrm{out}}=b(\mathcal P_{N_{\mathrm{mom}}})$,
\[
 Y\subseteq Y_{\mathrm{out}},\qquad \#\pi_0(Y_{\mathrm{out}})\le\Const N_{\mathrm{mom}},\qquad
 |Y_{\mathrm{out}}\setminus Y|\le6|\mathcal P_{N_{\mathrm{mom}}}\setminus\mathcal P|.
\]
Each interval contributes at most $2|a|$ under translation. Thus
\[
 |Y\mathbin{\triangle}(Y+a)|\le2|Y_{\mathrm{out}}\setminus Y|
       +|Y_{\mathrm{out}}\mathbin{\triangle}(Y_{\mathrm{out}}+a)|
 \le\Const(N_{\mathrm{mom}}^{-1}+N_{\mathrm{mom}}|a|).
\]
For $0<|a|\le1$ choose $N_{\mathrm{mom}}=\lceil |a|^{-1/2}\rceil$.
For $|a|>1$ use $2|Y|=O(1)$. Including $a=0$ gives
\begin{equation}\label{eq:packet-extension}
 |\mathcal P\mathbin{\triangle}(\mathcal P+a)|
   +u|K\mathbin{\triangle}(K+a/u)|\le \Const |a|^{1/2}
                       \qquad(a\in\R).
\end{equation}

\paragraph{The Hellmann--Feynman formula on the momentum set.}
For $p\in\mathcal P$ let $K_{\mathrm{lin},p}=L_p(\eta_p)-\eta_p I$.
In $L^2(\T)$ define the physical velocity by
\[
 v_{\mathrm{gr}}(p)=\frac2u\,
 \frac{\langle w_p,(\partial_p L_p)(\eta_p)w_p\rangle}
      {\langle w_p,(I-\partial_\eta L_p(\eta_p))w_p\rangle}.
\]
The forms are real by self-adjointness. The denominator is at
least $(1-\delta_{\mathrm{ker}})\|w_p\|_2^2\ge1/2$ by
\eqref{eq:ac-kernel} and $[w_p]=1$. The quotient before
multiplication by $2/u$ is $-2\sin p+O(\delta_{\mathrm{ker}})$
by \eqref{eq:ac-bloch} and \eqref{eq:ac-kernel}. Thus for
sufficiently large $M$ the continuous function $v_{\mathrm{gr}}$ satisfies
\[
 -6/u\le v_{\mathrm{gr}}(p)\le -v_{\mathrm{pair}},
 \qquad v_{\mathrm{pair}}=2\sin\alpha/u .
\]
For $p,q\in\mathcal P$ the two equations in \eqref{eq:ac-bloch}
and self-adjointness give
$\langle w_p,(K_{\mathrm{lin},q}-K_{\mathrm{lin},p})w_q\rangle=0$.
Replacing $w_q$ by $w_p$ costs $O(|q-p|^2)$ by
Lemma~\ref{lem:ac-newton}. Taylor's formula for $L_p(\eta)-\eta I$
in $(p,\eta)$ along the straight segment between the two
parameter pairs uses the second derivative bounds from
\eqref{eq:ac-kernel}. Dividing by the positive denominator gives
\begin{equation}\label{eq:packet-jet}
 |E_q-E_p-v_{\mathrm{gr}}(p)(q-p)|\le\Const u^{-1}|q-p|^2 .
\end{equation}
Only the operator is differentiated, so the estimate includes
isolated momenta.

\begin{lemma}[Pair propagation]\label{lem:ac-packet}
Under the hypotheses of Lemma~\ref{lem:ac-channel} with $M$
large enough for $-6/u\le v_{\mathrm{gr}}(p)\le-v_{\mathrm{pair}}$ on
$\mathcal P$, every Lipschitz function $f$
on $\mathcal P$ satisfies
\begin{equation}\label{eq:packet-cone}
 \left\|\mathbf1_{\{\max(n_1,j)\ge-\upsilon t\}}
     e^{-\mathrm i tH^{\mathrm{pair}}_x}\mathcal U f\right\|_2
  \le \Const_{\upsilon}\|f\|_{\mathrm{Lip}(\mathcal P)}t^{-1/4}
  \qquad(t\ge1,\ 0<\upsilon<v_{\mathrm{pair}}).
\end{equation}
The Lipschitz norm is the sum of the supremum norm and Lipschitz
constant. The constant $\Const_{\upsilon}$ may depend on the
fixed data, $M,\lambda$ and $\upsilon$, uniformly in $x,\omega,t$.
\end{lemma}

\begin{proof}
Let $\upsilon'=(\upsilon+v_{\mathrm{pair}})/2$ and take a smooth
function $\chi_{\mathrm{vel}}$ with compact support in $(-\infty,-\upsilon')$
equal to one on $[-6/u,-v_{\mathrm{pair}}]$.
We first estimate a scalar Fourier integral with amplitude $A$
Lipschitz on $\mathcal P$. Extend $F_t(p)=e^{-\mathrm i tE_p}A(p)$
by zero to $\R/(2\pi\Z)$ with measure $\dd p/(2\pi)$ and denote
by $\mathcal F$ the unitary Fourier map with kernel $e^{\mathrm i np}$.
For $s\in\R$ we claim
\begin{equation}\label{eq:packet-shift}
 \|F_t(\cdot-s/t)-e^{\mathrm i sv_{\mathrm{gr}}(\cdot)}F_t\|_2
 \le\Const\|A\|_{\mathrm{Lip}(\mathcal P)}
        (|s/t|^{1/4}+s^2/t).
\end{equation}
We take $e^{\mathrm i s v_{\mathrm{gr}}}F_t=0$ off $\mathcal P$.
If $|s/t|\le1$, the contribution to the $L^2$ norm off
$\mathcal P\cap(\mathcal P+s/t)$ is bounded by
\[
 \Const\|A\|_\infty
 |\mathcal P\mathbin{\triangle}(\mathcal P+s/t)|^{1/2}
 \le \Const\|A\|_\infty |s/t|^{1/4}
\]
by \eqref{eq:packet-extension}, also modulo $2\pi$.
On the overlap, $p,p-s/t\in\mathcal P$ in real coordinates since
$\operatorname{diam}\mathcal P<\pi$. By \eqref{eq:packet-jet},
\begin{align*}
 |A(p-s/t)-A(p)|&\le\|A\|_{\mathrm{Lip}(\mathcal P)}|s/t|,\\
 |t(E_{p-s/t}-E_p)+s v_{\mathrm{gr}}(p)|&\le\Const s^2/(ut).
\end{align*}
Using $|\ee^{\mathrm i x}-1|\le |x|$ for real $x$ proves
\eqref{eq:packet-shift} for $|s/t|\le1$. For $|s/t|>1$
the left side is at most $2\|A\|_\infty$.

\paragraph{A smooth velocity cutoff.}
Use the Fourier inversion convention
$\chi_{\mathrm{vel}}(y)=\int_\R\widehat\chi_{\mathrm{vel}}(s)e^{\mathrm i sy}\,\dd s$.
The identity
$\mathcal F(F_t(\cdot-s/t))(n)=e^{\mathrm i ns/t}(\mathcal F F_t)(n)$
fixes the direction of propagation. Since
$\chi_{\mathrm{vel}}(v_{\mathrm{gr}}(p))=1$ on $\mathcal P$, Plancherel's theorem
and \eqref{eq:packet-shift} yield
\begin{align*}
 \|(1-\chi_{\mathrm{vel}}(n/t))(\mathcal F F_t)(n)\|_{\ell^2_n}
 &\le \int_\R|\widehat\chi_{\mathrm{vel}}(s)|
     \|F_t(\cdot-s/t)-e^{\mathrm i sv_{\mathrm{gr}}(\cdot)}F_t\|_2\,\dd s\\
 &\le \Const_\upsilon\|A\|_{\mathrm{Lip}(\mathcal P)}t^{-1/4}.
\end{align*}
Rapid decay of $\widehat\chi_{\mathrm{vel}}$ justifies Fourier inversion in $L^2$.
The multiplier on the left equals one for $n\ge-\upsilon't$.

By the intertwining relation of Lemma~\ref{lem:ac-channel}
the evolving diagonal component is $SM_{e^{-\mathrm i t E_p}}f$.
Expanding $w_p(x+n\omega)$ in Fourier modes indexed by $b\in\Z$
yields the preceding scalar integrals with
$A_b(p)=\widehat w_p(b)f(p)$, multiplied by the unimodular
sequences $\mathrm e_{\T}(b(x+n\omega))$. The bounds for $w_p$
and $w_p-w_q$ on the strip of width $r_{\mathrm p}/4$ in
Lemma~\ref{lem:ac-newton} imply
\[
 \|A_b\|_{\mathrm{Lip}(\mathcal P)}
 \le \Const e^{-\pi r_{\mathrm p}|b|/2}\|f\|_{\mathrm{Lip}(\mathcal P)} .
\]
Summing gives
\[
 \|\mathbf1_{\{n\ge-\upsilon't\}}SM_{e^{-\mathrm i tE_p}}f\|_2
 \le \Const_\upsilon\|f\|_{\mathrm{Lip}(\mathcal P)}t^{-1/4}.
\]

\paragraph{Finite propagation off the diagonal.}
In term $k\ge0$ of $R_{\mathrm{off}}$ the matrix $D_x^kB$ can reach
$\max(n_1,j)\ge-\upsilon t$ only from $n\ge-\upsilon t-k-1$.
When $k+1\le(\upsilon'-\upsilon)t$ the input thus satisfies
$n\ge-\upsilon't$. Since $E_p\ge u$ and
$|E_p-E_q|\le6|p-q|/u$ on $\mathcal P$,
\[
 \|f E_{\cdot}^{-k-1}\|_{\mathrm{Lip}(\mathcal P)}
 \le \Const(k+2)u^{-k-1}\|f\|_{\mathrm{Lip}(\mathcal P)} .
\]
For $k+1\le(\upsilon'-\upsilon)t$ apply the diagonal estimate
at speed $\upsilon'$ to $f E_p^{-k-1}$, using
$\|D_x^kB\|\le\sqrt8(u/4)^k$. For $k+1>(\upsilon'-\upsilon)t$
use the operator bound for the lift. The two sums are controlled by
\[
 \frac{\Const_\upsilon}{u}\|f\|_{\mathrm{Lip}(\mathcal P)}
 \left(t^{-1/4}\sum_{k\ge0}(k+2)4^{-k}
       +\sum_{\substack{k\ge0\\ k+1>(\upsilon'-\upsilon)t}}2^{-k}\right)
 \le\Const_\upsilon\|f\|_{\mathrm{Lip}(\mathcal P)}t^{-1/4}.
\]
The diagonal and off-diagonal bounds prove
\eqref{eq:packet-cone}.
\end{proof}

\section{Slow spectators, scattering and infinite absolutely continuous multiplicity}\label{sec:ac}

\paragraph{Scale hierarchy guide.}
Here $m=d-2$ spectators interact with each other and with both
members of the pair. For fixed $M\ge100d^2$ let $h=\lambda^{-1}$.
In units of $\lambda$ the scales for sufficiently large coupling satisfy
\[
 0<h^3<h^2<h<\delta_{\mathrm{sp}}<1\le m<2m<M-m .
\]
We retain hops of orders $h$ and $h^2$ between configurations
whose energy difference is below a fixed threshold $\delta_{\mathrm{sp}}$.
Their graph in the collision-free sector has bounded components.
The remainder of order $h^3$ yields a speed of order $\lambda^{-2}$
in physical units. The circle of radius $2m$ separates diagonal
energies of modulus at most $m$ without collisions from energies
at least $M-m$ with a collision.

\subsection{Slow propagation in the spectator band}

For $v_a^0(x)=v(\theta_{a+2}+x)$, $1\le a\le m$, the spectator
operator on $\ell^2(\Z^m)$ and its low-energy projection are
\begin{align*}
 H_{\mathrm{sp}}&=\Delta_m+\lambda\sum_{a=1}^m v_a^0(l_a\omega)
          +u\sum_{1\le a<a'\le m}\mathbf1_{\{l_a=l_{a'}\}},\\
 P_{\mathrm{low}}&=\mathbf1_{[-2m\lambda,2m\lambda]}(H_{\mathrm{sp}}).
\end{align*}

\paragraph{A uniform threshold for resonant moves.}
For collision-free endpoints, moving label $a$ from $n$ to
$n+k$ changes the normalized potential by $F_{a,k}(n\omega)$.
Moving labels $a,a'$ from $n,n+1$ to $n+1,n+2$, respectively,
gives $F^*_{a,a'}(n\omega)$, where
\begin{align*}
 F_{a,k}(x)&=v_a^0(x+k\omega)-v_a^0(x)\qquad(k=1,2),\\
 F_{a,a'}^*(x)&=F_{a,1}(x)+F_{a',1}(x+\omega)\qquad(a\ne a').
\end{align*}
Choose an integer $h_v>0$ with $\widehat v(h_v)\ne0$. Let
$\Omega_{\mathrm{sp}}$ consist of the frequencies in $\Omega_{\mathrm D}$
satisfying
\begin{equation}\label{eq:slow-freq}
 |\mathrm{e}_{\T}(h_v\theta_{a+2})+\mathrm{e}_{\T}(h_v(\theta_{a'+2}+\omega))|
       \ge c_{\mathrm{ang}}
       \qquad(1\le a,a'\le m,\ a\ne a').
\end{equation}
Each ordered pair excludes measure $O(c_{\mathrm{ang}})$ since
multiplication by $h_v$ preserves Lebesgue measure on $\T$.
As $|\T\setminus\Omega_{\mathrm D}|<\varepsilon/3$, we can fix
$c_{\mathrm{ang}}>0$ so that the compact set $\Omega_{\mathrm{sp}}$
has complement of measure less than $2\varepsilon/3$. For $m=1$
there are no pair tests.

Let $\mathcal F_\omega$ be the list of all $F_{a,k}$ and
$F^*_{a,a'}$. For $\omega\in\Omega_{\mathrm{sp}}$ every member is
real analytic with finitely many zeros. In fact, irrationality
and the least period of $v$ exclude $F_{a,k}\equiv0$.
The Fourier coefficient of $F^*_{a,a'}$ at $h_v$ is
\[
 \widehat v(h_v)(\mathrm{e}_{\T}(h_v\omega)-1)
       \big(\mathrm{e}_{\T}(h_v\theta_{a+2})+\mathrm{e}_{\T}(h_v(\theta_{a'+2}+\omega))\big),
\]
which is nonzero by irrationality and \eqref{eq:slow-freq}.

Define $G_\omega(x)=\min_{F\in\mathcal F_\omega}
\min\{|F(x)|,|F(x-\omega)|\}$. Each forward orbit meets
$\{G_\omega>0\}$ by density. Thus the positivity sets of the
continuous functions
\[
 (x,\omega)\longmapsto\max_{0\le q<L_{\mathrm{test}}}G_\omega(x+q\omega)
                  \qquad(L_{\mathrm{test}}\in\N)
\]
form an increasing open cover of $\T\times\Omega_{\mathrm{sp}}$.
By compactness we may fix $L_{\mathrm{test}}=L_{\mathrm{cl}}$ and then
choose the threshold to satisfy
\[
  0<\delta_{\mathrm{sp}}<
    \min\left\{1,\min_{(x,\omega)\in\T\times\Omega_{\mathrm{sp}}}
             \max_{0\le q<L_{\mathrm{cl}}}G_\omega(x+q\omega)\right\}.
\]
Cut the physical line $\Z$ at each edge $(n,n+1)$ with
$G_\omega(n\omega)\ge\delta_{\mathrm{sp}}$. Applying the preceding
minimum bound at $x=k\omega$ for each $k\in\Z$ shows that every $L_{\mathrm{cl}}$
consecutive edges contain a cut. Each resulting interval has
at most $L_{\mathrm{cl}}$ sites. The choices of $L_{\mathrm{cl}}$
and $\delta_{\mathrm{sp}}$ are independent of $M,\lambda$.

\begin{proposition}[Spectator propagation]\label{prop:slow}
For fixed $M\ge100d^2$ there are positive constants
$\Const,\Const_{\mathrm{sp}},\lambda_{\mathrm{sp}}$ depending only on
$d,v,\theta,\varepsilon,M$ such that for all
$\omega\in\Omega_{\mathrm{sp}}$, $\lambda\ge\lambda_{\mathrm{sp}}$,
nonempty $A_{\mathrm{in}},A_{\mathrm{out}}\subset\Z^m$ and $t\in\R$,
\begin{equation}\label{eq:slow-sets}
 \|\mathbf1_{A_{\mathrm{out}}} e^{-\mathrm i t H_{\mathrm{sp}}}P_{\mathrm{low}}\mathbf1_{A_{\mathrm{in}}}\|
 \le \Const\exp\left(-\tfrac12\operatorname{dist}_\infty(A_{\mathrm{in}},A_{\mathrm{out}})
                     +\Const\lambda^{-2}|t|\right).
\end{equation}
Here distances between sets are infima in the maximum norm.
For $v_{\mathrm{cone}}\ge\Const_{\mathrm{sp}}\lambda^{-2}$ and $s\ge0$
one has
\begin{equation}\label{eq:slow-cone}
 \big\|\mathbf1_{\{\operatorname{dist}_\infty(\mathbf l,A_{\mathrm{in}})\ge v_{\mathrm{cone}}|t|+s\}}
           e^{-\mathrm i t H_{\mathrm{sp}}}P_{\mathrm{low}}\mathbf1_{A_{\mathrm{in}}}\big\|
 \le \Const\exp(-v_{\mathrm{cone}}|t|/4-s/2).
\end{equation}
\end{proposition}

\begin{proof}
Let $D_{\mathrm{sp}}$ be the diagonal part of
$H_{\mathrm{sp}}/\lambda=D_{\mathrm{sp}}+hT_{\mathrm{sp}}$ with
$T_{\mathrm{sp}}=\Delta_m$. Denote by $P_{\mathrm{free}}$ the
coordinate projection onto configurations with pairwise distinct
coordinates. For $m=1$ both $P_{\mathrm{free}}$ and $P_{\mathrm{low}}$
equal $I$ when $\lambda>2$.

We use the weighted Schur norm
\[
 \|Z\|_*=\max\left\{\sup_{\mathbf l}\sum_{\mathbf l'} |Z_{\mathbf l
 \mathbf l'}|e^{\|\mathbf l-\mathbf l'\|_1},
                     \sup_{\mathbf l'}\sum_{\mathbf l} |Z_{\mathbf l
 \mathbf l'}|e^{\|\mathbf l-\mathbf l'\|_1}\right\}.
\]
The triangle inequality gives submultiplicativity. The norm is
invariant under adjoints and dominates the operator norm by the Schur
test. Matrices of finite norm form a Banach algebra by entrywise
convergence of Cauchy sequences and Fatou's lemma applied to
their differences. The notation $O_*$ refers to the weighted Schur norm with
constants uniform under the stated conditions.

\paragraph{Unitary conjugation through second order.}
For a matrix $Z$ of finite weighted norm let
$d_{\mathrm{gap}}=D_{\mathrm{sp}}(\mathbf l)-D_{\mathrm{sp}}(\mathbf l')$
for each pair $(\mathbf l,\mathbf l')$. Define
\begin{align*}
 Z^{\mathrm r}_{\mathbf l\mathbf l'}&=
 Z_{\mathbf l\mathbf l'}\mathbf1_{\{|d_{\mathrm{gap}}|<\delta_{\mathrm{sp}}\}},\\
 \mathcal S(Z)_{\mathbf l\mathbf l'}&=0
                      &&(|d_{\mathrm{gap}}|<\delta_{\mathrm{sp}}),\\
 \mathcal S(Z)_{\mathbf l\mathbf l'}&=Z_{\mathbf l\mathbf l'}/d_{\mathrm{gap}}
                      &&(|d_{\mathrm{gap}}|\ge\delta_{\mathrm{sp}}).
\end{align*}
Then $\|\mathcal S(Z)\|_*\le\delta_{\mathrm{sp}}^{-1}\|Z\|_*$ and
$[\mathcal S(Z),D_{\mathrm{sp}}]=Z^{\mathrm r}-Z$.
For self-adjoint $Z$ the matrix $\mathcal S(Z)$ is skew-adjoint.
Let
\[
 S_{\mathrm{sp}}=\mathcal S(T_{\mathrm{sp}}),\qquad
 B_{\mathrm{hop}}=(T_{\mathrm{sp}}+T_{\mathrm{sp}}^{\mathrm r})/2,\qquad
 L_{\mathrm{sp}}=[S_{\mathrm{sp}},B_{\mathrm{hop}}].
\]
Since $L_{\mathrm{sp}}$ is self-adjoint, the skew-adjoint generator
$hS_{\mathrm{sp}}+h^2\mathcal S(L_{\mathrm{sp}})$ defines a unitary
operator $\mathcal V_{\mathrm{sp}}=\exp(hS_{\mathrm{sp}}+h^2\mathcal S(L_{\mathrm{sp}}))$.
Expanding $\mathcal V_{\mathrm{sp}}(H_{\mathrm{sp}}/\lambda)\mathcal V_{\mathrm{sp}}^*$
via the Baker--Campbell--Hausdorff (Lie-series) formula
$\ee^X A \ee^{-X}=A+[X,A]+\tfrac12[X,[X,A]]+O_*(\|X\|_*^3\|A\|_*)$
and using $[\mathcal S(Z),D_{\mathrm{sp}}]=Z^{\mathrm r}-Z$ at orders
$h$ and $h^2$ yields
\begin{align}
 K_{\mathrm{conj}}&=\mathcal V_{\mathrm{sp}}(H_{\mathrm{sp}}/\lambda)\mathcal V_{\mathrm{sp}}^*
       =K_{\mathrm{tr}}+O_*(h^3),\notag\\
 K_{\mathrm{tr}}&=D_{\mathrm{sp}}+h T_{\mathrm{sp}}^{\mathrm r}
                      +h^2L_{\mathrm{sp}}^{\mathrm r}.
 \label{eq:slow-trunc}
\end{align}
More explicitly, the first commutator with $D_{\mathrm{sp}}$ at order $h$
replaces $T_{\mathrm{sp}}$ by $T_{\mathrm{sp}}^{\mathrm r}$. The coefficient
of $h^2$ is
\[
 [S_{\mathrm{sp}},T_{\mathrm{sp}}+[S_{\mathrm{sp}},D_{\mathrm{sp}}]/2]
     +[\mathcal S(L_{\mathrm{sp}}),D_{\mathrm{sp}}]
 =L_{\mathrm{sp}}+(L_{\mathrm{sp}}^{\mathrm r}-L_{\mathrm{sp}}).
\]
Since $\|T_{\mathrm{sp}}\|_*=2m\exp(1)$ and
$\|D_{\mathrm{sp}}\|_*\le m+M\binom m2$, the exponent of
$\mathcal V_{\mathrm{sp}}$ is $O_*(h)$. Absolute convergence for
$h\le1$ implies the stated remainder and $\|\mathcal V_{\mathrm{sp}}\|_*=O(1)$.
Both retained matrices connect only configurations with diagonal energy
difference below $\delta_{\mathrm{sp}}$. Thus $P_{\mathrm{free}}$ commutes
with $K_{\mathrm{tr}}$ by the gap $M-2m>\delta_{\mathrm{sp}}$.

\paragraph{Cancellation and bounded components.}
On $\Z^m$ join distinct collision-free configurations if the
corresponding entry in $T_{\mathrm{sp}}^{\mathrm r}$ or
$L_{\mathrm{sp}}^{\mathrm r}$ is nonzero. Keep all configurations
with collisions as isolated vertices. An edge of $T_{\mathrm{sp}}^{\mathrm r}$
moves one label by one step. An edge of $L_{\mathrm{sp}}^{\mathrm r}$
arises from two hops moving one label by two sites or two labels
by one site each.

For two moving labels, if both intermediate configurations are
collision-free, the two paths cancel in $L_{\mathrm{sp}}$. On a
collision-free edge the entries of $S_{\mathrm{sp}}$ and
$B_{\mathrm{hop}}$ depend only on the moved label, its starting site
and the directed step, since the contact term vanishes at both
ends. Calling the entries $s_a,b_a$ and $s_{a'},b_{a'}$ for the
two steps, the commutator contributes
\[
       s_a b_{a'}-b_a s_{a'}+s_{a'} b_a-b_{a'} s_a=0 .
\]
If either order passes through a collision, its first hop lands
on the other moving label, which must vacate the site to leave
a collision-free endpoint. Opposite steps then exchange the
two adjacent labels. Equal steps give, up to reversal,
$(l_a,l_{a'})=(n,n+1)\mapsto(n+1,n+2)$. Both orderings of
the labels occur, accounting for the ordered pairs in
\eqref{eq:slow-freq}.

Orient a nonexchange move to the right and let $n$ be the leftmost
starting site of a moving label. Let $F\in\mathcal F_\omega$
correspond to the move. The endpoint energy difference gives
\[
 \max\{G_\omega(n\omega),G_\omega((n+1)\omega)\}
 \le|F(n\omega)|<\delta_{\mathrm{sp}} .
\]
Neither $(n,n+1)$ nor $(n+1,n+2)$ is a cut.
A nonexchange move therefore stays inside a cut interval.
An exchange preserves all occupied sites, even across a cut.

Consequently the occupancy of every interval is constant on
each component. A label can change intervals only by exchange
with a label in a neighboring occupied interval. Each run has at
most $m$ occupied intervals of length at most $L_{\mathrm{cl}}$,
giving component diameter $\le mL_{\mathrm{cl}}$ in the maximum
norm even for equal phases.

\paragraph{The exact low-energy generator.}
By \eqref{eq:slow-trunc} choose $\lambda_{\mathrm{sp}}>2$ so that
$\|Z-D_{\mathrm{sp}}\|_*<m/2$ for both
$Z\in\{K_{\mathrm{tr}},K_{\mathrm{conj}}\}$ whenever
$\lambda\ge\lambda_{\mathrm{sp}}$. On $|z|=2m$ the diagonal ranges and
the Neumann series give
\begin{align*}
 \|(z-D_{\mathrm{sp}})^{-1}\|_*&\le1/m,\\
 \|(Z-D_{\mathrm{sp}})(z-D_{\mathrm{sp}})^{-1}\|_*&<1/2,\qquad
 \|(z-Z)^{-1}\|_*\le2/m .
\end{align*}
The two reducing blocks of $K_{\mathrm{tr}}$ have spectra in the
$m/2$-neighborhoods of their respective diagonal ranges.
Since $\pm2m$ are in the resolvent sets, the inner projections are
\[
 \mathbf1_{[-2m,2m]}(K_{\mathrm{tr}})=P_{\mathrm{free}},\qquad
 \mathbf1_{[-2m,2m]}(K_{\mathrm{conj}})=
 P'=\mathcal V_{\mathrm{sp}}P_{\mathrm{low}}\mathcal V_{\mathrm{sp}}^*.
\]
For $q=0,1$ the Riesz formula and resolvent identity give
\begin{align*}
 &K_{\mathrm{conj}}^qP'-K_{\mathrm{tr}}^qP_{\mathrm{free}}\\
 &\quad=\frac1{2\pi\mathrm i}\int_{|z|=2m} z^q
 (z-K_{\mathrm{conj}})^{-1}(K_{\mathrm{conj}}-K_{\mathrm{tr}})
 (z-K_{\mathrm{tr}})^{-1}\,\dd z
 =O_*(h^3).
\end{align*}
Thus $\|P'\|_*=O(1)$. The bounded self-adjoint generator
$H_{\mathrm{low}}=\lambda K_{\mathrm{conj}}P'$ on all of
$\ell^2(\Z^m)$ vanishes on $\ker P'$ and satisfies
\begin{equation}\label{eq:slow-block}
 H_{\mathrm{low}}=\lambda K_{\mathrm{tr}}P_{\mathrm{free}}+E_{\mathrm{sp}},
 \qquad \|E_{\mathrm{sp}}\|_*\le\Const\lambda^{-2}
\end{equation}
since $\lambda h^3=\lambda^{-2}$. As $P'$ commutes with
$K_{\mathrm{conj}}$, we have the exact identity
\[
 e^{-\mathrm i t H_{\mathrm{sp}}}P_{\mathrm{low}}
  =\mathcal V_{\mathrm{sp}}^*e^{-\mathrm i tH_{\mathrm{low}}}P'
       \mathcal V_{\mathrm{sp}} .
\]

\paragraph{Exponential weights constant on the components.}
For $d_{\mathrm{sep}}=\operatorname{dist}_\infty(A_{\mathrm{in}},A_{\mathrm{out}})$ let
$f(\mathbf l)=\min(d_{\mathrm{sep}},\operatorname{dist}_\infty(\mathbf l,A_{\mathrm{in}}))$
and let $f_{\mathrm{cl}}(\mathbf l)$ be the minimum of $f$ on the component
of $\mathbf l$. The Lipschitz bound for $f$ and the component
diameter give $0\le f-f_{\mathrm{cl}}\le mL_{\mathrm{cl}}$, whence
\[
 |f_{\mathrm{cl}}(\mathbf l)-f_{\mathrm{cl}}(\mathbf l')|\le\|\mathbf l-\mathbf l'\|_1+mL_{\mathrm{cl}}.
\]
The weights $e^{\pm f_{\mathrm{cl}}/2}$ are bounded for fixed $d_{\mathrm{sep}}$.
The Schur test gives
$\|e^{f_{\mathrm{cl}}/2}Ze^{-f_{\mathrm{cl}}/2}\|\le e^{mL_{\mathrm{cl}}/2}\|Z\|_*$
independently of $d_{\mathrm{sep}}$. The leading operator
$\lambda K_{\mathrm{tr}}P_{\mathrm{free}}$ in \eqref{eq:slow-block} commutes with $f_{\mathrm{cl}}$ by the definition of the
graph. Applying the norm bound to $E_{\mathrm{sp}}$ therefore gives
\[
 \|e^{f_{\mathrm{cl}}/2}H_{\mathrm{low}}e^{-f_{\mathrm{cl}}/2}-H_{\mathrm{low}}\|
 \le (1+e^{mL_{\mathrm{cl}}/2})\|E_{\mathrm{sp}}\|_*
 \le\Const\lambda^{-2}.
\]
Duhamel's formula around the unitary group generated by
$H_{\mathrm{low}}$ and Gronwall's inequality yield
\[
 \|e^{f_{\mathrm{cl}}/2}e^{-\mathrm i tH_{\mathrm{low}}}e^{-f_{\mathrm{cl}}/2}\|
 \le\exp(\Const\lambda^{-2}|t|).
\]
The factors $\mathcal V_{\mathrm{sp}}^*,P',\mathcal V_{\mathrm{sp}}$ in the
exact evolution have uniformly bounded weighted Schur norms. Since $f_{\mathrm{cl}}=0$ on $A_{\mathrm{in}}$ and
$f_{\mathrm{cl}}\ge d_{\mathrm{sep}}-mL_{\mathrm{cl}}$ on $A_{\mathrm{out}}$,
restricting the product yields \eqref{eq:slow-sets}.
For \eqref{eq:slow-cone} take $A_{\mathrm{out}}$ to be the indicated
exterior region. For $A_{\mathrm{out}}=\varnothing$ the restriction
is zero. Otherwise $d_{\mathrm{sep}}\ge v_{\mathrm{cone}}|t|+s$.
Choosing $\Const_{\mathrm{sp}}$ four times the time coefficient
$\Const$ of \eqref{eq:slow-sets} produces \eqref{eq:slow-cone}.
\end{proof}

\subsection{Scattering with all pairwise contacts}

For $\omega\in\Omega_{\mathrm{sp}}\subset\Omega_{\mathrm D}$ fix
$M\ge100d^2$ large enough for Lemmas~\ref{lem:ac-channel}
and~\ref{lem:ac-packet}. Take $\lambda\ge\lambda_{\mathrm{sp}}$
with $\lambda>\max(M,\Const_{\mathrm{sp}}M/(2\sin\alpha))$.
Subdivide the speed interval into four equal parts, so that
\[
 v_{\mathrm{slow}}:=\Const_{\mathrm{sp}}\lambda^{-2}
 <v_{\mathrm{edge}}
 <v_{\mathrm{out}}<v_{\mathrm{test}}<v_{\mathrm{pair}} .
\]
The gap above $v_{\mathrm{slow}}$ absorbs the radius of any
fixed initial spectator support. The cutoff changes between
$v_{\mathrm{edge}}$ and $v_{\mathrm{out}}$.
The speed $v_{\mathrm{test}}$ allows for a nearest-neighbor hop
at the outer edge of the transition. Time estimates below
are uniform in $\omega$ at fixed $M,\lambda$ and these speeds.

For $x=\theta_1$ let $H_0=H^{\mathrm{pair}}_x\otimes I+
I\otimes H_{\mathrm{sp}}$. The difference $H-H_0$ consists
of every contact between a member of the pair and a spectator.
Since $n_2=\sigma j$, formula \eqref{eq:signed-model} gives
\begin{equation}\label{eq:ac-cross}
 V_{\mathrm{cross}}=H-H_0
 =u\sum_{a=1}^m\big(\mathbf1_{\{n_1=l_a\}}
                            +\mathbf1_{\{\sigma j=l_a\}}\big).
\end{equation}

\begin{proposition}[Existence of the wave operator]\label{prop:ac-scatter}
For $\omega\in\Omega_{\mathrm{sp}}$ and $M,\lambda$ as in the
speed comparison above, the limit
\[
 W_+F=\lim_{t\to+\infty}e^{\mathrm i tH}e^{-\mathrm i tH_0}F
\]
exists in norm for each $F$ in the closed Hilbert tensor product
$\mathcal K_0=\operatorname{ran}\mathcal U\otimes
\operatorname{ran}P_{\mathrm{low}}$. The map $W_+$ is an isometry
intertwining $H_0|_{\mathcal K_0}$ with $H$.
The range of $W_+$ reduces $H$ and the restriction to
$\operatorname{ran}W_+$ is
unitarily equivalent to
\[
 M_y\otimes I+I\otimes H_{\mathrm{sp}}|_{\operatorname{ran}P_{\mathrm{low}}}
 \quad\text{on }L^2(K,\dd y)\otimes\operatorname{ran}P_{\mathrm{low}}
\]
with $K$ as in \eqref{eq:ac-size}.
\end{proposition}

\begin{proof}
For $\psi=P_{\mathrm{low}}\phi$ with $\phi$ supported in
$[-R_{\mathrm{supp}},R_{\mathrm{supp}}]^m$ and
$t\ge R_{\mathrm{supp}}/(v_{\mathrm{edge}}-v_{\mathrm{slow}})$,
every point of $\{\|\mathbf l\|_\infty\ge v_{\mathrm{edge}}t\}$
is at distance at least $v_{\mathrm{slow}}t$ from the cube.
Proposition~\ref{prop:slow} with the cube as input set and
$s=0$ in \eqref{eq:slow-cone} gives
\begin{equation}\label{eq:ac-slow}
 \|\mathbf1_{\{\|\mathbf l\|_\infty\ge v_{\mathrm{edge}}t\}}\,
        e^{-\mathrm i tH_{\mathrm{sp}}}\psi\|_2
        \le\Const\|\phi\|_2\exp(-v_{\mathrm{slow}}t/4).
\end{equation}

\paragraph{Cook's method with a moving cutoff.}
In Cook's method~\cite{Cook} we gain a factor $t^{-1}$ by
differentiating a moving cutoff. Choose
$\chi_{\mathrm{cut}}\in C^\infty(\R,[0,1])$ with
\[
 \chi_{\mathrm{cut}}|_{(-\infty,-v_{\mathrm{out}}]}=1,\qquad
 \chi_{\mathrm{cut}}|_{[-v_{\mathrm{edge}},\infty)}=0,\qquad
 \Xi_t=\chi_{\mathrm{cut}}(n_1/t)\chi_{\mathrm{cut}}(j/t)
 \quad(t>0).
\]
Here $\Xi_t$ acts by multiplication independently of the spectators.
For $F=\mathcal U f\otimes\psi$ with $f$ as in
Lemma~\ref{lem:ac-packet} and $\psi=P_{\mathrm{low}}\phi$ for
finitely supported $\phi$, commutation of the tensor factors gives
\[
 e^{-\mathrm i tH_0}F=
 e^{-\mathrm i tH^{\mathrm{pair}}_x}\mathcal U f
 \otimes e^{-\mathrm i tH_{\mathrm{sp}}}\psi .
\]
Since $\operatorname{supp}(I-\Xi_t)\subseteq
\{\max(n_1,j)\ge-v_{\mathrm{out}}t\}$,
\eqref{eq:packet-cone} at speed $v_{\mathrm{out}}$ yields
\[
 \|(I-\Xi_t)e^{-\mathrm i tH_0}F\|=O_{f,\phi}(t^{-1/4}).
\]
Boundedness of $s\chi_{\mathrm{cut}}'(s)$ and $s^2\chi_{\mathrm{cut}}''(s)$
gives a uniform Taylor remainder, hence norm differentiability
of $\Xi_t$ for $t>0$. Thus
\[
 \frac{\dd}{\dd t}\big(e^{\mathrm i t H}\Xi_te^{-\mathrm i t H_0}F\big)
 =e^{\mathrm i t H}\big(\partial_t \Xi_t+\mathrm i[H_0,\Xi_t]+\mathrm i V_{\mathrm{cross}}\Xi_t\big)
     e^{-\mathrm i t H_0}F .
\]
The commutator involves only the four pair hops, each with a
cutoff difference bounded by $\Const/t$. Thus
\[
 \|\partial_t\Xi_t\|+\|[H_0,\Xi_t]\|\le\Const/t .
\]
For $\max(n_1,j)<-v_{\mathrm{out}}t-1$ the cutoff equals one at
the input and all neighboring sites. Hence the derivative and
commutator use inputs only where
\[
 \max(n_1,j)\ge-v_{\mathrm{out}}t-1\ge-v_{\mathrm{test}}t
 \qquad\big(t\ge(v_{\mathrm{test}}-v_{\mathrm{out}})^{-1}\big).
\]
Applying \eqref{eq:packet-cone} with $\upsilon=v_{\mathrm{test}}$ gives
\[
 \|(\partial_t\Xi_t+\mathrm i[H_0,\Xi_t])e^{-\mathrm i tH_0}F\|
 \le\Const_{f,\phi}t^{-1}t^{-1/4}=\Const_{f,\phi}t^{-5/4}.
\]

On $\operatorname{supp}(V_{\mathrm{cross}}\Xi_t)$ both $n_1$ and
$j$ are below $-v_{\mathrm{edge}}t$. By \eqref{eq:ac-cross}
some $l_a\in\{n_1,\sigma j\}$, so $|l_a|\ge v_{\mathrm{edge}}t$
for either orientation. Hence
\[
 \|V_{\mathrm{cross}}\Xi_te^{-\mathrm i t H_0}F\|
 \le\|V_{\mathrm{cross}}\|\,\|\mathcal U f\|\,
 \|\mathbf1_{\{\|\mathbf l\|_\infty\ge v_{\mathrm{edge}} t\}}e^{-\mathrm i t H_{\mathrm{sp}}}\psi\| .
\]
By \eqref{eq:ac-slow}, for
\[
 t\ge T_{\mathrm{cut}}:=\max\{1,R_{\mathrm{supp}}/(v_{\mathrm{edge}}-v_{\mathrm{slow}}),
                      1/(v_{\mathrm{test}}-v_{\mathrm{out}})\}
\]
we obtain
\[
 \left\|\frac{\dd}{\dd t}\big(e^{\mathrm i t H}\Xi_te^{-\mathrm i t H_0}F\big)\right\|
 \le\Const_{f,\phi,M,\lambda}\big(t^{-5/4}+\ee^{-v_{\mathrm{slow}}t/4}\big).
\]
The right side is integrable at infinity and the derivative is
continuous on $[1,T_{\mathrm{cut}}]$. Thus the modified evolution
converges in norm on $F$. Removing $\Xi_t$ costs $O_{f,\phi}(t^{-1/4})$.
Lipschitz functions on $\mathcal P$ are dense in
$\mathcal H_{\mathrm{pair}}$ by smooth approximation of the zero
extension on $I_\alpha$. Since $\mathcal U$ and $P_{\mathrm{low}}$
are bounded, the tensors used above span a dense subspace of
$\mathcal K_0$. Unitarity of $e^{\mathrm i tH}e^{-\mathrm i tH_0}$
extends the strong limit to $\mathcal K_0$ and preserves norms there.

In particular $\|e^{-\mathrm i tH}W_+F-e^{-\mathrm i tH_0}F\|\to0$
for every $F\in\mathcal K_0$. Thus the two particles remain
asymptotically bound in the scattering states. Indeed
\eqref{eq:ac-confinement} and $\|\mathcal U f\|\ge\|f\|/2$
give an operator norm bound on $\operatorname{ran}\mathcal U$.
Tensoring with the unitary spectator evolution and using
the norm limit gives, for every integer $a_{\mathrm{sep}}\ge1$,
\[
 \limsup_{t\to+\infty}
 \|\mathbf1_{\{|n_1-j|\ge a_{\mathrm{sep}}\}}\,
      e^{-\mathrm i tH}W_+F\|_2
 \le\Const u^{-1}2^{-a_{\mathrm{sep}}}\|F\|_2 .
\]

\paragraph{Intertwining on the scattering subspace.}
The space $\mathcal K_0$ reduces $H_0$ by
Lemma~\ref{lem:ac-channel} and the spectral definition of
$P_{\mathrm{low}}$. For $s\in\R$ and $F\in\mathcal K_0$
we may thus take the limit
\[
 e^{-\mathrm i sH}W_+F
 =\lim_{t\to\infty} e^{\mathrm i(t-s)H}e^{-\mathrm i(t-s)H_0}
                   e^{-\mathrm i sH_0}F
 =W_+e^{-\mathrm i sH_0}F .
\]
Both signs of $s$ are allowed, so the closed range reduces $H$.
Differentiation at $s=0$ yields the generator identity.
The unitary representation on $L^2(K,\dd y)$ from
Lemma~\ref{lem:ac-channel}, tensored with the identity on
$\operatorname{ran}P_{\mathrm{low}}$, yields the asserted
equivalence after composition with $W_+$.
\end{proof}

\subsection{Infinite rank in spectral windows and absolute continuity}

For $\lambda>2$ and a window of radius $\delta_{\mathrm{win}}$ we use
\[
 0<\frac{\delta_{\mathrm{win}}}{4m}
    <\frac{\delta_{\mathrm{win}}}{2m}
    <\delta_{\mathrm{win}}<m(\lambda-2).
\]
The first two bounds control the one-particle residual before
and after translation. The window detects the spectral mass of
a product of $m$ translated states. The final gap separates
the upper bound $m(\lambda+2)$ from the cutoff $2m\lambda$.

For $x\in\T$ let $H^{(1)}_x=\Delta_1+\lambda v(x+n\omega)$ on
$\ell^2(\Z)$ and denote the low-energy spectator restriction by
$D_{\mathrm{low}}=H_{\mathrm{sp}}|_{\operatorname{ran}P_{\mathrm{low}}}$.
Spatial separation allows us to use one test vector at a
single energy in all spectator coordinates.

\begin{lemma}[Infinite rank from a finite test vector]\label{lem:weyl}
Let $\omega$ be irrational, $\lambda>2$ and
$0<\delta_{\mathrm{win}}<m(\lambda-2)$. Suppose $E_{\mathrm{one}}\in\R$ satisfies $|E_{\mathrm{one}}|\le\lambda+2$
and for some $x\in\T$ a finitely supported unit vector $f$ satisfies
$\|(H^{(1)}_x-E_{\mathrm{one}})f\|\le\delta_{\mathrm{win}}/(4m)$.
Then the spectral projection of $D_{\mathrm{low}}$ on
$(m E_{\mathrm{one}}-\delta_{\mathrm{win}},m E_{\mathrm{one}}+\delta_{\mathrm{win}})$
has infinite rank.
\end{lemma}

\begin{proof}
For $(\mathcal T_k f)(n)=f(n-k)$ we have
$\mathcal T_k^*H^{(1)}_y\mathcal T_k=H^{(1)}_{y+k\omega}$. The map
$y\mapsto H^{(1)}_y$ is norm continuous since $v$ is uniformly continuous.
For each $a=1,\ldots,m$ choose $k_a$ so that
$\theta_{a+2}+k_a\omega$ is close enough to $x$ to give
\[
 \|(H^{(1)}_{\theta_{a+2}}-E_{\mathrm{one}})\mathcal T_{k_a}f\|
 <\delta_{\mathrm{win}}/(2m).
\]
Every positive tail of the irrational orbit is dense. Choose
$k_a(j)$ in lexicographic order of $(j,a)$ starting at $(1,1)$,
placing each translated support strictly to the right of all
previous ones. Disjoint supports give an orthonormal sequence
and eliminate every spectator contact. Thus
\[
 F_j=\bigotimes_{a=1}^m\mathcal T_{k_a(j)}f,\qquad
 \|(H_{\mathrm{sp}}-m E_{\mathrm{one}})F_j\|
 <m\,\frac{\delta_{\mathrm{win}}}{2m}=\frac{\delta_{\mathrm{win}}}{2}.
\]
For the spectral projection $P_{\mathrm{win}}$ of $H_{\mathrm{sp}}$
on the open interval of radius $\delta_{\mathrm{win}}$ about
$m E_{\mathrm{one}}$, the spectral theorem and Bessel's inequality give
\begin{align*}
 \|(I-P_{\mathrm{win}})F_j\|^2
 &\le\delta_{\mathrm{win}}^{-2}\|(H_{\mathrm{sp}}-m E_{\mathrm{one}})F_j\|^2<1/4,\\
 3J/4&\le\sum_{j=1}^J\|P_{\mathrm{win}}F_j\|^2
 \le\operatorname{rank}P_{\mathrm{win}}\qquad(J\ge1).
\end{align*}
Letting $J\to\infty$ proves infinite rank. Since
$m|E_{\mathrm{one}}|+\delta_{\mathrm{win}}<2m\lambda$,
$P_{\mathrm{win}}\le P_{\mathrm{low}}$ and restriction to
$\operatorname{ran}P_{\mathrm{low}}$ preserves the rank.
\end{proof}

\begin{lemma}[Multiplicity of a tensor sum]\label{lem:rank}
Let $K\subset\R$ be compact and let $D_{\mathrm{fib}}$ be a bounded
self-adjoint operator on a separable Hilbert space $\mathcal K$.
On $L^2(K,\dd y)\otimes\mathcal K$ the operator
$A_{\mathrm{sum}}=M_y\otimes I+I\otimes D_{\mathrm{fib}}$ is
absolutely continuous with multiplicity
\begin{equation}\label{eq:rank}
 \mathfrak m(E)=\operatorname{rank} Q_E,\qquad
 Q_E=\mathbf1_{E-K}(D_{\mathrm{fib}})
 \qquad\text{for Lebesgue almost every }E .
\end{equation}
For any $s\in\R$ and $\delta_{\mathrm{win}}>0$, if the spectral
projection of $D_{\mathrm{fib}}$ on $I_{\mathrm{win}}=(s-\delta_{\mathrm{win}},s+\delta_{\mathrm{win}})$ has infinite rank, then
\begin{equation}\label{eq:rank-window}
 |(K+s)\setminus\mathcal D_\infty(A_{\mathrm{sum}})|
 \le\sup_{|t|<\delta_{\mathrm{win}}}|K\setminus(K+t)|.
\end{equation}
\end{lemma}

\begin{proof}
Represent $D_{\mathrm{fib}}$ by multiplication by $\varsigma(z)$
on $L^2(Z,\mu)$, using a countable disjoint union of cyclic
representations. After extension by zero off $K$, the change
of variables and its inverse are
\[
 (y,z)\longmapsto(y+\varsigma(z),z),\qquad
 (E,z)\longmapsto(E-\varsigma(z),z).
\]
Both preserve product measure by Fubini's theorem and translation
invariance. The image consists of all square-integrable functions
supported where $E-\varsigma(z)\in K$. Hence
\[
 Q_E=M_{\mathbf1_K(E-\varsigma(\cdot))},\qquad
 L^2(K,\dd y)\otimes\mathcal K\simeq
 \int_\R^\oplus Q_E\mathcal K\,\dd E,\qquad A_{\mathrm{sum}}\simeq M_E .
\]
Joint measurability of the indicator produces a measurable field
of projections. In an orthonormal basis $(e_j)$ of $\mathcal K$
the rank $\sum_j\|Q_Ee_j\|^2$ is measurable.
The scalar spectral measure of $g$ is
$\|g(E)\|_{\mathcal K}^2\,\dd E$. Absolute continuity follows
and the direct integral multiplicity theorem gives \eqref{eq:rank}.

Choose an orthonormal sequence $f_j$ in the range of
$\mathbf1_{I_{\mathrm{win}}}(D_{\mathrm{fib}})$ and let $\mu_j$ be the corresponding
scalar spectral measures, so $\mu_j(I_{\mathrm{win}})=1$. By spectral calculus
\[
 \|Q_Ef_j\|^2=\int_{I_{\mathrm{win}}}\mathbf1_K(E-t)\,\dd\mu_j(t).
\]
On the measurable set
$F=\{E\in K+s:\operatorname{rank}Q_E<\infty\}$ we have $\|Q_E f_j\|\to0$
by Bessel's inequality for the finite-dimensional range of $Q_E$.
Dominated convergence on $F$ and Tonelli's theorem give
\begin{align*}
 |F|&=\lim_{j\to\infty}\int_F (1-\|Q_E f_j\|^2)\,\dd E\\
    &=\lim_{j\to\infty}\int_{I_{\mathrm{win}}} |F\setminus(K+t)|\,\dd\mu_j(t)
       \le \sup_{|t-s|<\delta_{\mathrm{win}}}|(K+s)\setminus(K+t)|.
\end{align*}
Translating by $-s$ proves \eqref{eq:rank-window} without any
regularity assumption on the spectator spectral measures.
\end{proof}

Under the hypotheses of Proposition~\ref{prop:ac-scatter} the
scattering subspace carries $A_{\mathrm{sum}}$ with
$D_{\mathrm{fib}}=D_{\mathrm{low}}$ and $K$ as in \eqref{eq:ac-size}.
Lemma~\ref{lem:rank} places the entire subspace in $\mathcal H_{\mathrm{ac}}(H)$.
Since the subspace reduces $H$, the absolutely continuous spectral
multiplicities for the two orthogonal summands of $H$ add
Lebesgue almost everywhere. Thus \eqref{eq:rank-window} holds with
$\mathcal D_\infty(H)$ in place of $\mathcal D_\infty(A_{\mathrm{sum}})$.
We fix a Borel representative of $\mathcal D_\infty(H)$.

For $0<\delta_{\mathrm{win}}\le1/u$ and $|t|<\delta_{\mathrm{win}}$
the energy part of \eqref{eq:packet-extension} at $a=ut$ gives
$|K\setminus(K+t)|\le\Const\sqrt{\delta_{\mathrm{win}}/u}$.
Whenever the projection of $D_{\mathrm{low}}$ on
$(s-\delta_{\mathrm{win}},s+\delta_{\mathrm{win}})$ has infinite
rank, \eqref{eq:rank-window} therefore gives
\begin{equation}\label{eq:translation-K}
 |(K+s)\setminus\mathcal D_\infty(H)|\le\Const\sqrt{\delta_{\mathrm{win}}/u}.
\end{equation}

\subsection{The measure of the band}

For fixed $M$ and sufficiently large $\lambda$ we use
\[
     0<\lambda^{-4}<u^{-1}<1<2<20<\lambda .
\]
A finite Dirichlet section gives residual $O(\lambda^{-4})$
in the original energy units, small compared with the length
of $K$ of order $u^{-1}$. Unit hopping has norm two on the
line. We impose a gap of twenty between the central diagonal
value and the other values in the section.

\paragraph{The finite frequency tests.}
Let $R_v$ bound the cardinality of each real level of $v$.
Such an integer exists because $v'$ has finitely many zeros
and $v$ is strictly monotone between consecutive critical points.
For $J_{\mathrm{sec}}=R_v+3$ we require all zeros of
\[
 x\longmapsto v(x+q\omega)-v(x)
       \qquad (q\in\Z,\ 0<|q|\le J_{\mathrm{sec}})
\]
to be simple. On the regular locus of $v(x)=v(y)$ let
$\pi_{\mathrm{diff}}(x,y)=y-x$. A tangent vector gives
\[
 \dd\pi_{\mathrm{diff}}(v'(y),v'(x))=v'(x)-v'(y).
\]
By Sard's theorem the critical values form a null set. The singular
locus consists of finitely many pairs of critical points of $v$.
Consequently
\[
 S_v=\{y-x:v(x)=v(y),\ v'(x)=v'(y)\},\qquad |S_v|=0 .
\]
A nonsimple zero forces $q\omega\in S_v$. Each map
$\omega\mapsto q\omega$ preserves measure for $q\ne0$.
Since $|\T\setminus\Omega_{\mathrm{sp}}|<2\varepsilon/3$,
inner regularity yields a compact set independent of $M,\lambda$ with
\[
 \Omega_{\mathrm{ac}}\subset
 \Omega_{\mathrm{sp}}\setminus\bigcup_{0<|q|\le J_{\mathrm{sec}}}
             \{\omega:q\omega\in S_v\},\qquad
 |\Omega_{\mathrm{ac}}|>1-\varepsilon .
\]

\begin{proof}[Completion of the proof of Theorem~\ref{thm:core}\,\textup{(ii)}]
Choose $M_0\ge 100d^2$ large enough for Proposition~\ref{prop:ac-scatter}
and fix $M\ge M_0$. For every $\omega\in\Omega_{\mathrm{ac}}$ we
take $\lambda$ above the uniform scattering threshold for $M$.
All further bounds on $\lambda$ will also be uniform in $\omega$.
In the estimates below, implicit constants may depend on
$d,v,\theta,\sigma,\varepsilon$ and on $M$ where indicated.

\emph{Separation of diagonal values.}
For $d_n(x)=\lambda v(x+n\omega)$ let
\[
 X_\lambda=\{x\in\T: |d_n(x)-d_0(x)|\ge20
                          \quad(0<|n|\le J_{\mathrm{sec}})\}.
\]
For $0<|n|\le J_{\mathrm{sec}}$ the zeros of $v(x+n\omega)-v(x)$
in $\T\times\Omega_{\mathrm{ac}}$ form a compact set covered by
finitely many open rectangles where the $x$ derivative has fixed sign
and modulus bounded below. Off the rectangles the modulus of
the difference is bounded below by compactness. For large $\lambda$
the mean value theorem thus gives at most one deleted interval
per rectangle at fixed $\omega$, of length $O(\lambda^{-1})$.
Summing over the rectangles and the $2J_{\mathrm{sec}}$ indices gives
\[
 |\T\setminus X_\lambda|\le\Const_{v,\Omega_{\mathrm{ac}}}\lambda^{-1},
 \qquad \#\pi_0(X_\lambda)
      \le\Const_{v,\Omega_{\mathrm{ac}}}.
\]

Uniformly in $(x,\omega)\in\T\times\Omega_{\mathrm{ac}}$ there exists
$c_{\mathrm{sep}}>0$ depending only on $v,\Omega_{\mathrm{ac}}$ such that
\[
 \#\{n:0<|n|\le J_{\mathrm{sec}},\
       |d_n(x)-d_0(x)|<c_{\mathrm{sep}}\lambda\}\le R_v-1 .
\]
Otherwise compactness and finiteness of the index set would give
a limiting pair with $v(x+n\omega)=v(x)$ for $R_v$ distinct
nonzero indices. Irrationality gives $R_v+1$ distinct points
on one level, contradicting the definition of $R_v$.

\paragraph{A finite test vector.}
On $[-J_{\mathrm{sec}},J_{\mathrm{sec}}]\cap\Z$ take the Dirichlet
restriction of $H^{(1)}_x$ for $x\in X_\lambda$. By the min--max
principle the ordered eigenvalues change by at most two
when the hopping is added to the diagonal. Thus there is
exactly one eigenvalue $E_{\mathrm{sec}}(x)$ within two of
$d_0(x)$ and the other eigenvalues stay at distance at least
eighteen from $d_0(x)$. The index of $d_0(x)$ in the ordered
diagonal is constant on each component of $X_\lambda$, so
$E_{\mathrm{sec}}$ is continuous there.

Let $f_x$ be a normalized eigenvector at $E_{\mathrm{sec}}(x)$,
extended by zero. For either choice of sign take
$a_j=|f_x(\pm j)|$, $0\le j\le J_{\mathrm{sec}}+1$.
Starting with $a_{J_{\mathrm{sec}}+1}=0$, the eigenvalue
equation gives by descending induction for $j=J_{\mathrm{sec}},\ldots,1$
\[
 \big(|E_{\mathrm{sec}}(x)-d_{\pm j}(x)|-1\big)a_j
       \le a_{j-1}.
\]
In fact, $|E_{\mathrm{sec}}-d_{\pm j}|a_j\le a_{j-1}+a_{j+1}$
and $a_{j+1}\le a_j$ imply the displayed bound, which in
turn gives $a_j\le a_{j-1}$ since $|E_{\mathrm{sec}}-d_{\pm j}|\ge18$.
On each side at least $J_{\mathrm{sec}}-(R_v-1)=4$ factors
are bounded below by $c_{\mathrm{sep}}\lambda-3$.

Multiplying along the side and using $a_0\le1$ gives
$a_{J_{\mathrm{sec}}}\le(c_{\mathrm{sep}}\lambda-3)^{-4}$
when $c_{\mathrm{sep}}\lambda\ge4$. The only possible
nonzero residual entries of $f_x$ are at $\pm(J_{\mathrm{sec}}+1)$.
Their moduli are the corresponding boundary values, giving
\[
 \|(H^{(1)}_x-E_{\mathrm{sec}}(x))f_x\|
 \le\sqrt{2}(c_{\mathrm{sep}}\lambda-3)^{-4}
 \le\Const_{\mathrm{sec}}\lambda^{-4}
\]
for all sufficiently large $\lambda$.

\paragraph{A set of spectator energies.}
Define
\[
 T_\lambda=\{m E_{\mathrm{sec}}(x):x\in X_\lambda\},\qquad
 \delta_\lambda=4m\Const_{\mathrm{sec}}\lambda^{-4}.
\]
Since $|E_{\mathrm{sec}}|\le\lambda+2$ and
$\delta_\lambda\le1/u<m(\lambda-2)$ for large $\lambda$ at
fixed $M$, Lemma~\ref{lem:weyl} applies with
$E_{\mathrm{one}}=E_{\mathrm{sec}}(x)$ and $\delta_{\mathrm{win}}=\delta_\lambda$.
Thus the spectral projection of $D_{\mathrm{low}}$ within
$\delta_\lambda$ of each $s\in T_\lambda$ has infinite rank
and \eqref{eq:translation-K} holds at every such $s$.

The number of components of $X_\lambda$ is uniformly bounded.
Their images under $m E_{\mathrm{sec}}$ are compact intervals in
$[-m(\lambda+2),m(\lambda+2)]$. Moreover
\begin{equation}\label{eq:ac-spectator-net}
         |[-m\lambda,m\lambda]\setminus T_\lambda|\le\Const,
              \qquad |T_\lambda|\le\Const\lambda .
\end{equation}
Indeed $m\lambda v(\T)=[-m\lambda,m\lambda]$ by symmetry and
\[
 |m\lambda v(\T\setminus X_\lambda)|
 \le m\lambda\|v'\|_\infty|\T\setminus X_\lambda|=O(1).
\]
On each retained component $I$, $|m\lambda v-mE_{\mathrm{sec}}|\le2m$
bounds the displacement of each endpoint of the image interval
by $2m$. Hence $|m\lambda v(I)\setminus mE_{\mathrm{sec}}(I)|\le4m$.

\paragraph{Integration over total energy.}
Let $I_m=[u-m\lambda,u+m\lambda]$. For $y\in K$ the interval
$I_m-y$ is a translate of $[-m\lambda,m\lambda]$ by at most
$9/u$ in absolute value by \eqref{eq:ac-size}. Thus
$|(I_m-y)\setminus T_\lambda|\le\Const+9/u$ by
\eqref{eq:ac-spectator-net}. Integrate over $E\in I_m$ and
$y\in K$, splitting according to whether $s=E-y$ belongs
to $T_\lambda$. Tonelli's theorem and \eqref{eq:translation-K}
give
\begin{align*}
 |K|\,|I_m\setminus\mathcal D_\infty(H)|
 &\le \int_{T_\lambda}|(K+s)\setminus\mathcal D_\infty(H)|\,\dd s
       +\int_K |(I_m-y)\setminus T_\lambda|\,\dd y\\
 &\le \Const\lambda\sqrt{\delta_\lambda/u}+\Const|K|.
\end{align*}
Dividing by $|K|\ge\nu_{\mathrm{pair}}/u$ in \eqref{eq:ac-size} gives
\[
 |I_m\setminus\mathcal D_\infty(H)|
 \le\Const+\Const\lambda\sqrt{u\delta_\lambda}
 =\Const+O_M(\lambda^{-1/2})
 \qquad(u=M\lambda).
\]
The estimate is uniform on $\Omega_{\mathrm{ac}}$ for large $\lambda$
at fixed $M$. Reversing $j=\sigma n_2$ preserves spectral multiplicity.
With $m=d-2\in\{1,2\}$ we obtain \eqref{eq:symmetric-band}
with the stated dependencies, which proves Theorem~\ref{thm:core}\,\textup{(ii)}.
\end{proof}

\begingroup
\linespread{1.0}\selectfont

\endgroup

\begin{thebibliography}{99}
\bibitem{AW}
M.~Aizenman and S.~Warzel,
\emph{Localization bounds for multiparticle systems},
Comm. Math. Phys. \textbf{290} (2009), 903--934.
\doi{10.1007/s00220-009-0792-6}

\bibitem{BVO}
E.~Baro, J.~de Vicente and M.~Otero,
\emph{Locally $\C$-Nash groups},
\href{https://arxiv.org/abs/1707.08171v3}{\textup{arXiv:1707.08171v3}} (2018).

\bibitem{BPR}
S.~Basu, R.~Pollack and M.-F.~Roy,
\emph{Algorithms in Real Algebraic Geometry}, second ed.,
Algorithms Comput. Math. \textbf{10}, Springer, Berlin, 2006.
\doi{10.1007/3-540-33099-2}

\bibitem{BN}
G.~Binyamini and D.~Novikov,
\emph{Complex cellular structures},
Ann. of Math. (2) \textbf{190} (2019), 145--248.
\doi{10.4007/annals.2019.190.1.3}

\bibitem{Bou}
J.~Bourgain,
\emph{Anderson localization for quasi-periodic lattice
Schr\"odinger operators on $\Z^d$, $d$ arbitrary},
Geom. Funct. Anal. \textbf{17} (2007), 682--706.
\doi{10.1007/s00039-007-0610-2}

\bibitem{BG}
J.~Bourgain and M.~Goldstein,
\emph{On nonperturbative localization with quasi-periodic potential},
Ann. of Math. (2) \textbf{152} (2000), 835--879.
\doi{10.2307/2661356}

\bibitem{BGS}
J.~Bourgain, M.~Goldstein and W.~Schlag,
\emph{Anderson localization for Schr\"odinger operators on $\Z^2$
with quasi-periodic potential},
Acta Math. \textbf{188} (2002), 41--86.
\doi{10.1007/BF02392795}

\bibitem{BK}
J.~Bourgain and I.~Kachkovskiy,
\emph{Anderson localization for two interacting quasiperiodic particles},
Geom. Funct. Anal. \textbf{29} (2019), 3--43.
\doi{10.1007/s00039-019-00478-4}

\bibitem{CS2}
V.~Chulaevsky and Y.~Suhov,
\emph{Eigenfunctions in a two-particle Anderson tight binding model},
Comm. Math. Phys. \textbf{289} (2009), 701--723.
\doi{10.1007/s00220-008-0721-0}

\bibitem{CSN}
V.~Chulaevsky and Y.~Suhov,
\emph{Multi-particle Anderson localisation: induction on the number of particles},
Math. Phys. Anal. Geom. \textbf{12} (2009), 117--139.
\doi{10.1007/s11040-008-9055-6}

\bibitem{Cook}
J.~M.~Cook,
\emph{Convergence to the M{\o}ller wave-matrix},
Journal of Mathematics and Physics \textbf{36} (1957), 82--87.
\doi{10.1002/sapm195736182}

\bibitem{DM}
L.~van den Dries and C.~Miller,
\emph{Geometric categories and o-minimal structures},
Duke Math. J. \textbf{84} (1996), 497--540.
\doi{10.1215/S0012-7094-96-08416-1}

\bibitem{JLS}
S.~Jitomirskaya, W.~Liu and Y.~Shi,
\emph{Anderson localization for multi-frequency quasi-periodic operators on $\Z^d$},
Geom. Funct. Anal. \textbf{30} (2020), 457--481.
\doi{10.1007/s00039-020-00530-8}

\bibitem{Milne}
J.~S.~Milne,
\emph{Algebraic Groups}, Cambridge University Press,
Cambridge, 2017.
\href{https://www.jmilne.org/math/Books/iAG2017.pdf}{\textup{Author's edition}}

\bibitem{Shi}
Y.~Shi,
\emph{Nonperturbative localization for multifrequency quasiperiodic
Schr\"odinger operators}, preprint (2026),
[\textup{hexagon:2612.05306v3}].

\bibitem{Wolff}
T.~H.~Wolff,
\emph{An improved bound for Kakeya type maximal functions},
Rev. Mat. Iberoam. \textbf{11} (1995), 651--674.
\doi{10.4171/RMI/188}

\end{thebibliography}
\end{document}